\documentclass[a4paper]{amsart}
\usepackage{fullpage}
\usepackage{amsmath,amssymb,mathtools,booktabs,tikz}
\usetikzlibrary{arrows.meta,calc,decorations.markings,positioning}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\newcommand{\certificatefont}{\normalfont\rmfamily}
\usepackage{bm}
\usepackage{microtype}
\usepackage{needspace}
\usepackage{tabularx,array}
\usepackage[hypertexnames=false]{hyperref}
\usepackage{doi}
\usepackage{float,adjustbox,placeins}
\hypersetup{colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,
	pdfkeywords={Polynomial zeros, critical points, reciprocal moments, Sendov's conjecture},
	pdftitle={Proof of the Tang--Zhang conjecture}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{conj}[thm]{Conjecture}
\theoremstyle{remark}\newtheorem{rem}[thm]{Remark}
\numberwithin{equation}{section}
\newcommand{\E}{\mathbb E}
\newcommand{\D}{\mathbb D}

\newcommand{\step}[1]{\smallskip\noindent\emph{#1}\enspace}
\newcommand{\TZfile}[2]{\href{https://github.com/zhangteng2000/tang-zhang-first-moment-certificates/blob/12e7e3f053fb220df038b3d3817a2ae825370464/#1}{#2}}
\title{Proof of the Tang--Zhang conjecture}
\author[T.~Zhang]{Teng Zhang}
\address{School of Mathematics and Statistics, Xi'an Jiaotong University, Xi'an 710049, P. R. China}
\email{teng.zhang@stu.xjtu.edu.cn}
\begin{document}
	\setlength{\emergencystretch}{2em}
	\begin{abstract}
		A strengthening of Sendov's conjecture, proposed by Tang and the author,
		asserts that if $p$ is a polynomial of degree $n\ge2$ with all its zeros
		in the closed unit disk, then for each zero $a$ of $p$ and every real
		$\lambda\ge1$, the critical points $\zeta_1,\ldots,\zeta_{n-1}$ of $p$ satisfy
		\[
		\sum_{j=1}^{n-1}\frac{1}{|a-\zeta_j|^\lambda}\ge n-1.
		\]
		In this paper, we prove this conjecture and characterize all cases of equality.
	\end{abstract}
	\maketitle
	
	\section{Introduction}
	In 1958, Sendov conjectured that if all zeros of a polynomial $p$ of
	degree $n\ge2$ lie in the closed unit disk, then for every zero $a$ of
	$p$, there exists a critical point $\zeta$ of $p$ such that
	$|a-\zeta|\le1$. This long-outstanding conjecture was recently proved
	by Lech Mazur~\cite{Maz26}, and a streamlined exposition of the
	proof was subsequently given by Tao~\cite{Tao26}. More recently,
	the author~\cite{Zha26c} obtained a proof based on the $D$-companion
	matrix that requires no computer-assisted verification. Recently, several strengthenings of Sendov's conjecture have been established, including Borcea's $2$-variance conjecture \cite{BF26,Zha26b} and Schmeisser's conjecture \cite{Zha26d}.

	Motivated by Sendov's conjecture, Tang and the author
	\cite[Conjecture~1.10]{TZ25}
	(see also \cite[Conjecture~19]{Tao26})
	proposed the following family of inequalities strengthening
	Sendov's conjecture, with Sendov's conjecture itself appearing
	as the weakest limiting case as $\lambda\to\infty$.
	
	\begin{conj}\label{conj:tz}
		Let $p$ be a polynomial of degree $n\ge2$ with all its zeros
		in the closed unit disk, and let
		$\zeta_1,\ldots,\zeta_{n-1}$ be its critical points,
		counted with multiplicity.
		For every zero $a$ of $p$ and every $\lambda\ge1$,
		\begin{equation*}
			\sum_{j=1}^{n-1}\frac{1}{|a-\zeta_j|^\lambda}\ge n-1,
		\end{equation*}
		where a term with zero denominator in a
		reciprocal-distance sum is interpreted as $+\infty$.
	\end{conj}
	
	The endpoint $\lambda=1$ is the strongest assertion in Conjecture~\ref{conj:tz}, by the monotonicity of power means. 
	
	The author recently established the conjecture for $\lambda=2$
	in \cite{Zha26a}, from which the case $\lambda\ge2$ follows
	immediately by the power mean inequality. In this paper, we prove
	the conjecture in its strongest form, corresponding to $\lambda=1$,
	and characterize all cases of equality.

	\begin{thm}\label{thm:main}
		Let $p$ be a polynomial of degree $n\ge2$ with all its zeros
		in the closed unit disk, and let $\zeta_1,\ldots,\zeta_{n-1}$
		be its critical points, counted with multiplicity.
		Then, for every zero $a$ of $p$,
		\begin{equation*}
			\sum_{j=1}^{n-1}\frac{1}{|a-\zeta_j|}\ge n-1,
		\end{equation*}
		where a term with zero denominator is interpreted as $+\infty$.
		Equality holds if and only if $|a|=1$ and
		\[
		p(z)=c\begin{cases}
			z^2-a^2, & n=2,\\
			(z-a)(z^2+baz+a^2),\quad 1\le b\le2, & n=3,\\
			z^n-a^n\quad\text{or}\quad(z-a)(z+a)^{n-1}, & n\ge4,
		\end{cases}
		\]
		where $c$ is a nonzero complex constant.
	\end{thm}

	For two vectors $u,v\in\mathbb R^m$, let
	$u_1^\downarrow\ge\cdots\ge u_m^\downarrow$ and
	$v_1^\downarrow\ge\cdots\ge v_m^\downarrow$ denote their
	entries arranged in decreasing order. We say that $u$ is
	\emph{weakly majorized by} $v$, and write $u\prec_w v$, if
	\[
	\sum_{j=1}^k u_j^\downarrow
	\le \sum_{j=1}^k v_j^\downarrow,
	\qquad 1\le k\le m.
	\]
	For the theory of majorization, we refer the reader to \cite{MOA11}.
	
	\begin{rem}[Weak majorization]\label{rem:weak-majorization}
		At a simple zero $a$ of $p$, the inequality in
		Theorem~\ref{thm:main} is equivalent to
		\[
		(1,\ldots,1)\prec_w
		\left(\frac{1}{|a-\zeta_1|},\ldots,
		\frac{1}{|a-\zeta_{n-1}|}\right).
		\]
		Consequently, for every nondecreasing convex function
		$\varphi:[0,\infty)\to\mathbb R$, we have
		\[
		\sum_{j=1}^{n-1}\varphi\!\left(\frac{1}{|a-\zeta_j|}\right)
		\ge (n-1)\varphi(1).
		\]
		Taking $\varphi(t)=t^\lambda$ yields
		Conjecture~\ref{conj:tz} for every $\lambda\ge1$.
	\end{rem}
	
	\subsection{Notation}\label{sec:notation}
	
	Let $p$ be a polynomial of degree $n\ge2$ with all its zeros in the
	closed unit disk. At a simple zero $a$ of $p$, we may assume, after a
	rotation, that $0\le a\le1$. Denote the other zeros of $p$ by
	$z_1,\ldots,z_{n-1}$ and the critical points of $p$ by
	$\zeta_1,\ldots,\zeta_{n-1}$, all counted with multiplicity.
	We use the following notation throughout the paper.
	
	\begin{itemize}
		\item $\displaystyle q_j:=\frac{1}{a-\zeta_j}$ and
		$\displaystyle d_i:=\frac{1}{a-z_i}$, for $1\le i,j\le n-1$.
		
		\item $\displaystyle \mu:=\frac{1}{n-1}\sum_{j=1}^{n-1}q_j$ and
		$x:=\operatorname{Re}\mu$.
		
		\item $\displaystyle s:=\frac{1}{n-1}\sum_{j=1}^{n-1}|q_j|^2$,
		so that $\|q\|_2^2=(n-1)s$.
		
		\item $\displaystyle P:=\prod_{j=1}^{n-1}|q_j|$ and $E:=-\log P$.
		
		\item $\displaystyle F(w):=\prod_{j=1}^{n-1}(1-wq_j)$ and
		$\displaystyle J(w):=\int_0^wF(u)\,du$, where $w\in\mathbb C$.
		
		\item $\displaystyle H(t):=\prod_{j=1}^{n-1}(1-t+t|q_j|)$,
		where $0\le t\le1$.
		
		\item $h:=1-a^2$ and $\displaystyle \ell:=\frac{1}{1+a}$.
		
		\item $\displaystyle D:=\frac{\sqrt{s-1}}{a\sqrt{s}}$
		when $0<a<1$ and $s\ge1$.
		
		\item $\displaystyle W:=1-
		\frac{\max_{1\le j\le n-1}|q_j|^2}{(n-1)s}$.
		
		\item $\displaystyle E_0:=\frac{16}{5}\log(n-1)+1$.
		
		\item $\displaystyle e_k(\xi):=
		\sum_{1\le j_1<\cdots<j_k\le n-1}\xi_{j_1}\cdots\xi_{j_k}$
		for $\xi\in\mathbb C^{n-1}$ and $1\le k\le n-1$, with
		$e_0(\xi):=1$. The normalized elementary symmetric functions are
		$\displaystyle \widehat e_k(\xi):=
		\frac{e_k(\xi)}{\binom{n-1}{k}}$ for $0\le k\le n-1$.
		
		\item $\E$ denotes the arithmetic mean over the indicated list,
		and $u_+:=\max\{u,0\}$ for $u\in\mathbb R$.
	\end{itemize}
	
	For convenience, we write $r_j=|q_j|$ when only the moduli of
	$q_j$ are involved. We denote by $F_j$ and $H_j$ the products
	obtained from $F$ and $H$, respectively, by omitting the $j$th
	factor. Similarly, $F_{ij}$ and $H_{ij}$ denote the products
	with the $i$th and $j$th factors omitted. Unless otherwise
	stated, the indices $i$ and $j$ range from $1$ to $n-1$.
	As usual, an empty sum is zero and an empty product is one.

	\subsection{Overview of the proof}\label{sec:overview}
	
	The main idea is to reduce the proof of Theorem~\ref{thm:main} to the
	exclusion of a configuration in which the first absolute moment of the
	reciprocal critical points is exactly one. Two necessary integral
	inequalities provide the starting point for the exclusion argument.
	We combine analytic estimates with rigorous interval arithmetic to
	cover all degrees. We first settle the elementary cases.
	
	\begin{lem}[Elementary cases]\label{lem:elementary}
		Theorem~\ref{thm:main} holds if $a=0$, $|a|=1$, or $2\le n\le5$.
		In each of the three cases, the inequality is strict whenever $|a|<1$.
	\end{lem}
	
	The proof of Lemma~\ref{lem:elementary} is given in
	Section~\ref{sec:elementary}. Product and trace identities settle the
	cases $a=0$ and $|a|=1$, including the equality classification on the
	unit circle. A direct estimate of the reflected integral settles the
	degrees $2\le n\le5$.
	
	The following lemma reduces the failure of strictness at a simple
	interior zero to an equality for the first absolute moment, while
	fixing the smallest enclosing disk of the unmarked zeros.
	
	\begin{lem}[Normalization]\label{lem:normalize}
		Suppose that a polynomial of degree $n$, with all its zeros in the
		closed unit disk, has a simple interior zero at which the sum of the
		reciprocal distances to the critical points is at most $n-1$.
		Then there exists a polynomial of the same degree, with all its zeros
		in the closed unit disk, having a simple zero $a$ such that
		\begin{equation}\label{eq:overview-level}
			0<a<1,\qquad \sum_{j=1}^{n-1}|q_j|=n-1.
		\end{equation}
		Moreover, the smallest disk containing the unmarked zeros
		$z_1,\ldots,z_{n-1}$ is the closed unit disk.
	\end{lem}
	
	Lemma~\ref{lem:normalize} is proved in Section~\ref{sec:normal} by
	rescaling the smallest enclosing disk and moving the marked zero while
	keeping the other zeros fixed. We call a configuration satisfying the
	conclusion of Lemma~\ref{lem:normalize} a normalized configuration.
	By the Cauchy--Schwarz and arithmetic--geometric mean inequalities,
	\eqref{eq:overview-level} implies $s\ge1$ and $P\le1$, hence $E\ge0$.
	
	\begin{lem}[Necessary integral inequalities]
		\label{lem:overview-integrals}
		Under the hypotheses of Theorem~\ref{thm:main}, suppose that $a$ is a
		simple zero satisfying \eqref{eq:overview-level}. Then
		\begin{align}
			1&\le\left|\int_0^1\prod_{j=1}^{n-1}
			\bigl(a+(1-a^2)tq_j\bigr)\,dt\right|,
			\label{eq:overview-reflected}\\
			1&\le |F(a)|+\frac{(n-1)a|\mu|P}{n}
			+a^2\sum_{j=1}^{n-1}|q_j|^2\int_0^1t|F_j(at)|\,dt.
			\label{eq:overview-first}
		\end{align}
		Moreover, $|F(a)|\le P$.
	\end{lem}
	
	The proof of Lemma~\ref{lem:overview-integrals} is given in
	Section~\ref{sec:basic-integrals}. The reflection of the polynomial
	$p(z)/(z-a)$ in the unit circle yields \eqref{eq:overview-reflected}.
	Integrating the differential identity \eqref{eq:overview-ordinary}
	for $F$ yields \eqref{eq:overview-first}. In Section~\ref{sec:integral},
	integrating the centered identity \eqref{eq:overview-centered} gives
	\eqref{eq:overview-centered-bound}. The radial identity
	\eqref{eq:overview-radial} evaluates the radial contribution exactly,
	leaving the angular term in \eqref{eq:overview-angular}.
	
	\begin{lem}[Exclusion of low and large degrees]\label{lem:degrees}
		No normalized configuration exists if $2\le n\le20$ or $n\ge81$.
		Consequently, a normalized configuration can exist only if
		$21\le n\le80$.
	\end{lem}
	
	The proof of Lemma~\ref{lem:degrees} is given in
	Section~\ref{sec:large-degrees}. For $2\le n\le5$, the integral
	inequality \eqref{eq:overview-low-degree-integral}, obtained from
	\eqref{eq:overview-reflected}, gives a contradiction. For
	$6\le n\le20$, the reflected and centered integral estimates are
	combined with the interval verification in Appendix~\ref{cert:S.L}.
	
	For $81\le n\le250$, the small-radius estimate
	(Lemma~\ref{lem:small-radius}), the large-variance estimate
	\eqref{eq:overview-large-variance}, and the low-entropy estimate
	(Lemma~\ref{lem:uniform-low-entropy}) reduce the problem to the finite
	parameter grids verified in Appendix~\ref{cert:S.G}.
	For $251\le n\le1400$, the uniform product estimates and the interval
	comparisons in Appendices~\ref{cert:S.M} and~\ref{cert:S.H}, together
	with Appendix~\ref{cert:S.U} for $n\ge1001$ and
	Lemma~\ref{lem:analytic-boundary-closure}, exclude the ranges listed in
	Table~\ref{tab:overview-large-ranges}.
	
	For $n\ge1401$, Lemma~\ref{lem:small-radius} excludes $a\le1/10$.
	For $1/10<a\le1/2$, Theorem~\ref{lem:uniform-inner-bridge} excludes
	$E\le3$, $E\le5.3$, and $E\le9.22$ in the respective intervals
	$1/10<a\le0.2$, $0.2<a\le0.475$, and $0.475<a\le1/2$.
	The complementary entropy ranges are excluded in
	Appendix~\ref{cert:S.B} by estimates for products with a factor
	omitted. For $1/2<a<1$, Lemma~\ref{lem:unified-large-product} excludes
	$E\le E_0$. Thus it remains to consider $E>E_0$, or equivalently
	$P<e^{-1}(n-1)^{-16/5}$. The radial and angular estimates in
	Appendix~\ref{cert:S.U} exclude $1/2<a<499/500$;
	Lemma~\ref{lem:analytic-boundary-closure} excludes
	$499/500\le a<1$. Both the analytic estimates and the interval
	comparisons used for $n\ge1401$ are uniform in $n$ and require no
	upper bound on the degree.
	
	By Lemma~\ref{lem:degrees}, it remains to exclude normalized
	configurations with $21\le n\le80$. Lemma~\ref{lem:small-radius}
	gives $a>1667/5000$, and Lemma~\ref{lem:variance-cut} gives $s>21/20$.
	The upper bound for $s$ follows from \eqref{eq:range}, while
	$0\le x\le1$ follows by averaging \eqref{eq:disk} and using
	\eqref{eq:overview-level}. Finally, Lemma~\ref{lem:cluster} gives
	$|\mu|^2<10s/11$. Hence every remaining configuration satisfies
	\begin{equation}\label{eq:overview-domain}
		\frac{1667}{5000}\le a<1,\qquad
		\frac{21}{20}\le s\le1+\frac{(n-2)a^2}{(1+a)^2},\qquad
		0\le x\le1,\qquad x^2\le\frac{10}{11}s.
	\end{equation}
	
	\begin{prop}[Exclusion of the remaining domain]\label{prop:finite}
		For $21\le n\le80$, no normalized configuration satisfies
		\eqref{eq:overview-domain}.
	\end{prop}
	
	Section~\ref{sec:finite} proves Proposition~\ref{prop:finite} by
	covering \eqref{eq:overview-domain} with closed parameter boxes on which
	the reflected-product, angular, Newton, weighted-determinant, or
	joint-moment necessary inequalities are strictly violated.
	
	\begin{proof}[Proof of Theorem~\ref{thm:main}]
		At a multiple zero, the sum of the reciprocal distances to the
		critical points is infinite. By Lemma~\ref{lem:elementary}, it remains
		to establish strictness at a simple zero $a$ with $0<|a|<1$ and
		$n\ge6$. Suppose that $\sum_{j=1}^{n-1}|a-\zeta_j|^{-1}\le n-1$.
		Lemma~\ref{lem:normalize} yields a normalized configuration satisfying
		\eqref{eq:overview-level}. By Lemma~\ref{lem:degrees}, the degree
		satisfies $21\le n\le80$. Lemmas~\ref{lem:small-radius},
		\ref{lem:variance-cut}, and~\ref{lem:cluster}, together with
		\eqref{eq:disk} and \eqref{eq:range}, imply \eqref{eq:overview-domain},
		contrary to Proposition~\ref{prop:finite}. The inequality in
		Theorem~\ref{thm:main} is therefore strict at every interior zero.
		Lemma~\ref{lem:elementary} gives the equality classification on the
		unit circle.
	\end{proof}
	
	Tables~\ref{tab:overview-ranges} and~\ref{tab:overview-large-ranges}
	summarize the proof for all degrees, specifying the parameter ranges
	excluded by each argument and the appendices containing the
	corresponding computer-assisted verification.
	In each degree interval, ``remaining'' refers to the parameter
	range not covered by the preceding rows of the table.
	
	\begin{table}[htbp]
		\centering
		\caption{Exclusions in degrees $2\le n\le250$ for $0<a<1$.}
		\label{tab:overview-ranges}
		\small
		\setlength{\tabcolsep}{4pt}
		\renewcommand{\arraystretch}{1.04}
		\begin{tabularx}{\linewidth}
			{@{}l p{0.42\linewidth} >{\raggedright\arraybackslash}X@{}}
			\toprule
			Degree $n$ & Additional conditions
			& Exclusion inequality or argument \\
			\midrule
			
			$2$--$5$
			& All $a$
			& Lemma~\ref{lem:overview-small-degrees};
			\eqref{eq:overview-low-degree-integral} \\
			
			\midrule
			
			$6$--$9$
			& $a\le0.74,0.6,0.5,0.4$, respectively
			& \eqref{eq:overview-low-degree-integral} \\
			
			& Remaining
			& Reflected and centered integral estimates;
			\mbox{Appendix~\ref{cert:S.L}} \\
			
			\midrule
			
			$10$--$20$
			& $n(1-a)\le0.1$, $s\le1.1$
			& \eqref{eq:overview-corner} \\
			
			& Remaining
			& \eqref{eq:overview-centered-bound}, \eqref{eq:translated};
			\mbox{Appendix~\ref{cert:S.L}} \\
			
			\midrule
			
			$21$--$80$
			& $a\le1667/5000$
			& \eqref{eq:overview-first}, \eqref{eq:overview-endpoint};
			Appendices~\ref{cert:S.R0}, \ref{cert:S.R1} \\
			
			& $s\le21/20$
			& \eqref{eq:overview-small-variance};
			\mbox{Appendix~\ref{cert:S.V}} \\
			
			& $(n-1)(1-a)\le0.01$,\newline
			$4(s-1)\ge6(n-1)(n-2)(1-a)$
			& Corollary~\ref{cor:explicit-boundary} \\
			
			& Remaining
			& \eqref{eq:angle}, \eqref{eq:overview-weighted-determinant},
			Newton and joint-moment tests;
			\mbox{Proposition~\ref{prop:finite}};
			Appendices~\ref{cert:S.D}--\ref{cert:S.W} \\
			
			\midrule
			
			$81$--$250$
			& $a\le6/25$
			& \eqref{eq:overview-first}, \eqref{eq:overview-endpoint};
			Appendices~\ref{cert:S.R0}, \ref{cert:S.R1} \\
			
			& $a>6/25$, $D\ge9/5$
			& \eqref{eq:overview-large-variance} \\
			
			& $(n-1)a^2\ge120$, $E\le5/2$; or
			$(n-1)a^2\ge236$, $E\le5$
			& Lemma~\ref{lem:uniform-low-entropy} \\
			
			& $n\ge101$, $W\le0.04$,\newline
			$(1-a)\max_j|q_j|\le1$
			& \eqref{eq:overview-dominant};
			Lemma~\ref{lem:dominant-excess} \\
			
			& Remaining
			& Weighted deletion, signed radial and angular tests;
			\mbox{Appendix~\ref{cert:S.G}} \\
			
			\bottomrule
		\end{tabularx}
		
		\par\smallskip
		\centering
		\caption{Exclusions in degrees $n\ge251$ for $0<a<1$.}
		\label{tab:overview-large-ranges}
		\small
		\setlength{\tabcolsep}{4pt}
		\renewcommand{\arraystretch}{1.03}
		\begin{tabularx}{\linewidth}
			{@{}l p{0.42\linewidth} >{\raggedright\arraybackslash}X@{}}
			\toprule
			Degree $n$ & Additional conditions
			& Exclusion inequality or argument \\
			\midrule
			
			$251$--$500$
			& $a\le0.1$
			& Lemma~\ref{lem:small-radius};
			\mbox{Appendix~\ref{cert:S.R0}} \\
			
			& $0.1<a\le0.5$
			& Reflected product and signed integral estimates;
			\mbox{Appendix~\ref{cert:S.M}} \\
			
			& $0.5<a\le0.925$
			& Middle-annulus estimates;
			\mbox{Appendix~\ref{cert:S.M}} \\
			
			& $a>0.925$, $E\le E_0$
			& \eqref{eq:overview-entropy-master};
			Lemma~\ref{lem:unified-large-product} \\
			
			& $251\le n\le300$, $0.925<a\le0.96$, $E>E_0$
			& Angular and drift estimates;
			\mbox{Appendix~\ref{cert:S.H}} \\
			
			& $251\le n\le300$, $0.96<a<1$, $E>E_0$
			& Dominant and angular tests;
			\mbox{Appendix~\ref{cert:S.H}} \\
			
			& $301\le n\le500$, $0.925<a<1$, $E>E_0$
			& Dominant and angular tests;
			\mbox{Appendix~\ref{cert:S.H}} \\
			
			\midrule
			
			$501$--$1000$
			& $a\le0.1$
			& Lemma~\ref{lem:small-radius};
			\mbox{Appendix~\ref{cert:S.R0}} \\
			
			& $0.1<a\le0.5$
			& \mbox{Appendix~\ref{cert:S.M}} \\
			
			& $a>0.5$, $E\le E_0$
			& \eqref{eq:overview-entropy-master};
			Lemma~\ref{lem:unified-large-product} \\
			
			& $a>0.5$, $E>E_0$
			& Angular estimates;
			\mbox{Appendix~\ref{cert:S.H}} \\
			
			\midrule
			
			$1001$--$1400$
			& $a\le0.1$
			& Lemma~\ref{lem:small-radius};
			\mbox{Appendix~\ref{cert:S.R0}} \\
			
			& $0.1<a\le0.5$
			& \mbox{Appendix~\ref{cert:S.M}} \\
			
			& $a>0.5$, $E\le E_0$
			& \eqref{eq:overview-entropy-master} \\
			
			& $0.5<a<0.998$, $E>E_0$
			& Angular estimates;
			\mbox{Appendix~\ref{cert:S.U}} \\
			
			& $0.998\le a<1$
			& \eqref{eq:overview-angular-contradiction};
			Lemma~\ref{lem:analytic-boundary-closure} \\
			
			\midrule
			
			$\ge1401$
			& $a\le0.1$
			& Lemma~\ref{lem:small-radius};
			\mbox{Appendix~\ref{cert:S.R0}} \\
			
			& $0.1<a\le0.2$, $E\le3$; or\newline
			$0.2<a\le0.475$, $E\le5.3$; or\newline
			$0.475<a\le0.5$, $E\le9.22$
			& Theorem~\ref{lem:uniform-inner-bridge};
			\eqref{bridge:eq:bridge-master} \\
			
			& $0.1<a\le0.5$, remaining
			& Deleted-factor estimates;
			\mbox{Appendix~\ref{cert:S.B}} \\
			
			& $a>0.5$, $E\le E_0$
			& \eqref{eq:overview-entropy-master} \\
			
			& $0.5<a<0.998$, $E>E_0$
			& Angular estimates;
			\mbox{Appendix~\ref{cert:S.U}} \\
			
			& $0.998\le a<1$
			& \eqref{eq:overview-angular-contradiction};
			Lemma~\ref{lem:analytic-boundary-closure} \\
			
			\bottomrule
		\end{tabularx}
	\end{table}

	\subsection{Organization of the paper}
	
	Section~\ref{sec:elementary} proves Lemmas~\ref{lem:elementary}
	and~\ref{lem:overview-integrals}. Section~\ref{sec:normal} proves
	Lemma~\ref{lem:normalize} and derives the geometric bounds
	\eqref{eq:disk} and \eqref{eq:range}. Sections~\ref{sec:integral}
	and~\ref{sec:constraints} develop the centered integral estimates
	and the restrictions obtained by reflection. The concentration
	inequality in Section~\ref{sec:concentration} and the estimates in
	Section~\ref{sec:input} are used in Section~\ref{sec:large-degrees}
	to prove Lemma~\ref{lem:degrees}.
	Section~\ref{sec:single-newton-boundary} treats the near-boundary
	region by Newton's inequalities.
	Sections~\ref{sec:native-derivations} and
	\ref{sec:weighted-determinant-replacement} derive the analytic
	inequalities used in the verification of \eqref{eq:overview-domain}.
	Section~\ref{sec:finite} completes the proof of
	Proposition~\ref{prop:finite}.
	
	Appendix~\ref{sec:replay} describes the arithmetic conventions and
	reproduction procedure. Appendices~\ref{cert:S.R0}--\ref{cert:S.W}
	specify the estimates and interval tests for the parameter ranges in
	Tables~\ref{tab:overview-ranges} and~\ref{tab:overview-large-ranges}.
	The accompanying archive contains the computational certificates,
	verification programs, and instructions for reproducing the computations.
	
	\subsection{Acknowledgments and AI tools disclosure.}
	This work was supported by the China Scholarship Council.
	
	ChatGPT was used for English-language editing and proofreading, and as an
	exploratory tool for discussing possible approaches to selected parts of
	the argument.  The mathematical arguments and proofs in the original manuscript were
	independently developed, checked, and written by the author.
	
	\section{Elementary cases and basic integral identities}
	\label{sec:elementary}
	
	We prove Lemmas~\ref{lem:elementary} and~\ref{lem:overview-integrals}.
	Multiplication by a nonzero constant and rotation of the zeros do not
	affect the reciprocal-distance sum. We may therefore assume that
	$p$ is monic and $0\le a\le1$. If $a$ is a multiple zero, the
	reciprocal-distance sum is infinite. At a simple zero $a$, write
	$p(z)=(z-a)\prod_{i=1}^{n-1}(z-z_i)$ and use the notation introduced
	in Section~\ref{sec:notation}.
	
	Factoring $p$ and $p'$ gives
	\begin{equation}\label{eq:overview-primitive}
		F(w)=\frac{p'(a-w)}{p'(a)},\qquad
		J(w)=-\frac{p(a-w)}{p'(a)}.
	\end{equation}
	In particular,
	\begin{equation}\label{eq:J}
		J(w)=w\prod_{i=1}^{n-1}(1-wd_i).
	\end{equation}
	Since $F=J'$, comparison of the linear and leading coefficients gives
	\begin{equation}\label{eq:overview-trace-product}
		\sum_{j=1}^{n-1}q_j=2\sum_{i=1}^{n-1}d_i,\qquad
		P=n\prod_{i=1}^{n-1}|d_i|=\frac{n}{|p'(a)|}.
	\end{equation}

	\subsection{The origin and the unit circle}
	
	\begin{lem}\label{lem:overview-endpoints}
		The inequality in Theorem~\ref{thm:main} is strict at $a=0$
		and holds at $|a|=1$. The equality cases at $|a|=1$ are
		precisely those stated in Theorem~\ref{thm:main}.
	\end{lem}
	
	\begin{proof}
		Suppose first that $a=0$. Since $|z_i|\le1$ for every $i$,
		\eqref{eq:overview-trace-product} gives $P\ge n$.
		The arithmetic--geometric mean inequality therefore yields
		\[
		\sum_{j=1}^{n-1}|q_j|
		\ge(n-1)P^{1/(n-1)}
		\ge(n-1)n^{1/(n-1)}
		>n-1.
		\]
		
		Suppose now that $a=1$. By \eqref{eq:overview-trace-product},
		\begin{equation}\label{eq:overview-boundary-trace}
			\sum_{j=1}^{n-1}|q_j|
			\ge\operatorname{Re}\sum_{j=1}^{n-1}q_j
			=n-1+\sum_{i=1}^{n-1}
			\frac{1-|z_i|^2}{|1-z_i|^2}
			\ge n-1.
		\end{equation}
		Equality in \eqref{eq:overview-boundary-trace} holds if and only if
		$|z_i|=1$ for every $i$ and $q_j>0$ for every $j$.
		By the Gauss--Lucas theorem, $|\zeta_j|\le1$, and hence
		$q_j\ge1/2$ whenever equality holds.
		
		Comparison of the coefficients in $F=J'$ gives
		\begin{equation}\label{eq:normalized-coefficients}
			\widehat e_k(q)=(k+1)\widehat e_k(d),
			\qquad 0\le k\le n-1.
		\end{equation}
		Set $Q_j=2q_j-1$ and $V_i=2d_i-1$.
		Translating the variables in \eqref{eq:normalized-coefficients}
		gives
		\begin{equation}\label{eq:overview-boundary-coefficients}
			\widehat e_k(Q)
			=(k+1)\widehat e_k(V)+k\widehat e_{k-1}(V),
			\qquad 1\le k\le n-1.
		\end{equation}
		
		Under the equality assumptions, $Q_j\ge0$ and
		$\widehat e_1(Q)=1$. Moreover, $|z_i|=1$ implies
		$\operatorname{Re}d_i=1/2$, so every $V_i$ is purely imaginary.
		The case $k=1$ of \eqref{eq:overview-boundary-coefficients}
		gives $\widehat e_1(V)=0$.
		
		Assume first that $n\ge4$. Taking $k=2,3$ in
		\eqref{eq:overview-boundary-coefficients}, we obtain
		\[
		\widehat e_2(Q)=3\widehat e_2(V),\qquad
		\widehat e_3(Q)=3\widehat e_2(V)+4\widehat e_3(V).
		\]
		Since $\widehat e_3(V)$ is purely imaginary and
		$\widehat e_2(Q),\widehat e_3(Q)$ are real, it follows that
		$\widehat e_3(Q)=\widehat e_2(Q)$. Apply Newton's inequalities
		\cite[\S2.22, Theorem~51]{HLP52} to $(Q_j+\varepsilon)_{j=1}^{n-1}$
		and let $\varepsilon\downarrow0$. This gives
		\[
		0\le\widehat e_2(Q)\le\widehat e_1(Q)^2=1,\qquad
		\widehat e_2(Q)^2
		\ge\widehat e_1(Q)\widehat e_3(Q)=\widehat e_2(Q).
		\]
		Consequently, $\widehat e_2(Q)\in\{0,1\}$.
		
		If $\widehat e_2(Q)=1$, the identity
		\[
		\sum_{j=1}^{n-1}(Q_j-1)^2
		=(n-1)(n-2)(1-\widehat e_2(Q))
		\]
		gives $Q_j=1$ for every $j$. Thus $q_j=1$ and $\zeta_j=0$
		for every $j$. Since $p$ is monic and $p(1)=0$, we obtain
		$p(z)=z^n-1$.
		
		If $\widehat e_2(Q)=0$, the nonnegativity of the $Q_j$ and
		the identity $\sum_{j=1}^{n-1}Q_j=n-1$ imply that, up to
		permutation,
		\[
		(Q_1,\ldots,Q_{n-1})=(n-1,0,\ldots,0).
		\]
		The critical points are therefore $(n-2)/n$ and $-1$,
		the latter with multiplicity $n-2$. Integrating
		$p'(z)=(nz-(n-2))(z+1)^{n-2}$ and using $p(1)=0$, we obtain
		$p(z)=(z-1)(z+1)^{n-1}$.
		
		For $n=3$, equality in \eqref{eq:overview-boundary-trace}
		implies that both critical points are real. Since $p$ is monic
		and $p(1)=0$, the polynomial $p$ has real coefficients.
		Its other two zeros lie on the unit circle and are either
		a conjugate pair or both equal to $-1$. Hence
		\[
		p(z)=(z-1)(z^2+bz+1),\qquad -2<b\le2.
		\]
		The discriminant of $p'$ is $4(b-1)(b+2)$. Thus both
		critical points are real if and only if $1\le b\le2$.
		
		For $n=2$, the critical point is the midpoint of the two
		zeros. Equality in \eqref{eq:overview-boundary-trace} therefore
		forces the other zero to be $-1$, giving $p(z)=z^2-1$.
		
		Conversely, each polynomial listed in the equality classification
		has all its unmarked zeros on the unit circle and all its critical
		points real and strictly less than $1$. Equality follows from
		\eqref{eq:overview-boundary-trace}. Undoing the rotation and monic
		normalization completes the proof.
	\end{proof}

	\subsection{The necessary integral inequalities}
	\label{sec:basic-integrals}
	
	\begin{proof}[Proof of Lemma~\ref{lem:overview-integrals}]
		The Gauss--Lucas theorem gives
		$|1-aq_j|=|\zeta_jq_j|\le|q_j|$ for every $j$.
		Consequently,
		\begin{equation}\label{eq:primitive-endpoint}
			|F(a)|\le P,\qquad
			|J(a)|=\frac{|p(0)|}{|p'(a)|}\le\frac{aP}{n},
		\end{equation}
		where the second inequality follows from
		\eqref{eq:overview-primitive}, \eqref{eq:overview-trace-product},
		and $|p(0)|=a\prod_{i=1}^{n-1}|z_i|\le a$.
		
		Evaluating \eqref{eq:J} at $w=-h/a$ yields
		\[
		\left|\int_0^1\prod_{j=1}^{n-1}(a+htq_j)\,dt\right|
		=\prod_{i=1}^{n-1}
		\left|\frac{1-az_i}{a-z_i}\right|\ge1,
		\]
		where the inequality follows from
		$|1-az_i|^2-|a-z_i|^2=h(1-|z_i|^2)\ge0$.
		This proves \eqref{eq:overview-reflected}.
		
		To establish \eqref{eq:overview-first}, differentiate $F$ and
		use $(1-wq_j)F_j(w)=F(w)$ to obtain
		\begin{equation}\label{eq:overview-ordinary}
			F'(w)+(n-1)\mu F(w)
			=-w\sum_{j=1}^{n-1}q_j^2F_j(w).
		\end{equation}
		Integrating \eqref{eq:overview-ordinary} from $0$ to $a$ and
		using $F(0)=1$ gives
		\[
		1=F(a)+(n-1)\mu J(a)
		+\sum_{j=1}^{n-1}q_j^2\int_0^a wF_j(w)\,dw.
		\]
		Taking absolute values, substituting $w=at$, and applying
		\eqref{eq:primitive-endpoint}, we obtain
		\eqref{eq:overview-first}.
	\end{proof}

	\subsection{Degrees two through five}
	
	\begin{lem}\label{lem:overview-small-degrees}
		No configuration satisfying \eqref{eq:overview-level} exists
		when $2\le n\le5$.
	\end{lem}
	
	\begin{proof}
		By the arithmetic--geometric mean inequality and
		$\sum_{j=1}^{n-1}|q_j|=n-1$,
		\[
		\prod_{j=1}^{n-1}|a+htq_j|
		\le\left(a+\frac{ht}{n-1}
		\sum_{j=1}^{n-1}|q_j|\right)^{n-1}
		=(a+ht)^{n-1}
		\]
		for $0\le t\le1$. Combining this bound with
		\eqref{eq:overview-reflected} gives
		\begin{equation}\label{eq:overview-low-degree-integral}
			1\le\int_0^1(a+ht)^{n-1}\,dt
			=\frac{(a+h)^n-a^n}{nh}.
		\end{equation}
		Since $h=1-a^2$, direct calculation gives
		\[
		1-\int_0^1(a+ht)^4\,dt
		=\frac{(1-a)^3(1+a)}5
		\bigl[4+a^4+3a(1-a^2)\bigr]>0.
		\]
		For $2\le n\le5$, the monotonicity of the integral power
		means therefore yields
		\[
		\int_0^1(a+ht)^{n-1}\,dt
		\le\left(\int_0^1(a+ht)^4\,dt\right)^{(n-1)/4}<1,
		\]
		contrary to \eqref{eq:overview-low-degree-integral}.
	\end{proof}
	
	\begin{proof}[Proof of Lemma~\ref{lem:elementary}]
		At a multiple zero, the reciprocal-distance sum is infinite.
		Lemma~\ref{lem:overview-endpoints} establishes the assertion
		at the origin and on the unit circle, including the equality
		classification.
		
		Suppose that $2\le n\le5$ and that $a$ is a simple interior
		zero satisfying $\sum_{j=1}^{n-1}|q_j|\le n-1$.
		Lemma~\ref{lem:normalize} yields a configuration satisfying
		\eqref{eq:overview-level}, contrary to
		Lemma~\ref{lem:overview-small-degrees}.
		Thus the inequality is strict at every interior zero when
		$2\le n\le5$.
	\end{proof}
	
	\begin{rem}\label{rem:higher-moments}
		For $\lambda>1$, equality in Remark~\ref{rem:weak-majorization}
		with $\varphi(t)=t^\lambda$ requires
		$\sum_{j=1}^{n-1}|q_j|=n-1$. Strict convexity gives $|q_j|=1$
		for every $j$.
		Theorem~\ref{thm:main} implies that $|a|=1$. After rotation,
		the equality condition in \eqref{eq:overview-boundary-trace}
		gives $q_j=1$ for every $j$, so all critical points are zero.
		Consequently, equality for $\lambda>1$ holds precisely for
		$p(z)=c(z^n-a^n)$ with $|a|=1$ and $c\ne0$.
	\end{rem}
	
	\section{Reduction to a level set}\label{sec:normal}
	
	The following lemma combines the Gauss--Lucas theorem with
	Schoenberg's inequality. The latter was conjectured by
	Schoenberg \cite{Sch86} and proved independently by
	Pereira \cite{Per03} and Malamud \cite{Mal05}.
	
	\begin{lem}[{\cite{Per03, Mal05}}]
		\label{lem:compression-geometry}\label{lem:gl}\label{lem:schoenberg}
		Let $p(z)=\prod_{i=1}^n(z-z_i)$, where $n\ge2$, and let
		$\zeta_1,\ldots,\zeta_{n-1}$ be its critical points, counted
		with multiplicity. Set $G=\frac1n\sum_{i=1}^n z_i$. Then
		\begin{gather}
			\zeta_j\in\operatorname{conv}\{z_1,\ldots,z_n\},
			\qquad
			\frac1{n-1}\sum_{j=1}^{n-1}\zeta_j=G,
			\label{eq:gauss-lucas-centroid}\\
			\sum_{j=1}^{n-1}|\zeta_j-G|^2
			\le\frac{n-2}{n}\sum_{i=1}^n|z_i-G|^2.
			\label{eq:schoenberg}
		\end{gather}
	\end{lem}
	
	\begin{proof}[Proof of Lemma~\ref{lem:normalize}]
		\step{Step 1. Normalization of the smallest enclosing disk.}
		
		Let $c$ and $R$ be the center and radius of the smallest closed
		disk containing all zeros of $p$. Since $a$ is a simple zero,
		$0<R\le1$. Under the affine transformation
		$z\mapsto(z-c)/R$, the first absolute moment of the reciprocal
		critical points becomes $R\E|q|$.
		
		If $R<1$, then $R\E|q|<1$. By
		Lemma~\ref{lem:overview-endpoints}, the transformed marked zero
		cannot lie on the unit circle.
		
		If $R=1$, the smallest enclosing disk is the original closed
		unit disk. Indeed, the smallest enclosing disk is unique:
		the intersection of two distinct disks of the same radius
		is contained in a disk of strictly smaller radius centered
		at the midpoint of their centers. Since the original marked
		zero is interior, the transformed marked zero is also interior.
		
		After the affine transformation, the smallest enclosing disk
		is the closed unit disk, and the first absolute moment is at
		most one. Moreover, the origin belongs to the convex hull of
		the zeros on the unit circle. Otherwise, a strict separating
		line would allow a sufficiently small displacement of the center
		that decreases the radius of the enclosing disk.
		
		All zeros on the unit circle are unmarked. There exist nonnegative
		weights $\alpha_i$, supported on the unmarked zeros on the unit
		circle, such that
		\begin{equation}\label{eq:contact-weights}
			\sum_{i=1}^{n-1}\alpha_i=1,\qquad
			\sum_{i=1}^{n-1}\alpha_i z_i=0.
		\end{equation}
		For every $b\in\mathbb C$, \eqref{eq:contact-weights} gives
		$\sum_{i=1}^{n-1}\alpha_i|z_i-b|^2=1+|b|^2$.
		Hence no disk of radius less than one can contain all the
		unmarked zeros. Their smallest enclosing disk is therefore
		the closed unit disk.
		
		\step{Step 2. Attainment of the level $\E|q|=1$.}
		
		If the transformed first absolute moment equals one, the desired
		configuration has already been obtained. Suppose that it is
		strictly less than one.
		
		Move the marked zero along the segment joining it to the origin,
		keeping all unmarked zeros fixed. As long as the marked zero
		remains simple, the critical points, counted with multiplicity,
		vary continuously as a multiset. The first absolute moment is
		therefore continuous.
		
		If a first collision occurs at $b$, the limiting polynomial has a zero
		of multiplicity at least two at $b$, so its derivative vanishes there.
		On the boundary of any sufficiently small disk centered at $b$ that
		contains no other limiting critical point, the derivatives converge
		uniformly and the limiting derivative is nonzero. By Rouch\'e's theorem,
		the disk contains a critical point before the collision for all
		parameters sufficiently close to it. The least distance from the
		moving marked zero to the critical points therefore tends to zero.
		If the zero reaches the origin without a collision,
		Lemma~\ref{lem:overview-endpoints} gives $\E|q|>1$.
		
		In either case, the intermediate value theorem gives a simple
		marked zero at which $\E|q|=1$, before the first collision
		or arrival at the origin. A rotation places this zero in $(0,1)$.
		The unmarked zeros have remained fixed, so their smallest
		enclosing disk is still the closed unit disk.
	\end{proof}
	
	We now assume the normalization in Lemma~\ref{lem:normalize}.
	The weights in \eqref{eq:contact-weights} satisfy
	\[
	\alpha_i
	=\left|\sum_{\substack{1\le k\le n-1\\k\ne i}}
	\alpha_kz_k\right|
	\le1-\alpha_i
	\]
	whenever $\alpha_i>0$. Thus $0\le2\alpha_i\le1$ for every $i$.
	Since $\sum_{i=1}^{n-1}2\alpha_i z_i=0$, we obtain
	\begin{equation}\label{eq:contact-centroid-bound}
		\left|\sum_{i=1}^{n-1}z_i\right|
		=\left|\sum_{i=1}^{n-1}(1-2\alpha_i)z_i\right|
		\le n-3.
	\end{equation}
	Equation \eqref{eq:contact-weights} also implies that at least
	one unmarked zero on the unit circle has nonnegative real part.
	
	By the weighted arithmetic--geometric mean inequality,
	\[
	\prod_{i=1}^{n-1}|a-z_i|^{2\alpha_i}
	\le\sum_{i=1}^{n-1}\alpha_i|a-z_i|^2
	=1+a^2.
	\]
	Since $|a-z_i|\le1+a$ and
	$\sum_{i=1}^{n-1}(1-2\alpha_i)=n-3$, it follows that
	\begin{equation}\label{eq:contact-product-bound}
		\prod_{i=1}^{n-1}|a-z_i|
		\le(1+a^2)(1+a)^{n-3}.
	\end{equation}
	
	By the Gauss--Lucas theorem, $|\zeta_j|\le1$ for every $j$.
	Substituting $\zeta_j=a-1/q_j$ gives
	\begin{equation}\label{eq:disk}
		\begin{gathered}
			|1-aq_j|\le|q_j|,\qquad
			|q_j|+a\operatorname{Re}q_j\ge1,\\
			h|q_j|^2+2a\operatorname{Re}q_j\ge1,\qquad
			|q_j|\ge\ell.
		\end{gathered}
	\end{equation}
	The second inequality follows by writing
	$1-a\operatorname{Re}q_j\le|1-aq_j|\le|q_j|$.
	The third follows by squaring the first, and the last follows
	from $|a-\zeta_j|\le1+a$.
	
	Averaging the second inequality in \eqref{eq:disk} and using
	$\E|q|=1$ gives $x\ge0$. Since $x\le|\mu|\le1$,
	\begin{equation}\label{eq:normalized-first-moment}
		0\le x\le|\mu|\le1.
	\end{equation}
	
	The nonnegative numbers $|q_j|-\ell$ have sum
	$(n-1)(1-\ell)$. Hence
	\[
	\sum_{j=1}^{n-1}(|q_j|-\ell)^2
	\le(n-1)^2(1-\ell)^2.
	\]
	Expanding the squares and using $\E|q|=1$ gives the upper
	bound for $s$ in
	\begin{equation}\label{eq:range}
		1\le s\le1+(n-2)(1-\ell)^2,\qquad
		P\ge\frac{n\ell^{n-1}(1+a)^2}{1+a^2}.
	\end{equation}
	The lower bound $s\ge1$ follows from the Cauchy--Schwarz
	inequality, while the lower bound for $P$ follows from
	\eqref{eq:overview-trace-product} and
	\eqref{eq:contact-product-bound}.
	
	\begin{lem}\label{lem:peak}
		Under \eqref{eq:overview-level}, one has
		\begin{equation}\label{eq:peak}
			\max_{1\le j\le n-1}|q_j|
			\le\frac{(n-1)a}{1+a},\qquad
			\max_{1\le i\le n-1}|d_i|\le\frac{n-1}{2}.
		\end{equation}
		Moreover,
		\begin{equation}\label{eq:sharp-second}
			s\le\frac{(n-1)a^2+1+2/(n-1)}{(1+a)^2}.
		\end{equation}
	\end{lem}
	
	\begin{proof}
		Set $u_j=(1+a)|q_j|-1$. By \eqref{eq:disk},
		$u_j\ge0$, and \eqref{eq:overview-level} gives
		$\sum_{j=1}^{n-1}u_j=(n-1)a$.
		
		Evaluating $p'$ at $1/a$ and factoring $p$ gives
		\[
		\prod_{j=1}^{n-1}(a+hq_j)
		=\prod_{i=1}^{n-1}\frac{1-az_i}{a-z_i}
		\left(1+h\sum_{i=1}^{n-1}\frac1{1-az_i}\right).
		\]
		Since $|z_i|\le1$, we have
		$|(1-az_i)/(a-z_i)|\ge1$ and
		$\operatorname{Re}(1-az_i)^{-1}\ge(1+a)^{-1}$.
		On the other hand,
		\[
		|a+hq_j|\le a+h|q_j|=1+(1-a)u_j.
		\]
		Consequently,
		\begin{equation}\label{eq:peak-product}
			1+(n-1)(1-a)
			\le\prod_{j=1}^{n-1}|a+hq_j|
			\le\prod_{j=1}^{n-1}[1+(1-a)u_j].
		\end{equation}
		
		Fix an index $j$ and set
		$v=\sum_{i\ne j}u_i$. We claim that $v\ge1$.
		If $(1-a)v\ge1$, the claim is immediate. Otherwise,
		\[
		\prod_{i\ne j}[1+(1-a)u_i]
		\le e^{(1-a)v}
		\le\frac1{1-(1-a)v}.
		\]
		Substituting this bound into \eqref{eq:peak-product} yields
		\[
		n-1\le u_j+[1+(n-1)(1-a)]v
		=(n-1)a+(n-1)(1-a)v.
		\]
		Since $a<1$, we again obtain $v\ge1$. Thus
		$u_j\le(n-1)a-1$, which proves the first inequality in
		\eqref{eq:peak}.
		
		To prove the second inequality, suppose that $J(w)=0$ for
		some $w$ with $0<|w|<2/(n-1)$. By the first inequality in
		\eqref{eq:peak} and \eqref{eq:overview-level},
		\[
		|wq_j|<1,\qquad
		\sum_{j=1}^{n-1}|wq_j|<2.
		\]
		For $0\le t\le1$, the argument of $1-twq_j$ has a fixed
		sign and is monotone in $t$, with absolute value at most
		$\arcsin|wq_j|$. Hence all values of $F(tw)$ lie in a sector
		of opening at most
		\[
		\sum_{j=1}^{n-1}\arcsin|wq_j|
		\le\frac{\pi}{2}\sum_{j=1}^{n-1}|wq_j|<\pi.
		\]
		Since no factor vanishes, the integral of $F(tw)$ over
		$0\le t\le1$ cannot be zero. This contradicts
		$J(w)=w\int_0^1F(tw)\,dt=0$.
		Applying this conclusion to the zeros $w=a-z_i$ of $J$
		proves the second inequality in \eqref{eq:peak}.
		
		Finally, the bounds
		$0\le u_j\le(n-1)a-1$ and
		$\sum_{j=1}^{n-1}u_j=(n-1)a$ imply $(n-1)a\ge1$.
		If $(n-1)a\le2$, then
		\[
		\sum_{j=1}^{n-1}u_j^2
		\le(n-1)a((n-1)a-1)
		\le((n-1)a-1)^2+1.
		\]
		If $(n-1)a\ge2$, the sum of squares is maximized by
		placing $(n-1)a-1$ in one coordinate, $1$ in another,
		and zero in the remaining coordinates. Thus, in either case,
		\[
		\sum_{j=1}^{n-1}u_j^2\le((n-1)a-1)^2+1.
		\]
		Expanding
		$\sum_{j=1}^{n-1}(1+u_j)^2=(n-1)(1+a)^2s$
		gives \eqref{eq:sharp-second}.
	\end{proof}
	
	\section{An integral estimate at the first moment}
	\label{sec:integral}
	
	Throughout this section, we assume $n\ge3$ and
	\eqref{eq:overview-level}. Following the notation in
	Section~\ref{sec:notation}, we write
	\[
	F_{ij}(w)=
	\prod_{\substack{1\le k\le n-1\\k\notin\{i,j\}}}(1-wq_k).
	\]

	\subsection{The centered identity and radial cancellation}
	
	The identity \eqref{eq:overview-ordinary} involves the second
	moment of the reciprocal critical points. Centering the factors
	at their mean $\mu$ gives an identity involving their pairwise
	differences.
	
	\begin{lem}\label{lem:pair}
		Let $q_1,\ldots,q_{n-1}\in\mathbb C$, and let $\mu$ be their
		arithmetic mean. Define $F$ and $J$ as in
		Section~\ref{sec:notation}. Then
		\begin{equation}\label{eq:overview-centered}
			\bigl[(1-w\mu)F(w)+n\mu J(w)\bigr]'
			=-\frac{w}{n-1}
			\sum_{1\le i<j\le n-1}(q_i-q_j)^2F_{ij}(w).
		\end{equation}
	\end{lem}
	
	\begin{proof}
		Since $J'=F$ and
		$F'(w)=-\sum_{i=1}^{n-1}q_iF_i(w)$, differentiation gives
		\[
		\bigl[(1-w\mu)F(w)+n\mu J(w)\bigr]'
		=-\sum_{i=1}^{n-1}(q_i-\mu)F_i(w).
		\]
		Using $\mu=\frac1{n-1}\sum_{j=1}^{n-1}q_j$, we obtain
		\[
		\sum_{i=1}^{n-1}(q_i-\mu)F_i(w)
		=\frac1{n-1}\sum_{1\le i<j\le n-1}
		(q_i-q_j)(F_i(w)-F_j(w)).
		\]
		Substituting
		$F_i(w)-F_j(w)=w(q_i-q_j)F_{ij}(w)$ proves
		\eqref{eq:overview-centered}.
	\end{proof}
	
	Integrating \eqref{eq:overview-centered} from $0$ to $a$ and
	using $F(0)=1$ and $J(0)=0$, we obtain
	\[
	1=(1-a\mu)F(a)+n\mu J(a)
	+\frac1{n-1}\sum_{1\le i<j\le n-1}
	(q_i-q_j)^2\int_0^a wF_{ij}(w)\,dw.
	\]
	Taking absolute values, substituting $w=at$, and applying
	\eqref{eq:primitive-endpoint} gives
	\begin{equation}\label{eq:overview-centered-bound}
		1\le (|1-a\mu|+a|\mu|)P
		+\frac{a^2}{n-1}\sum_{1\le i<j\le n-1}
		|q_i-q_j|^2\int_0^1t|F_{ij}(at)|\,dt.
	\end{equation}
	
	We next separate the radial and angular contributions in
	\eqref{eq:overview-centered-bound}. Recall from
	Section~\ref{sec:notation} that
	\[
	H(t)=\prod_{j=1}^{n-1}(1-t+t|q_j|).
	\]
	By the triangle inequality and \eqref{eq:disk},
	\begin{equation}\label{eq:radial-factor-bound}
		|1-atq_j|
		\le1-t+t|1-aq_j|
		\le1-t+t|q_j|,
		\qquad 0\le t\le1.
	\end{equation}
	In particular, $|F_{ij}(at)|\le H_{ij}(t)$.
	
	Apply Lemma~\ref{lem:pair} to the real numbers
	$1-|q_1|,\ldots,1-|q_{n-1}|$, whose mean is zero by
	\eqref{eq:overview-level}. The corresponding product is $H(t)$.
	Hence
	\[
	-H'(t)=\frac{t}{n-1}
	\sum_{1\le i<j\le n-1}
	(|q_i|-|q_j|)^2H_{ij}(t).
	\]
	Integrating over $[0,1]$ and using $H(0)=1$ and $H(1)=P$ gives
	\begin{equation}\label{eq:overview-radial}
		\frac1{n-1}\sum_{1\le i<j\le n-1}
		(|q_i|-|q_j|)^2\int_0^1tH_{ij}(t)\,dt
		=1-P.
	\end{equation}
	
	Since
	\[
	|q_i-q_j|^2
	=(|q_i|-|q_j|)^2
	+2\bigl(|q_i||q_j|-\operatorname{Re}(q_i\overline{q_j})\bigr),
	\]
	combining \eqref{eq:overview-centered-bound},
	\eqref{eq:radial-factor-bound}, and \eqref{eq:overview-radial}
	gives
	\begin{equation}\label{eq:overview-angular}
		1-a^2\le (|1-a\mu|+a|\mu|-a^2)P
		+\frac{2a^2}{n-1}\sum_{1\le i<j\le n-1}
		\bigl(|q_i||q_j|-\operatorname{Re}(q_i\overline{q_j})\bigr)
		\int_0^1tH_{ij}(t)\,dt.
	\end{equation}
	Thus the radial contribution to the majorant in
	\eqref{eq:overview-centered-bound} is exactly $a^2(1-P)$,
	and only the angular contribution remains to be estimated.
	
	The normalization \eqref{eq:overview-level} also gives
	\begin{equation}\label{eq:angular-sum}
		2\sum_{1\le i<j\le n-1}
		\bigl(|q_i||q_j|-\operatorname{Re}(q_i\overline{q_j})\bigr)
		=(n-1)^2(1-|\mu|^2).
	\end{equation}

	\subsection{A scalar integral estimate}
	
	Set
	\begin{equation}\label{eq:radial-extremizers}
		U:=1+\sqrt{(n-2)(s-1)},\qquad
		L:=1-\sqrt{\frac{s-1}{n-2}}.
	\end{equation}
	For $0\le t\le1$, define
	\[
	f_t(r):=1-t+tr,\qquad
	B(t):=f_t(U)f_t(L)^{n-2}.
	\]
	The list $(U,L,\ldots,L)$ has the same first two moments
	as $(|q_1|,\ldots,|q_{n-1}|)$.
	
	\begin{lem}\label{lem:hermite}
		Let $\phi\in C^3([\ell,U])$ satisfy $\phi'''\ge0$. Then
		\begin{equation}\label{eq:hermite-comparison}
			\sum_{j=1}^{n-1}\phi(|q_j|)
			\le\phi(U)+(n-2)\phi(L).
		\end{equation}
		In particular,
		\begin{equation}\label{eq:radial-product-majorant}
			H(t)\le B(t),\qquad 0\le t\le1.
		\end{equation}
	\end{lem}
	
	\begin{proof}
		For each $j$, the Cauchy--Schwarz inequality and
		$\sum_{k=1}^{n-1}(|q_k|-1)=0$ give
		\[
		(|q_j|-1)^2
		\le(n-2)\sum_{k\ne j}(|q_k|-1)^2.
		\]
		Since $\sum_{k=1}^{n-1}(|q_k|-1)^2=(n-1)(s-1)$,
		it follows that $|q_j|\le U$. Moreover, \eqref{eq:range}
		gives $L\ge\ell$.
		
		If $s=1$, all the moduli $|q_j|$ are equal to one, and
		\eqref{eq:hermite-comparison} holds with equality.
		Suppose that $s>1$. Let $Q$ be the quadratic Hermite
		interpolant satisfying
		\[
		Q(L)=\phi(L),\qquad Q'(L)=\phi'(L),\qquad Q(U)=\phi(U).
		\]
		For $r\in[\ell,U]\setminus\{L,U\}$, let $Q_r$ be the polynomial
		of degree at most three interpolating $\phi$ at $L,L,U,r$ in the
		Hermite sense. Then
		$Q_r(z)-Q(z)=c(z-L)^2(z-U)$, where $c$ is the third divided
		difference at these nodes. By the Hermite interpolation remainder formula and the
		mean value theorem for divided differences
		\cite[(16), p.~50 and (44), p.~61]{deB05}, we have
		\[
		\phi(r)-Q(r)
		=\frac{\phi'''(\xi)}{6}(r-L)^2(r-U)\le0
		\]
		for some $\xi\in[\ell,U]$. At $r=L,U$ equality follows by interpolation.
		
		Since the lists $(|q_1|,\ldots,|q_{n-1}|)$ and
		$(U,L,\ldots,L)$ have the same first two moments,
		\[
		\sum_{j=1}^{n-1}\phi(|q_j|)
		\le\sum_{j=1}^{n-1}Q(|q_j|)
		=Q(U)+(n-2)Q(L)
		=\phi(U)+(n-2)\phi(L).
		\]
		This proves \eqref{eq:hermite-comparison}.
		
		Taking $\phi(r)=\log f_t(r)$, for which
		$\phi'''(r)=2t^3/f_t(r)^3\ge0$, and exponentiating
		\eqref{eq:hermite-comparison} gives
		\eqref{eq:radial-product-majorant}.
	\end{proof}
	
	By \eqref{eq:disk} and \eqref{eq:radial-product-majorant},
	\[
	H_{ij}(t)\le\frac{B(t)}{(1-at/(1+a))^2}.
	\]
	Moreover, $|1-a\mu|+a|\mu|\ge1$, so the coefficient of $P$
	in \eqref{eq:overview-angular} is positive. Substituting
	\eqref{eq:angular-sum} and $P=H(1)\le B(1)$ into
	\eqref{eq:overview-angular}, we obtain
	\begin{equation}\label{eq:overview-scalar-cancel}
		1-a^2\le (|1-a\mu|+a|\mu|-a^2)B(1)
		+a^2(n-1)(1-|\mu|^2)
		\int_0^1\frac{tB(t)}{(1-at/(1+a))^2}\,dt.
	\end{equation}
	
	A sharper estimate follows by summing the angular contributions
	in \eqref{eq:overview-angular} before applying
	\eqref{eq:radial-product-majorant}.
	
	\begin{prop}\label{prop:angle}
		For $n\ge3$ and $0\le t\le1$, set
		\[
		A(t):=1-\frac{t(1-t)(s-1)}{f_t(U)f_t(L)},\qquad
		d(t):=\frac{1-x}{1-atx/(1+a)}.
		\]
		Under \eqref{eq:overview-level}, one has
		\begin{equation}\label{eq:angle}
			1-a^2\le
			\bigl(\min\{1,\sqrt{1-2ax+a^2}\}+a-a^2\bigr)B(1)
			+a^2(n-1)\int_0^1tB(t)
			\bigl[A(t)^2-(A(t)-d(t))_+^2\bigr]\,dt.
		\end{equation}
	\end{prop}
	
	\begin{proof}
		For a fixed $t\in[0,1]$, put
		\[
		b:=\frac1{n-1}\sum_{j=1}^{n-1}
		\frac{|q_j|}{f_t(|q_j|)},\qquad
		v:=\frac1{n-1}\sum_{j=1}^{n-1}
		\frac{q_j}{f_t(|q_j|)}.
		\]
		Since $H_{ij}(t)=H(t)/(f_t(|q_i|)f_t(|q_j|))$,
		direct expansion gives
		\begin{equation}\label{eq:weighted-angular-sum}
			2\sum_{1\le i<j\le n-1}
			\bigl(|q_i||q_j|-\operatorname{Re}(q_i\overline{q_j})\bigr)
			H_{ij}(t)
			=(n-1)^2H(t)(b^2-|v|^2).
		\end{equation}
		
		For $0<t<1$, the function $r\mapsto r/f_t(r)$ has third
		derivative $6t^2(1-t)/f_t(r)^4\ge0$.
		Lemma~\ref{lem:hermite} therefore gives
		\[
		b\le\frac1{n-1}
		\left(\frac{U}{f_t(U)}
		+(n-2)\frac{L}{f_t(L)}\right)
		=A(t).
		\]
		The equality on the right follows from
		\eqref{eq:radial-extremizers}. By continuity, $b\le A(t)$
		also holds at $t=0,1$.
		
		Set $e_j=|q_j|-\operatorname{Re}q_j\ge0$.
		The second inequality in \eqref{eq:disk} gives
		\[
		|q_j|\ge\frac{1+ae_j}{1+a}.
		\]
		Since $\E e=1-x$, we obtain
		\begin{align*}
			b-|v|
			&\le b-\operatorname{Re}v\\
			&=\frac1{n-1}\sum_{j=1}^{n-1}
			\frac{e_j}{f_t(|q_j|)}\\
			&\le\frac1{n-1}\sum_{j=1}^{n-1}
			\frac{e_j}{1-at/(1+a)+ate_j/(1+a)}\\
			&\le\frac{1-x}{1-atx/(1+a)}
			=d(t).
		\end{align*}
		The last inequality follows from the concavity of
		\[
		u\longmapsto
		\frac{u}{1-at/(1+a)+atu/(1+a)}
		\]
		on $[0,\infty)$.
		
		It follows that $|v|\ge(b-d(t))_+$. Since the function
		$u\mapsto u^2-(u-d)_+^2$ is nondecreasing on $[0,\infty)$
		for every $d\ge0$, the bound $b\le A(t)$ gives
		\begin{equation}\label{eq:weighted-angular-bound}
			b^2-|v|^2
			\le b^2-(b-d(t))_+^2
			\le A(t)^2-(A(t)-d(t))_+^2.
		\end{equation}
		
		Substituting \eqref{eq:weighted-angular-sum} and
		\eqref{eq:weighted-angular-bound} into
		\eqref{eq:overview-angular} yields
		\[
		1-a^2\le (|1-a\mu|+a|\mu|-a^2)P
		+a^2(n-1)\int_0^1tH(t)
		\bigl[A(t)^2-(A(t)-d(t))_+^2\bigr]\,dt.
		\]
		By \eqref{eq:disk} and \eqref{eq:normalized-first-moment},
		\[
		|1-a\mu|
		\le\frac1{n-1}\sum_{j=1}^{n-1}|1-aq_j|
		\le1,\qquad
		|1-a\mu|^2\le1-2ax+a^2.
		\]
		Since $|1-a\mu|+a|\mu|-a^2\ge1-a^2>0$,
		we may apply \eqref{eq:radial-product-majorant}
		to both $H(t)$ and $P=H(1)$. The resulting inequality
		is precisely \eqref{eq:angle}.
	\end{proof}

	\subsection{Two further integral identities}
	
	When a single reciprocal critical point carries a large
	proportion of the second moment, it is useful to retain its
	factor in the primitive and apply Lemma~\ref{lem:pair} to
	the remaining factors. The following lemma gives the
	corresponding identity.
	
	\begin{lem}\label{lem:deletion}
		Write $F=ST$, where
		$T(u)=\prod_{j\in I}(1-uq_j)$ for an index set $I$ of
		cardinality $m\ge1$. Suppose that
		$\nu=\frac1m\sum_{j\in I}q_j\ne0$, and define
		\[
		C(u):=\frac1{\nu}\int_0^1
		t^m S\left(\frac{1-t}{\nu}+tu\right)\,dt.
		\]
		Then, for every $b\in\mathbb C$,
		\begin{equation}\label{eq:deletion-identity}
			C(0)=J(b)+(1-b\nu)C(b)T(b)
			+\frac1m\int_0^b uC(u)
			\sum_{\substack{i<j\\i,j\in I}}
			(q_i-q_j)^2T_{ij}(u)\,du.
		\end{equation}
	\end{lem}
	
	\begin{proof}
		Writing $S(u)$ as a polynomial in $1-u\nu$, suppose that
		$S(u)=\sum_{k=0}^{\deg S}c_k(1-u\nu)^k$. By the definition
		of $C$,
		\[
		C(u)=\frac1{\nu}\sum_{k=0}^{\deg S}
		\frac{c_k(1-u\nu)^k}{m+k+1}.
		\]
		Differentiation therefore gives
		\begin{equation}\label{eq:deletion-coefficient-identity}
			(m+1)\nu C(u)-(1-u\nu)C'(u)=S(u).
		\end{equation}
		Applying Lemma~\ref{lem:pair} to the $m$ factors of $T$ yields
		\begin{equation}\label{eq:deletion-centered-identity}
			(1-u\nu)T'(u)+m\nu T(u)
			=-\frac{u}{m}\sum_{\substack{i<j\\i,j\in I}}
			(q_i-q_j)^2T_{ij}(u).
		\end{equation}
		By the product rule and
		\eqref{eq:deletion-coefficient-identity}--%
		\eqref{eq:deletion-centered-identity},
		\[
		\bigl[(1-u\nu)C(u)T(u)\bigr]'
		=-S(u)T(u)
		-\frac{uC(u)}m\sum_{\substack{i<j\\i,j\in I}}
		(q_i-q_j)^2T_{ij}(u).
		\]
		Integrating from $0$ to $b$ and using $T(0)=1$ and
		$J'=ST$ proves \eqref{eq:deletion-identity}.
		When $m=1$, the pairwise sum is empty.
	\end{proof}
	
	In particular, if $S(u)=1-uQ$ and $m=n-2$, then
	\begin{equation}\label{eq:deletion-single}
		n(n-1)\nu^2C(u)
		=n\nu-Q-(n-1)\nu Qu.
	\end{equation}
	The pairwise sum in \eqref{eq:deletion-identity} is controlled
	by the variance of the remaining reciprocal critical points:
	\begin{equation}\label{eq:deleted-variance}
		\sum_{\substack{i<j\\i,j\in I}}|q_i-q_j|^2
		=m\sum_{j\in I}|q_j-\nu|^2.
	\end{equation}
	
	For the interval verification, we also use the differential
	equation obtained by expanding \eqref{eq:overview-centered}:
	\begin{equation}\label{eq:centered-differential}
		(1-u\mu)F'(u)+(n-1)\mu F(u)
		=-\frac{u}{n-1}
		\sum_{1\le i<j\le n-1}(q_i-q_j)^2F_{ij}(u).
	\end{equation}
	The variation-of-constants formulas for
	\eqref{eq:overview-ordinary} and
	\eqref{eq:centered-differential} give the two integral tests
	used in the first stage of the interval verification in
	Section~\ref{sec:finite}. The integrating factor for
	\eqref{eq:centered-differential} is well defined on $[0,a]$,
	since $|u\mu|\le a<1$.
	
	For $0<b<a$, the identity $J'=F$ and
	\eqref{eq:primitive-endpoint} give
	\begin{equation}\label{eq:primitive-short}
		|J(b)|
		\le|J(a)|+\int_b^a|F(u)|\,du
		\le\frac{aP}{n}+\int_b^a|F(u)|\,du.
	\end{equation}
	
	We finally derive a signed radial integral identity for the
	right-hand side of \eqref{eq:overview-ordinary}. Set
	\[
	Z(t):=\sum_{i=1}^{n-1}
	\frac{|q_i|^2}{f_t(|q_i|)}
	\left(1-\frac{|F_i(at)|}{H_i(t)}\right).
	\]
	By \eqref{eq:radial-factor-bound}, $Z(t)\ge0$, and all
	denominators are positive by \eqref{eq:disk}.
	
	Writing $b_i=|q_i|-1$, we have $\sum_{i=1}^{n-1}b_i=0$ and
	\begin{align*}
		\sum_{i=1}^{n-1}H_i(t)
		&=(n-1)H(t)-tH'(t),\\
		\sum_{i=1}^{n-1}b_iH_i(t)
		&=H'(t),\\
		t\sum_{i=1}^{n-1}b_i^2H_i(t)
		&=-H'(t).
	\end{align*}
	Indeed, the first two identities follow from
	$(1+tb_i)H_i(t)=H(t)$ and the product rule.
	For the third identity, use
	$\sum_{i=1}^{n-1}b_i(1+tb_i)H_i(t)=0$.
	
	Expanding $|q_i|^2=(1+b_i)^2$ gives
	\[
	t\sum_{i=1}^{n-1}|q_i|^2H_i(t)
	=(n-1)tH(t)-(1-t)^2H'(t).
	\]
	By the definition of $Z(t)$ and integration by parts,
	\begin{equation}\label{eq:signed-radial}
		\int_0^1t\sum_{i=1}^{n-1}|q_i|^2|F_i(at)|\,dt
		=1+\int_0^1\bigl((n+1)t-2-tZ(t)\bigr)H(t)\,dt.
	\end{equation}
	The endpoint contribution in \eqref{eq:signed-radial}
	is exactly one because $H(0)=1$.
	
	To estimate $Z(t)$, we use the factorwise identity
	\begin{equation}\label{eq:factor-loss}
		f_t(|q_j|)^2-|1-atq_j|^2
		=2t(1-t)(|q_j|-1+a\operatorname{Re}q_j)
		+t^2(h|q_j|^2+2a\operatorname{Re}q_j-1).
	\end{equation}
	Both terms on the right-hand side of
	\eqref{eq:factor-loss} are nonnegative by \eqref{eq:disk}.
	Moreover,
	\[
	(\log H)'(0)=\sum_{j=1}^{n-1}(|q_j|-1)=0,\qquad
	(\log H)''(t)=
	-\sum_{j=1}^{n-1}\frac{(|q_j|-1)^2}{f_t(|q_j|)^2}\le0.
	\]
	Consequently, $H$ is nonincreasing on $[0,1]$.
	In the interval verification of \eqref{eq:signed-radial},
	we may therefore bound $H$ by its value at the left endpoint
	on intervals where the coefficient of $H$ is nonnegative,
	and by its value at the right endpoint on intervals where
	the coefficient is nonpositive.
	
	\section{Restrictions from the zeros of the polynomial}
	\label{sec:constraints}
	
	\subsection{Two evaluations of a reflected polynomial}
	
	For a polynomial $f$ of degree $k$, define its reflected
	polynomial by
	\[
	f^*(z):=z^k\overline{f(1/\bar z)},
	\]
	with its polynomial extension at $z=0$. Let $g(z)=p(z)/(z-a)$.
	Both $g$ and $p'$ have degree $n-1$.
	
	\begin{lem}\label{lem:reflect}
		Let $p$ have degree $n\ge2$ and all its zeros in the closed unit disk.
		Let $a\in(0,1)$ be a simple zero of $p$.
		Let $\gamma\in(0,a)$ be the unique solution of
		\[
		a-\gamma
		=\frac{\gamma(1-a\gamma)}{1+(n-1)(1-a\gamma)}.
		\]
		Then
		\begin{align}
			\prod_{j=1}^{n-1}|a+hq_j|
			&\ge1+(n-1)h(1-ax/2),
			\label{eq:ref}\\
			\prod_{j=1}^{n-1}
			\frac{|1-(a-\gamma)q_j|}
			{|\gamma+(1-a\gamma)q_j|}
			&\le\frac1{1+(n-1)(1-a\gamma)}.
			\label{eq:translated}
		\end{align}
	\end{lem}
	
	\begin{proof}
		Define
		\[
		\mathcal Tg(z)
		:=(n-(n-1)az)g(z)-z(1-az)g'(z).
		\]
		Since $p'(z)=g(z)+(z-a)g'(z)$, direct calculation on
		the unit circle gives
		\begin{equation}\label{eq:reflection-boundary-identity}
			\begin{aligned}
				|p'(z)|^2-|\mathcal Tg(z)|^2
				={}&\bigl(n+1+(n-1)a^2-2na\operatorname{Re}z\bigr)\\
				&\times\bigl(2\operatorname{Re}
				(zg'(z)\overline{g(z)})-(n-1)|g(z)|^2\bigr).
			\end{aligned}
		\end{equation}
		The first factor on the right-hand side of
		\eqref{eq:reflection-boundary-identity} satisfies
		\[
		n+1+(n-1)a^2-2na\operatorname{Re}z
		\ge(1-a)(n+1-(n-1)a)>0.
		\]
		For $|z|=1$ and $g(z)\ne0$, we have
		\[
		2\operatorname{Re}\frac{zg'(z)}{g(z)}-(n-1)
		=\sum_{i=1}^{n-1}\frac{1-|z_i|^2}{|z-z_i|^2}
		\ge0.
		\]
		By continuity, the second factor in
		\eqref{eq:reflection-boundary-identity} is nonnegative
		at every point of the unit circle. Hence
		$|\mathcal Tg(z)|\le|p'(z)|=|(p')^*(z)|$ for $|z|=1$.
		
		By the Gauss--Lucas theorem, $(p')^*$ has no zero in
		the open unit disk. At a boundary zero of $(p')^*$,
		the inequality $|\mathcal Tg|\le|(p')^*|$ on the unit
		circle implies that $\mathcal Tg$ vanishes to at least
		the same order. The quotient $\mathcal Tg/(p')^*$
		therefore has removable singularities at all boundary zeros.
		The maximum modulus principle gives
		\begin{equation}\label{eq:reflection-operator-bound}
			|\mathcal Tg(z)|\le|(p')^*(z)|,\qquad |z|\le1.
		\end{equation}
		
		We first evaluate \eqref{eq:reflection-operator-bound}
		at $z=a$. Since $g(a)=p'(a)$, equation
		\eqref{eq:overview-trace-product} gives
		\[
		\frac{g'(a)}{g(a)}
		=\sum_{i=1}^{n-1}d_i
		=\frac{n-1}{2}\mu.
		\]
		Consequently,
		\[
		\frac{\mathcal Tg(a)}{p'(a)}
		=1+(n-1)h(1-a\mu/2).
		\]
		On the other hand, factoring $p'$ and $(p')^*$ gives
		\[
		\left|\frac{(p')^*(a)}{p'(a)}\right|
		=\prod_{j=1}^{n-1}
		\left|\frac{1-a\zeta_j}{a-\zeta_j}\right|
		=\prod_{j=1}^{n-1}|a+hq_j|.
		\]
		Combining the last two identities with
		\eqref{eq:reflection-operator-bound} and taking real
		parts proves \eqref{eq:ref}.
		
		For the second evaluation, observe that
		\begin{equation}\label{eq:reflection-second-identity}
			\begin{aligned}
				&z(1-az)p'(z)+(z-a)\mathcal Tg(z)\\
				&\qquad=
				\bigl((n+1+(n-1)a^2)z-na(1+z^2)\bigr)g(z).
			\end{aligned}
		\end{equation}
		The quadratic polynomial
		\[
		(n+1+(n-1)a^2)z-na(1+z^2)
		\]
		is negative at $z=0$ and positive at $z=a$.
		Its two roots have product one, so exactly one root lies
		in $(0,a)$. Denote this root by $\gamma$. Its defining
		equation is equivalent to
		\[
		a-\gamma
		=\frac{\gamma(1-a\gamma)}
		{1+(n-1)(1-a\gamma)}.
		\]
		Evaluating \eqref{eq:reflection-second-identity}
		at $z=\gamma$, we obtain
		\[
		\mathcal Tg(\gamma)
		=\frac{\gamma(1-a\gamma)}{a-\gamma}p'(\gamma)
		=[1+(n-1)(1-a\gamma)]p'(\gamma).
		\]
		It follows from \eqref{eq:reflection-operator-bound} that
		\[
		\left|\frac{p'(\gamma)}{(p')^*(\gamma)}\right|
		\le\frac1{1+(n-1)(1-a\gamma)}.
		\]
		Finally,
		\[
		\left|\frac{p'(\gamma)}{(p')^*(\gamma)}\right|
		=\prod_{j=1}^{n-1}
		\frac{|1-(a-\gamma)q_j|}
		{|\gamma+(1-a\gamma)q_j|}.
		\]
		The denominators are nonzero because
		$|\gamma\zeta_j|<1$. This proves \eqref{eq:translated}.
	\end{proof}
	
	The proof of \cite[proof of Proposition~10(i), (16)]{Tao26} also uses reflection.
	In that proposition each reciprocal has modulus at most one. For
	Lemma~\ref{lem:reflect} the disk constraint on the zeros of $p$ suffices.
	
	Applying the arithmetic--geometric mean inequality to
	the squared factors in \eqref{eq:ref}, we obtain
	\begin{equation}\label{eq:overview-reflected-moment}
		[1+(n-1)h(1-ax/2)]^{2/(n-1)}
		\le a^2+2ahx+h^2s.
	\end{equation}
	
	We next derive a bound for $1-x$ near the unit circle.
	Taking logarithms in \eqref{eq:overview-reflected-moment}
	gives
	\[
	\log[1+(n-1)h(1-ax/2)]
	\le\frac{n-1}{2}\log(a^2+2ahx+h^2s).
	\]
	Using $\log(1+t)\ge t-t^2/2$ for $t\ge0$ and
	$\log t\le t-1$ for $t>0$, we obtain
	\[
	(n-1)h(1-ax/2)-\frac{(n-1)^2h^2}{2}(1-ax/2)^2
	\le\frac{n-1}{2}(a^2+2ahx+h^2s-1).
	\]
	Since $a^2-1=-h$, cancellation gives
	\begin{equation}\label{eq:boundary}
		3(1-ax)
		\le h\bigl[s+(n-1)(1-ax/2)^2\bigr].
	\end{equation}
	For $n\ge4$, equation \eqref{eq:range} gives
	$s\le(n+2)/4$. Since $0\le x\le1$, equation
	\eqref{eq:boundary} therefore implies
	\begin{equation}\label{eq:boundary-deficit}
		1-x
		\le\frac{(1-a)(5n-2)}6
		\le(n-1)(1-a).
	\end{equation}
	
	The product inequality \eqref{eq:ref} also yields
	a stronger restriction that retains the angular loss.
	Set $u_j=|q_j|-\ell\ge0$. By \eqref{eq:overview-level},
	\[
	\frac1{n-1}\sum_{j=1}^{n-1}u_j=1-\ell.
	\]
	Moreover,
	\begin{equation}\label{eq:radial-pair-moment}
		\sum_{1\le i<j\le n-1}u_i u_j
		=\frac{n-1}{2}
		\bigl[1+(n-2)(1-\ell)^2-s\bigr].
	\end{equation}
	
	For $M\ge\max_{1\le j\le n-1}|q_j|$, the identity
	\[
	(a+h|q_j|)^2-|a+hq_j|^2
	=2ah(|q_j|-\operatorname{Re}q_j)
	\]
	and the inequality $1-t\le e^{-t}$ give
	\[
	|a+hq_j|
	\le(a+h|q_j|)
	\exp\left(
	-\frac{ah(|q_j|-\operatorname{Re}q_j)}
	{(a+hM)^2}\right).
	\]
	Since $a+h\ell=1$, multiplying over $j$ gives
	\[
	\prod_{j=1}^{n-1}|a+hq_j|
	\le\prod_{j=1}^{n-1}(1+hu_j)
	\exp\left(
	-\frac{(n-1)ah(1-x)}
	{[1+h(M-\ell)]^2}\right).
	\]
	Combining this inequality with \eqref{eq:ref}, we obtain
	\begin{equation}\label{eq:reflected-angular}
		[1+(n-1)h(1-ax/2)]
		\exp\left(
		\frac{(n-1)ah(1-x)}
		{[1+h(M-\ell)]^2}\right)
		\le\prod_{j=1}^{n-1}(1+hu_j).
	\end{equation}
	
	We use two upper bounds for the right-hand side of
	\eqref{eq:reflected-angular}. Applying
	Lemma~\ref{lem:hermite} to
	$\phi(r)=\log[1+h(r-\ell)]$ gives
	\begin{equation}\label{eq:reflected-hermite-bound}
		\prod_{j=1}^{n-1}(1+hu_j)
		\le[1+h(U-\ell)][1+h(L-\ell)]^{n-2}.
	\end{equation}
	
	A second bound follows from Newton's inequalities.
	Since $\widehat e_1(u)=1-\ell$, the successive ratios
	of the normalized elementary symmetric functions
	are nonincreasing whenever the denominators are positive.
	Thus
	\begin{equation}\label{eq:radial-newton}
		\widehat e_k(u)
		\le\widehat e_2(u)
		\left(\frac{\widehat e_2(u)}{1-\ell}\right)^{k-2},
		\qquad 3\le k\le n-1.
	\end{equation}
	If $\widehat e_2(u)=0$, then at most one $u_j$ is
	positive, and \eqref{eq:radial-newton} remains valid.
	
	Expanding $\prod_{j=1}^{n-1}(1+hu_j)$ in powers of $h$
	and applying \eqref{eq:radial-newton} gives
	\begin{equation}\label{eq:reflected-newton-bound}
		\begin{aligned}
			\prod_{j=1}^{n-1}(1+hu_j)
			\le{}&1+(n-1)h(1-\ell)
			+\binom{n-1}{2}h^2\widehat e_2(u)\\
			&+\sum_{k=3}^{n-1}\binom{n-1}{k}
			h^k\widehat e_2(u)
			\left(\frac{\widehat e_2(u)}{1-\ell}\right)^{k-2}.
		\end{aligned}
	\end{equation}
	By \eqref{eq:radial-pair-moment},
	\[
	\widehat e_2(u)
	=\frac{1+(n-2)(1-\ell)^2-s}{n-2}.
	\]
	Taking the smaller of the right-hand sides of
	\eqref{eq:reflected-hermite-bound} and
	\eqref{eq:reflected-newton-bound} in
	\eqref{eq:reflected-angular} gives a joint restriction
	on $x$ and $s$.

	\subsection{Moment constraints}
	
	We now apply the centroid identity
	\eqref{eq:gauss-lucas-centroid} and Schoenberg's inequality
	\eqref{eq:schoenberg} to the normalized configuration.
	
	Let $n\ge3$ and take $M\ge\max_{1\le j\le n-1}|q_j|$.
	Since $\zeta_j=a-1/q_j$, the centroid identity gives
	\[
	\frac1{n-1}\sum_{j=1}^{n-1}\frac1{q_j}
	=a-\frac{a+\sum_{i=1}^{n-1}z_i}{n}
	=\frac{(n-1)a-\sum_{i=1}^{n-1}z_i}{n}.
	\]
	Taking real parts and using
	\eqref{eq:contact-centroid-bound}, we obtain
	\[
	\frac{(n-1)a-n+3}{n}
	\le\frac1{n-1}\sum_{j=1}^{n-1}
	\frac{\operatorname{Re}q_j}{|q_j|^2}
	\le\frac{(n-1)a+n-3}{n}.
	\]
	
	By Schoenberg's inequality \eqref{eq:schoenberg},
	\[
	\frac1{n-1}\sum_{j=1}^{n-1}|\zeta_j-G|^2
	\le\frac{n-2}{n-1}
	\frac1n\left(|a-G|^2+
	\sum_{i=1}^{n-1}|z_i-G|^2\right).
	\]
	Since the zeros and the critical points have the same
	centroid, it follows that
	\[
	\frac1{n-1}\sum_{j=1}^{n-1}|\zeta_j|^2
	\le\frac1n\left(a^2+\sum_{i=1}^{n-1}|z_i|^2\right)
	-\frac{\operatorname{Var}(\zeta)}{n-2},
	\]
	where
	$\operatorname{Var}(\zeta)
	=\frac1{n-1}\sum_{j=1}^{n-1}|\zeta_j-G|^2$.
	
	For every pair $i,j$, we have
	\[
	|\zeta_i-\zeta_j|
	=\left|\frac1{q_i}-\frac1{q_j}\right|
	\ge\frac{\bigl||q_i|-|q_j|\bigr|}{M^2}.
	\]
	Consequently,
	\begin{equation}\label{eq:critical-variance-lower}
		\begin{aligned}
			\operatorname{Var}(\zeta)
			&=\frac1{(n-1)^2}
			\sum_{1\le i<j\le n-1}|\zeta_i-\zeta_j|^2\\
			&\ge\frac1{(n-1)^2M^4}
			\sum_{1\le i<j\le n-1}(|q_i|-|q_j|)^2
			=\frac{s-1}{M^4}.
		\end{aligned}
	\end{equation}
	Using $|z_i|\le1$ and \eqref{eq:critical-variance-lower},
	we obtain
	\[
	\frac1{n-1}\sum_{j=1}^{n-1}|\zeta_j|^2
	\le1-\frac hn-\frac{s-1}{(n-2)M^4}.
	\]
	Finally, substituting
	\[
	|\zeta_j|^2
	=a^2+\frac{1-2a\operatorname{Re}q_j}{|q_j|^2}
	\]
	gives
	\begin{equation}\label{eq:moment}
		\frac1{n-1}\sum_{j=1}^{n-1}
		\frac{1-2a\operatorname{Re}q_j}{|q_j|^2}
		\le\frac{n-1}{n}h-\frac{s-1}{(n-2)M^4}.
	\end{equation}

	\begin{lem}[Exact finite-list moment extrema]
		\label{lem:finite-moment-extrema}
		Let $n\ge3$, $0<\ell<1$, and let
		$r_1,\ldots,r_{n-1}\ge\ell$ satisfy
		$\E r=1$ and $\E r^2=s$. Set
		\[
		S=(n-1)(1-\ell),\qquad
		Q=(n-1)(s-2\ell+\ell^2),\qquad
		k=\left\lceil\frac{S^2}{Q}\right\rceil.
		\]
		For $k\ge2$, define
		\[
		u_-=\frac Sk-
		\sqrt{(k-1)\left(\frac Qk-\frac{S^2}{k^2}\right)},
		\qquad
		u_+=\frac Sk+
		\sqrt{\frac1{k-1}\left(\frac Qk-\frac{S^2}{k^2}\right)}.
		\]
		Let $r^-=(r_1^-,\ldots,r_{n-1}^-)$ be the list consisting
		of $n-1-k$ copies of $\ell$, one copy of $\ell+u_-$,
		and $k-1$ copies of $\ell+u_+$.
		
		If $k=1$, let $r^-$ consist of $n-2$ copies of $\ell$
		and one copy of $\ell+S$.
		
		Let $U$ and $L$ be defined by
		\eqref{eq:radial-extremizers}. Then every function
		$f\in C^3([\ell,U])$ satisfying $f'''\ge0$ satisfies
		\begin{equation}\label{eq:finite-moment-comparison}
			\sum_{j=1}^{n-1}f(r_j^-)
			\le\sum_{j=1}^{n-1}f(r_j)
			\le(n-2)f(L)+f(U).
		\end{equation}
		Both bounds are attained. If $f'''>0$ on $[\ell,U]$,
		the minimizing list is unique up to permutation.
	\end{lem}
	
	\begin{proof}
		We first prove the lower bound in
		\eqref{eq:finite-moment-comparison} under the assumption
		$f'''>0$. The admissible moment set is compact,
		so the sum $\sum_{j=1}^{n-1}f(r_j)$ attains its minimum.
		
		Fix a minimizing list and consider the coordinates
		strictly greater than $\ell$. If all such coordinates
		are equal, the number of positive shifted coordinates
		is $S^2/Q$, which equals $k$.
		
		Suppose that the coordinates strictly greater than
		$\ell$ are not all equal. The gradients of the two
		moment constraints are then linearly independent on
		the interior coordinates. By the method of Lagrange
		multipliers, there exist $\lambda,\beta\in\mathbb R$
		such that
		\[
		f'(r)=\lambda+2\beta r
		\]
		at every interior coordinate.
		
		Since $f'''>0$, the function
		$r\mapsto f'(r)-\lambda-2\beta r$ is strictly convex.
		It therefore has at most two zeros, say $r_-<r_+$.
		Moreover, the smaller value $r_-$ can occur only once.
		Indeed, if it occurred at two coordinates, the vector
		$(1,-1)$ supported on those coordinates would be tangent
		to both moment constraints. The second variation of
		the Lagrangian in that direction would be
		\[
		2(f''(r_-)-2\beta)<0,
		\]
		because
		\[
		2\beta=\frac{f'(r_+)-f'(r_-)}{r_+-r_-}
		>f''(r_-).
		\]
		This contradicts the second-order necessary condition
		for a constrained local minimum.
		
		Suppose that there are $j\ge2$ coordinates strictly
		greater than $\ell$. Their shifted values consist of
		one smaller positive value and $j-1$ copies of a
		larger value. The moment equations are
		\[
		(r_--\ell)+(j-1)(r_+-\ell)=S,
		\]
		and
		\[
		(r_--\ell)^2+(j-1)(r_+-\ell)^2=Q.
		\]
		Solving the two equations gives
		\[
		r_--\ell
		=\frac Sj-\sqrt{(j-1)
			\left(\frac Qj-\frac{S^2}{j^2}\right)}
		\]
		and
		\[
		r_+-\ell
		=\frac Sj+\sqrt{\frac1{j-1}
			\left(\frac Qj-\frac{S^2}{j^2}\right)}.
		\]
		The nonnegativity of the discriminant and the strict
		positivity of $r_--\ell$ imply
		$j-1<S^2/Q\le j$. Hence $j=k$, and the minimizing
		list agrees with $r^-$ up to permutation.
		
		If only one shifted coordinate is positive, then
		$Q=S^2$, so $k=1$ and the minimizing list consists
		of $n-2$ copies of $\ell$ and one copy of $\ell+S$.
		
		This proves both the lower bound and the uniqueness
		assertion when $f'''>0$. For $f'''\ge0$, apply the
		strict case to $f(r)+\varepsilon r^3$ and let
		$\varepsilon\downarrow0$.
		
		The upper bound follows from the Hermite interpolation
		argument in Lemma~\ref{lem:hermite}. Indeed, every
		$r_j$ belongs to $[\ell,U]$, and the list
		$(U,L,\ldots,L)$ has the prescribed first two moments.
		Thus
		\[
		\sum_{j=1}^{n-1}f(r_j)
		\le f(U)+(n-2)f(L).
		\]
		Both extremal lists satisfy the moment constraints,
		so both bounds in \eqref{eq:finite-moment-comparison}
		are attained.
	\end{proof}
	
	Lemma~\ref{lem:finite-moment-extrema} applies, in
	particular, to $f(r)=r^\lambda$ for $\lambda>2$
	and to $f(r)=\log r$. The following proposition
	provides a common integral representation of the
	differences between the actual list and the minimizing
	list $r^-$.
	
	\begin{prop}[A common positive remainder kernel]
		\label{prop:peano}
		Let $r$ and $r^-$ be the lists in
		Lemma~\ref{lem:finite-moment-extrema}. For
		$f\in C^3([\ell,U])$, define
		\[
		\mathcal L(f):=\frac1{n-1}\sum_{j=1}^{n-1}
		[f(r_j)-f(r_j^-)]
		\]
		and
		\[
		K(t):=\frac1{2(n-1)}\sum_{j=1}^{n-1}
		[(r_j-t)_+^2-(r_j^--t)_+^2].
		\]
		Then $K(t)\ge0$ on $[\ell,U]$ and
		\begin{equation}\label{eq:peano-kernel}
			\mathcal L(f)=\int_\ell^U f'''(t)K(t)\,dt.
		\end{equation}
		In particular, if $\psi\in C^3([\ell,U])$
		satisfies $\psi'''>0$, then
		\begin{equation}\label{eq:peano-comparison}
			\left(\min_{\ell\le t\le U}
			\frac{f'''(t)}{\psi'''(t)}\right)\mathcal L(\psi)
			\le\mathcal L(f)
			\le
			\left(\max_{\ell\le t\le U}
			\frac{f'''(t)}{\psi'''(t)}\right)\mathcal L(\psi).
		\end{equation}
		Moreover, $\mathcal L(\psi)>0$ unless $r$ and $r^-$
		agree up to permutation.
	\end{prop}
	
	\begin{proof}
		Taylor's formula with integral remainder gives
		\[
		f(r)=f(\ell)+f'(\ell)(r-\ell)
		+\frac12f''(\ell)(r-\ell)^2
		+\frac12\int_\ell^U(r-t)_+^2f'''(t)\,dt.
		\]
		Since $r$ and $r^-$ have identical first two moments,
		applying $\mathcal L$ cancels the constant, linear,
		and quadratic terms. By the definition of $K$,
		we obtain \eqref{eq:peano-kernel}.
		
		We claim that $K(t)\ge0$ on $[\ell,U]$.
		Suppose otherwise. By continuity, there is an interval
		on which $K<0$. Choose a nonzero continuous function
		$\varphi\ge0$ supported in that interval, and define
		\[
		f(r)=\frac12\int_\ell^U(r-t)_+^2\varphi(t)\,dt.
		\]
		Then $f'''=\varphi\ge0$, whereas
		\eqref{eq:peano-kernel} gives
		\[
		\mathcal L(f)=\int_\ell^U\varphi(t)K(t)\,dt<0.
		\]
		This contradicts \eqref{eq:finite-moment-comparison}.
		Hence $K\ge0$.
		
		Since $\psi'''>0$, the pointwise inequalities
		\[
		\left(\min_{[\ell,U]}\frac{f'''}{\psi'''}\right)
		\psi'''(t)
		\le f'''(t)
		\le
		\left(\max_{[\ell,U]}\frac{f'''}{\psi'''}\right)
		\psi'''(t)
		\]
		can be integrated against the nonnegative function
		$K(t)$. Equation \eqref{eq:peano-kernel} then gives
		\eqref{eq:peano-comparison}.
		
		The strict positivity of $\mathcal L(\psi)$ follows
		from the uniqueness assertion in
		Lemma~\ref{lem:finite-moment-extrema}.
	\end{proof}
	
	For $\lambda>2$, set
	\[
	\Delta_\lambda:=
	\frac1{n-1}\sum_{j=1}^{n-1}
	\bigl(r_j^\lambda-(r_j^-)^\lambda\bigr).
	\]
	Taking $\psi(t)=t^4$ in
	\eqref{eq:peano-comparison}, we obtain
	\begin{equation}\label{eq:quartic-peano}
		\mathcal L(f)
		\le\Delta_4
		\max_{\ell\le t\le U}\frac{f'''(t)}{24t}.
	\end{equation}
	Equation \eqref{eq:peano-kernel} also gives
	\begin{equation}\label{eq:power-moment-kernel}
		\frac{\Delta_\lambda}
		{\lambda(\lambda-1)(\lambda-2)}
		=\int_\ell^U t^{\lambda-3}K(t)\,dt,
		\qquad \lambda>2.
	\end{equation}
	Applying the Cauchy--Schwarz inequality with respect
	to the nonnegative measure $K(t)\,dt$, we obtain
	\[
	\left(\int_\ell^U tK(t)\,dt\right)^2
	\le\left(\int_\ell^U K(t)\,dt\right)
	\left(\int_\ell^U t^2K(t)\,dt\right).
	\]
	By \eqref{eq:power-moment-kernel}, this is equivalent to
	\[
	\Delta_3\Delta_5\ge\frac58\Delta_4^2.
	\]
	
	The weighted determinant estimates in
	Section~\ref{sec:weighted-determinant-replacement}
	use \eqref{eq:quartic-peano} with the exact finite-list
	minimizer from Lemma~\ref{lem:finite-moment-extrema},
	rather than an extremal probability measure.

	\subsection{Joint constraints on elementary symmetric functions}
	
	The interval verification in Section~\ref{sec:finite}
	requires joint bounds for several power sums and
	product values. The following lemma reduces the
	associated coefficient hull to lists with at most
	two distinct positive values.
	
	\begin{lem}[Two positive values suffice]
		\label{lem:slice}\label{native:thm:variance-hull}
		Fix the sum and the sum of squares of a nonnegative
		list $u_1,\ldots,u_{n-1}$. The convex hull of the
		coefficient vectors of
		$\prod_{j=1}^{n-1}(z-u_j)$ is generated by lists
		with at most two distinct positive values.
	\end{lem}
	
	\begin{proof}
		The admissible lists form a compact set, as does their image in
		coefficient space. Its convex hull is compact in finite dimension and
		is generated by its extreme points \cite[Corollary~18.5.1]{Roc70}.
		Each extreme point belongs to the image, since any finite convex
		combination representing it can use only that same point.
		
		Suppose that an admissible polynomial representing
		an extreme point has $k\ge3$ distinct positive roots.
		Write it as $RS$, where $S$ is the monic polynomial
		having each distinct positive root exactly once.
		Thus $\deg S=k$, and all roots of $S$ are simple
		and positive.
		
		For sufficiently small $\varepsilon>0$, both
		$S+\varepsilon$ and $S-\varepsilon$ have only
		positive real roots. This follows by applying the
		intermediate value theorem on disjoint intervals
		around the simple roots of $S$.
		
		Consequently, $R(S+\varepsilon)$ and
		$R(S-\varepsilon)$ have only nonnegative roots.
		Since
		$\deg R=n-1-k\le n-4$, adding or subtracting
		$\varepsilon R$ does not change the coefficients
		of $z^{n-2}$ and $z^{n-3}$. By Vieta's formulas,
		the sum and the sum of squares of the roots are
		unchanged.
		
		Thus $R(S+\varepsilon)$ and $R(S-\varepsilon)$
		are two distinct admissible polynomials whose
		coefficient vectors have midpoint equal to the
		coefficient vector of $RS$. This contradicts
		extremality.
	\end{proof}
	
	We apply Lemma~\ref{lem:slice} to
	$u_j=|q_j|-\ell$. The generating lists can be
	parametrized explicitly. Suppose that a list has
	$k$ positive entries with mean $m$ and variance
	$d^2$, and that $j$ of the positive entries take
	the larger value. Solving the two moment equations
	gives
	\begin{equation}\label{eq:two-value-generators}
		m+d\sqrt{\frac{k-j}{j}},
		\qquad
		m-d\sqrt{\frac{j}{k-j}},
		\qquad 1\le j<k.
	\end{equation}
	The first value occurs $j$ times, and the second
	occurs $k-j$ times. The remaining $n-1-k$ entries
	are zero. Only nonnegative values in
	\eqref{eq:two-value-generators} are admissible.
	Lists whose positive entries are all equal are
	included separately.
	
	Lemma~\ref{lem:slice} also gives the convex hull of the joint range
	of the third, fourth, and fifth power sums. Indeed, Newton's
	identities express the $k$th power sum as a
	polynomial of weighted degree $k$ in the elementary
	symmetric functions, where $e_i$ has weight $i$.
	Since $e_1$ and $e_2$ are fixed, a term containing
	two factors from $e_3,e_4,\ldots$ can first occur
	at weighted degree six.
	
	It follows that the third, fourth, and fifth power
	sums are affine functions of the coefficient vector
	on the prescribed moment set. Translation by $\ell$
	preserves this affine dependence. Hence linear
	bounds involving the third, fourth, and fifth power
	sums of $|q_j|$ can be verified on the generating
	lists in \eqref{eq:two-value-generators}.

	\subsection{A centered identity for a dominant reciprocal}
	
	Fix an index $j_0\in\{1,\ldots,n-1\}$, and write
	\[
	Q=q_{j_0},\qquad R=|Q|,\qquad
	\nu=\frac1{n-2}
	\sum_{\substack{1\le j\le n-1\\j\ne j_0}}q_j.
	\]
	Let
	\[
	B=\sum_{\substack{1\le j\le n-1\\j\ne j_0}}
	|q_j-\nu|^2.
	\]
	
	\begin{lem}[Centered primitive estimate]
		\label{lem:centered-primitive}
		Suppose that $n\ge3$, $R>3$, and the normalized
		configuration satisfies \eqref{eq:disk} and
		\eqref{eq:primitive-endpoint}. Set
		\[
		\Delta=n\nu-Q,\qquad
		K=\frac{R-1}{a}-2\ell.
		\]
		Then $\nu\ne0$, $K>0$, and
		\begin{equation}\label{eq:centered-dominant}
			|\Delta|\left(1-\frac B{K^2}\right)
			\le\mathcal E+
			\frac{2(n-1)B|\nu|R}{K^3},
			\qquad
			\mathcal E\le3\|q\|_2^3e^{1-R}.
		\end{equation}
	\end{lem}
	
	\begin{proof}
		Summing the second inequality in \eqref{eq:disk}
		over $j\ne j_0$ and using
		$\sum_{j\ne j_0}|q_j|=n-1-R$, we obtain
		\[
		(n-2)\operatorname{Re}\nu
		\ge\frac{R-1}{a}>0.
		\]
		Hence $\nu\ne0$. Moreover, $R>3$ implies
		$K=(R-1)/a-2\ell>0$.
		
		Apply Lemma~\ref{lem:deletion} with
		$S(w)=1-wQ$ and $T(w)=F_{j_0}(w)$.
		By \eqref{eq:deletion-single},
		\[
		C(w)=\frac{\Delta-(n-1)\nu Qw}{n(n-1)\nu^2}.
		\]
		Equation \eqref{eq:deletion-identity} gives
		\begin{equation}\label{eq:dominant-integral}
			\begin{aligned}
				C(0)={}&J(a)+(1-a\nu)C(a)F_{j_0}(a)\\
				&+\frac1{n-2}\int_0^a wC(w)
				\sum_{\substack{1\le i<j\le n-1\\
						i,j\ne j_0}}
				(q_i-q_j)^2F_{ijj_0}(w)\,dw.
			\end{aligned}
		\end{equation}
		
		For $0\le w\le a$, equation
		\eqref{eq:radial-factor-bound} gives
		\[
		|1-wq_j|
		\le1+\frac wa(|q_j|-1)
		\le\exp\left(\frac wa(|q_j|-1)\right).
		\]
		Furthermore, for distinct $i,j,j_0$, the normalization
		and the bound $|q_i|,|q_j|\ge\ell$ imply
		\[
		\sum_{k\notin\{i,j,j_0\}}(|q_k|-1)
		=3-R-|q_i|-|q_j|
		\le3-R-2\ell.
		\]
		Consequently,
		\begin{equation}\label{eq:dominant-decay}
			|F_{ijj_0}(w)|\le e^{-Kw},
			\qquad 0\le w\le a,
		\end{equation}
		where we used
		$(R-3+2\ell)/a=(R-1)/a-2\ell=K$.
		
		Multiplying \eqref{eq:dominant-integral} by
		$n(n-1)\nu^2$, applying \eqref{eq:deleted-variance} and \eqref{eq:dominant-decay},
		and taking absolute values, we obtain
		\[
		|\Delta|
		\le\mathcal E+
		B\int_0^a w
		(|\Delta|+(n-1)|\nu|Rw)e^{-Kw}\,dw,
		\]
		where
		\[
		\mathcal E=
		n(n-1)|\nu|^2|J(a)|
		+|1-a\nu|
		|\Delta-(n-1)a\nu Q|\,|F_{j_0}(a)|.
		\]
		Since
		\[
		\int_0^\infty we^{-Kw}\,dw=\frac1{K^2},
		\qquad
		\int_0^\infty w^2e^{-Kw}\,dw=\frac2{K^3},
		\]
		it follows that
		\begin{equation}\label{eq:dominant-primitive-bound}
			|\Delta|
			\le\mathcal E+\frac{B|\Delta|}{K^2}
			+\frac{2(n-1)B|\nu|R}{K^3}.
		\end{equation}
		
		It remains to estimate $\mathcal E$. The normalization
		\eqref{eq:overview-level} gives
		\[
		|\nu|\le\frac{n-1-R}{n-2}<1.
		\]
		By \eqref{eq:disk},
		\[
		|1-a\nu|
		\le\frac1{n-2}
		\sum_{j\ne j_0}|1-aq_j|
		\le\frac{n-1-R}{n-2}<1.
		\]
		Using $\log t\le t-1$ for $t>0$, we also obtain
		\[
		P=R\prod_{j\ne j_0}|q_j|
		\le Re^{1-R},
		\qquad
		|F_{j_0}(a)|
		\le\prod_{j\ne j_0}|q_j|
		\le e^{1-R}.
		\]
		Since $|\Delta|\le n|\nu|+R<n+R$, equation
		\eqref{eq:primitive-endpoint} yields
		\[
		\mathcal E
		\le[2(n-1)R+n+R]e^{1-R}.
		\]
		Finally, $n-1\le\|q\|_2^2$, $R\le\|q\|_2$, and
		$\|q\|_2\ge R>3$ imply
		\[
		\mathcal E\le3\|q\|_2^3e^{1-R}.
		\]
		Combining this bound with
		\eqref{eq:dominant-primitive-bound} proves
		\eqref{eq:centered-dominant}.
	\end{proof}

	\begin{lem}[Uniform dominant exclusion]
		\label{lem:dominant-excess}
		No normalized configuration with $n\ge101$ satisfies
		\[
		W\le\frac1{25},\qquad
		(1-a)\max_{1\le j\le n-1}|q_j|\le1
		\]
		simultaneously.
	\end{lem}
	
	\begin{proof}
		Choose $j_0$ such that
		$R=|q_{j_0}|=\max_{1\le j\le n-1}|q_j|$,
		and use $Q,\nu,B,\Delta,K$ from
		Lemma~\ref{lem:centered-primitive}. Set
		\[
		\vartheta=\frac R{\|q\|_2}=\sqrt{1-W},
		\qquad
		\eta=\frac{(n-2)|\nu|}{\|q\|_2}.
		\]
		We also define the excesses of the first and second
		moments above the lower bound $\ell$ by
		\[
		X=\sum_{j\ne j_0}(|q_j|-\ell),\qquad
		C_r=\sum_{j\ne j_0}(|q_j|^2-\ell^2).
		\]
		In particular,
		\[
		\sum_{j\ne j_0}|q_j|^2=W\|q\|_2^2,
		\qquad
		R=n-1-(n-2)\ell-X.
		\]
		
		Since $s\ge1$ and $n\ge101$, we have
		$\|q\|_2\ge\sqrt{n-1}\ge10$. Moreover,
		$\vartheta\ge\sqrt{24/25}>97/100$, so $R>97/10$.
		
		Summing the second and third inequalities in
		\eqref{eq:disk} over $j\ne j_0$, we obtain
		\begin{equation}\label{dom:basic}
			\begin{gathered}
				(n-2)\operatorname{Re}\nu\ge R-1,\\
				\|q\|_2\ge
				\frac{n-2}{2(\eta+W/\vartheta)},\\
				(n-2)\operatorname{Re}\nu
				\ge(n-2)\ell-\frac{h}{2a}C_r.
			\end{gathered}
		\end{equation}
		Indeed, the second inequality follows from
		\[
		n-2
		\le hW\|q\|_2^2+2a(n-2)\operatorname{Re}\nu
		\le2\|q\|_2(W/\vartheta+\eta),
		\]
		where we used $(1-a)R\le1$. For the third inequality,
		use $h\ell^2+2a\ell=1$.
		
		The first inequality in \eqref{eq:peak} gives
		\[
		X=n-1-R-(n-2)\ell\ge\ell\ge\frac12.
		\]
		Moreover,
		\begin{equation}\label{dom:variance}
			B\le W\|q\|_2^2,\qquad
			B\le\frac{C_r}{a},\qquad
			C_r\le X(\|q\|_2\sqrt W+\ell).
		\end{equation}
		The first two inequalities follow from the minimizing
		property of the arithmetic mean and the estimate
		\[
		|q_j-\ell|^2
		\le\frac{|q_j|^2-\ell^2}{a},
		\]
		which is a consequence of \eqref{eq:disk}.
		For the last inequality in \eqref{dom:variance},
		write
		\[
		C_r=\sum_{j\ne j_0}
		(|q_j|-\ell)(|q_j|+\ell)
		\]
		and use $|q_j|\le\|q\|_2\sqrt W$ for $j\ne j_0$.
		
		\step{Step 1. An upper bound for the mean of the remaining reciprocals.}
		
		By the Cauchy--Schwarz inequality,
		\[
		n-1
		=R+\sum_{j\ne j_0}|q_j|
		\le\|q\|_2
		\bigl(1+\sqrt{(n-2)W}\bigr).
		\]
		Since $W\le1/25$, it follows that
		\[
		\|q\|_2\ge
		\frac{n-1}{1+\sqrt{(n-2)/25}}>33.
		\]
		The last inequality follows because the function
		$t\mapsto(t-1)/(1+\sqrt{(t-2)/25})$ is increasing
		for $t\ge101$, and its value at $t=101$ exceeds
		$33$.
		
		Since $\vartheta\ge\sqrt{24/25}>979/1000$,
		the assumption $(1-a)R\le1$ gives
		$a>969/1000$ and $\ell<127/250$. Consequently,
		\[
		k:=\frac K{\|q\|_2}
		\ge\vartheta-\frac{1+2\ell}{\|q\|_2}
		>\frac{917}{1000}.
		\]
		
		The function $t\mapsto t^3e^{1-979t/1000}$ is
		decreasing for $t\ge33$. Hence the bound for
		$\mathcal E$ in \eqref{eq:centered-dominant} gives
		\begin{equation}\label{dom:endpoint-error}
			\mathcal E
			\le3\|q\|_2^3e^{1-R}
			<3\cdot33^3(10/27)^{31}
			<10^{-8},
		\end{equation}
		where we used $e>27/10$.
		
		Combining \eqref{eq:centered-dominant},
		\eqref{dom:variance}, and
		\eqref{dom:endpoint-error}, and dividing by
		$\|q\|_2$, we obtain
		\begin{equation}\label{dom:mean-upper}
			\frac{|\Delta|}{\|q\|_2}
			\le
			\frac{10^{-8}}{\|q\|_2(1-W/k^2)}
			+\frac{2(n-1)\vartheta W}
			{(n-2)k^3(1-W/k^2)}\eta.
		\end{equation}
		On the other hand, $\Delta=n\nu-Q$ gives
		\[
		\frac{|\Delta|}{\|q\|_2}
		\ge\frac n{n-2}\eta-\vartheta
		\ge\eta-1.
		\]
		Using
		\[
		\frac{n-1}{n-2}\le\frac{100}{99},\qquad
		W\le\frac1{25},\qquad
		k>\frac{917}{1000}
		\]
		in \eqref{dom:mean-upper}, we obtain
		\[
		\eta\le
		\frac{
			1+\dfrac{10^{-8}}
			{33[1-(1/25)/(917/1000)^2]}
		}{
			1-\dfrac{2(100/99)(1/25)}
			{(917/1000)^3[1-(1/25)/(917/1000)^2]}
		}
		<\frac98.
		\]
		
		Substituting $\eta<9/8$ into the second inequality
		in \eqref{dom:basic} gives
		\begin{equation}\label{dom:improved}
			\|q\|_2>\frac{17}{40}(n-2)
			\ge\frac{1683}{40},\qquad
			a>\frac{97}{100},\qquad
			\vartheta>\frac{97}{100},\qquad
			k>\frac{23}{25}.
		\end{equation}
		Moreover, the last inequality in
		\eqref{dom:variance} gives
		\begin{equation}\label{dom:relative-excess}
			t:=\frac{C_r}{\|q\|_2X}
			\le\sqrt W+\frac{\ell}{\|q\|_2}
			<\frac{11}{50}.
		\end{equation}
		
		\step{Step 2. Contradiction from the centered primitive estimate.}
		
		By the third inequality in \eqref{dom:basic}
		and the identity $R=n-1-(n-2)\ell-X$, we have
		\[
		\begin{aligned}
			\operatorname{Re}\Delta
			&=n\operatorname{Re}\nu-\operatorname{Re}Q\\
			&\ge n\ell-\frac{nh}{2a(n-2)}C_r-R\\
			&=X+(1-a)\left[
			(n-1)\ell-\frac n{n-2}
			\frac{1+a}{2a}C_r\right].
		\end{aligned}
		\]
		Since $(1-a)R\le1$ and
		$R=\vartheta\|q\|_2$, it follows that
		\begin{equation}\label{dom:delta-lower}
			\operatorname{Re}\Delta
			\ge X\left[
			1-\frac n{n-2}\frac{1+a}{2a\vartheta}t
			\right].
		\end{equation}
		
		Substituting \eqref{dom:improved} and
		\eqref{dom:relative-excess} into
		\eqref{dom:delta-lower}, we obtain
		\[
		\operatorname{Re}\Delta
		>X\left[
		1-\frac{101}{99}
		\frac{1+97/100}{2(97/100)^2}
		\frac{11}{50}\right]
		>\frac34X.
		\]
		By the first inequality in \eqref{dom:variance},
		\[
		\frac B{K^2}\le\frac W{k^2}<\frac1{20}.
		\]
		The second inequality in \eqref{dom:variance}
		and the definition of $t$ give
		\[
		B\le\frac{t\|q\|_2X}{a}.
		\]
		Consequently,
		\[
		\begin{aligned}
			\frac{2(n-1)B|\nu|R}{K^3}
			&\le\frac{2(n-1)\eta\vartheta}
			{(n-2)ak^3}tX\\
			&<
			\frac{2(100/99)(9/8)(11/50)}
			{(97/100)(23/25)^3}X
			<\frac23X.
		\end{aligned}
		\]
		
		Combining the last three estimates with
		\eqref{eq:centered-dominant} and
		\eqref{dom:endpoint-error}, we obtain
		\[
		\frac{57}{80}X<\frac23X+10^{-8},
		\]
		or equivalently,
		\[
		\frac{11}{240}X<10^{-8}.
		\]
		This contradicts $X\ge1/2$.
	\end{proof}

	\subsection{A contact on the unit circle}
	
	For $|w|=1$ and $b\in\overline{\D}\setminus\{w\}$,
	let
	\[
	P_b(w):=\frac{1-|b|^2}{|w-b|^2}
	\]
	denote the Poisson kernel.
	
	\begin{lem}\label{lem:poisson}
		Let $w=z_k$ be an unmarked zero on the unit circle.
		Then either $p'(w)=0$, or
		\begin{equation}\label{eq:boundary-poisson-identity}
			\sum_{j=1}^{n-1}P_{\zeta_j}(w)
			=n-1+2P_a(w)
			+2\sum_{\substack{1\le i\le n-1\\i\ne k}}
			P_{z_i}(w).
		\end{equation}
	\end{lem}
	
	\begin{proof}
		Suppose that $p'(w)\ne0$. Write
		\[
		p(z)=(z-w)g_w(z).
		\]
		Logarithmic differentiation gives
		\[
		\frac{p''(w)}{p'(w)}
		=2\frac{g_w'(w)}{g_w(w)}
		=\frac2{w-a}
		+2\sum_{\substack{1\le i\le n-1\\i\ne k}}
		\frac1{w-z_i}.
		\]
		On the other hand,
		\[
		\frac{p''(w)}{p'(w)}
		=\sum_{j=1}^{n-1}\frac1{w-\zeta_j}.
		\]
		Multiplying by $2w$, taking real parts, and using
		\[
		2\operatorname{Re}\frac w{w-b}
		=1+P_b(w)
		\]
		proves \eqref{eq:boundary-poisson-identity}.
	\end{proof}
	
	By \eqref{eq:contact-weights}, there exists an unmarked
	zero $w$ on the unit circle satisfying
	$\operatorname{Re}w\ge0$. Set
	$\delta_j=|w-\zeta_j|^2$.
	If $w$ is a simple zero, the nonnegativity of the
	Poisson kernels in
	\eqref{eq:boundary-poisson-identity} gives
	\[
	\sum_{j=1}^{n-1}
	\frac{1-|\zeta_j|^2}{|w-\zeta_j|^2}
	\ge n-1+\frac{2h}{|w-a|^2}.
	\]
	Multiplying by
	$|w-a|^2\prod_{j=1}^{n-1}\delta_j$, we obtain
	\begin{equation}\label{eq:closed-poisson}
		\begin{aligned}
			&|w-a|^2\sum_{j=1}^{n-1}
			(1-|\zeta_j|^2)
			\prod_{\substack{1\le k\le n-1\\k\ne j}}\delta_k\\
			&\qquad\ge
			\bigl((n-1)|w-a|^2+2h\bigr)
			\prod_{j=1}^{n-1}\delta_j.
		\end{aligned}
	\end{equation}
	
	If $w$ is a multiple zero, then $\zeta_j=w$ for
	at least one $j$. Since $|w|=1$, both sides of
	\eqref{eq:closed-poisson} vanish.
	Thus \eqref{eq:closed-poisson} remains valid
	when an unmarked zero is multiple.
	
	Since $|w|=1$ and $\operatorname{Re}w\ge0$, we may
	write
	\[
	w=\frac{1+it}{1-it},\qquad -1\le t\le1.
	\]
	Suppose that $\zeta_j\ne1$ for every $j$, and define
	\[
	u_j+iv_j=\frac{1+\zeta_j}{1-\zeta_j},
	\qquad
	U_a=\frac{1+a}{1-a}.
	\]
	Direct calculation gives
	\[
	P_{\zeta_j}(w)
	=\frac{(1+t^2)u_j}{(1-tv_j)^2+t^2u_j^2},
	\qquad
	P_a(w)=\frac{(1+t^2)U_a}{1+t^2U_a^2}.
	\]
	When all $\delta_j>0$, equation
	\eqref{eq:closed-poisson} is therefore equivalent to
	\begin{equation}\label{eq:poisson-cayley}
		\frac1{n-1}\sum_{j=1}^{n-1}
		\frac{u_j}{(1-tv_j)^2+t^2u_j^2}
		\ge\frac1{1+t^2}
		+\frac{2U_a}{(n-1)(1+t^2U_a^2)}.
	\end{equation}
	The interval tests in Section~\ref{sec:finite}
	use \eqref{eq:poisson-cayley} only when all
	denominators have certified positive lower bounds.
	Otherwise, the polynomial inequality
	\eqref{eq:closed-poisson} is used.

	\subsection{A coefficient identity under translation}
	
	Recall from \eqref{eq:normalized-coefficients} that
	\[
	\widehat e_k(q)=(k+1)\widehat e_k(d),
	\qquad 0\le k\le n-1.
	\]
	Set $Q_j=(1+a)q_j-1$ and $V_i=(1+a)d_i-1$.
	Then
	\begin{equation}\label{eq:translated-coefficients}
		\begin{gathered}
			\widehat e_k(q)=(k+1)\widehat e_k(d),\\
			\widehat e_k(Q)
			=(k+1)\widehat e_k(V)+k\widehat e_{k-1}(V),
			\qquad 1\le k\le n-1.
		\end{gathered}
	\end{equation}
	Indeed, the translation formula for normalized
	elementary symmetric functions gives
	\[
	\widehat e_k(Q)
	=\sum_{j=0}^k\binom{k}{j}
	(-1)^{k-j}(1+a)^j\widehat e_j(q).
	\]
	Substituting
	$\widehat e_j(q)=(j+1)\widehat e_j(d)$
	and using
	\[
	(j+1)\binom{k}{j}
	=(k+1)\binom{k}{j}
	-k\binom{k-1}{j},
	\]
	we obtain the second identity in
	\eqref{eq:translated-coefficients}.
	
	The cases $k=1,2,3$ of
	\eqref{eq:translated-coefficients} are used in
	Section~\ref{sec:single-newton-boundary} to derive
	the Newton inequalities near the unit circle.
	For $a=1$, equation \eqref{eq:translated-coefficients}
	reduces to \eqref{eq:overview-boundary-coefficients},
	which was used in the equality classification in
	Lemma~\ref{lem:overview-endpoints}.
	
	\section{A uniform concentration inequality}\label{sec:concentration}
	
	We establish a lower bound for $s/|\mu|^2$ that does not require the
	smallest-enclosing-disk condition in Lemma~\ref{lem:normalize}.
	The bound will be used in the small-variance, low-entropy, and
	near-boundary estimates.
	
	\begin{lem}[Concentration inequality]
		\label{lem:cluster}\label{lem:cluster-strong}\label{lem:concentration-32-25}
		Let $p$ be a polynomial of degree $n$ with all its zeros in the
		closed unit disk, and let $a$ be a simple interior zero. If
		$\E|q|\le1$, then $s>C|\mu|^2$ whenever $n\ge n_0$, where $n_0$
		and $C$ are given by the following table:
		\[
		\begin{array}{c|cccccccc}
			n_0&7&10&13&19&27&37&61&121\\ \hline
			C&11/10&23/20&6/5&5/4&32/25&13/10&33/25&4/3.
		\end{array}
		\]
	\end{lem}
	
	\begin{proof}
		If $\mu=0$, the assertion follows from $s>0$. Suppose that $\mu\ne0$.
		Apply the affine transformation $z\mapsto\mu(a-z)$ and normalize the
		resulting polynomial $p_0$ to be monic. Its marked zero is the origin,
		its zeros lie in a disk of radius $R=|\mu|$, and its critical points
		are $1/v_j$, where $v_j=q_j/\mu=1+\xi_j$. Set
		\[
		A=\E|\xi|^2=\frac{s}{|\mu|^2}-1,\qquad
		S=\E|v|,\qquad G=\E(1/v),\qquad
		\mathcal D=p_0(G)\prod_{j=1}^{n-1}(-v_j).
		\]
		By Vieta's formulas, $G$ is also the centroid of the zeros of $p_0$.
		Since $\E v=1$ and $RS=\E|q|\le1$, we have
		\begin{equation}\label{eq:concentration-normalization}
			\E\xi=0,\qquad \E|v|^2=1+A,\qquad S\ge1,\qquad RS\le1.
		\end{equation}
		Write $\alpha=C-1$ and suppose, to obtain a contradiction, that
		$A\le\alpha$.
		
		If $A=0$, then all the critical points of $p_0$ are equal to one.
		Since $p_0$ is monic and $p_0(0)=0$, it follows that
		$p_0(z)=(z-1)^n-(-1)^n$. Its zeros form a regular polygon on the
		circle of radius one centered at one. If $b$ is the center of the
		containing disk of radius $R$, the mean squared distance of the
		zeros from $b$ is $1+|1-b|^2$. Thus $R\ge1$. By
		\eqref{eq:concentration-normalization}, $R\le1$, so $R=1$ and $b=1$.
		The marked zero is then on the boundary of the containing disk,
		contrary to the hypothesis that it is interior. Hence $0<A\le\alpha$.
		
		\step{Step 1. Bounds for the elementary symmetric functions.}
		For a centered polynomial of degree $d\ge3$, Schoenberg's inequality
		(Lemma~\ref{lem:schoenberg}) implies that the mean squared modulus
		of its critical points is at most $(d-2)/(d-1)$ times the mean
		squared modulus of its zeros. Differentiation preserves the centroid.
		Apply the inequality successively to the monic polynomial
		$\prod_{j=1}^{n-1}(z+\xi_j)$ until its degree is $k$. The resulting
		monic polynomial of degree $k$ has constant coefficient
		$\widehat e_k(\xi)$ and mean squared root modulus at most
		$(k-1)A/(n-2)$. The arithmetic--geometric mean inequality therefore
		gives
		\begin{equation}\label{eq:unified-chain-coefficient}
			|\widehat e_k(\xi)|
			\le\left(\frac{k-1}{n-2}A\right)^{k/2},
			\qquad 2\le k\le n-1.
		\end{equation}
		
		For $n\ge n_0\ge7$ and $0<\alpha\le1/3$, we claim that
		\begin{equation}\label{eq:unified-Q}
			\frac1A\sum_{k=2}^{n-1}|\widehat e_k(\xi)|
			\le Q:=\sum_{k=2}^5
			\left(\frac{k-1}{n_0-2}\right)^{k/2}\alpha^{k/2-1}
			+\frac{n_0-4}{2}\left[
			\frac{125\alpha^2}{(n_0-2)^3}+\alpha^{(n_0-3)/2}\right].
		\end{equation}
		Indeed, by \eqref{eq:unified-chain-coefficient} and $A\le\alpha$,
		the summand is bounded by
		$t_k=((k-1)/(n-2))^{k/2}\alpha^{k/2-1}$.
		The continuous extension of $t_k$ satisfies
		\[
		\frac{d^2}{dk^2}\log t_k=\frac{k-2}{2(k-1)^2}\ge0
		\qquad(k\ge2).
		\]
		In particular, $t_k$ is convex. Summing its secant bound on
		$[6,n-1]$ yields, for $n\ge8$,
		\[
		\sum_{k=6}^{n-1}t_k
		\le\frac{n-6}{2}(t_6+t_{n-1})
		\le\frac{n-4}{2}\left[
		\frac{125\alpha^2}{(n-2)^3}+\alpha^{(n-3)/2}\right].
		\]
		The final inequality also holds for $n=7$. The factor
		$(n-4)/(n-2)^3$ decreases for $n\ge7$, and the ratio of successive
		values of $(n-4)\alpha^{(n-3)/2}$ is at most
		$(4/3)\sqrt\alpha<1$. The terms with $2\le k\le5$ also decrease
		with $n$. Replacing $n$ by $n_0$ gives \eqref{eq:unified-Q}.
		
		\step{Step 2. A bound for the inverse second moment.}
		Since $0$ and $1/v_j$ lie in a disk of radius $R\le1$, the
		Gauss--Lucas theorem gives $|v_j|\ge1/2$. The identity
		$G-1=\E(\xi^2/v)$, which follows from $\E\xi=0$, implies
		$|G-1|\le2A$.
		
		Set $b=1+2A$ and consider the quadratic polynomial
		\[
		\mathcal Q_b(r)=\frac{4b+4}{b^3}r^2
		-\frac{8b^2+8b+2}{b^3}r+\frac{4b^2+4b+3}{b^2}.
		\]
		For $r\ge1/2$, direct factorization gives
		\[
		\mathcal Q_b(r)-\frac1{r^2}
		=\frac{(r-b)^2(2r-1)(2br+b+2r)}{b^3r^2}\ge0.
		\]
		The coefficient of $r$ in $\mathcal Q_b$ is negative. Hence
		$S\ge1$ and $\E|v|^2=1+A$ imply
		\begin{equation}\label{eq:unified-inverse-square}
			\E|v|^{-2}\le \mathcal R(A):=
			\frac{1+12A+16A^2}{(1+2A)^2}.
		\end{equation}
		Since $1-G=\E[(v-1)(1/v-G)]$, the Cauchy--Schwarz inequality
		gives $|G-1|^2\le A(\E|v|^{-2}-|G|^2)$. Combining this
		with \eqref{eq:unified-inverse-square}, we obtain
		\begin{equation}\label{eq:unified-Hermite-endpoint}
			\E|1-Gv|^2=|G-1|^2+A|G|^2\le A\mathcal R(A).
		\end{equation}
		We shall also use that $\mathcal R'(A)=8(1+A)/(1+2A)^3>0$.
		
		\step{Step 3. Estimate the normalized polynomial value.}
		Factoring $p_0'$ and using $p_0(0)=0$ yields the first identity in
		\begin{equation}\label{eq:unified-beta}
			\begin{gathered}
				\mathcal D=n\int_0^G\prod_{j=1}^{n-1}(1-tv_j)\,dt,\\
				n\int_0^1\prod_{j=1}^{n-1}(1-tv_j)\,dt
				=1+\sum_{k=2}^{n-1}(-1)^k\widehat e_k(\xi).
			\end{gathered}
		\end{equation}
		The second identity follows by expanding
		$\prod_{j=1}^{n-1}(1-t-t\xi_j)$ and using the beta integral
		$n\int_0^1t^k(1-t)^{n-1-k}\,dt=\binom{n-1}{k}^{-1}$.
		The term with $k=1$ vanishes because $\E\xi=0$.
		By \eqref{eq:unified-Q} and \eqref{eq:unified-beta},
		\[
		\left|n\int_0^1\prod_{j=1}^{n-1}(1-tv_j)\,dt-1\right|
		\le AQ.
		\]
		
		For the remaining integral, parametrize the segment from $1$ to $G$
		by $t=1+u(G-1)$, $0\le u\le1$. The arithmetic--geometric mean
		inequality gives
		\[
		\left|\prod_{j=1}^{n-1}(1-tv_j)\right|
		\le\bigl(\E|1-tv|^2\bigr)^{(n-1)/2}.
		\]
		As a function of $u$, the mean square on the right is convex. Its
		values at $u=0$ and $u=1$ are $A$ and at most $A\mathcal R(A)$,
		respectively, by \eqref{eq:unified-Hermite-endpoint}. Therefore
		\[
		\frac{n}{A}\left|\int_1^G\prod_{j=1}^{n-1}(1-tv_j)\,dt\right|
		\le2n\int_0^1[A+uA(\mathcal R(A)-1)]^{(n-1)/2}\,du.
		\]
		Set $B=\alpha\mathcal R(\alpha)$. For the eight choices of $\alpha$
		in the lemma, $\alpha<B<1$. Since $A\le\alpha$ and $\mathcal R$
		is increasing, evaluating the last integral yields
		\begin{equation}\label{eq:unified-segments}
			\begin{aligned}
				\frac{n}{A}\left|\int_1^G\prod_{j=1}^{n-1}(1-tv_j)\,dt\right|
				&\le\frac{4n}{n+1}
				\frac{B^{(n+1)/2}-\alpha^{(n+1)/2}}{B-\alpha}\\
				&<\frac{4B^{(n+1)/2}}{B-\alpha}
				\le L:=\frac{4B^{(n_0+1)/2}}{B-\alpha}.
			\end{aligned}
		\end{equation}
		Here the last inequality uses $n\ge n_0$ and $B<1$.
		
		\step{Step 4. Uniform numerical bounds.}
		The constants $Q$ and $L$ in \eqref{eq:unified-Q} and
		\eqref{eq:unified-segments} satisfy the following rational bounds:
		\begin{equation}\label{eq:unified-concentration-table}
			\begin{array}{c|c|c|c|c|c}
				n_0&\alpha&Q<&L<&\gamma&\eta\\ \hline
				7&1/10&37/100&11/200&11/25&23/50\\
				10&3/20&23/100&3/50&5/12&4/9\\
				13&1/5&17/100&89/500&2/5&10/23\\
				19&1/4&21/200&41/200&7/20&2/5\\
				27&7/25&7/100&23/100&7/20&2/5\\
				37&3/10&9/200&53/200&7/20&2/5\\
				61&8/25&1/40&8/25&7/20&2/5\\
				121&1/3&3/200&31/100&7/20&2/5.
			\end{array}
		\end{equation}
		For the terms with $k=3,5$ in \eqref{eq:unified-Q}, the following
		pairs of rational upper bounds apply in the order of the rows of
		\eqref{eq:unified-concentration-table}:
		\[
		\begin{gathered}
			(2/25,1/55),\quad(1/20,3/280),\quad(7/200,1/140),\\
			(21/1000,7/2000),\quad(3/250,1/625),\quad(3/400,3/4000),\\
			(9/2500,11/50000),\quad(13/10000,1/25000).
		\end{gathered}
		\]
		For $n_0=10$, the half-integer powers in the tail bounds can be
		estimated using $\sqrt\alpha<2/5$ and
		$\sqrt B=\sqrt{237/845}<3/5$. All other powers in the tail bounds
		are integers. Thus the comparisons in
		\eqref{eq:unified-concentration-table} reduce to rational
		inequalities, with squaring used only for positive quantities.
		
		Each row satisfies $Q+L\le\gamma$, $\gamma\alpha<1/2$, and
		$\gamma+\gamma^2\alpha<\eta$. Combining \eqref{eq:unified-beta},
		\eqref{eq:unified-Q}, and \eqref{eq:unified-segments} gives
		$|\mathcal D-1|<\gamma A$. Since $-\log(1-u)\le u+u^2$ for
		$0\le u\le1/2$, we obtain
		\begin{equation}\label{eq:unified-log-D}
			-\log|\mathcal D|\le-\log(1-\gamma A)
			\le(\gamma+\gamma^2\alpha)A<\eta A.
		\end{equation}
		
		\step{Step 5. Contradiction with the containing disk.}
		Since $|v_j-1|\le\sqrt{(n-1)A}$, the function $\log r$ has second
		derivative at most $-[1+\sqrt{(n-1)A}]^{-2}$ throughout the interval
		containing the moduli $|v_j|$ and their mean $S$.
		Taylor's inequality at $S$ and $\log S\ge(S-1)/S$ give
		\begin{equation}\label{eq:concentration-entropy}
			n\log S-\sum_{j=1}^{n-1}\log|v_j|
			\ge\frac{(n-1)(1+A-S^2)}{2(1+\sqrt{(n-1)A})^2}
			+\frac{S^2-1}{S(S+1)}.
		\end{equation}
		Both $1+A-S^2$ and $S^2-1$ are nonnegative by
		\eqref{eq:concentration-normalization}. In each row of
		\eqref{eq:unified-concentration-table},
		$(n-1)(1-\sqrt\alpha)^2>1$ and $1/[S(S+1)]\ge\eta$.
		For the first three rows of \eqref{eq:unified-concentration-table}, the two inequalities follow from
		$\sqrt\alpha<19/60,2/5,9/20$ and $S<21/20,43/40,11/10$,
		respectively. For the remaining rows, use $n\ge19$,
		$\sqrt\alpha<7/12$ and $S<7/6$. In particular, the first
		coefficient on the right-hand side of \eqref{eq:concentration-entropy}
		is at least $1/2\ge\eta$. Thus
		\begin{equation}\label{eq:concentration-entropy-lower}
			n\log S-\sum_{j=1}^{n-1}\log|v_j|\ge\eta A.
		\end{equation}
		
		The centroid $G$ minimizes the mean squared distance to the zeros
		of $p_0$. Since the zeros of $p_0$ lie in a disk of radius $R$, their mean
		squared distance from $G$ is at most $R^2$. The arithmetic--geometric
		mean inequality gives $|p_0(G)|\le R^n$. By the definition of
		$\mathcal D$, \eqref{eq:unified-log-D} and
		\eqref{eq:concentration-entropy-lower} imply
		\begin{equation}\label{eq:concentration-final}
			n\log(RS)\ge\log|\mathcal D|+n\log S
			-\sum_{j=1}^{n-1}\log|v_j|>0.
		\end{equation}
		This contradicts $RS\le1$ in \eqref{eq:concentration-normalization}.
		Hence $A>\alpha$, which is equivalent to $s>C|\mu|^2$.
	\end{proof}
	
	\begin{cor}[A parameterized concentration factor]\label{cor:parametric-concentration}
		Let $0<\alpha<(\sqrt{17}-1)/8$, and set
		\[
		B=\frac{\alpha(1+12\alpha+16\alpha^2)}{(1+2\alpha)^2},
		\qquad \eta=\frac1{1+\alpha+\sqrt{1+\alpha}}.
		\]
		Define
		\[
		n_0(\alpha)=1+\left\lceil\max\left\{
		6,\ 1+\frac4{\eta(1-\sqrt\alpha)^2},\
		\frac{2\log(16/[\eta(B-\alpha)])}{\log(1/B)}-2
		\right\}\right\rceil.
		\]
		If $p$ has degree $n\ge n_0(\alpha)$, all its zeros lie in the
		closed unit disk, and $a$ is a simple interior zero, then
		\[
		\E|q|\le1\quad\Longrightarrow\quad s>(1+\alpha)|\mu|^2.
		\]
		In particular, every factor $1<C<(7+\sqrt{17})/8$ holds for
		$n\ge n_0(C-1)$.
	\end{cor}
	
	\begin{proof}
		Use the affine normalization in the proof of Lemma~\ref{lem:cluster},
		and suppose that $0<A\le\alpha$. The cases $\mu=0$ and $A=0$ were
		settled there. By \eqref{eq:unified-chain-coefficient},
		\[
		\frac1A\sum_{k=2}^{n-1}|\widehat e_k(\xi)|
		\le\frac1{n-2}\sum_{k=2}^{\infty}(k-1)\alpha^{k/2-1}
		=\frac1{(n-2)(1-\sqrt\alpha)^2}\le\frac\eta4.
		\]
		The inequality $\alpha<B<1$ follows from
		$(4\alpha+1)(4\alpha^2+\alpha-1)<0$ and the definition of $B$.
		The first strict bound in \eqref{eq:unified-segments}, which uses
		only $0<A\le\alpha$ and $\alpha<B<1$, gives
		\[
		\frac{n}{A}\left|\int_1^G\prod_{j=1}^{n-1}(1-tv_j)\,dt\right|
		<\frac{4B^{(n+1)/2}}{B-\alpha}\le\frac\eta4,
		\]
		by the definition of $n_0(\alpha)$. Consequently,
		\eqref{eq:unified-beta} implies $|\mathcal D-1|<\eta A/2$.
		Using $\eta\alpha/2<1/2$, we obtain
		\[
		-\log|\mathcal D|\le-\log(1-\eta A/2)
		\le(\eta/2+\eta^2\alpha/4)A<\eta A.
		\]
		The degree bound gives $(n-1)(1-\sqrt\alpha)^2>1$; also
		$S(S+1)\le1+\alpha+\sqrt{1+\alpha}$. Hence the right-hand side
		of \eqref{eq:concentration-entropy} is at least $\eta A$.
		Substitution into \eqref{eq:concentration-final} contradicts
		$RS\le1$ and completes the proof.
	\end{proof}
	
	\subsection{Consequences near the boundary and at small variance}
	
	Throughout this subsection assume \eqref{eq:overview-level}.
	Suppose first that $n\ge10$, $n(1-a)\le1/10$, and $s\le11/10$.
	The boundary estimate \eqref{eq:boundary} gives $x>979/1000$
	(see the proof of Corollary~\ref{cor:regular-corners-uniform}).
	Lemma~\ref{lem:cluster} then yields the contradiction
	\begin{equation}\label{eq:overview-corner}
		\frac{11}{10}\ge s>\frac{23}{20}|\mu|^2
		\ge\frac{23}{20}x^2>\frac{23}{20}\left(\frac{979}{1000}\right)^2
		>\frac{11}{10}.
	\end{equation}
	
	For $21\le n\le80$ and $s\le21/20$, the estimate obtained from
	the centered identity \eqref{eq:overview-centered} is
	\begin{equation}\label{eq:overview-small-variance}
		\begin{aligned}
			1\le{}&a|\mu|+|1-a\mu|
			\left(1-2ax+\frac{21}{20}a^2\right)^{(n-1)/2}\\
			&+(n-1)\left(\frac{21}{20}-|\mu|^2\right)
			\left(\frac{n-1}{n-2}\right)^{(n-2)/2}
			\int_0^a t\left(1-2tx+\frac{21}{20}t^2\right)^{(n-3)/2}\,dt.
		\end{aligned}
	\end{equation}
	The derivation is given in the proof of Lemma~\ref{lem:variance-cut}.
	In that proof, \eqref{eq:overview-reflected-moment} supplies a lower
	bound for $x$, and Lemma~\ref{lem:cluster} bounds $|\mu|^2$ from above.
	The interval verification excludes the entire small-variance domain
	by means of \eqref{eq:overview-small-variance}.
	
	\section{Small radii, radial variance and entropy}\label{sec:input}
	
	Throughout this section, $a$ is a simple zero satisfying
	\eqref{eq:overview-level}. We first exclude small values of $a$ and
	$s-1$. We then use the entropy $E=-\log P$ to obtain exclusions that
	are uniform in the degree. Section~\ref{sec:native-derivations}
	provides the analytic inequalities used by the interval verifier;
	Appendices~\ref{cert:S.R0}--\ref{cert:S.W} specify the estimates for
	the individual parameter ranges. Table~\ref{tab:certificates} identifies
	the corresponding computational certificates.
	
	Lemma~\ref{lem:overview-integrals} and $|\mu|\le1$ give the following
	necessary inequalities, in the form used by the verifier:
	\begin{align}
		1&\le\left|\int_0^1\prod_{j=1}^{n-1}(a+htq_j)\,dt\right|
		=\prod_{i=1}^{n-1}\left|\frac{1-az_i}{a-z_i}\right|,
		\label{eq:extint}\\
		1&\le |F(a)|+\frac{(n-1)aP}{n}
		+a^2\sum_{j=1}^{n-1}|q_j|^2\int_0^1u|F_j(au)|\,du.
		\label{eq:firstibp}
	\end{align}
	The product identity in the proof of Lemma~\ref{lem:peak} also gives
	\begin{equation}\label{eq:input-reflected-product}
		\prod_{j=1}^{n-1}|a+hq_j|\ge1+(n-1)(1-a).
	\end{equation}
	
	\subsection{Exclusion of small radii}
	
	\begin{lem}\label{lem:small-radius}
		Under \eqref{eq:overview-level}, one has $a>1/10$.
		Moreover, $a>1667/5000$ if $21\le n\le80$, and $a>6/25$
		if $81\le n\le251$.
	\end{lem}
	
	\begin{proof}
		\step{Step 1. The endpoint product estimate and the range $a\le1/10$.}
		Set $\rho_j=|a+hq_j|$. Since $\zeta_j=a-1/q_j$,
		\begin{equation}\label{eq:reflected-factor-square}
			\rho_j^2=1+h|q_j|^2(1-|\zeta_j|^2).
		\end{equation}
		We use the entropy function $\phi(t)=t-\log(1+t)$ for $t>-1$.
		For $r>0$ and $v\ge0$, we claim that
		\begin{equation}\label{eq:scalar-reflected-entropy}
			\log(1+r^2v)\le\frac98[2\phi(r-1)+v].
		\end{equation}
		Indeed, the maximum of $\log(1+r^2v)-9v/8$ over $v\ge0$ is zero
		if $r^2\le9/8$, and is $\log(8r^2/9)-1+9/(8r^2)$ otherwise.
		For $r^2>9/8$, the derivative of the difference between
		$9\phi(r-1)/4$ and the maximum is
		\[
		\frac{9r^3-17r^2+9}{4r^3}>0.
		\]
		The cubic in the numerator has minimum $31/2187$ on $r>0$.
		At $r=\sqrt{9/8}$ the difference is nonnegative, which proves
		\eqref{eq:scalar-reflected-entropy}.
		
		Apply \eqref{eq:scalar-reflected-entropy} with $r=|q_j|$ and
		$v=h(1-|\zeta_j|^2)\le2(1-|\zeta_j|)$. By
		\eqref{eq:reflected-factor-square},
		\[
		\phi(|q_j|-1)+1-|\zeta_j|\ge\frac89\log\rho_j.
		\]
		Since $\log|\zeta_j|\le|\zeta_j|-1$ and
		$\sum_{j=1}^{n-1}(|q_j|-1)=0$, summing the inequality gives
		\[
		\log|F(a)|=\sum_{j=1}^{n-1}(\log|q_j|+\log|\zeta_j|)
		\le-\frac89\sum_{j=1}^{n-1}\log\rho_j
		\]
		when $F(a)\ne0$; the resulting product inequality is immediate if
		$F(a)=0$. Combining it with \eqref{eq:ref}, we obtain
		\begin{equation}\label{eq:overview-endpoint}
			|F(a)|\le\left[\prod_{j=1}^{n-1}|a+hq_j|\right]^{-8/9}
			\le[1+(n-1)h(1-ax/2)]^{-8/9}.
		\end{equation}
		
		For $0<a\le1/10$, Appendix~\ref{cert:S.R0} applies
		\eqref{eq:firstibp} after centering the integration variable using
		$J(a)$. The parameters used in the verification are
		\[
		m=\operatorname{Re}\E[(q/|q|)^2],\qquad
		y=\frac xa-\frac{1-m}{4(1+a)}.
		\]
		The disk and reflection inequalities give
		\begin{equation}\label{eq:small-radius-drift}
			a^2(n-1)y\ge\frac{\log[1+(n-1)(1-a)]}{1+a}>0.
		\end{equation}
		For $|q_j|\le3$, Appendix~\ref{cert:S.R0} expands
		$\log|1-auq_j|$ through the quadratic term and bounds the remainder
		using $a|q_j|\le3/10$. For $|q_j|>3$, it uses the radial chord
		and the additional loss \eqref{r0:eq:large-radius-loss}
		\[
		(1-a)|q_j|-1\ge\frac89\log\rho_j+\frac{|q_j|}{5}.
		\]
		If $m<0$, the resulting upper bounds for the right-hand side of
		the centered form of \eqref{eq:firstibp} in Appendix~\ref{cert:S.R0} are, respectively,
		$0.733,0.892,0.840,0.821,0.803,0.929$ on the six intervals with
		endpoints $0,1/5,1/2,1,2,4,\infty$ in the variable $y$.
		If $m\ge0$, the verification separates the two signs of the retained
		quadratic coefficient. In the nonnegative range, it uses either
		\[
		\int_0^\infty\left|t-\frac{\log2}{c}\right|e^{-ct}\,dt
		=\frac{\log2}{c^2},\qquad c>0,
		\]
		or the median of the measure with linear--quadratic exponential
		density to center the integral. Appendix~\ref{cert:S.R0} supplies
		the full bounds, including the case $n\ge10001$ with no positive
		uniform lower bound on the drift. The certified upper bounds are
		strictly below one throughout $0<a\le1/10$, contrary to the centered form of \eqref{eq:firstibp}.
		
		\step{Step 2. The finite radius intervals above $1/10$.}
		Write $L=\sum_{j=1}^{n-1}\log\rho_j$. The triangle inequality gives
		$|q_j|(1-|\zeta_j|)\ge\ell(\rho_j-1)$: indeed, for
		$\zeta_j=r e^{i\theta}$, the inequality
		$|1-a\zeta_j|-|a-\zeta_j|\le(1+a)(1-r)$ follows by comparing both
		moduli at $e^{i\theta}$. By the radial chord inequality,
		\[
		|1-auq_j|\le1+u(|q_j||\zeta_j|-1),\qquad 0\le u\le1.
		\]
		Using $\rho_i-1\ge\log\rho_i$ and
		$\sum_{i=1}^{n-1}(|q_i|-1)=0$, we obtain, when
		$|q_j|=\ell+v$,
		\[
		\sum_{\substack{1\le i\le n-1\\i\ne j}}
		(|q_i||\zeta_i|-1)\le-k(v),\qquad
		k(v)=\ell L+\ell-1+v-\ell\log(1+hv).
		\]
		Here we used $\rho_j\le a+h|q_j|=1+hv$.
		For $0<k(v)<n-2$, the arithmetic--geometric mean inequality
		applied to the remaining $n-2$ factors gives
		\begin{equation}\label{eq:small-radius-deleted-integral}
			\begin{aligned}
				\int_0^1u|F_j(au)|\,du
				&\le\int_0^1u\left(1-\frac{k(v)u}{n-2}\right)^{n-2}\,du\\
				&=\frac{(n-2)^2}{n(n-1)k(v)^2}
				\left[1-\left(1-\frac{k(v)}{n-2}\right)^{n-1}
				\left(1+\frac{(n-1)k(v)}{n-2}\right)\right].
			\end{aligned}
		\end{equation}
		The chord also gives the exponential bound
		$|F_j(au)|\le e^{-k(v)u}$. In the sum in \eqref{eq:firstibp},
		Appendix~\ref{cert:S.R1} treats a factor of maximal modulus
		separately. For the other factors, it bounds the integral in
		\eqref{eq:small-radius-deleted-integral} multiplied by $(\ell+v)^2$
		by an affine function of $v$, and uses
		$\sum_{j=1}^{n-1}(|q_j|-\ell)=(n-1)(1-\ell)$.
		The endpoint and angular refinements in Appendix~\ref{cert:S.R1}
		also use a convex bound in $\log\rho$, derived from
		$(1-a)\rho+2a/\rho-(1+a)$ for $a\le1667/5000$.
		
		The partition specified in Appendix~\ref{cert:S.R1} consists of
		closed radius intervals with endpoints in $10^{-4}\mathbb Z$.
		For $21\le n\le80$, the $4{,}140$ boxes cover
		$[1/10,1667/5000]$. For $81\le n\le251$, the $5{,}130$ boxes
		cover $[1/10,6/25]$. On every box the interval verifier establishes
		an upper bound strictly below one for the right-hand side of
		\eqref{eq:firstibp}. This proves the claimed exclusions.
	\end{proof}
	
	\subsection{Exclusion of small radial variance}
	
	We derive the real-segment bound below directly under
	$\E|q|=1$ and $s\le21/20$.
	
	\begin{lem}\label{lem:variance-cut}
		Under \eqref{eq:overview-level}, if $21\le n\le80$, then $s>21/20$.
	\end{lem}
	
	\begin{proof}
		Suppose that $s\le21/20$. Lemma~\ref{lem:cluster} gives
		$|\mu|^2\le(10/11)(21/20)$. By \eqref{eq:overview-reflected-moment},
		\begin{equation}\label{eq:small-variance-reflection}
			[1+(n-1)h(1-ax/2)]^{2/(n-1)}
			\le1+h(2ax-1+21h/20),\qquad 0\le x\le|\mu|.
		\end{equation}
		The left-hand side is decreasing in $x$, and the right-hand side
		is increasing. Therefore bisection gives a lower bound for $x$ on
		each parameter box; the certificate uses the equivalent coordinate
		$2ax$.
		
		\step{A centered integral estimate.}
		For $0\le t\le a$, put $B_1(t)=\sum_{j=1}^{n-1}(q_j-\mu)F_j(t)$.
		Differentiating $F$ and using $\sum_{j=1}^{n-1}(q_j-\mu)=0$ yields
		\begin{equation}\label{eq:variance-centered-identity}
			\begin{gathered}
				[(1-t\mu)F(t)]'=-n\mu F(t)-B_1(t),\\
				(1-t\xi)B_1(t)=t\sum_{j=1}^{n-1}(q_j-\mu)(q_j-\xi)F_j(t),
				\qquad \xi\in\mathbb C.
			\end{gathered}
		\end{equation}
		By Lemma~\ref{lem:cluster}, $s-|\mu|^2>0$. The Cauchy--Schwarz
		inequality gives
		\[
		|1-t\xi|\,|B_1(t)|
		\le t(n-1)(s-|\mu|^2)
		\sqrt{1+\frac{|\xi-\mu|^2}{s-|\mu|^2}}\max_j|F_j(t)|.
		\]
		Taking the supremum of the quotient on the left over $\xi\in\mathbb C$
		and using the Euclidean norm of the corresponding linear functional
		gives
		\[
		\sup_{\xi\in\mathbb C}
		\frac{|1-t\xi|}{\sqrt{1+|\xi-\mu|^2/(s-|\mu|^2)}}
		=\sqrt{|1-t\mu|^2+t^2(s-|\mu|^2)}
		=\sqrt{1-2tx+st^2}.
		\]
		By the arithmetic--geometric mean inequality,
		\[
		\max_j|F_j(t)|\le
		\left[\frac{n-1}{n-2}(1-2tx+st^2)\right]^{(n-2)/2}.
		\]
		Consequently,
		\begin{equation}\label{eq:variance-centered-integrand}
			|B_1(t)|\le t(n-1)(s-|\mu|^2)
			\left(\frac{n-1}{n-2}\right)^{(n-2)/2}
			(1-2tx+st^2)^{(n-3)/2}.
		\end{equation}
		Integrating the first identity in \eqref{eq:variance-centered-identity}
		from $0$ to $a$ gives
		\[
		1=(1-a\mu)F(a)+n\mu J(a)+\int_0^a B_1(t)\,dt.
		\]
		Since $|J(a)|\le aP/n\le a/n$ and
		$|F(a)|\le(1-2ax+a^2s)^{(n-1)/2}$ by the arithmetic--geometric
		mean inequality, \eqref{eq:variance-centered-integrand} and
		$s\le21/20$ imply
		\begin{equation}\label{eq:moment-direct}
			\begin{aligned}
				1\le{}&a|\mu|+|1-a\mu|(1-2ax+21a^2/20)^{(n-1)/2}\\
				&+(n-1)(21/20-|\mu|^2)
				\left(\frac{n-1}{n-2}\right)^{(n-2)/2}
				\int_0^a t(1-2tx+21t^2/20)^{(n-3)/2}\,dt.
			\end{aligned}
		\end{equation}
		This proves \eqref{eq:overview-small-variance}.
		
		In Appendix~\ref{cert:S.V}, the lower bound for $x$ obtained from
		\eqref{eq:small-variance-reflection} is used to bound
		\eqref{eq:moment-direct} from above. On each integration panel,
		the convex quadratic $1-2tx+21t^2/20$ is bounded by the larger
		of its two endpoint values, and the weight $t$ is integrated exactly.
		The verification uses $112$ integration panels and at most $22$
		bisections along a branch. Its six closed integer ranges cover
		$20\le n\le100$, including the required range $21\le n\le80$.
		It also uses $n\le(1+a)^{n-1}$, which follows from
		\eqref{eq:overview-trace-product}, $|a-z_i|\le1+a$, and $P\le1$.
		Every one of the $8{,}634$ terminal rectangles is excluded by
		one of the certified tests. Thus no configuration satisfying
		$s\le21/20$ remains in the required degree range.
	\end{proof}
	
	\begin{cor}\label{cor:regular-corners-uniform}
		No configuration satisfying \eqref{eq:overview-level} can satisfy
		\[
		n\ge10,\qquad 0<n(1-a)\le1/10,\qquad s\le11/10.
		\]
	\end{cor}
	
	\begin{proof}
		By \eqref{eq:boundary-deficit}, $1-x\le(n-1)(1-a)$. Hence
		$1-ax\le n(1-a)\le1/10$ and $1-ax/2\le11/20$.
		Using \eqref{eq:boundary} once more, we obtain
		\[
		\begin{aligned}
			3a(1-x)&\le(1-a)\bigl[(1+a)(s+(n-1)(1-ax/2)^2)-3\bigr]\\
			&\le\frac{1-a}{200}[121(n-1)-160]<\frac{121}{2000}.
		\end{aligned}
		\]
		Since $a\ge99/100$, we have $1-x<121/5940<21/1000$.
		Substitution of $x>979/1000$ into \eqref{eq:overview-corner}
		gives the contradiction.
	\end{proof}
	
	\subsection{Low entropy and the product of reciprocal distances}
	
	By \eqref{eq:overview-level} and the arithmetic--geometric mean inequality,
	$P\le1$. With the entropy function $\phi(t)=t-\log(1+t)$ introduced
	in the proof of Lemma~\ref{lem:small-radius}, we have
	\begin{equation}\label{eq:entropy-sum}
		E=-\log P=\sum_{j=1}^{n-1}\phi(|q_j|-1)\ge0.
	\end{equation}
	The estimate below exploits the relation between $E$ and $s-1$.
	
	\begin{lem}\label{thm:entropy-endpoints}\label{lem:uniform-low-entropy}\label{lem:uniform-small-entropy}\label{cor:uniform-low-entropy-five}
		Let $p$ have degree $n\ge2$, all its zeros in the closed unit disk,
		and a simple marked zero satisfying \eqref{eq:overview-level}.
		Neither of the following parameter ranges is possible:
		\[
		(n-1)a^2\ge120,\quad E\le\frac52;
		\qquad
		(n-1)a^2\ge236,\quad E\le5.
		\]
		No smallest-enclosing-disk or centroid-sign hypothesis is required.
	\end{lem}
	
	The proof uses the concentration inequality in Lemma~\ref{lem:cluster},
	in the following weaker form:
	\begin{equation}\label{eq:concentration}
		s>\frac{32}{25}|\mu|^2\qquad(n\ge121,\ \E|q|\le1).
	\end{equation}
	Both ranges in Lemma~\ref{lem:uniform-low-entropy} satisfy the degree
	condition in \eqref{eq:concentration}.
	
	\begin{proof}
		Put $t=(n-1)a^2$ and let $G$ denote the common centroid of the zeros
		and critical points of $p$. We use $u=a^2$ in the polynomial comparisons
		in this proof. For the two ranges, let $\varepsilon,t_0,K,R$ be the
		constants in
		\begin{equation}\label{eq:parameter-table}
			\begin{array}{c|ccc}
				\varepsilon&t_0&K&R\\ \hline
				5/2&120&8&11/2\\
				5&236&11&17/2
			\end{array}
			\qquad (0\le E\le\varepsilon,\ t\ge t_0).
		\end{equation}
		We first show that
		\begin{equation}\label{eq:low-entropy-radius-variance}
			(n-1)(s-1)\le KE,\qquad
			\max_{1\le j\le n-1}|q_j|<R.
		\end{equation}
		Jensen's inequality for the probability density $2v$ on $[0,1]$,
		applied to the identity
		$\phi(z)=z^2\int_0^1v/(1+vz)\,dv$, gives
		\begin{equation}\label{eq:entropy-quadratic}
			\phi(r-1)\ge\frac{(r-1)^2}{2(1+2(r-1)/3)},\qquad r>0.
		\end{equation}
		The identity above gives
		$(r-1)^2/\phi(r-1)=\bigl(\int_0^1v/(1+v(r-1))\,dv\bigr)^{-1}$,
		with value $2$ at $r=1$. The integral decreases with $r$, so the
		ratio increases. At $r=11/2$, the right-hand side of
		\eqref{eq:entropy-quadratic} equals $81/32>5/2$, and the ratio is
		at most $8$. For the second row of \eqref{eq:parameter-table}, $e^{7/3}>17/2$, as follows from
		the exponential series through degree four. Hence
		\[
		\phi(17/2-1)>\frac{31}{6}>5,\qquad
		\frac{(17/2-1)^2}{\phi(17/2-1)}<\frac{675}{62}<11.
		\]
		Since $\phi$ is nonnegative, \eqref{eq:entropy-sum} gives the bound
		on $\max_j|q_j|$ in each row. Summing the corresponding ratio bound
		then gives \eqref{eq:low-entropy-radius-variance}.
		
		Set $\kappa=259/25$. We next establish
		\begin{equation}\label{eq:inverse-radius}
			\E|q|^{-2}\le1+\frac{\kappa E}{n-1}.
		\end{equation}
		For $r>0$, the ratio
		\[
		\frac{r^{-2}-1+2(r-1)}{\phi(r-1)}
		\]
		is decreasing, with its value at $r=1$ defined by continuity:
		the ratio of the derivatives of the numerator and denominator is
		$2(1+r^{-1}+r^{-2})$. Its supremum for $r>1/2$ equals
		$2/(\log2-1/2)<\kappa$. The final inequality follows from the first
		four terms of $\log2=2\sum_{j=0}^\infty3^{-(2j+1)}/(2j+1)$.
		Using $|q_j|\ge\ell>1/2$ from \eqref{eq:disk} and
		$\sum_{j=1}^{n-1}(|q_j|-1)=0$ proves \eqref{eq:inverse-radius}.
		
		We shall use the integrated form of \eqref{eq:overview-ordinary}:
		\begin{equation}\label{eq:ordinary-identity}
			1=F(b)+(n-1)\mu J(b)
			+\sum_{j=1}^{n-1}q_j^2\int_0^b wF_j(w)\,dw.
		\end{equation}
		The identity holds for any $b\in\mathbb C$, since $F(0)=1$ and
		$J(0)=0$.
		
		\step{Case 1. $\operatorname{Re}G\le a/4$.}
		Put $b=1-u/2$ and $B=\E|1-aq|$. Since
		$|1-aq_j|=|q_j||\zeta_j|$, the Cauchy--Schwarz inequality gives
		$B^2\le s\E|\zeta|^2$. The centroid identity and
		$\zeta_j=a-1/q_j$ give
		\[
		\E|\zeta|^2=\E|q|^{-2}-a^2+2a\operatorname{Re}G
		\le b+\E|q|^{-2}-1.
		\]
		In particular, $B^2\le s(b+\E|q|^{-2}-1)$. A bound that couples
		the two factors on the right is
		\begin{equation}\label{eq:coupled}
			B\le\mathcal B(E):=\left[
			b+\frac{E}{n-1}\max\{2b+\kappa,Kb+6\}
			+\frac{K\kappa E^2}{(n-1)^2}\right]^{1/2}.
		\end{equation}
		To verify \eqref{eq:coupled} for $E>0$, use the weights
		$\phi(|q_j|-1)/E$ and denote the corresponding weighted average by
		$\langle\cdot\rangle$. Define
		\[
		\sigma(r)=\frac{(r-1)^2}{\phi(r-1)},\qquad
		\tau(r)=\frac{r^{-2}-1+2(r-1)}{\phi(r-1)},
		\]
		with continuous extensions at $r=1$. Then
		\[
		s=1+\frac{E}{n-1}\langle\sigma\rangle,\qquad
		\E|q|^{-2}=1+\frac{E}{n-1}\langle\tau\rangle.
		\]
		For $1/2<r\le1$, we have $\sigma(r)\le2$ and $\tau(r)\le\kappa$.
		For $1\le r<R$, we have $\sigma(r)\le K$ and $\tau(r)\le6$.
		Consequently,
		$\langle b\sigma+\tau\rangle\le\max\{2b+\kappa,Kb+6\}$
		and $\langle\sigma\rangle\langle\tau\rangle\le K\kappa$.
		Expanding the product proves \eqref{eq:coupled}.
		If $E=0$, all the moduli are one, and \eqref{eq:coupled} follows
		directly from $B^2\le b$.
		
		The triangle inequality gives
		$|1-avq_j|\le1+v(|1-aq_j|-1)$ for $0\le v\le1$. By
		$1+z\le e^z$, it follows that
		\begin{equation}\label{eq:low-entropy-chord}
			\begin{gathered}
				|F_j(av)|\le\exp[-v\{(n-1)(1-B)-1\}],\quad 0\le v\le1,\\
				|F(a)|\le e^{-(n-1)(1-B)},\qquad |J(a)|\le aP/n.
			\end{gathered}
		\end{equation}
		In \eqref{eq:ordinary-identity}, take the endpoint $a$ and apply
		\eqref{eq:low-entropy-chord}, \eqref{eq:concentration}, and
		\eqref{eq:low-entropy-radius-variance}. Replacing $B$ by
		$\mathcal B(E)$ gives
		\begin{equation}\label{eq:lower-function}
			1\le H_-(E):=
			\sqrt u\,e^{-E}\sqrt{\frac{1+KE/(n-1)}{32/25}}
			+e^{-(n-1)(1-\mathcal B(E))}
			+\frac{t+uKE}{[(n-1)(1-\mathcal B(E))-1]^2},
		\end{equation}
		provided $(n-1)(1-\mathcal B(E))-1>0$. The integral term in
		\eqref{eq:ordinary-identity} has been estimated by extending
		$\int_0^1v\exp[-v\{(n-1)(1-\mathcal B(E))-1\}]\,dv$ to $[0,\infty)$.
		
		We show that $H_-$ is convex on $[0,\varepsilon]$ once the positivity
		of the denominator is established. For $d=2b+\kappa$ or $d=Kb+6$,
		\[
		4bK\kappa-d^2>0\qquad(1/2\le b\le1,\ K\in\{8,11\}).
		\]
		For the first choice of $d$, the difference increases with $b$ and
		is positive at $b=1/2$. For the second, it is concave in $b$ and
		positive at both endpoints. Hence the two functions
		$v\mapsto\sqrt{b+dv+K\kappa v^2}$ are increasing and convex, and
		so is their maximum $\mathcal B$ in \eqref{eq:coupled}.
		Thus $(n-1)(1-\mathcal B)-1$ is decreasing and concave; on its
		positive range, its reciprocal square is increasing and convex.
		Multiplication by the positive increasing affine function $t+uKE$
		preserves convexity. The exponential term in \eqref{eq:lower-function}
		is also convex. Finally, writing $c_0=K/(n-1)\le1/10$, we have
		\[
		\frac{(e^{-E}\sqrt{1+c_0E})''}{e^{-E}\sqrt{1+c_0E}}
		=1-\frac{c_0}{1+c_0E}-\frac{c_0^2}{4(1+c_0E)^2}>0.
		\]
		It therefore suffices to establish positivity of the denominator at
		$E=\varepsilon$ and strict upper bounds below one at $E=0,\varepsilon$.
		
		At $E=0$, $\mathcal B(0)=\sqrt{1-u/2}\le1-u/4-u^2/32$.
		Using $\sqrt{25/32}<177/200$ and $t\ge120$, we obtain
		\begin{equation}\label{eq:low-entropy-lower-zero}
			H_-(0)\le\frac{177}{200}\sqrt u
			+\frac{120}{(29+15u/4)^2}+\frac1{10000}
			\le\frac{177}{200}+\frac{1920}{17161}+\frac1{10000}<1.
		\end{equation}
		The middle expression increases on $(0,1]$: the derivative of its
		first term is at least $177/400$, whereas the absolute value of
		the derivative of the rational term is at most
		$900/29^3<177/400$.
		
		For $\varepsilon=5/2$, use $E/(n-1)\le(5/2)u/120$ in
		\eqref{eq:coupled}. The square of $\mathcal B(5/2)$ is at most
		the larger of
		\[
		1-\frac{97u}{400}+\frac{109u^2}{7200},\qquad
		1-\frac{5u}{24}-\frac{341u^2}{7200}.
		\]
		Both polynomials are bounded above by
		$[1-u(5/48+u/75)]^2$ on $[0,1]$. For the second polynomial,
		the difference has positive coefficients after the zero linear
		term. For the first, the difference divided by $u$ has a positive
		constant term, a negative linear coefficient, and positive higher
		coefficients; the sum of its constant and linear coefficients is
		$37/11520>0$.
		In particular, $(n-1)(1-\mathcal B(5/2))-1\ge23/2+8u/5>0$.
		Since $e^{5/2}>12$ and $\sqrt{175/192}/12<2/25$,
		\begin{equation}\label{eq:low-entropy-lower-five-halves}
			H_-(5/2)\le\frac2{25}
			+\frac{120+20u}{(23/2+8u/5)^2}+\frac1{10000}
			\le\frac2{25}+\frac{480}{529}+\frac1{10000}<1.
		\end{equation}
		The rational term decreases for $u\ge0$.
		
		For $\varepsilon=5$, $K=11$, so $Kb+6$ is the larger branch in
		\eqref{eq:coupled} for $1/2\le b\le1$. Using $t\ge236$ gives
		\[
		\mathcal B(5)^2\le1-\frac{33u}{236}
		-\left(\frac{55}{472}-\frac{2849}{55696}\right)u^2
		\le[1-u(33/472+u/40)]^2.
		\]
		The final inequality follows by expanding the difference, whose
		coefficients after the zero linear term are positive. Hence
		$(n-1)(1-\mathcal B(5))-1\ge31/2+59u/10>0$.
		Since $e^5>100$ and $1+55/236<32/25$,
		\begin{equation}\label{eq:low-entropy-lower-five}
			H_-(5)\le\frac1{100}
			+\frac{236+55u}{(31/2+59u/10)^2}+\frac1{10000}
			\le\frac1{100}+\frac{944}{961}+\frac1{10000}<1.
		\end{equation}
		Again the rational term decreases for $u\ge0$.
		
		In \eqref{eq:low-entropy-lower-zero}--\eqref{eq:low-entropy-lower-five},
		the exponential terms are bounded using $e^{10}>10^4$, which follows
		from $e>8/3$. The bounds hold uniformly for $t\ge t_0$: for fixed $u$
		and $E$, the upper bound $\mathcal B(E)$ in \eqref{eq:coupled}
		decreases as $t$ increases, and the function
		$t\mapsto(t+C)/(\theta t-1)^2$ is decreasing for $C\ge0$,
		$\theta t>1$. The endpoint positivity and monotonicity of
		$\mathcal B$ ensure that the denominator in \eqref{eq:lower-function}
		is positive throughout $[0,\varepsilon]$. Convexity now gives
		$H_-(E)<1$, contradicting \eqref{eq:lower-function}.
		
		\step{Case 2. $\operatorname{Re}G>a/4$.}
		Averaging the third inequality in \eqref{eq:disk} gives
		\[
		(n-1)x\ge\frac{(n-1)a}{2}
		-\frac{(1-u)(n-1)(s-1)}{2a}.
		\]
		For $0\le w\le a/2$, the inequality
		$\log|1-wq_j|\le-w\operatorname{Re}q_j+w^2|q_j|^2/2$
		and \eqref{eq:low-entropy-radius-variance} yield
		\[
		|F_j(w)|,\ |F(w)|
		\le\exp[-w\{(n-1)x-R-a(n-1)s/4\}].
		\]
		Define
		\begin{equation}\label{eq:upper-entropy-drift}
			A(E)=\frac t4-\left(\frac K2-\frac{Ku}{4}\right)E-R\sqrt u.
		\end{equation}
		The positive decay coefficient in the last exponential is at least
		$A(E)/a$. Also, by the centroid condition,
		$\sum_{i=1}^{n-1}\operatorname{Re}z_i=\operatorname{Re}(nG-a)
		>(n-1)a/4-3a/4$. Since
		$|a/2-z_i|^2\le1+u/4-a\operatorname{Re}z_i$, we have
		\[
		|p(a/2)|=\frac a2\prod_{i=1}^{n-1}|a/2-z_i|
		\le\frac a2\exp\left(\frac{(n-1)u}{8}
		-\frac a2\sum_{i=1}^{n-1}\operatorname{Re}z_i\right)
		\le\frac a2e^{3u/8}.
		\]
		Using \eqref{eq:overview-primitive} and
		\eqref{eq:overview-trace-product} in \eqref{eq:ordinary-identity}
		with endpoint $a/2$, and using \eqref{eq:concentration}, gives
		\begin{equation}\label{eq:upper-function}
			1\le H_+(E):=e^{-A(E)/2}
			+\frac{\sqrt u}{2}e^{-E+3u/8}
			\sqrt{\frac{1+KE/(n-1)}{32/25}}
			+\frac{t+uKE}{A(E)^2},
		\end{equation}
		provided $A(E)>0$. By \eqref{eq:upper-entropy-drift}, $A(E)$ is decreasing and affine.
		Thus $H_+$ is convex wherever $A(E)>0$, by the same reciprocal-square
		and exponential-square-root convexity arguments used for
		\eqref{eq:lower-function}.
		
		The following table supplies a positive lower bound for $A(E)$
		and upper bounds for the second and third terms of
		\eqref{eq:upper-function} at both entropy endpoints:
		\begin{equation}\label{eq:low-entropy-upper-endpoints}
			\begin{array}{c|c|c|c|c}
				(\varepsilon,t_0)&E&A(E)\text{ lower bound}
				&\text{Primitive term}&\text{Integral term}\\ \hline
				(5/2,120)&0&49/2&531/800&480/2401\\
				(5/2,120)&5/2&1479/80&1/16&896000/2187441\\
				(5,236)&0&101/2&531/800&944/10201\\
				(5,236)&5&23&3/400&291/529
			\end{array}
		\end{equation}
		For the second row, complete the square in
		$30-10+5u-(11/2)\sqrt u$. For the last row, use the lower bound
		$A(5)\ge t/4-55/2-17/2$. The primitive bounds follow from
		$e^{3/8}<3/2$ and \eqref{eq:low-entropy-radius-variance}, together
		with the bounds for $e^{-E}$ used in
		\eqref{eq:low-entropy-lower-five-halves} and
		\eqref{eq:low-entropy-lower-five}. The rational integral bounds
		hold for all $t\ge t_0$, because $(t+C)/(t/4-D)^2$ decreases
		when $C,D\ge0$ and $t/4>D$.
		
		Since each lower bound in \eqref{eq:low-entropy-upper-endpoints}
		exceeds $10$, the first term in \eqref{eq:upper-function} is less
		than $1/100$ at each endpoint. Adding $1/100$ to the sum of the
		last two entries in each row of \eqref{eq:low-entropy-upper-endpoints}
		gives a number strictly less than one. In particular, $A(E)>0$
		throughout $[0,\varepsilon]$, and convexity gives $H_+(E)<1$ there.
		This contradicts \eqref{eq:upper-function} and completes the proof.
	\end{proof}
	
	The scalar endpoint comparisons in the proof of
	Lemma~\ref{lem:uniform-low-entropy} are checked by rational enclosures
	in the accompanying computational archive. The estimates are uniform
	for $t\ge t_0$; no finite degree cutoff is used.
	
	\subsection{Angular loss and the large-product range}
	
	The following lemma combines the radial chord inequality with the
	entropy identity \eqref{eq:entropy-sum}. It bounds every deleted product
	$F_j(au)$ uniformly in $j$, for use in \eqref{eq:firstibp}.
	
	\begin{lem}[Angular entropy]\label{lem:angular-entropy-unified}
		Let $1/2\le a<1$, $0\le u\le1$, $r\ge(1+a)^{-1}$,
		$z=r-1$, and let $\phi$ be the entropy function in \eqref{eq:entropy-sum}. Then
		\begin{equation}\label{eq:angular-entropy-scalar}
			\frac{[a^2r^2-z^2]_+}{(1+u z)^2}
			\ge a^2\{1+2(1-u)z-C(u)\phi(z)\},
			\qquad C(u)=\max\{10,6+8u\}.
		\end{equation}
		For $a\ge11/12$, the constant choice $C(u)=6$ also works.
		Consequently, if $\E|q|=1$, $|1-aq_j|\le|q_j|$, and
		$E=-\sum_j\log|q_j|$, then
		\begin{equation}\label{eq:angular-entropy-unified-deletion}
			|F_j(au)|\le2\exp\left[-c_a(u)E
			-\frac{a^2u(1-u)}2\{(n-2)-C(u)E\}\right],
			\qquad c_a(u)=\frac{u^2}{1+a(1-u)}.
		\end{equation}
	\end{lem}
	\begin{proof}
		\step{Step 1. The bound with $C(u)=\max\{10,6+8u\}$.}
		Set $\mathcal K_u(r)=[a^2r^2-z^2]_+/(1+uz)^2$.
		Equality holds in \eqref{eq:angular-entropy-scalar} when $z=0$. Fix $z\ne0$ and $u$.
		The difference between the tangent and $\mathcal K_u(r)$, divided by $a^2$,
		is decreasing with $a$, since
		\[
		\frac{\mathcal K_u(r)}{a^2}
		=\frac{[(1+z)^2-z^2/a^2]_+}{(1+uz)^2}
		\]
		is increasing. Also
		\begin{equation}\label{eq:entropy-ratio}
			\frac{z^2}{\phi(z)}\le2(1+2z/3),\qquad z>-1,
		\end{equation}
		by \eqref{eq:entropy-quadratic} with $r=1+z$, where the quotient
		at $z=0$ has its limiting value $2$.
		
		First suppose $z\ge0$. If $z\ge1$, the tangent difference is at most
		$1+2(1-u)z\le1+2z$, and \eqref{eq:entropy-ratio} gives
		\[
		\frac{1+2z}{\phi(z)}
		\le\frac2{z^2}+\frac{16}{3z}+\frac83\le10.
		\]
		If $0\le z\le1$, the numerator in the positive part is nonnegative
		at $a=1/2$ and hence for every allowed $a$. By monotonicity in $a$
		and \eqref{eq:entropy-ratio}, it suffices to prove
		\[
		\Phi=5(1+uz)^2-(1+2z/3)
		[3+4u-3u^2+2(1-u)u^2z]\ge0.
		\]
		Write $\Phi=c_0+c_1z+c_2z^2$. Direct expansion gives
		\[
		c_0=2-4u+3u^2>0,\qquad
		c_0+c_1=\frac{10}{3}u+3u^2+2u^3\ge0,\qquad
		c_2=\frac{u^2(11+4u)}3\ge0.
		\]
		Thus $\Phi=c_0(1-z)+(c_0+c_1)z+c_2z^2\ge0$, proving the constant $10$
		for every nonnegative $z$.
		
		Now put $y=-z$. The support condition gives
		$0\le y\le a/(1+a)<1/2$. For $1/3\le y<1/2$, the least allowed
		$a$ is $y/(1-y)$, at which the positive part is zero. The tangent
		difference divided by $a^2\phi(-y)$ is then
		\[
		(1-u)\frac{1-2y}{\phi(-y)}+u\frac1{\phi(-y)}.
		\]
		Both quotients decrease with $y$ on this interval. At $y=1/3$,
		\eqref{eq:entropy-ratio} gives $\phi(-1/3)\ge1/14$. The normalized tangent difference is therefore at most
		$(14/3)(1-u)+14u\le6+8u$.
		
		For $0\le y\le1/3$, take the least allowed $a=1/2$. After \eqref{eq:entropy-ratio},
		the desired bound is the nonnegativity of
		\[
		\Phi=(6+8u)(1-uy)^2
		-2(1-2y/3)[3+4u-3u^2-2(1-u)u^2y].
		\]
		The following exact decomposition proves it:
		\[
		\Phi=b_0(1-u)^3+3b_1u(1-u)^2+3b_2u^2(1-u)+b_3u^3,
		\]
		where
		\[
		b_0=4y,\quad b_1=\frac{16y}{9},\quad
		b_2=2-\frac{52y}{9}+\frac{10y^2}{9}\ge\frac{16}{81},\quad
		b_3=(1-3y)\left(6-\frac{14y}{3}\right)\ge0.
		\]
		This establishes the bound with $6+8u$ for every negative $z$. Together with the bound for $z\ge0$, it proves \eqref{eq:angular-entropy-scalar}.
		Finally $\max\{10,6+8u\}\le10+4u\le14$ on $[0,1]$.
		
		\step{Step 2. The bound with $C(u)=6$ for $a\ge11/12$.}
		The normalized tangent difference decreases with $a$ by the monotonicity of $\mathcal K_u(r)/a^2$. We may therefore apply \eqref{eq:entropy-ratio} in the following
		ranges.
		For $0\le z\le a/(1-a)$, the difference divided by $a^2$ is
		\[
		\frac{z^2[a^{-2}-1+4u-3u^2+2(1-u)u^2z]}{(1+uz)^2}.
		\]
		The part containing $a^{-2}-1$, divided by $\phi(z)$, is at most
		$2(1+a)(1-a/3)/a^2$, by \eqref{eq:entropy-ratio}. For the remaining part, set $y=uz$.
		The coefficient comparison
		\[
		[(4-3u)+2(1-u)y](u+2y/3)\le\frac43(1+y)^2
		\]
		follows term by term: its constant, linear, and quadratic
		coefficients are bounded by $4/3$, $8/3$, and $4/3$ respectively.
		Thus the total ratio is at most
		\[
		\frac{2(1+a)(1-a/3)}{a^2}+\frac83
		\le\frac83(1+a^{-2})
		\le\frac{2120}{363}<6.
		\]
		The middle inequality is equivalent to $(a^{-1}-1)^2\ge0$.
		If $z\ge a/(1-a)\ge11$, the positive part is zero and
		\[
		\frac{1+2(1-u)z}{\phi(z)}
		\le\frac2{z^2}+\frac{16}{3z}+\frac83
		\le\frac{1150}{363}<6.
		\]
		
		For negative $z$, write $y=-z$. Then $0<y<1/2$.
		If $y\ge11/23$, the smallest allowed $a$ is $y/(1-y)$,
		at which $\mathcal K_u(r)=0$. The normalized tangent is at most one,
		whereas \eqref{eq:entropy-ratio} gives
		\[
		6\phi(-y)\ge\frac{3y^2}{1-2y/3}
		\ge\frac{1089}{1081}>1.
		\]
		This proves the bound with constant six in this range.
		
		It remains to consider $0\le y\le11/23$, where the least
		allowed $a$ is $11/12$. Put $b=23/121=(12/11)^2-1$.
		By \eqref{eq:entropy-ratio}, it suffices to show
		\[
		\Phi=3(1-uy)^2-(1-2y/3)
		[b+4u-3u^2-2(1-u)u^2y]\ge0.
		\]
		The exact decomposition
		\[
		\Phi=b_0(1-u)^3+3b_1u(1-u)^2+3b_2u^2(1-u)+b_3u^3
		\]
		has coefficients
		\[
		\begin{split}
			b_0&=(2by-3b+9)/3,\\
			b_1&=(3b-5)(2y-3)/9,\\
			b_2&=(6by-9b+5y^2-20y+12)/9,\\
			b_3&=(2by-3b+9y^2-16y+6)/3.
		\end{split}
		\]
		Here $b_0\ge340/121>0$. Each of $b_1,b_2,b_3$ decreases on
		$[0,11/23]$; their values at its right endpoint are respectively
		\[
		\frac{25192}{25047},\qquad
		\frac{51488}{192027},\qquad
		\frac{384}{64009}.
		\]
		All are positive, completing the proof.
		
		\step{Step 3. The deleted-factor estimate.}
		For $r=|q|$ and $z=r-1$, direct expansion yields
		\[
		(1+uz)^2-|1-auq|^2
		=u(r^2-|1-aq|^2)+u(1-u)(a^2r^2-z^2).
		\]
		Since $|1-aq|\le r$ and $|1-auq|\le1+uz$,
		the left-hand side is at least $u(1-u)[a^2r^2-z^2]_+$.
		Using $1-v\le e^{-v}$ for the squared ratio gives
		\[
		|1-auq|\le(1+u(r-1))
		\exp[-u(1-u)\mathcal K_u(r)/2].
		\]
		The integral representation of $\phi$ used in \eqref{eq:entropy-quadratic} gives
		$\phi(uz)\ge c_a(u)\phi(z)$, since
		$(1+vz)/(1+uvz)\ge[1+a(1-u)]^{-1}$ for $0\le v\le1$.
		Take logarithms, apply \eqref{eq:angular-entropy-scalar}, and sum over all indices except $j$, using
		$\sum_{i=1}^{n-1}(|q_i|-1)=0$ and $\sum_{i=1}^{n-1}\phi(|q_i|-1)=E$. After dropping a nonpositive
		deleted entropy term, the remainder beyond the exponent in \eqref{eq:angular-entropy-unified-deletion} is at most
		\[
		c_a(u)\phi(|q_j|-1)-u[1-a^2(1-u)^2](|q_j|-1).
		\]
		For $|q_j|\ge1$ this is nonpositive, because $\phi(|q_j|-1)\le (|q_j|-1)$ and
		$c_a(u)\le u^2\le u[1-a^2(1-u)^2]$.
		For $|q_j|<1$ it is at most $\phi(|q_j|-1)-(|q_j|-1)=-\log|q_j|\le\log(1+a)$.
		Exponentiation proves \eqref{eq:angular-entropy-unified-deletion}, since $1+a\le2$.
	\end{proof}
	
	\begin{lem}[A uniform large-product exclusion]
		\label{lem:uniform-large-product}\label{lem:unified-large-product}
		Let $p$ have degree $n$, with all its zeros in the closed unit disk,
		and let its simple marked zero satisfy \eqref{eq:overview-level}.
		If either
		\[
		n\ge501,\quad a\ge\frac12,
		\qquad\text{or}\qquad
		n\ge251,\quad a\ge\frac{11}{12},
		\]
		then
		\[
		E>E_0=\frac{16}{5}\log(n-1)+1.
		\]
		There is no minimal-enclosing-disk or centroid-sign hypothesis.
	\end{lem}
	\begin{proof}
		Set $t=(n-1)a^2$.
		The two cases give $t\ge125$ and $t>210$, respectively.
		Lemma~\ref{lem:uniform-low-entropy} excludes $E\le5/2$.
		Substituting \eqref{eq:angular-entropy-unified-deletion} into \eqref{eq:firstibp}, using the bounds
		$|F(a)|\le e^{-E}$ and $(n-1)|\mu||J(a)|\le e^{-E}$, gives
		\begin{equation}\label{eq:large-product-unified-master}
			1\le2e^{-E}+2ts\int_0^1u\exp\left[-c_a(u)E
			-\frac t2\left(1-\frac1{n-1}-\frac{C(u)E}{n-1}\right)
			u(1-u)\right]du,
		\end{equation}
		where $c_a(u)\ge c(u):=u^2/(2-u)$.
		
		\step{Step 1. Uniform bounds for $s$ and convexity in $E$.}
		For $E\le5$, \eqref{eq:low-entropy-radius-variance} gives $(n-1)(s-1)\le11E$.
		For $5\le E\le E_0$, use the following two rows:
		\[
		\begin{array}{c|ccccc}
			n_0-1& E_0\text{ lower bound}&E_0/{(n-1)}\text{ upper bound}
			&E_0^2/{(n-1)}\text{ upper bound}&\lambda&Y\text{ with }s<Y\\\hline
			500&20&21/500&441/500&7/6&221/100\\
			250&17&19/250&361/250&6/5&31/10
		\end{array}
		\]
		Indeed $6<\log500<25/4$ and $5<\log250<45/8$;
		both ratios involving $E_0$ decrease with $n\ge n_0$.
		In each row, $(\lambda-1)y-\log(1+\lambda y)>0$ for $y$ above
		the indicated lower bound. Thus $|q_j|-1<\lambda E_0$, and the
		increasing ratio $z^2/\phi(z)$ gives
		${(n-1)}(s-1)\le\lambda^2E_0E\le\lambda^2E_0^2$, proving $s<Y$.
		The stated bounds follow from $e<11/4$, $e^{5/2}>12$,
		$e^3>20$, and the first few positive exponential terms.
		
		For $n\ge501$ and $5\le E\le E_0$, replace $s$ in
		\eqref{eq:large-product-unified-master} by the fixed constant
		$Y=221/100$, and call the resulting right side $\mathcal G(E)$.
		Each integrand is the exponential of an affine function of $E$,
		so $\mathcal G$ is convex. It suffices to bound $\mathcal G(5)$ and $\mathcal G(E_0)$.
		The constant $Y$ is fixed throughout the entropy interval, which is essential for the convexity argument.
		
		\step{Step 2. Four uniform integral estimates.}
		Except for $\mathcal G(E_0)$, it suffices to bound
		\[
		2e^{-E_*}+2tY\int_0^1u e^{-E_*c(u)-dt u(1-u)}du
		\]
		with the following constants:
		\begin{equation}\label{eq:large-product-unified-rows}
			\begin{array}{c|cccc}
				\text{case}&t_0&E_*&Y&d\\\hline
				n\ge501,\quad5/2\le E\le5&125&5/2&111/100&429/1000\\
				n\ge501,\quad \mathcal G(5)&125&5&221/100&429/1000\\
				n\ge251,\quad5/2\le E\le5&210&5/2&61/50&219/500\\
				n\ge251,\quad5\le E\le E_0&210&5&31/10&27/100
			\end{array}
		\end{equation}
		The last two rows of \eqref{eq:large-product-unified-rows} use $a\ge11/12$ and $C=6$.
		In every row $s\le Y$ and
		$(1-1/{(n-1)}-C(u)E/{(n-1)})/2\ge d$.
		Split the integration interval into $[0,1/5]$, $[1/5,4/5]$, and $[4/5,1]$.
		Writing $\lambda_0=4d/5$, the contributions, including $2tY$,
		are at most
		\begin{equation}\label{eq:large-product-three-integrals}
			\frac{2Y}{t\lambda_0^2},\qquad
			\frac{3Yt}{5}e^{-4dt/25},\qquad
			\frac{2tY e^{-E_*}}{\lambda_0t-3E_*}.
		\end{equation}
		For the first bound in \eqref{eq:large-product-three-integrals}, use $1-u\ge4/5$ and extend the integral to infinity.
		For the second bound, use $u(1-u)\ge4/25$ and
		$\int_{1/5}^{4/5}u\,du=3/10$.
		For the last bound, set $v=1-u$, use $c(u)\ge1-3v$, and extend the
		resulting exponential integral to infinity.
		Every denominator is positive at $t=t_0$, and all three bounds
		decrease thereafter. Thus only the displayed values of $t_0$ are needed.
		
		\step{Step 3. The endpoint $E=E_0$ when $n\ge501$.}
		For $\mathcal G(E_0)$ use $E_0>20$ and
		\[
		\frac12\left(1-\frac1{n-1}-\frac{C(u)E_0}{n-1}\right)
		\ge d_0(u):=
		\begin{cases}
			289/1000,&u\le1/2,\\
			(373-168u)/1000,&u\ge1/2.
		\end{cases}
		\]
		On $[0,1/5]$, the first estimate in \eqref{eq:large-product-three-integrals} with $d=289/1000$ gives
		$3250/4913<2/3$.
		On $[1/5,4/5]$, $f(u)=d_0(u)u(1-u)$ is concave, including
		its downward derivative jump at $1/2$, and
		$f(u)\ge1193/31250>1/125$.
		Hence $t e^{-tf(u)}$ decreases for $t\ge125$.
		At $t=125$, the chord of $f$ and tangent of $c$ give
		\[
		20c(u)+125f(u)\ge\frac{2801}{450}
		+\frac{6098}{2025}(u-1/5)>6+3(u-1/5).
		\]
		Extending this linear-exponential integral to infinity bounds
		the middle contribution by $(884/9)e^{-6}<221/900<1/4$.
		On $[4/5,1]$, $c(u)\ge8/15$ and
		$u d_0(u)\ge1193/6250$, since $u d_0(u)$ is increasing there.
		The late integral is therefore at most
		\[
		\frac{2(221/100)}{1193/6250}e^{-32/3}
		<\frac{221}{305408}<\frac1{1000}.
		\]
		Also $2e^{-E_0}<1/1000$.
		
		\step{Step 4. Contradiction.}
		For the four rows of \eqref{eq:large-product-unified-rows} and the endpoint
		$E=E_0$ when $n\ge501$, Steps 2 and 3 give the strict rational upper bounds
		\begin{equation}\label{eq:large-product-unified-totals}
			\begin{array}{c|c|ccc|c}
				\text{case}&2e^{-E_*}&[0,1/5]&[1/5,4/5]&[4/5,1]&\text{total}\\\hline
				500,\ [5/2,5]&1/6&19/125&9/500&33/50&299/300\\
				500,\ \mathcal G(5)&1/72&31/100&7/200&7/50&449/900\\
				250,\ [5/2,5]&1/6&1/10&1/1000&13/20&2753/3000\\
				250,\ [5,E_0]&1/72&19/30&1/20&3/10&359/360\\
				500,\ \mathcal G(E_0)&1/1000&2/3&1/4&1/1000&689/750
			\end{array}
		\end{equation}
		All totals are below one. For the middle terms in the first two rows, $4dt_0/25=429/50>17/2$, so its exponential exceeds
		$e^6e^{5/2}>4800$. For the next two rows the exponents exceed
		$12$ and $9$, giving lower bounds $160000$ and $8000$.
		For the last row use $e^6>400$ and
		$e^{32/3}>e^9\cdot4>32000$.
		The two base inequalities $e^{5/2}>12$ and $e^3>20$ follow
		from the positive Taylor sums through orders six and eight.
		Thus \eqref{eq:large-product-unified-totals} consists only of
		elementary rational comparisons, checked by the accompanying verification program.
		Convexity of $\mathcal G$ covers every $5<E<E_0$ when $n\ge501$; the other
		rows apply directly. This contradicts
		\eqref{eq:large-product-unified-master} in both asserted ranges.
	\end{proof}
	
	\begin{lem}[Gaussian prefix]\label{drift:lem:gaussian-prefix}
		For every $\sigma\ge4$,
		\[
		\int_0^{7\sigma/4} t\exp(1/2-\sigma t+t^2/2)\,dt
		<\frac{303}{1000}.
		\]
	\end{lem}
	\begin{proof}
		On $0\le t\le\sigma/4$ use $t^2/2\le\sigma t/8$.
		The resulting integral is
		\[
		\frac{64e^{1/2}}{49\sigma^2}
		\{1-(1+7\sigma^2/32)e^{-7\sigma^2/32}\}.
		\]
		It decreases for $\sigma\ge4$: writing $x=7\sigma^2/32\ge7/2$,
		the derivative has the sign of $-1+(1+x+x^2)e^{-x}<0$.
		The inequality $e^x>1+x+x^2$ for $x\ge7/2$ follows from the Taylor sum through order four.
		On $[\sigma/4,7\sigma/4]$, set $t=\sigma v$. Since
		$v-v^2/2\ge7/32$ for $1/4\le v\le7/4$,
		$\sigma^2e^{-\sigma^2(v-v^2/2)}$ decreases for $\sigma\ge4$.
		The bounds on the two subintervals are largest at $\sigma=4$. It therefore suffices to bound the integral at $\sigma=4$,
		using its quadratic secants on the five fixed intervals
		\[
		[0,1],\ [1,2],\ [2,5],\ [5,6],\ [6,7].
		\]
		For $[l,r]$, replace $t^2$ by $(l+r)t-lr$ and integrate
		$t\exp(1/2-lr/2-(4-(l+r)/2)t)$ exactly.
		The elementary bounds
		\[
		e^{1/2}<33/20,\quad 20<e^3<21,\quad
		240<e^{11/2}<294,\quad e^7<(11/4)^7
		\]
		give the five rational upper bounds
		\[
		\frac{201}{1715}<\frac{59}{500},\quad
		\frac{303}{12250}<\frac1{40},\quad
		\frac8{240}-\frac{14}{(11/4)^7}<\frac{11}{500},\quad
		\frac{32}{9\cdot240}-\frac{26}{9(11/4)^7}<\frac{13}{1000},\quad
		\frac{653}{5250}<\frac18.
		\]
		The five rational upper bounds sum to $303/1000$.
		Here $e^{1/2}<33/20$ follows from $e<87/32<(33/20)^2$;
		$e<87/32$ is the third Taylor sum with the remaining positive tail
		bounded geometrically. Also $e^{5/2}>12$ and $e^3>20$ follow from
		Taylor sums of orders six and eight, while
		$e^{11/2}<21^2/(3/2)=294$.
	\end{proof}
	
	\section{Large degrees: small-product estimates and the degree reduction}
	\label{sec:large-degrees}
	
	We now study normalized configurations with small $P$. The estimates
	in this section use the rescaled integration interval $[0,A]$, where
	\[
	A=a\|q\|_2,\qquad \sigma=\frac{(n-1)x}{\|q\|_2},\qquad
	b_j=\frac{|q_j|-1}{A}.
	\]
	The quantities $D,E$ and $\|q\|_2$ retain their meanings from
	Section~\ref{sec:notation}. In particular,
	\begin{equation}\label{eq:scaled-radial-data}
		\sum_{j=1}^{n-1}b_j=0,\qquad
		\sum_{j=1}^{n-1}b_j^2=D^2,\qquad
		a^2D^2=1-\frac{n-1}{\|q\|_2^2}<1.
	\end{equation}
	The last identity and the average of the third inequality in
	\eqref{eq:disk} yield
	\begin{equation}\label{drift:eq:drift-geometry}
		A^2=\frac{(n-1)a^2}{1-a^2D^2},\qquad
		\sigma\ge\frac A2(1-D^2).
	\end{equation}
	For $0\le t\le A$, set
	\[
	L(t)=H(t/A)=\prod_{j=1}^{n-1}(1+tb_j),\qquad
	M(t)=\frac1{\|q\|_2^2}\sum_{j=1}^{n-1}
	|q_j|^2|F_j(t/\|q\|_2)|.
	\]
	Thus $L(0)=1$ and $L(A)=P$, and $L_j$ denotes $L$ with its $j$th factor
	omitted. Substitution of $t=Au$ into \eqref{eq:firstibp}, using
	$|F(a)|\le P=e^{-E}$, gives
	\begin{equation}\label{drift:eq:drift-necessary}
		1-2e^{-E}\le\int_0^A tM(t)\,dt.
	\end{equation}
	
	We derive three upper bounds for $M$. The inequality
	$\log|1-wq_j|\le-w\operatorname{Re}q_j+w^2|q_j|^2/2$ gives
	\[
	|F_j(t/\|q\|_2)|\le e^{1/2-\sigma t+t^2/2}.
	\]
	Indeed, omitting one factor can increase the exponent by at most
	$y-y^2/2\le1/2$, where $y=t|q_j|/\|q\|_2$.
	The radial chord inequality gives
	$|F_j(t/\|q\|_2)|\le L_j(t)$, hence
	\begin{equation}\label{eq:scaled-weighted-chord}
		M(t)\le L(t)\sum_{j=1}^{n-1}
		\frac{|q_j|^2/\|q\|_2^2}{1+tb_j}\le L(t).
	\end{equation}
	For the second inequality, the sum is convex in $t$, and its
	endpoint values at $0$ and $A$ are $1$ and $(n-1)/\|q\|_2^2\le1$,
	respectively. All factors of $L$ are positive by \eqref{eq:disk}.
	Logarithmic differentiation and \eqref{eq:scaled-radial-data} give
	\begin{equation}\label{eq:scaled-log-derivative}
		-\frac{L'(t)}{L(t)}=t\sum_{j=1}^{n-1}\frac{b_j^2}{1+tb_j}
		\ge\frac{tD^2}{1+tD},\qquad L(t)\le(1+Dt)e^{-Dt}.
	\end{equation}
	The last inequality follows by integration from zero to $t$.
	Finally, the entropy comparison in the proof of
	Lemma~\ref{lem:angular-entropy-unified} gives
	\[
	-\log L(Au)=\sum_{j=1}^{n-1}\phi(u(|q_j|-1))
	\ge\frac{Eu^2}{1+a(1-u)}\ge\frac{Eu^2}{2-u},
	\qquad 0\le u\le1.
	\]
	Combining the Gaussian bound, \eqref{eq:scaled-weighted-chord},
	\eqref{eq:scaled-log-derivative}, and the entropy bound, we obtain
	\begin{equation}\label{drift:eq:drift-envelopes}
		M(t)\le e^{1/2-\sigma t+t^2/2},\qquad
		M(t)\le(1+Dt)e^{-Dt},\qquad
		M(Au)\le e^{-Eu^2/(2-u)}.
	\end{equation}
	For $0\le t_0<A$, put $u_0=t_0/A$. If $D,E>0$, the integral
	of $tM(t)$ over $[t_0,A]$ is bounded above by each of
	\begin{equation}\label{drift:eq:drift-tails}
		\frac{e^{-Dt_0}}{D^2}\bigl[(Dt_0)^2+3Dt_0+3\bigr],\qquad
		\frac{A^2(2-u_0)}{2E}\exp\left(-\frac{Eu_0^2}{2-u_0}\right).
	\end{equation}
	The first bound follows by integrating the second estimate in
	\eqref{drift:eq:drift-envelopes} over $[t_0,\infty)$.
	For the second, use $2-u\le2-u_0$ when $u\ge u_0$ and extend the
	resulting Gaussian integral to infinity. If $t_0\ge A$, no tail
	integral is required.
	
	\subsection{A uniform bound on the real mean}
	\begin{thm}\label{lem:uniform-outer-drift}
		Suppose that \eqref{eq:overview-level} holds, $n\ge251$, $11/12\le a<1$, and
		$E>E_0=(16/5)\log {(n-1)}+1$.
		Then
		\[
		D\ge\frac25,\qquad \sigma<4,\qquad D^2>1-\frac8A.
		\]
		
	\end{thm}
	\begin{proof}
		We have $E_0>17$, so
		$1-2e^{-E}>3999/4000$.
		If $D<2/5$, then $\sigma>(21/50)A>4$ and
		$A^2<25{(n-1)}/21$. Set $t_0=7\sigma/4$. If $t_0\ge A$, Lemma~\ref{drift:lem:gaussian-prefix} alone contradicts \eqref{drift:eq:drift-necessary}. We may therefore assume $t_0<A$, so $u_0>147/200$.
		The entropy tail in \eqref{drift:eq:drift-tails} is decreasing in $u_0,E$.
		It is also decreasing in $n\ge251$ after substituting
		$A^2\le25{(n-1)}/21$ and $E=E_0$, because
		$(16/5)(147/200)^2/(2-147/200)>1$.
		At $n=251$, use $E_0>17$, and then $e^7>800$:
		\[
		\text{tail}<
		\frac{(25\cdot250/21)(253/200)}{34\cdot800}<\frac1{50}.
		\]
		Together with Lemma~\ref{drift:lem:gaussian-prefix}, this contradicts
		\eqref{drift:eq:drift-necessary}. Hence $D\ge2/5$.
		
		If $\sigma\ge12$, use the Gaussian bound in \eqref{drift:eq:drift-envelopes} on $[0,18]$, where it is bounded by
		$e^{1/2-3t}$. The first moment is less than $2/9$.
		For $A>18$, the first bound in \eqref{drift:eq:drift-tails} with $t_0=18$ is decreasing in $D$; for $A\le18$ the tail is zero. In either case it is bounded above by
		\[
		\frac{1911}{4}e^{-36/5}<\frac{1911}{4800}<\frac25,
		\]
		because $e^{36/5}>e^6\cdot3>1200$.
		This contradicts \eqref{drift:eq:drift-necessary}, proving $\sigma<12$.
		
		Suppose finally that $4\le\sigma<12$ and set $t_0=7\sigma/4$. If $t_0\ge A$, Lemma~\ref{drift:lem:gaussian-prefix} gives the contradiction directly. Thus assume $t_0<A$.
		If $D\le11/20$, then \eqref{drift:eq:drift-geometry} gives
		\[
		A<\frac{3200}{93},\qquad u_0\ge\frac{1953}{3200}.
		\]
		Using $A\le3200/93$, $u_0\ge1953/3200$, and $E\ge17$, the exponential argument in the
		entropy tail exceeds $9/2$, and the prefactor is at most
		\[
		\frac{(3200/93)^2(4447/3200)}{34}.
		\]
		Since $e^{9/2}>20(21/5)=84$, the tail is less than $3/5$.
		The sum of this tail bound and the bound in Lemma~\ref{drift:lem:gaussian-prefix} is less than $903/1000$,
		contradicting \eqref{drift:eq:drift-necessary}.
		
		If $D\ge11/20$, then
		\begin{equation}\label{drift:eq:product-drift}
			D\sigma\ge25/8.
		\end{equation}
		For $D\ge25/32$ this follows directly from $\sigma\ge4$.
		For $11/20\le D\le25/32$, put $z=D^2$ and $k=121/144$.
		Equation~\eqref{drift:eq:drift-geometry} gives
		\[
		D^2\sigma^2\ge\frac{250kz(1-z)^2}{4(1-kz)}.
		\]
		The rational function $z(1-z)^2/(1-kz)$ has one interior maximum
		on $(0,1)$, since the sign of its derivative is that of
		$1-3z+2kz^2$. Its minimum on the indicated interval is therefore
		at an endpoint. Both endpoint values exceed $(25/8)^2$, by exact
		rational comparison, proving \eqref{drift:eq:product-drift}.
		The radial tail at $t_0$ is consequently less than
		\[
		\frac{400}{121}
		\left\{(175/32)^2+3(175/32)+3\right\}e^{-175/32}<\frac{69}{100}.
		\]
		The strict numerical comparison follows from $e^5>148$ (Taylor order twelve)
		and the fourth Taylor sum for $e^{15/32}$.
		The sum of this tail bound and the bound in Lemma~\ref{drift:lem:gaussian-prefix} is less than $993/1000$,
		again contradicting \eqref{drift:eq:drift-necessary}.
		Thus $\sigma<4$, and \eqref{drift:eq:drift-geometry} gives the final
		strict inequality for $D^2$.
	\end{proof}
	
	\subsection{A single large reciprocal}
	
	The next lemma strengthens Lemma~\ref{lem:dominant-excess} for
	$n\ge1001$. It uses the centered primitive estimate
	\eqref{eq:centered-dominant} with the distinguished factor retained
	exactly and the remaining factors controlled by their mean and variance.
	
	\begin{lem}[Exclusion of a dominant reciprocal in large degree]
		\label{lem:large-loww}
		Let $n\ge1001$, $0<a<1$, and $q_1,\ldots,q_{n-1}\ne0$ satisfy
		\[
		|a-q_j^{-1}|\le1,\qquad \sum_{j=1}^{n-1}|q_j|=n-1,
		\qquad |J(a)|\le\frac{aP}{n},\qquad
		\max_{1\le j\le n-1}|q_j|\le\frac{(n-1)a}{1+a}.
		\]
		There is no index $j_0$ such that, with $R=|q_{j_0}|$,
		\[
		W=1-\frac{R^2}{\|q\|_2^2}\le\frac7{100},\qquad (1-a)R\le1.
		\]
	\end{lem}
	
	\begin{proof}
		Write $Q=q_{j_0}$ and use the notation of
		Lemma~\ref{lem:centered-primitive}:
		\[
		\nu=\frac1{n-2}\sum_{j\ne j_0}q_j,\qquad
		B=\sum_{j\ne j_0}|q_j-\nu|^2,\qquad
		\Delta=n\nu-Q,\qquad K=\frac{R-1}{a}-2\ell.
		\]
		As in the proof of Lemma~\ref{lem:dominant-excess}, set
		\[
		\vartheta=\frac{R}{\|q\|_2}=\sqrt{1-W},\qquad
		\eta=\frac{(n-2)|\nu|}{\|q\|_2},\qquad
		X=\sum_{j\ne j_0}(|q_j|-\ell),\qquad
		C_r=\sum_{j\ne j_0}(|q_j|^2-\ell^2).
		\]
		Since $W\le7/100$, the distinguished reciprocal has maximal modulus,
		so $W$ agrees with the global definition in Section~\ref{sec:notation}.
		Summing the inequalities in \eqref{eq:disk} over the remaining indices,
		and using the peak bound, gives
		\begin{equation}\label{loww:disk-constraints}
			\begin{gathered}
				(n-2)\operatorname{Re}\nu\ge R-1,\qquad
				\|q\|_2\ge\frac{n-2}{2(\eta+W/\vartheta)},\\
				(n-2)\operatorname{Re}\nu\ge(n-2)\ell-\frac h{2a}C_r,\\
				X\ge\ell\ge\frac12,\qquad B\le W\|q\|_2^2,\qquad
				B\le C_r/a,\qquad \|q\|_2<\frac{n-1}{2\vartheta}.
			\end{gathered}
		\end{equation}
		The first inequality uses $R>1$, which follows from
		$\|q\|_2\ge\sqrt{n-1}$ and $\vartheta\ge\sqrt{93/100}$.
		The bounds in \eqref{loww:disk-constraints} follow by the same
		summation as in \eqref{dom:basic} and \eqref{dom:variance}; the final
		upper bound uses $R\le(n-1)a/(1+a)<(n-1)/2$.
		
		\step{Step 1. A preliminary estimate for $\|q\|_2$.}
		By Lemma~\ref{lem:centered-primitive},
		\begin{equation}\label{loww:centered}
			|\Delta|\left(1-\frac B{K^2}\right)
			\le\mathcal E+\frac{2B(n-1)|\nu|R}{K^3},\qquad
			\mathcal E\le3\|q\|_2^3e^{1-R}.
		\end{equation}
		The Cauchy--Schwarz inequality gives
		\[
		\frac{n-1}{\|q\|_2}\le1+\sqrt{\frac{7(n-2)}{100}}.
		\]
		The function $(n-1)/(1+\sqrt{7(n-2)/100})$ is increasing for
		$n\ge1001$ and exceeds $100$ at $n=1001$. Thus $\|q\|_2>100$.
		Since $(1-a)R\le1$ and $\vartheta\ge\sqrt{93/100}$, we have
		\[
		\vartheta>\vartheta_0:=241/250,\qquad a>989/1000,\qquad
		\ell<503/1000,\qquad K/\|q\|_2>943/1000.
		\]
		Moreover, since $t^3e^{-\vartheta_0t}$ decreases for $t\ge100$
		and $e>27/10$, it follows that
		\[
		\mathcal E<3\cdot100^3(10/27)^{95}<\varepsilon:=10^{-8}.
		\]
		Using $B\le W\|q\|_2^2$ in \eqref{loww:centered} and
		$|\Delta|/\|q\|_2\ge\eta-1$, we obtain
		\[
		\eta\le
		\frac{1+\varepsilon/[100(1-(7/100)/(943/1000)^2)]}
		{1-2(1000/999)(7/100)/[(943/1000)^3(1-(7/100)/(943/1000)^2)]}
		<49/40.
		\]
		Substituting this bound into \eqref{loww:disk-constraints} yields
		\begin{equation}\label{loww:H-preparation}
			\|q\|_2>5(n-2)/13.
		\end{equation}
		The identity $K-(R-2)=(1-a)[(R-1)/a-\ell]>0$ also gives $K>R-2$.
		
		\step{Step 2. A sharper estimate for the radial excess.}
		Since $|q_j|\ge\ell$ and
		$\sum_{j\ne j_0}|q_j|^2=W\|q\|_2^2$, we have
		\[
		\max_{j\ne j_0}|q_j|^2\le W\|q\|_2^2-(n-3)\ell^2.
		\]
		By \eqref{loww:disk-constraints},
		\[
		(n-2)\ell\ge(n-2)/2>(n-1)/3
		>(n-1)\sqrt{W/(1-W)}>2\|q\|_2\sqrt W.
		\]
		The third inequality follows from $W\le7/100<1/10$.
		Consequently,
		$\sqrt{W\|q\|_2^2-(n-3)\ell^2}+\ell\le\|q\|_2\sqrt W$.
		Multiplying by the nonnegative excesses $|q_j|-\ell$ and summing gives
		\begin{equation}\label{loww:sharp-radial}
			C_r=\sum_{j\ne j_0}(|q_j|-\ell)(|q_j|+\ell)
			\le\|q\|_2X\sqrt W.
		\end{equation}
		
		\step{Step 3. A one-variable comparison.}
		Put $y=1/(n-2)\in(0,1/999]$, $w_0=7/100$, and
		\[
		A_0=\frac{13}{5\vartheta_0},\qquad a_y=1-A_0y,
		\qquad c_y=1-2A_0y.
		\]
		By \eqref{loww:H-preparation}, $(1-a)R\le1$, and $K>R-2$,
		\begin{equation}\label{loww:scaled-lower-bounds}
			a>a_y>0,\qquad K/(\vartheta\|q\|_2)>c_y>0.
		\end{equation}
		Define
		\[
		d(y)=\frac{2(1+y)w_0}{c_y[c_y^2(1-w_0)-w_0]},\qquad
		\mathcal U(y)=\frac1{1+2y-d(y)}.
		\]
		The denominators are positive for $0\le y\le1/999$. To see this,
		$c_y^2(1-w_0)-w_0$ is decreasing and positive at $y=1/999$.
		Moreover, logarithmic differentiation gives
		\[
		\frac{d'(y)}{d(y)}=\frac1{1+y}+\frac{2A_0}{c_y}
		+\frac{4A_0c_y(1-w_0)}{c_y^2(1-w_0)-w_0}.
		\]
		Since $c_y\le1$, $d(y)\ge2w_0/(1-2w_0)$ and
		$c_y/[c_y^2(1-w_0)-w_0]\ge1/(1-2w_0)$, it follows that
		\[
		d'(y)\ge\frac{2w_0}{1-2w_0}
		\left[\frac{999}{1000}+2A_0+
		\frac{4A_0(1-w_0)}{1-2w_0}\right]>2.
		\]
		Thus $1+2y-d(y)$ is decreasing and is positive at $y=1/999$;
		its reciprocal $\mathcal U$ is increasing.
		
		Since $|\Delta|/\|q\|_2\ge(1+2y)\eta-\vartheta$,
		\eqref{loww:centered} and \eqref{loww:scaled-lower-bounds} imply
		\[
		(1+2y)\frac{\eta}{\vartheta}-1
		\le\frac{\varepsilon}{\vartheta\|q\|_2[1-W/(c_y^2(1-W))]}
		+\frac{2(1+y)W}{c_y[c_y^2(1-W)-W]}\frac{\eta}{\vartheta}.
		\]
		The coefficient of $\eta/\vartheta$ on the right is increasing in
		$W$ and at most $d(y)$. Put
		\[
		g(y)=1-\frac{w_0}{c_y^2(1-w_0)}.
		\]
		Using \eqref{loww:H-preparation} and the endpoint comparison
		$\mathcal U(1/999)/[\vartheta_0(5\cdot999/13)g(1/999)]<1$,
		we obtain
		\begin{equation}\label{loww:mean-refined}
			\frac{\eta}{\vartheta}<\mathcal U(y)+\varepsilon.
		\end{equation}
		
		Let $\tau=\sqrt{7/93}$. The third inequality in
		\eqref{loww:disk-constraints}, together with
		$R=n-1-(n-2)\ell-X$, gives
		\[
		\operatorname{Re}\Delta\ge X+(1-a)
		\left[(n-1)\ell-\frac n{n-2}\frac{1+a}{2a}C_r\right].
		\]
		By $(1-a)R\le1$ and \eqref{loww:sharp-radial},
		\begin{equation}\label{loww:delta-lower}
			\operatorname{Re}\Delta\ge
			X\left[1-(1+2y)\frac{1+a}{2a\vartheta}
			\frac{C_r}{\|q\|_2X}\right]\ge\lambda(y)X,
			\qquad \lambda(y)=1-(1+2y)\frac{1+a_y}{2a_y}\tau.
		\end{equation}
		Equations \eqref{loww:scaled-lower-bounds},
		\eqref{loww:mean-refined}, and \eqref{loww:sharp-radial} give
		\[
		1-\frac B{K^2}\ge g(y),\qquad
		\frac{2B(n-1)|\nu|R}{K^3}
		<\frac{2(1+y)[\mathcal U(y)+\varepsilon]\tau}{a_yc_y^3}X.
		\]
		Substitution into \eqref{loww:centered}, using
		\eqref{loww:delta-lower}, yields
		\begin{equation}\label{loww:final-comparison}
			\Gamma(y)X<\varepsilon,\qquad
			\Gamma(y)=g(y)\lambda(y)
			-\frac{2(1+y)[\mathcal U(y)+\varepsilon]\tau}{a_yc_y^3}.
		\end{equation}
		The functions $g$ and $\lambda$ are decreasing and positive on
		$[0,1/999]$, as can be checked at $y=1/999$. The second term in
		$\Gamma$ is increasing, so $\Gamma$ is decreasing. At the endpoint,
		the rational upper bound $\tau<34294/125000$ gives
		$\Gamma(1/999)>1/5000$. Therefore \eqref{loww:final-comparison}
		implies $X/5000<10^{-8}$, contrary to $X\ge1/2$ in
		\eqref{loww:disk-constraints}. This completes the proof.
	\end{proof}
	
	\subsection{Angular loss when no reciprocal is dominant}
	
	For the angular estimates, assume $D>0$ and use the normalized radii
	\[
	m_j=\frac{|q_j|}{\|q\|_2},\qquad
	W_j=1-m_j^2,\qquad \omega_j=\frac{b_j}{D},\qquad
	\gamma_j=b_j+\operatorname{Re}\frac{q_j}{\|q\|_2}.
	\]
	By \eqref{eq:disk} and \eqref{eq:scaled-radial-data},
	$\gamma_j\ge0$, $\sum_{j=1}^{n-1}\gamma_j=\sigma$, and
	\begin{equation}\label{eq:angular-normalized-data}
		\sum_{j=1}^{n-1}m_j^2=1,\qquad
		\sum_{j=1}^{n-1}\omega_j^2=1,\qquad
		m_j=aD\omega_j+\frac1{\|q\|_2},\qquad W=\min_jW_j.
	\end{equation}
	Let $I_j=\int_0^A tL_j(t)\,dt$, and let $\nu_j$ be the probability
	measure on $[0,A]$ with density $tL_j(t)/I_j$. In the next two lemmas,
	assume
	\begin{equation}\label{eq:angular-mass-assumptions}
		n\ge1001,\qquad a\ge499/500,\qquad \|q\|_2>117,
		\qquad D>193/200,\qquad\sigma<4,
	\end{equation}
	and
	\begin{equation}\label{eq:angular-mass-hypothesis}
		\nu_j\bigl(\{t:1/2\le Dt\le5\}\bigr)>17/25,\qquad 1\le j\le n-1.
	\end{equation}
	The hypotheses \eqref{eq:angular-mass-assumptions} and \eqref{eq:angular-mass-hypothesis} will be established in the proof of
	Lemma~\ref{lem:analytic-boundary-closure}.
	
	For a fixed index $j$, write $\omega=\omega_j$, and define
	\[
	\mathcal R(\omega)=\min_{u\in\{1/2,5\}}
	\frac{1+\omega u}{1+\sqrt{1-\omega^2}\,u},\qquad
	f=\min_{1/2\le u\le5}\frac{u(1-u/(DA))}{D(1+\omega u)^2}.
	\]
	The ratio $(1+\omega u)/(1+\sqrt{1-\omega^2}u)$ is monotone in $u$,
	so the minimum over the interval is attained at one of its endpoints.
	The unit-vector constraint in \eqref{eq:angular-normalized-data}
	gives $\omega_i\le\sqrt{1-\omega^2}$ for $i\ne j$.
	We shall compare the angular coefficient
	\begin{equation}\label{non:coefficient}
		\frac{17}{25}W_j\mathcal R(\omega)\chi(f),
		\qquad \chi(v)=\frac{1-e^{-4v}}4,
	\end{equation}
	with the radial charge $2/A$. The origin of the coefficient
	\eqref{non:coefficient} is explained in the proof of
	Lemma~\ref{lem:analytic-boundary-closure}.
	
	\begin{lem}[Angular coefficient for a non-dominant reciprocal]\label{lem:nondominant-charge}
		Under \eqref{eq:angular-mass-assumptions} and \eqref{eq:angular-mass-hypothesis}, if $m_j\le22/25$, the coefficient in \eqref{non:coefficient} is greater
		than $1/50=0.02$.  Since $2/A<0.0172$, its residual over the
		radial charge is greater than $0.0028$.
		For every index with $\omega \ge5/6$, whether dominant or not, the
		coefficient divided by $W_j$ is greater than $9/100$.
	\end{lem}
	\begin{proof}
		
		The disk gives $b_j\ge-\ell/{\|q\|_2}$, where $\ell=(1+a)^{-1}<251/500$.
		Consequently
		\begin{equation}\label{non:zrange}
			\omega >-\frac{251/500}{(193/200)117}>-1/200.
		\end{equation}
		The derivative of the function defining $f$ has the sign of $1-(\omega+2/(DA))u$. Hence its minimum on $[1/2,5]$ is attained at an endpoint.
		Also
		\[
		\frac{1-5/(Da{\|q\|_2})}D>19/20.
		\]
		It follows that
		\begin{equation}\label{non:flower}
			f\ge f_0(\omega ):=\min\left\{
			\frac{19}{10(\omega +2)^2},\frac{19}{4(1+5\omega )^2}\right\}.
		\end{equation}
		
		\step{The range \(-1/200\le \omega \le5/6\).}
		In this range $3/20<f_0(\omega )<1/2$.
		The function $\chi$ is concave, and the endpoint bounds
		\[
		e^{3/5}>250/139,\qquad e^2>125/17
		\]
		show that
		\begin{equation}\label{non:hline}
			\chi(v)\ge\frac3{10}v+\frac{33}{500}
			\qquad(3/20\le v\le1/2).
		\end{equation}
		The first exponential inequality follows from the Taylor sum through
		degree three, and the second from the sum through degree six.
		
		On the interval specified by \eqref{non:zrange} and $\omega\le5/6$,
		\eqref{non:hline} and \eqref{non:flower} imply the bound
		\begin{equation}\label{non:h-simple}
			\chi(f)\ge\frac1{5(1+\omega )}.
		\end{equation}
		To prove \eqref{non:h-simple}, substitute the two branches of \eqref{non:flower} into \eqref{non:hline} and multiply by $1+\omega$.  For the first endpoint one obtains
		\[
		H_1(\omega )=(1+\omega )\left(\frac{57}{100(\omega +2)^2}+\frac{33}{500}\right),
		\]
		whose derivative is
		$33/500-(57/100)\omega /(\omega +2)^3>0$; for $\omega \ge0$ use
		$\omega /(\omega +2)^3\le1/27$, and for negative $\omega $ the assertion is immediate.
		For the second endpoint one obtains
		\[
		H_2(\omega )=(1+\omega )\left(\frac{57}{40(1+5\omega )^2}+\frac{33}{500}\right),
		\]
		whose derivative is
		$33/500-(57/40)(9+5\omega )/(1+5\omega )^3<0$ on this interval.
		The rational function subtracted here decreases with $\omega $, and its
		value at $5/6$ still exceeds $33/500$.
		Finally $H_1(-1/200)>1/5$ and $H_2(5/6)>1/5$.
		This proves \eqref{non:h-simple} without dividing the interval further.
		
		Two elementary geometric bounds suffice for $\mathcal R(\omega )$:
		\begin{equation}\label{non:Rbounds}
			(1-\omega )\mathcal R(\omega )\ge4/25,\qquad \mathcal R(\omega )/(1+\omega )\le101/100.
		\end{equation}
		For $-1/200\le \omega \le0$, the minimum is at $u=5$, and
		$13/80\le \mathcal R(\omega )\le1$; this gives both assertions.
		For $0\le \omega \le5/6$, apply
		$\sqrt{1-\omega ^2}\le1-\omega ^2/2$ at both endpoints.  The two inequalities
		\[
		6(1-\omega )(1+5\omega )\ge6-5\omega ^2/2,\qquad
		6(1-\omega )(2+\omega )\ge3-\omega ^2/2
		\]
		give $(1-\omega )\mathcal R(\omega )\ge1/6>4/25$.
		Their differences are $\omega (24-55\omega /2)$ and
		$9-6\omega -11\omega ^2/2$, respectively, both nonnegative on this interval.
		The upper bound follows by choosing $u=1/2$:
		$\mathcal R(\omega )/(1+\omega )\le(2+\omega )/(2(1+\omega ))\le1$.
		
		By \eqref{eq:angular-normalized-data} and \eqref{eq:scaled-radial-data},
		\[
		m_j=aD\omega +1/{\|q\|_2},\qquad (aD)^2+{(n-1)}/{\|q\|_2}^2=1.
		\]
		Cauchy--Schwarz therefore gives
		\begin{equation}\label{non:coupling}
			m_j^2\le \omega ^2+1/{(n-1)},\qquad W_j\ge1-\omega ^2-1/{(n-1)}.
		\end{equation}
		Combining \eqref{non:coefficient}, \eqref{non:h-simple},
		\eqref{non:Rbounds}, and \eqref{non:coupling}, the coefficient is greater than
		\[
		\frac{17}{125}\left[(1-\omega )\mathcal R(\omega )-\frac{\mathcal R(\omega )}{{(n-1)}(1+\omega )}\right]
		\ge\frac{17}{125}\left(\frac4{25}-\frac{101}{100000}\right)
		>0.0216>0.02.
		\]
		
		\step{The range \(\omega \ge5/6\).}
		Here $\omega >\sqrt{1-\omega ^2}$, so the ratio minimum is at $u=1/2$.
		The Pythagorean tangent
		$12\omega +5\sqrt{1-\omega ^2}\le13$ gives
		\[
		\mathcal R(\omega )\ge\frac{10+5\omega }{23-12\omega }.
		\]
		Since $\omega ^2\ge2/5$, the second branch in \eqref{non:flower} is the smaller one.
		Thus \eqref{non:flower} gives
		$f\ge f_*(\omega )=19/[4(1+5\omega )^2]$, with
		\[
		19/144\le f_*(\omega )\le171/961<9/50.
		\]
		Concavity of $\chi$, checked at $19/144$ and $9/50$ using
		$\chi(v)\ge v-2v^2+(8/3)v^3-(8/3)v^4$, proves
		\[
		\chi(v)\ge(11/20)v+289/10000
		\qquad(19/144\le v\le9/50).
		\]
		The tangent inequality
		$f_*(\omega )\ge19/144+(95/432)(1-\omega )$ now gives
		\[
		\frac{17}{25}\mathcal R(\omega )\chi(f)
		\ge\frac{17}{25}\frac{10+5\omega }{23-12\omega }
		\left[\frac{11}{20}\left(\frac{19}{144}
		+\frac{95}{432}(1-\omega )\right)+\frac{289}{10000}\right]
		>\frac9{100}.
		\]
		After multiplication by $23-12\omega $, the difference between the two sides of the claimed bound is a concave quadratic.  Its values at $5/6$ and $1$ are positive.
		This proves the second assertion of the lemma.
		For an index with $m_j\le22/25$, one has $W_j\ge141/625$,
		so its full coefficient is greater than
		$ (9/100)(141/625)=0.020304>0.02$.
		
		Finally any index with $m_j>22/25$ satisfies
		$\omega \ge m_j-1/{\|q\|_2}>5/6$, since $aD\le1$ and ${\|q\|_2}>117$.
		Thus the bound $0.09W_j$ from the second assertion applies to every index with $m_j>22/25$.
	\end{proof}
	
	\subsection{Angular loss for an intermediate dominant reciprocal}
	
	Retain \eqref{eq:angular-mass-assumptions} and
	\eqref{eq:angular-mass-hypothesis}. Let $Q=q_{j_0}$ be a distinguished
	reciprocal, set $R=|Q|$ and $\vartheta=R/\|q\|_2$, and suppose that
	$(1-a)R\le1$ and
	\[
	w:=W_{j_0}=1-\vartheta^2\in[7/100,141/625].
	\]
	In particular, $\vartheta\ge22/25$. For the distinguished index,
	\eqref{non:coefficient} takes the form
	\begin{equation}\label{inter:coefficient}
		\frac{17}{25}w\min_{1/2\le u\le5}
		\frac{1+\omega_{j_0}u}{1+\sqrt{1-\omega_{j_0}^2}\,u}
		\frac{1-e^{-4f}}4,
		\qquad
		f=\min_{1/2\le u\le5}\frac{u(1-u/(DA))}{D(1+\omega_{j_0}u)^2}.
	\end{equation}
	
	\begin{lem}[Angular coefficient for an intermediate dominant reciprocal]\label{lem:intermediate-charge}
		Under the hypotheses of this subsection the coefficient in
		\eqref{inter:coefficient} is greater than $(183/2000)w$, whereas
		the radial charge $2/A$ is less than $(43/500)w$.
		Thus the residual coefficient is greater than
		\[
		\frac{11}{2000}w\ge\frac{77}{200000}=0.000385>0.0003.
		\]
	\end{lem}
	\begin{proof}
		
		\step{Step 1. A lower bound for the angular coefficient.}
		Write $\omega =\omega_{j_0}$.  Since $aD\le1$, $\vartheta \ge22/25$, and ${\|q\|_2}>117$,
		\[
		87/100< \vartheta -1/{\|q\|_2}\le \omega \le1.
		\]
		The normalization $\sum_j\omega_j^2=1$ gives the useful exact bound
		\[
		\omega_i\le\sqrt{1-\omega ^2}\qquad(i\ne j_0).
		\]
		Consequently, because $\omega>\sqrt{1-\omega^2}$, the minimum ratio in \eqref{inter:coefficient} equals
		\[
		\mathcal R(\omega ):=\frac{1+\omega /2}{1+\sqrt{1-\omega ^2}/2}
		\ge\frac{10+5\omega }{23-12\omega }.
		\]
		The last step is the Cauchy inequality
		$12\omega +5\sqrt{1-\omega ^2}\le13$.
		
		As in the proof of Lemma~\ref{lem:nondominant-charge}, the minimum defining $f$ is attained at an endpoint.
		For $\omega \ge87/100$, the lower endpoint value at $u=1/2$ is no
		smaller than the lower value obtained at $u=5$; indeed
		$(1+5\omega )^2\ge10(1+\omega /2)^2$.
		Using $D\le1/a<1003/1000$ and
		$Da{\|q\|_2}>(193/200)(499/500)117$ gives
		\[
		f\ge \frac{19}{4(1+5\omega )^2}=:f_*(\omega ).
		\]
		Here $19/144\le f_*(\omega )<1/6$.
		Recall $\chi(v)=(1-e^{-4v})/4$ from \eqref{non:coefficient}.
		The function $\chi$ is concave, and the fourth-order Taylor inequality
		\[
		\chi(v)\ge v-2v^2+\frac83v^3-\frac83v^4
		\]
		at $v=19/144$ and $v=1/6$ proves
		\[
		\chi(v)\ge\frac{11}{20}v+\frac{297}{10000}
		\qquad(19/144\le v\le1/6).
		\]
		Convexity of $f_*(\omega )$ gives its tangent lower bound at $\omega =1$:
		\[
		f_*(\omega )\ge\frac{19}{144}+\frac{95}{432}(1-\omega ).
		\]
		Hence the coefficient in \eqref{inter:coefficient}, divided by $w$, is
		at least
		\[
		\mathcal C(\omega )=\frac{17}{25}\frac{10+5\omega }{23-12\omega }
		\left[\frac{11}{20}\left(\frac{19}{144}
		+\frac{95}{432}(1-\omega )\right)+\frac{297}{10000}\right]
		>\frac{183}{2000}.
		\]
		For the final strict comparison, multiply by $23-12\omega >0$.
		The resulting difference is a concave quadratic in $\omega $;
		its values at $87/100$ and $1$ are both strictly positive.
		The two endpoint comparisons prove the bound on the entire interval.
		
		\step{Step 2. An upper bound for the radial charge.}
		With the notation of Lemma~\ref{lem:centered-primitive}, set
		\[
		\nu=\frac1{n-2}\sum_{j\ne j_0}q_j,\qquad
		B=\sum_{j\ne j_0}|q_j-\nu|^2,\qquad
		\Delta=n\nu-Q,\qquad K=\frac{R-1}{a}-2\ell.
		\]
		We have $B\le w\|q\|_2^2$. By \eqref{eq:centered-dominant},
		\[
		|\Delta|\left(1-\frac B{K^2}\right)
		\le\mathcal E+\frac{2B(n-1)|\nu|R}{K^3},\qquad
		\mathcal E\le3\|q\|_2^3e^{1-R}
		<3\cdot117^3(10/27)^{101}<\varepsilon:=10^{-8},
		\]
		since $R=\vartheta\|q\|_2$, $\vartheta\ge22/25$, and
		$\|q\|_2>117$.
		
		If $w\ge1/5$, the initial lower bound ${\|q\|_2}>117$ directly gives
		\[
		\frac{2}{a{\|q\|_2}w}<\frac{10}{(499/500)117}<\frac{43}{500}=0.086.
		\]
		It remains to consider $7/100\le w\le1/5$.
		Put $c=49/50$, $r=1000/999$, and $\eta=(n-2)|\nu|/\|q\|_2$.
		Since $\ell<501/1000$, $\vartheta \ge22/25$ and ${\|q\|_2}>117$,
		\[
		K/{\|q\|_2}\ge \vartheta -(1+2\ell)/{\|q\|_2}>c\vartheta .
		\]
		The estimate \eqref{eq:centered-dominant}, $B\le w{\|q\|_2}^2$, and
		$|\Delta|/{\|q\|_2}\ge \eta-1$ now give
		\[
		\eta\le\frac{1+e_0}{1-d(w)},\qquad
		d(w)=\frac{2rw}{c^3-c(1+c^2)w},\qquad
		e_0=\frac{\varepsilon}{117[1-(1/5)/(c^2(4/5))]}.
		\]
		Indeed $\vartheta ^2=1-w$ and the coefficient of $\eta$ is at most
		$2r\vartheta w/[c^3\vartheta ^3(1-w/(c^2\vartheta ^2))]=d(w)$.
		All denominators are positive for $w\le1/5$.
		Consequently
		\[
		\frac{\eta}{w}\le(1+e_0)g(w),\qquad
		g(w)=\frac1w+\frac{2r}{c^3-[c(1+c^2)+2r]w}.
		\]
		This is a sum of two positive reciprocal affine functions, hence is
		convex on the whole interval.  Exact rational endpoint comparisons give
		\[
		g(7/100)<179/10,\qquad g(1/5)<179/10,\qquad
		(1+e_0)(179/10)<18.
		\]
		Thus $\eta/w<18$.  Summing \eqref{eq:disk} over $j\ne j_0$, as in \eqref{dom:basic}, and using $(1-a)R\le1$, we obtain
		${\|q\|_2}\ge(n-2)/(2(\eta+w/\vartheta ))$, and therefore
		\[
		\frac{2}{a{\|q\|_2}w}
		\le\frac4{a(n-2)}\left(\frac{\eta}{w}+\frac1\vartheta \right)
		<\frac4{(499/500)999}\left(18+\frac{25}{22}\right)
		<0.077<0.086.
		\]
		The bounds for $w\ge1/5$ and $7/100\le w\le1/5$ prove the radial charge bound for $7/100\le w\le141/625$.
		Together with the angular coefficient $>0.0915w$, it gives residual
		$>0.0055w\ge0.000385>0.0003$.
	\end{proof}
	
	\subsection{Completion of the large-degree boundary range}
	
	\begin{lem}[A uniform analytic boundary closure]\label{lem:analytic-boundary-closure}
		No configuration satisfying \eqref{eq:overview-level} exists when
		$n\ge1001$ and $499/500\le a<1$.
	\end{lem}
	
	\begin{proof}
		Assume that $n\ge1001$ and $499/500\le a<1$. We use the notation
		of Section~\ref{sec:large-degrees} and the inequalities
		\eqref{eq:disk}, \eqref{eq:peak}, and $|J(a)|\le aP/n$.
		Lemma~\ref{lem:unified-large-product} gives $E>E_0$, and
		Theorem~\ref{lem:uniform-outer-drift} gives $\sigma<4$. In particular,
		\begin{equation}\label{closure:retained-input}
			P<(n-1)^{-3},\qquad \sigma<4.
		\end{equation}
		The normalization implies $\sqrt{n-1}\le\|q\|_2\le n-1$.
		Summing the third inequality in \eqref{eq:disk} gives
		\[
		n-1\le h\|q\|_2^2+2a\sigma\|q\|_2
		<0.004\|q\|_2^2+8\|q\|_2.
		\]
		Since the last expression is increasing in $\|q\|_2$ and is less
		than $1000$ at $\|q\|_2=117$, we have $\|q\|_2>117$. By
		\eqref{drift:eq:drift-geometry},
		$D^2\ge1-2\sigma/A>1-8/A>(193/200)^2$.
		Combining this with \eqref{eq:scaled-radial-data} gives
		\begin{equation}\label{closure:basic}
			\|q\|_2>117,\qquad D>193/200,\qquad D<1/a<1003/1000.
		\end{equation}
		
		\step{Step 1. A lower bound for the radial first-moment mass.}
		Use $I_j$, $\nu_j$, and $\omega_j$ as defined in the angular-loss
		subsection, and set $u=Dt$. Since $b_i\ge-\ell/\|q\|_2$ and
		$\ell<251/500$, the inequality
		$\log(1+v)\ge v-v^2/[2(1-c)]$ for $v\ge-c$, $0\le c<1$,
		gives, for $0\le u\le5$,
		\[
		L_j(u/D)\ge\exp\left[-\omega_ju-
		\frac{(1-\omega_j^2)u^2}{2(1-5(251/500)/(D\|q\|_2))}\right].
		\]
		Here we used $\sum_{i\ne j}b_i=-b_j$ and
		$\sum_{i\ne j}b_i^2=D^2-b_j^2$. By \eqref{closure:basic}, the
		reciprocal in the denominator is less than $c:=103/100$.
		For $0\le u\le1$, use $z+(c/2)(1-z^2)\le c$ for $|z|\le1$.
		For $1\le u\le5$, use $2zu\le c(1+z^2u^2)$. Thus
		\[
		L_j(u/D)\ge e^{-cu}\quad(0\le u\le1),\qquad
		L_j(u/D)\ge e^{-c(1+u^2)/2}\quad(1\le u\le5).
		\]
		Since $DA>5$ by \eqref{closure:basic}, integration gives
		\begin{equation}\label{closure:radial-integral}
			D^2I_j\ge\int_0^1u e^{-cu}\,du+\int_1^5u e^{-c(1+u^2)/2}\,du
			=\frac{1-e^{-c}}{c^2}-\frac{e^{-13c}}c>0.606>0.59.
		\end{equation}
		For the rational comparison in \eqref{closure:radial-integral},
		use $e^{-c}<35701/100000$ and $e^{-13c}<1/600000$. The positive
		Taylor sum for $e^c$ through degree ten exceeds $100000/35701$
		and $14/5$, while $(14/5)^{13}>600000$. By \eqref{closure:basic},
		we obtain $I_j>0.58$.
		
		Since $L_j(t)\le e^{-tb_j}\le e^{(251/500)t/\|q\|_2}$,
		\eqref{closure:radial-integral} gives
		\begin{equation}\label{closure:lower-tail}
			\nu_j(\{t:Dt<1/2\})
			\le\frac{(1/8)\exp((251/1000)/(D\|q\|_2))}{0.59}<0.213.
		\end{equation}
		The strict numerical comparison follows from $e^x\le(1-x)^{-1}$ for $0\le x<1$.
		
		For the upper tail, \eqref{eq:scaled-log-derivative} implies that
		$L(t)/[(1+Dt)e^{-Dt}]$ is nonincreasing. Consequently, the probability
		measure with density proportional to $tL(t)$ on $[0,A]$, after the
		change of variable $u=Dt$, is stochastically dominated by the
		probability density $u(1+u)e^{-u}/3$ on $[0,\infty)$. Indeed, the
		ratio of the two normalized densities is nonincreasing (and is zero
		beyond $DA$), which gives the comparison of their upper tails.
		If $b_j\ge0$, passing from $L$ to $L_j$ multiplies the density by
		the decreasing function $(1+tb_j)^{-1}$ and preserves the domination.
		If $b_j<0$, then $I_j\ge\int_0^AtL(t)\,dt$ and
		$L_j(t)/L(t)\le1+t/\|q\|_2$. To verify $L_j(t)/L(t)\le1+t/\|q\|_2$, use
		$b_j\ge-\ell/\|q\|_2$ and observe that
		$(1+v)(1-\ell v)\ge1$ for $0\le v\le a$.
		In both cases, the upper-tail comparison gives
		\begin{equation}\label{closure:upper-tail}
			\nu_j(\{t:Dt>5\})
			\le\left(\frac{43}3+\frac{273}{3D\|q\|_2}\right)e^{-5}<0.103.
		\end{equation}
		The constants $43$ and $273$ are obtained by integrating
		$u(1+u)e^{-u}$ and $u^2(1+u)e^{-u}$ over $[5,\infty)$,
		respectively. The strict numerical comparison follows from \eqref{closure:basic}
		and $e^5>148$ (the Taylor sum through degree fourteen suffices).
		Combining \eqref{closure:radial-integral}, \eqref{closure:lower-tail},
		and \eqref{closure:upper-tail}, we obtain
		\begin{equation}\label{closure:mass}
			\nu_j(\{t:1/2\le Dt\le5\})>0.684>17/25,\qquad I_j>0.58.
		\end{equation}
		Equations \eqref{closure:basic} and \eqref{closure:mass} establish
		the hypotheses \eqref{eq:angular-mass-assumptions} and
		\eqref{eq:angular-mass-hypothesis}.
		
		\step{Step 2. A positive lower bound for $\sigma$.}
		For $0\le t\le1$, the logarithmic lower bound used in Step 1 gives
		\[
		\log L(t)\ge-\frac{D^2t^2}{2(1-(251/500)/\|q\|_2)}\ge-0.51t^2,
		\]
		where the last inequality follows from \eqref{closure:basic}.
		Since $e^{-u}\ge1-u$ for $u\ge0$ and $A>1$, we obtain
		\[
		\int_0^A L(t)\,dt\ge\int_0^1(1-0.51t^2)\,dt=0.83,
		\qquad \int_0^A tL(t)\,dt\le3/D^2.
		\]
		The second inequality follows by integrating the upper bound in
		\eqref{eq:scaled-log-derivative} on $[0,\infty)$.
		Write $\widetilde F(t)=F(t/\|q\|_2)$. From \eqref{eq:disk},
		\[
		\left(\operatorname{Im}\frac{q_j}{\|q\|_2}\right)^2
		\le\frac{2\gamma_jm_j}{a}.
		\]
		Indeed, $a^2(\operatorname{Im}q_j)^2\le |q_j|^2-(1-a\operatorname{Re}q_j)^2
		\le2|q_j|(|q_j|-1+a\operatorname{Re}q_j)$. Since
		$\sum_j\gamma_j=\sigma$ and $\sum_jm_j=(n-1)/\|q\|_2$,
		the Cauchy--Schwarz inequality yields
		\[
		\sum_{j=1}^{n-1}\left|\frac{q_j}{\|q\|_2}+b_j\right|
		\le\sigma+\sqrt{\frac{2\sigma(n-1)}{a\|q\|_2}}.
		\]
		All chord factors $1+tb_j$ are at least $\ell>1/2$, and the
		modulus of the corresponding factor of $\widetilde F$ is no
		larger than $1+tb_j$. The telescoping identity for products gives
		\[
		|\widetilde F(t)-L(t)|\le2tL(t)
		\sum_{j=1}^{n-1}\left|\frac{q_j}{\|q\|_2}+b_j\right|.
		\]
		Integrating and using $\int_0^AtL(t)\,dt\le3/D^2$, we obtain
		\begin{equation}\label{closure:primitive-difference}
			\int_0^A|\widetilde F(t)-L(t)|\,dt
			\le\frac6{D^2}\left(\sigma+\sqrt{\frac{2\sigma(n-1)}{a\|q\|_2}}\right).
		\end{equation}
		If $\sigma\le\|q\|_2/[200(n-1)]$, then \eqref{closure:basic},
		$\|q\|_2\le n-1$, and $\sqrt{(1/100)/(499/500)}<501/5000$ give
		\[
		\int_0^A|\widetilde F(t)-L(t)|\,dt
		<\frac{13}2\left(\frac1{200}+\frac{501}{5000}\right)=0.6838.
		\]
		It follows that $|\int_0^A\widetilde F(t)\,dt|>0.1462$.
		On the other hand, $J'=F$ and $|J(a)|\le aP/n$ give
		\[
		\left|\int_0^A\widetilde F(t)\,dt\right|
		=\|q\|_2|J(a)|\le\frac{a\|q\|_2}{n}P<P<0.001
		\]
		by \eqref{closure:retained-input}. Thus
		\begin{equation}\label{closure:sigma-lower}
			\sigma>\frac{\|q\|_2}{200(n-1)}.
		\end{equation}
		
		\step{Step 3. Comparison of angular loss and radial contribution.}
		Define
		\[
		C_j=(m_j^2-b_j^2)_+,\qquad
		\Psi=\sum_{j=1}^{n-1}m_j^2
		\int_0^A t\bigl(L_j(t)-|\widetilde F_j(t)|\bigr)\,dt.
		\]
		By \eqref{eq:disk}, $a^2|q_j|^2-(|q_j|-1)^2\le2A\gamma_j$,
		so $C_j\le2\gamma_j/A$. Also, \eqref{drift:eq:drift-necessary}
		gives
		\[
		\sum_{j=1}^{n-1}m_j^2\int_0^A t|\widetilde F_j(t)|\,dt\ge1-2P.
		\]
		By \eqref{eq:scaled-log-derivative},
		$-L'(t)=t\sum_{j=1}^{n-1}b_j^2L_j(t)$, and hence
		\[
		\sum_{j=1}^{n-1}m_j^2I_j
		=1-P+\sum_{j=1}^{n-1}(m_j^2-b_j^2)I_j
		\le1-P+\sum_{j=1}^{n-1}C_jI_j.
		\]
		Subtracting the two bounds yields
		\begin{equation}\label{closure:cost}
			\Psi\le P+\sum_{j=1}^{n-1}C_jI_j.
		\end{equation}
		
		We now obtain a lower bound for $\Psi$. For $0\le t\le A$, set
		$f_j(t)=t(1-t/A)/(1+tb_j)^2$. Direct expansion gives
		\[
		(1+tb_j)^2-|1-tq_j/\|q\|_2|^2
		=2t\gamma_j+t^2(b_j^2-m_j^2)
		\ge2t\gamma_j(1-t/A).
		\]
		It follows that
		\[
		\frac{|\widetilde F_i(t)|}{L_i(t)}
		\le\exp\left(-\sum_{j\ne i}\gamma_jf_j(t)\right).
		\]
		By \eqref{closure:sigma-lower}, $\sigma>0$. Jensen's inequality for
		the concave function $v\mapsto1-e^{-v}$, with weights
		$\gamma_j/\sigma$ and the omitted weight assigned the value zero, gives
		\[
		1-\frac{|\widetilde F_i(t)|}{L_i(t)}
		\ge\sum_{j\ne i}\gamma_j\frac{1-e^{-\sigma f_j(t)}}{\sigma}
		\ge\sum_{j\ne i}\gamma_j\chi(f_j(t)),
		\]
		where the last inequality uses $\sigma<4$ and the definition of
		$\chi$ in \eqref{non:coefficient}. Multiplying by $t m_i^2 L_i(t)$,
		integrating, and summing over $i$ gives
		\begin{equation}\label{closure:angular-allocation}
			\Psi\ge\sum_{j=1}^{n-1}\gamma_j\int_0^A
			t\chi(f_j(t))\sum_{i\ne j}m_i^2L_i(t)\,dt.
		\end{equation}
		Since $L_i/L_j=(1+tb_j)/(1+tb_i)$ and
		$\sum_{i\ne j}m_i^2=W_j$, the restriction of $\nu_j$ to
		$1/2\le Dt\le5$ in \eqref{closure:mass} shows that the integral
		in \eqref{closure:angular-allocation}, divided by $I_j$, is bounded
		below by the coefficient \eqref{non:coefficient}. For an index
		satisfying the hypotheses of Lemma~\ref{lem:intermediate-charge},
		the same coefficient is written in \eqref{inter:coefficient}.
		Here the bound $\omega_i\le\sqrt{1-\omega_j^2}$ follows from
		\eqref{eq:angular-normalized-data}. Thus the coefficient estimates
		apply simultaneously to all summands of \eqref{closure:angular-allocation}.
		
		We distinguish three cases for an index $j$.
		
		If $m_j\le22/25$, Lemma~\ref{lem:nondominant-charge} and
		$C_j\le2\gamma_j/A$ show that the contribution to
		$\Psi-\sum_j C_j I_j$ is at least $0.0028 I_j\gamma_j$, with strict
		inequality if $\gamma_j>0$. By \eqref{closure:mass} and
		$(n-1)/\|q\|_2^2\le1$, this is at least
		$(3/5000)\gamma_j(n-1)/\|q\|_2^2$.
		
		If $m_j>22/25$ and $C_j=0$, Lemma~\ref{lem:nondominant-charge}
		gives an angular coefficient greater than $0.09W_j$. Since every
		other modulus is at least $\ell>1/2$, we have
		\begin{equation}\label{closure:remaining-square-mass}
			W_j=\frac{\sum_{i\ne j}|q_i|^2}{\|q\|_2^2}
			\ge\frac{n-2}{4\|q\|_2^2}>0.249\frac{n-1}{\|q\|_2^2}.
		\end{equation}
		Together with $I_j>0.58$ in \eqref{closure:mass}, the bound gives
		a contribution at least $(3/5000)\gamma_j(n-1)/\|q\|_2^2$,
		strictly greater when $\gamma_j>0$.
		
		If $m_j>22/25$ and $C_j>0$, then $|q_j|>1$ and
		$a|q_j|>|q_j|-1$, so $(1-a)|q_j|<1$.
		Lemma~\ref{lem:large-loww} excludes $W_j\le7/100$. Also
		$W_j<141/625$ since $m_j>22/25$. Lemma~\ref{lem:intermediate-charge}
		therefore gives a residual coefficient greater than $0.0055W_j$,
		and in particular greater than $0.0045W_j$. Equations
		\eqref{closure:mass} and \eqref{closure:remaining-square-mass}
		give a contribution at least $(3/5000)\gamma_j(n-1)/\|q\|_2^2$,
		with strict inequality when $\gamma_j>0$, because
		$0.0045\cdot0.249\cdot0.58=0.00064989>0.0006$.
		
		By \eqref{closure:sigma-lower}, at least one $\gamma_j$ is positive.
		Summing the three indexwise bounds in \eqref{closure:angular-allocation}
		and using \eqref{closure:sigma-lower}, we obtain
		\begin{equation}\label{closure:net-loss}
			\Psi-\sum_{j=1}^{n-1}C_jI_j
			>\frac3{5000}\frac{n-1}{\|q\|_2^2}\sigma
			>\frac{3\cdot10^{-6}}{\|q\|_2}
			\ge\frac{3\cdot10^{-6}}{n-1}.
		\end{equation}
		Since $P<(n-1)^{-3}\le10^{-6}/(n-1)$ by
		\eqref{closure:retained-input}, the lower bound
		\eqref{closure:net-loss} contradicts \eqref{closure:cost}.
		This completes the proof.
	\end{proof}
	
	\subsection{The intermediate radii}
	\begin{thm}\label{lem:uniform-inner-bridge}
		Let $p$ have degree $n$, with all its zeros in the closed unit disk,
		and let its simple marked zero satisfy \eqref{eq:overview-level}.
		For every $n\ge1401$, each of the following ranges is impossible:
		\[
		\begin{array}{c|c}
			a\text{ range}&E\text{ upper bound}\\\hline
			{[1/10,1/5]}&3\\
			{[1/5,19/40]}&53/10\\
			{[19/40,1/2]}&461/50
		\end{array}
		\]
		There is no upper degree restriction or minimal-enclosing-disk
		hypothesis. 
	\end{thm}
	
	\begin{proof}
		For the scalar estimates, write $r_j=|q_j|$, $\rho_j=|a+hq_j|$, and
		$g_j=r_j-1+a\operatorname{Re}q_j\ge0$.
		The reflected product bound \eqref{eq:input-reflected-product} gives
		\begin{equation}\label{bridge:eq:bridge-reflection}
			\sum_j\log \rho_j\ge\log(1+{(n-1)}(1-a)).
		\end{equation}
		By \eqref{eq:entropy-sum}, $E=\sum_j\phi(r_j-1)$.
		Use the following fixed constants in the three radius ranges:
		\begin{equation}\label{bridge:eq:bridge-constants}
			\begin{array}{c|ccccc}
				{[a_-,a_+]}&\varepsilon&R&Y&L&z_0\\\hline
				{[1/10,1/5]}&3&6&57/56&7&14\\
				{[1/5,19/40]}&53/10&9&183/175&13/2&56\\
				{[19/40,1/2]}&461/50&14&1569/1400&13/2&2527/8
			\end{array}
		\end{equation}
		Here $z={(n-1)}a^2\ge z_0$, $\E r^2\le Y$, and
		$\sum_j\log \rho_j\ge L$.
		To check the second-moment bound, note that
		$\phi(R-1)>\varepsilon$ for the displayed radii. Hence all $r_j<R$,
		and monotonicity of $x^2/\phi(x)$ gives
		\[
		\sum_j(r_j-1)^2\le\frac{(R-1)^2}{\varepsilon}E
		\le(R-1)^2.
		\]
		Dividing by $n-1\ge1400$ gives the three bounds $s\le Y$ in \eqref{bridge:eq:bridge-constants}.
		The radius comparisons require only $e^2>6$, $e^{5/2}>9$, and $e^3>14$.
		For the reflection floor use
		$e^7<(87/32)^7<1121$ and
		$e^{13/2}<(87/32)^6(33/20)<701$.
		
		\step{Step 1. A lower bound for the angular defect.}
		Use the same set $B=\{j:r_j\le2\}$ in every range, and write
		$E_T=\sum_{j\notin B}\phi(r_j-1)$.
		The monotonicity of the entropy ratios used in \eqref{eq:low-entropy-radius-variance} gives
		\begin{equation}\label{bridge:eq:bridge-tail}
			\sum_{j\in B}(r_j-1)^2\le\frac{10}{3}(E-E_T),\qquad
			\sum_{j\notin B}r_j\le\frac{20}{3}E_T,\qquad
			\sum_{j\notin B}\log \rho_j\le\frac52 E_T.
		\end{equation}
		For the first two inequalities in \eqref{bridge:eq:bridge-tail}, use $\log2<7/10$ and evaluate the increasing
		ratio $(r-1)^2/\phi(r-1)$ and decreasing ratio $r/\phi(r-1)$ at $r=2$.
		For the third inequality in \eqref{bridge:eq:bridge-tail}, $\rho_j\le a+(1-a^2)r_j\le r_j+1/(4r_j)$.
		The ratio
		$\log(r+1/(4r))/\phi(r-1)$ decreases for $r>1$:
		its numerator divided by $r-1$ decreases, and its denominator
		$\phi(r-1)/(r-1)$ increases.
		At $r=2$ it is less than $5/2$, because
		$e^5>148>289/2=(17/8)^2 2^5$.
		
		The disk identity
		\[
		(r_j-1)^2+2g_j-a^2r_j^2
		=\frac{\rho_j^2-1}{h}\ge2\log \rho_j
		\]
		and $\sum_{j\in B}r_j^2\ge {(n-1)}-2\sum_{j\notin B}r_j$ now imply,
		after any one deletion,
		\begin{align*}
			\sum_{j\in B,\ j\ne i}g_j
			&\ge\frac z2-\frac{20}{3}a^2E_T
			-\frac53(E-E_T)+(L-\tfrac52E_T)_+-(1+2a_+)\\
			&\ge \beta(E)z+\eta(E),
		\end{align*}
		where the second line uses $a^2=z/{(n-1)}\le z/1400$ and $E_T\le E$, and
		\begin{equation}\label{bridge:eq:bridge-beta-eta}
			\beta(E)=\frac12-\frac E{210},\qquad
			\eta(E)=
			\begin{cases}
				L-(1+2a_+)-\tfrac52E,&0\le E\le2L/5,\\
				-\tfrac53E-(1+2a_+)+\tfrac23L,&E\ge2L/5.
			\end{cases}
		\end{equation}
		Indeed the remaining minimization over $0\le E_T\le E$ is
		\[
		\min\left\{\frac53E_T+(L-\tfrac52E_T)_+\right\}
		=\begin{cases}L-5E/6,&E\le2L/5,\\2L/3,&E\ge2L/5.\end{cases}
		\]
		This is why the degree variable is retained in the term $\beta(E)z$.
		
		\step{Step 2. A uniform estimate for the deleted products.}
		Put $v=8L/9$, $\delta=a_+/(1+a_+)$, and
		$j(t)=t(1-t)/(1+t)^2$.
		The exact squared chord identity, with
		$\epsilon_j=1-|\zeta_j|^2$, gives
		\[
		(1+t(r_j-1))^2-|1-atq_j|^2
		=2t(1-t)g_j+t^2r_j^2\epsilon_j.
		\]
		The scalar reflection comparison
		\begin{equation}\label{bridge:eq:bridge-scalar}
			\phi(t(r-1))+\frac{t^2r^2\epsilon}{2(1+t(r-1))^2}
			\ge\frac89t^2\log|a+(1-a^2)q|
		\end{equation}
		therefore yields the singly deleted upper bound
		\begin{equation}\label{bridge:eq:bridge-deleted}
			|F_i(at)|\le
			\exp\{\delta t-vt^2-[\beta(E)z+\eta(E)]j(t)\}.
		\end{equation}
		To verify \eqref{bridge:eq:bridge-scalar}, set $r=|q|$ and
		$\epsilon=1-|a-1/q|^2\ge0$. If $r\le1$, then
		$1+t(r-1)\le1$ and $\log|a+hq|\le r^2\epsilon/2$ by
		\eqref{eq:reflected-factor-square}. If $r\ge1$, the integral
		representation of $\phi$ gives $\phi(t(r-1))\ge t^2\phi(r-1)$,
		while $r/(1+t(r-1))\ge1$. In this case,
		\eqref{eq:scalar-reflected-entropy}, together with
		$|a+hq|^2=1+hr^2\epsilon\le1+r^2\epsilon$, gives
		\[
		\frac89\log|a+hq|
		\le\phi(r-1)+\frac\epsilon2.
		\]
		Multiplication by $t^2$ proves \eqref{bridge:eq:bridge-scalar}.
		Deleting the reflection term costs at most $t(1-\ell)$,
		since
		$\log\rho_i\le h(r_i-\ell)$ and $(8/9)ht^2\le t$.
		The bounded angular denominator is at most $(1+t)^2$; this proves
		\eqref{bridge:eq:bridge-deleted}.
		
		Using \eqref{eq:firstibp}, $|J(a)|\le aP/n$, and
		$|F(a)|\le e^{-v}$ from \eqref{eq:overview-endpoint} and \eqref{bridge:eq:bridge-reflection} gives the necessary inequality
		\begin{equation}\label{bridge:eq:bridge-master}
			1\le a_+e^{-E}+e^{-v}
			+Yz\int_0^1t
			\exp\{\delta t-vt^2-[\beta(E)z+\eta(E)]j(t)\}\,dt.
		\end{equation}
		For fixed $z$, the right side of \eqref{bridge:eq:bridge-master} is convex in $E$ on each
		of the two intervals separated by $2L/5$: by \eqref{bridge:eq:bridge-beta-eta},
		$\beta$ and $\eta$ are affine there,
		and $Y$ is the fixed row constant. Thus only
		\[
		E=0,\qquad E=2L/5,\qquad E=\varepsilon
		\]
		need to be checked in each radius row.
		
		\step{Step 3. Uniform integral bounds for $z\ge z_0$.}
		Fix one of the nine entropy values specified in Step 2 and write
		$\beta=\beta(E)$, $\eta=\eta(E)$, and
		$\theta=\beta+\min(0,\eta)/z_0>0$.
		Use $p=1/20$, $b=19/20$, and
		$k_p=(1-p)/(1+p)^2=380/441$.
		On $[0,p]$, $j(t)\ge k_p t$ and
		$zt e^{-\theta z k_pt}\le1/(e\theta k_p)$. Hence its contribution
		in \eqref{bridge:eq:bridge-master} is at most
		\begin{equation}\label{bridge:eq:bridge-early}
			\frac{Yp}{\theta k_p}\exp(\delta p-1).
		\end{equation}
		On $[b,1]$, $j(t)\ge b(1-t)/4$; extending the exponential
		integral in $1-t$ to infinity gives the upper bound
		\begin{equation}\label{bridge:eq:bridge-late}
			\frac{4Y}{\theta b}\exp(\delta-vb^2).
		\end{equation}
		For $[p,b]$, use the thirty fixed panels with endpoints
		\[
		t_k=\frac{5+3k}{100},\qquad k=0,\ldots,30.
		\]
		On a panel $[l,r]$, put
		\[
		m=\min\{j(l),j(r)\},\qquad z_*=
		\max\{z_0,1/(\beta m)\}.
		\]
		The minimum occurs at an endpoint because $j$ has a single maximum
		at $1/3$. Since $\beta z+\eta>0$ throughout $z\ge z_0$, one may
		replace $j(t)$ by $m$. The exact maximum of
		$z e^{-\beta m z}$ on $[z_0,\infty)$ is at $z_*$.
		Integrating the remaining Gaussian factor exactly gives the panel bound
		\begin{equation}\label{bridge:eq:bridge-panel}
			\frac{Yz_*}{2v}\exp\{\delta r-(\beta z_*+\eta)m\}
			\{e^{-vl^2}-e^{-vr^2}\}.
		\end{equation}
		The bounds \eqref{bridge:eq:bridge-early}--\eqref{bridge:eq:bridge-panel} hold for every $z\ge z_0$; no finite sampling of the degree or radius is involved.
		
		Adding \eqref{bridge:eq:bridge-early}, the thirty values in
		\eqref{bridge:eq:bridge-panel}, \eqref{bridge:eq:bridge-late}, and the two endpoint
		terms in \eqref{bridge:eq:bridge-master} gives the following strict rational
		upper bounds:
		\begin{equation}\label{bridge:eq:bridge-totals}
			\begin{array}{c|ccc}
				a\text{ range}&E=0&E=2L/5&E=\varepsilon\\\hline
				{[1/10,1/5]}&676/1000&895/1000&927/1000\\
				{[1/5,19/40]}&889/1000&687/1000&979/1000\\
				{[19/40,1/2]}&643/1000&189/1000&185/1000
			\end{array}
		\end{equation}
		Every entry of \eqref{bridge:eq:bridge-totals} is less than one, so the convexity in Step 2 contradicts
		\eqref{bridge:eq:bridge-master} on the full asserted ranges.
		The verification program bounds the exponential on each of the thirty panels
		by rational Taylor estimates with outward rounding to 160 binary places.
		Only the integration variable is subdivided.
	\end{proof}
	
	\subsection{The parameter exclusions}\label{sec:exclusion-summary}
	
	We summarize the exclusions in terms of the parameters $a,s,E,D,W$
	and $E_0$ defined in Section~\ref{sec:notation}.
	
	\begin{lem}\label{lem:overview-exclusions}
		Under the normalization in Lemma~\ref{lem:normalize}, none of the
		following ranges is possible:
		\begin{enumerate}
			\item $0<a\le1/10$; if $21\le n\le80$, also $a\le1667/5000$
			or $s\le21/20$; if $81\le n\le251$, also $a\le6/25$.
			\item $n\ge81$, $a\ge6/25$, and $D\ge9/5$.
			\item $(n-1)a^2\ge120$, $E\le5/2$; or
			$(n-1)a^2\ge236$, $E\le5$.
			\item $E\le E_0$ when $n\ge501$, $a\ge1/2$, or when
			$n\ge251$, $a\ge11/12$.
			\item $n\ge101$, $W\le1/25$, and
			$(1-a)\max_{1\le j\le n-1}|q_j|\le1$; the bound on $W$ may be
			increased to $7/100$ if $n\ge1001$.
			\item $n\ge1001$ and $499/500\le a<1$.
			\item $n\ge1401$ and any one of the following:
			$1/10\le a\le1/5$, $E\le3$;
			$1/5\le a\le19/40$, $E\le53/10$;
			$19/40\le a\le1/2$, $E\le461/50$.
			\item $n\ge21$, $(n-1)(1-a)\le1/100$, and
			$4(s-1)\ge6(n-1)(n-2)(1-a)$.
			In addition, the range $0<1-a\le1/[20(n-1)^2]$ is excluded
			for every $n\ge7$.
		\end{enumerate}
	\end{lem}
	
	\begin{proof}
		Assertion~(1) follows from Lemmas~\ref{lem:small-radius}
		and~\ref{lem:variance-cut}. Assertion~(3) is
		Lemma~\ref{lem:uniform-low-entropy}. Assertion~(4) follows from
		Lemma~\ref{lem:unified-large-product}; assertion~(5) follows from
		Lemmas~\ref{lem:dominant-excess} and~\ref{lem:large-loww}; assertion~(6)
		is Lemma~\ref{lem:analytic-boundary-closure}; assertion~(7) is
		Theorem~\ref{lem:uniform-inner-bridge}. Assertion~(8) is established
		in Corollary~\ref{cor:explicit-boundary}.
		
		It remains to prove assertion~(2). Suppose $n\ge81$, $a\ge6/25$, and
		$D\ge9/5$. Equation \eqref{eq:scaled-radial-data} gives $aD<1$,
		so $a<5/9$. By \eqref{eq:scaled-log-derivative},
		\[
		L(t)\le(1+9t/5)e^{-9t/5},\qquad
		P=L(A)\le(1+9A/5)e^{-9A/5}.
		\]
		The radial majorant in \eqref{eq:scaled-weighted-chord} bounds the
		integral term of \eqref{eq:firstibp} by $\int_0^A tL(t)\,dt$.
		Moreover, since $a(9/5)^2<3$ and
		$(v^2+3v+3)/(1+v)\ge3$ for $v\ge0$, direct integration gives
		\[
		aP\le\int_A^\infty t(1+9t/5)e^{-9t/5}\,dt.
		\]
		By \eqref{eq:overview-endpoint} and $0\le x\le1$,
		\[
		|F(a)|\le[1+80(1-(5/9)^2)(1-5/18)]^{-8/9}<1/20.
		\]
		Substituting the endpoint and radial bounds into \eqref{eq:firstibp}
		yields
		\begin{equation}\label{eq:overview-large-variance}
			1\le\frac1{20}+\int_0^\infty t(1+9t/5)e^{-9t/5}\,dt
			=\frac1{20}+\frac{25}{27}<1.
		\end{equation}
		This contradiction proves assertion~(2).
	\end{proof}
	
	The following bounds from assertions~(4)--(6) enter the degree
	reduction and the exclusion tables in Section~\ref{sec:overview}.
	
	For $a\ge1/2$, Lemma~\ref{lem:angular-entropy-unified} gives
	\begin{equation}\label{eq:overview-entropy-product}
		|F_j(at)|\le2\exp\left\{-\frac{t^2 E}{1+a(1-t)}
		-\frac{a^2t(1-t)}2[n-2-C(t)E]\right\},
	\end{equation}
	where $C(t)=\max\{10,6+8t\}$, and $C(t)=6$ may be used if
	$a\ge11/12$. Combining \eqref{eq:overview-entropy-product} with
	\eqref{eq:overview-first}, $|F(a)|\le P=e^{-E}$, and $|\mu|\le1$ yields
	\begin{equation}\label{eq:overview-entropy-master}
		1\le2e^{-E}+2a^2(n-1)s\int_0^1t\exp\left\{-\frac{t^2E}{1+a(1-t)}
		-\frac{a^2t(1-t)}2[n-2-C(t)E]\right\}\,dt.
	\end{equation}
	The bounds \eqref{eq:low-entropy-radius-variance} and
	\eqref{eq:large-product-unified-totals} give the contradiction in
	Lemma~\ref{lem:unified-large-product}.
	
	For a reciprocal $Q=q_{j_0}$ of maximal modulus $R=|Q|$, use
	$\nu,B,K$ from Lemma~\ref{lem:centered-primitive}. If $R>3$,
	\eqref{eq:centered-dominant} gives
	\begin{equation}\label{eq:overview-dominant}
		|n\nu-Q|\left(1-\frac B{K^2}\right)
		\le3[(n-1)s]^{3/2}e^{1-R}+\frac{2B(n-1)|\nu|R}{K^3}.
	\end{equation}
	For $n\ge101$, $W\le1/25$, and $(1-a)R\le1$, the proof of
	Lemma~\ref{lem:dominant-excess} reduces \eqref{eq:overview-dominant}
	to the incompatible inequalities
	\[
	\frac12\le X,\qquad \frac{11}{240}X<10^{-8},
	\qquad X=\sum_{j\ne j_0}(|q_j|-\ell).
	\]
	The sharper bound \eqref{loww:sharp-radial} gives the extension to
	$W\le7/100$ in Lemma~\ref{lem:large-loww}.
	
	For the near-boundary range $n\ge1001$, $499/500\le a<1$, define
	\begin{equation}\label{eq:overview-net-loss}
		\begin{aligned}
			\mathcal A={}&a^2\sum_{j=1}^{n-1}|q_j|^2\int_0^1
			t\bigl(H_j(t)-|F_j(at)|\bigr)\,dt\\
			&-\sum_{j=1}^{n-1}\bigl(a^2|q_j|^2-(|q_j|-1)^2\bigr)_+
			\int_0^1tH_j(t)\,dt.
		\end{aligned}
	\end{equation}
	Under the change of variable $t\mapsto At$, the expression in
	\eqref{eq:overview-net-loss} equals $\Psi-\sum_{j=1}^{n-1}C_jI_j$
	from the proof of Lemma~\ref{lem:analytic-boundary-closure}.
	By \eqref{closure:cost}, $\mathcal A\le P$. On the other hand,
	\eqref{closure:net-loss} gives $\mathcal A>3\cdot10^{-6}/(n-1)$.
	Since $P<(n-1)^{-3}$ by \eqref{closure:retained-input}, we obtain
	\begin{equation}\label{eq:overview-angular-contradiction}
		\mathcal A\le P<\frac1{(n-1)^3}
		\le\frac{10^{-6}}{n-1}<\frac{3\cdot10^{-6}}{n-1}<\mathcal A.
	\end{equation}
	For assertion~(8), Corollary~\ref{cor:explicit-boundary} uses the
	translated coefficient identities and Newton's inequalities to prove
	$4(s-1)<6(n-1)(n-2)(1-a)$ in the stated degree and width range.
	
	\subsection{Reduction to a bounded range of degrees}
	
	We complete the proof of Lemma~\ref{lem:degrees} by combining the
	analytic exclusions with the interval verification. Only the degrees
	$21\le n\le80$ will remain.
	
	\begin{proof}[Proof of Lemma~\ref{lem:degrees}]
		\step{Step 1. Degrees $2\le n\le20$.}
		Lemma~\ref{lem:overview-small-degrees} excludes $2\le n\le5$.
		For $6\le n\le13$, the tests in Appendix~\ref{cert:S.L} use
		\eqref{eq:J} and \eqref{eq:extint} under \eqref{eq:overview-level}.
		For $14\le n\le20$, they also use the lower bound
		$P\ge n/[(1+a^2)(1+a)^{n-3}]$ in \eqref{eq:range}, which is valid
		with repeated unmarked zeros by the proof of Lemma~\ref{lem:normalize}.
		For $n=10$, the near-boundary part of the partition satisfies
		$1-a\le1/100$ and $s\le11/10$; for $11\le n\le20$ it satisfies
		$1-a\le1/200$ and $s\le11/10$. Each part has $n(1-a)\le1/10$,
		and is excluded by Corollary~\ref{cor:regular-corners-uniform}.
		Appendix~\ref{cert:S.L} verifies the exact containments of the
		near-boundary pieces and excludes the complement by subdividing
		closed parameter boxes. For $n=18,19,20$, the subdivision gives the following counts
		\[
		\begin{array}{c|rrr}
			n&18&19&20\\ \hline
			\text{Cells}&55{,}885&96{,}520&231{,}788\\
			\text{Terminal cells}&27{,}955&48{,}273&115{,}907
		\end{array}
		\]
		Every terminal cell passes a strict exclusion test in
		Appendix~\ref{cert:S.L}. Hence no normalized configuration exists
		for $2\le n\le20$.
		
		\step{Step 2. A degree-independent bound for the radial variance.}
		For $n\ge81$ and $a\ge6/25$, assertion~(2) of
		Lemma~\ref{lem:overview-exclusions}, proved in
		\eqref{eq:overview-large-variance}, gives $D<9/5$.
		For $n\ge251$, Lemma~\ref{lem:small-radius} gives $a>1/10$,
		and $aD<1$ by \eqref{eq:scaled-radial-data}. In particular,
		the radial parameter $D$ is bounded independently of the degree.
		The estimates in Appendices~\ref{cert:S.G}, \ref{cert:S.M},
		\ref{cert:S.H}, \ref{cert:S.U}, and \ref{cert:S.B} are formulated
		in terms of the bounded radial parameters and the product or angular
		constraints from \eqref{eq:overview-entropy-master},
		\eqref{eq:overview-dominant}, and \eqref{eq:overview-angular-contradiction}.
		
		\step{Step 3. Degrees $n\ge1401$.}
		Lemma~\ref{lem:small-radius} excludes $a\le1/10$.
		For $1/10<a\le1/2$, Theorem~\ref{lem:uniform-inner-bridge} excludes
		$E\le3$, $E\le53/10$, and $E\le461/50$ on
		$[1/10,1/5]$, $[1/5,19/40]$, and $[19/40,1/2]$, respectively.
		The complementary entropy ranges are excluded by the forty-five
		indexed rows of Appendix~\ref{cert:S.B}, whose estimates hold uniformly
		on the specified degree intervals, including the unbounded interval.
		
		For $1/2<a<1$, Lemma~\ref{lem:unified-large-product} gives $E>E_0$.
		If $499/500\le a<1$, Lemma~\ref{lem:analytic-boundary-closure}
		excludes the entire remaining range. If $1/2<a<499/500$,
		Appendix~\ref{cert:S.U} excludes the complementary small-product
		range by uniform interval estimates. Thus no upper degree cutoff is
		required in either radius range.
		
		\step{Step 4. Degrees $251\le n\le1400$.}
		Appendix~\ref{cert:S.M} treats the middle annulus using closed
		intervals in $1/\sqrt{n-1}$, and Appendix~\ref{cert:S.H} treats the
		outer ranges. The interval lists extend through $n=1401$ and hence
		cover the required degrees. The middle-annulus test uses
		\[
		\sum_{j=1}^{n-1}\log|a+hq_j|
		\ge\log[1+(n-1)h(1-a/2)],
		\]
		which follows from \eqref{eq:ref} and $x\le1$.
		The four outer ranges in Appendix~\ref{cert:S.H} start at the radii
		$0.5,0.925,0.925,0.96$, respectively.
		Lemma~\ref{lem:unified-large-product} excludes $E\le E_0$ in each
		range: the first has $n\ge501$, while the other ranges have $n\ge251$
		and $a\ge11/12$. In the high-radius small-product ranges,
		Theorem~\ref{lem:uniform-outer-drift} gives $D\ge2/5$ and $\sigma<4$.
		Appendices~\ref{cert:S.H} and~\ref{cert:S.U} exclude the remaining
		ranges outside Lemma~\ref{lem:analytic-boundary-closure}.
		The exact degree, radius, and entropy containments are specified in
		Appendices~\ref{cert:S.M}, \ref{cert:S.H}, and \ref{cert:S.U}.
		
		\step{Step 5. Degrees $81\le n\le250$.}
		Lemma~\ref{lem:small-radius} excludes $a\le6/25$.
		Lemma~\ref{lem:uniform-low-entropy} excludes $E\le5/2$ for
		$201\le n\le251$, $a\ge0.9$, and for $151\le n\le201$,
		$a\ge0.94$, since $(n-1)a^2\ge120$ on both ranges.
		Lemma~\ref{lem:dominant-excess} excludes $W\le1/25$ and
		$(1-a)\max_j|q_j|\le1$ for $n\ge101$.
		Appendix~\ref{cert:S.G} covers the remaining parameter boxes.
		For $91\le n\le251$, the verification
		uses $2{,}137$ common calls and $6{,}543$ supplementary calls.
		For $81\le n\le90$, there are $134$ middle and $14$ boundary cells
		per degree after the common calls, with two cells subdivided into
		sixteen each. Thus $10(134+14-2+32)=1{,}780$ further calls suffice.
		Appendix~\ref{cert:S.G} verifies coverage of all closed endpoints
		and all degree indices.
		
		Steps 3--5 exclude every $n\ge81$, and Step 1 excludes every
		$2\le n\le20$. Therefore a normalized configuration can exist only
		for $21\le n\le80$, as asserted.
	\end{proof}

	\section{A Newton inequality near the boundary}\label{sec:single-newton-boundary}
	
	Throughout this section, assume $0<a<1$, $n\ge7$, and
	$\E|q|=1$. We use the notation of Section~\ref{sec:notation}.
	Set $\delta=1-a$ and write
	\[
	R_j={(1+a)}|q_j|-1,\qquad Q_j={(1+a)}q_j-1=R_j-\eta_j+i\tau_j,
	\qquad V_i={(1+a)}d_i-1.
	\]
	The lower bound $|q_j|\ge\ell$ in \eqref{eq:disk} gives
	$R_j\ge0$. Since $\eta_j=(1+a)(|q_j|-\operatorname{Re}q_j)$,
	we have $\eta_j\ge0$, $\E R=a$, and $\E\eta=(1+a)(1-x)$.
	For the cubic coefficient estimates in this section, set
	$C_3=(n-1)^2/((n-2)(n-3))$.
	The cases $k=1,2,3$ of \eqref{eq:translated-coefficients} give
	\begin{equation}\label{eq:newton-coefficients}
		\widehat e_1(Q)=1+2\widehat e_1(V),\qquad
		\widehat e_2(Q)-\widehat e_3(Q)=2\widehat e_1(V)-4\widehat e_3(V).
	\end{equation}
	By the definition of $R_j$, $\E R^2=a^2+(1+a)^2(s-1)$.
	The upper bound for $s$ in \eqref{eq:sharp-second} therefore gives
	\begin{equation}\label{eq:newton-radial-second}
		b:=\widehat e_2(R)=a^2-\frac{{(1+a)}^2(s-1)}{n-2}
		\ge\frac{2({(n-1)}a-1)}{{(n-1)}(n-2)}.
	\end{equation}
	
	\begin{lem}\label{lem:newton-combined}
		Suppose $\E R=a\ge2/3$, $\E\eta=d$, $(\E|\tau|)^2\le w^2$,
		and $\E\tau^2\le T$. Then
		\begin{equation}\label{eq:newton-combined}
			\operatorname{Re}(\widehat e_2(Q)-\widehat e_3(Q))
			\ge \widehat e_2(R)-\widehat e_3(R)-\mathcal E,
		\end{equation}
		where
		\[
		\mathcal E=\frac{2{(n-1)}a d}{n-2}
		+\frac{3(n-1)^2(ad^2+dw^2)+((3a-1){(n-1)}+2)T}{(n-2)(n-3)}.
		\]
	\end{lem}
	\begin{proof}
		First replace $Q_j$ by $R_j+i\tau_j$ and write $\gamma=\E\tau$.
		Expanding the second and third normalized elementary symmetric
		functions shows that the difference between
		$\operatorname{Re}(\widehat e_2(R+i\tau)-\widehat e_3(R+i\tau))$
		and $\widehat e_2(R)-\widehat e_3(R)$ equals
		\[
		\frac{{(n-1)}C\gamma^2-6{(n-1)}\gamma\E(R\tau)+6\E(R\tau^2)-C\E\tau^2}
		{(n-2)(n-3)},\qquad C=(3a-1){(n-1)}+2.
		\]
		The Cauchy--Schwarz inequality gives
		$|\E(R\tau)|^2\le a\E(R\tau^2)$. Hence the first three
		terms in the numerator have sum at least
		\[
		6\left(\sqrt{\E(R\tau^2)}
		-\frac{(n-1)\sqrt a}{2}|\gamma|\right)^2
		+(n-1)\left(C-\frac32(n-1)a\right)\gamma^2\ge0,
		\]
		where the last inequality follows from
		$2C-3(n-1)a=(3a-2)(n-1)+4\ge0$.
		The imaginary contribution is therefore bounded below by
		$-CT/((n-2)(n-3))$.
		
		Now substitute $Q_j=R_j-\eta_j+i\tau_j$.
		In $\operatorname{Re}(\widehat e_2(Q)-\widehat e_3(Q))$,
		the additional terms containing $R_iR_j\eta_k$,
		$\eta_i\eta_j$, and $\eta_i\eta_j\eta_k$ are nonnegative.
		The possible negative contributions contain $R_i\eta_j$,
		$R_i\eta_j\eta_k$, or $\eta_i\tau_j\tau_k$.
		Enlarge each sum over distinct indices to the corresponding
		unrestricted sum of nonnegative terms, using absolute values
		for the $\tau$ factors. The three losses are at most
		\[
		\frac{2(n-1)ad}{n-2},\qquad
		3C_3ad^2,\qquad 3C_3d(\E|\tau|)^2,
		\]
		respectively. Adding the bound for the imaginary contribution
		and using $(\E|\tau|)^2\le w^2$ proves
		\eqref{eq:newton-combined}.
	\end{proof}
	
	The proof of the next proposition bounds the two errors in
	\eqref{eq:newton-coefficients} in terms of the same nonnegative
	quantity $\delta\E|V|^2+\operatorname{Re}\E V$.
	Keeping this quantity until the errors are combined is needed
	for the boundary estimate.
	
	\begin{prop}[Analytic Newton gap]\label{prop:analytic-newton-gap}
		Let $n\ge7$ and $0<\varepsilon={(n-1)}\delta\le7/100$. Define
		\begin{align}
			f(\varepsilon)&=\left(3-12\varepsilon-\frac35\varepsilon^2\right)^{-1},
			\label{eq:gap-f}\\
			\Phi_n(\varepsilon,b)&=\varepsilon\left[
			f\left(10+\frac{24}{n-3}+\frac2{(n-1)}\right)
			+12f^2\frac{n-2}{n-3}(1+7\varepsilon)b
			+4f^3\frac{(n-2)^2}{{(n-1)}(n-3)}\varepsilon^2b^2\right].
			\label{eq:gap-phi}
		\end{align}
		Every exact-level interior configuration satisfies
		\begin{equation}\label{eq:analytic-newton-gap}
			1-b/a<\Phi_n(\varepsilon,b).
		\end{equation}
		In \eqref{eq:gap-phi}, $f=f(\varepsilon)$. The function $\Phi_n$ is nondecreasing in each of $\varepsilon,b\ge0$
		on the stated range.
	\end{prop}
	\begin{proof}
		Since $\delta=\varepsilon/(n-1)$, the assumption
		$0<\varepsilon\le7/100$ implies $a>2/3$. Thus
		Lemma~\ref{lem:newton-combined} applies.
		Set $A=\E|V|^2$, $\E V=-u+i\beta$, $d=(1+a)(1-x)$,
		and $c=\E|\operatorname{Re}V|$. We first establish
		\begin{equation}\label{eq:common-defect}
			c\le\delta A-u,\qquad u=(\delta+d)/2,\qquad
			(\E|\tau|)^2\le2{(1+a)}d-d^2,\qquad T:=\E\tau^2\le2{(n-1)}a d,
			\qquad \beta^2\le {(1+a)}d/2.
		\end{equation}
		Indeed, the disk condition $|z_i|\le1$ and
		$z_i=a-(1+a)/(1+V_i)$ imply
		$2\operatorname{Re}V_i\ge-\delta|V_i|^2$.
		Since $|t|=t+2(-t)_+$ for real $t$, averaging gives
		$c\le-u+\delta A$. The first identity in
		\eqref{eq:newton-coefficients} gives
		$2u=1-a+d=\delta+d$ and $\E\tau=2\beta$.
		Furthermore,
		\[
		\tau_j^2=2(R_j+1)\eta_j-\eta_j^2.
		\]
		By Cauchy--Schwarz applied to
		$\sqrt{\eta_j}\sqrt{2(R_j+1)-\eta_j}$,
		we obtain $(\E|\tau|)^2\le d[2(1+a)-d]$.
		The first bound in \eqref{eq:peak} gives $R_j+1\le(n-1)a$,
		so $\E\tau^2\le2(n-1)ad$. Finally,
		$4\beta^2\le(\E|\tau|)^2\le2(1+a)d$.
		This proves \eqref{eq:common-defect}. In particular,
		$u\le\delta A$ and $d+\delta\le2\delta A$.
		By \eqref{eq:boundary-deficit}, $1-x\le(n-1)(1-a)=\varepsilon$.
		
		\step{Step 1. Couple the raw second moment to $b$.}
		The case $k=2$ of \eqref{eq:translated-coefficients}, together with
		$(n-2)\widehat e_2(V)=(n-1)(\E V)^2-\E V^2$ and the analogous
		identity for $Q$, gives
		\begin{equation}\label{eq:newton-raw-second-identity}
			3A={(n-1)}-2nu+{(n-1)}u^2-{(n-1)}\beta^2-\operatorname{Re}\E Q^2+6\E(\operatorname{Re} V)^2.
		\end{equation}
		The second inequality in \eqref{eq:peak} yields
		$|V_i|\le(1+a)(n-1)/2+1\le n$.
		By \eqref{eq:common-defect} and $1-x\le\varepsilon$,
		we have $u\le13\varepsilon/12<2/25$,
		$T\le4(n-1)\varepsilon\le7(n-1)/25$, and
		$\operatorname{Re}\E Q^2\ge-T$.
		Also $\E(\operatorname{Re}V)^2\le nc\le n\delta A$.
		Substitution into \eqref{eq:newton-raw-second-identity} gives
		$(3-6n\delta)A\le(n-1)(1+u^2)+T$. Since
		$n/(n-1)\le7/6$, we conclude that
		\begin{equation}\label{eq:newton-preliminary-A}
			\frac{251}{100}A\le\frac{804}{625}(n-1),\qquad
			A\le\frac{3216}{6275}(n-1)<\frac35(n-1).
		\end{equation}
		For a sharper estimate, note that
		$\operatorname{Re}Q_j^2=R_j^2-(4R_j+2)\eta_j+2\eta_j^2$.
		Using $\max R_j\le(n-1)a-1$ from \eqref{eq:peak} and
		$\E R^2=(n-1)a^2-(n-2)b$ from \eqref{eq:newton-radial-second},
		we obtain
		\[
		\operatorname{Re}\E Q^2\ge {(n-1)}a^2-(n-2)b-(4{(n-1)}a-2)d.
		\]
		Substitution into \eqref{eq:newton-raw-second-identity} gives
		\[
		\begin{split}
			3A&\le (n-2)b+(n-2)\delta-{(n-1)}\delta^2
			+[3(n-2)-4{(n-1)}\delta]d+{(n-1)}(\delta+d)^2/4+6n\delta A\\
			&\le (n-2)b+12{(n-1)}\delta A+{(n-1)}\delta^2A^2.
		\end{split}
		\]
		By \eqref{eq:newton-preliminary-A}, the last quadratic term is at most
		$\frac35\varepsilon^2 A$. Dividing by
		$3-12\varepsilon-\frac35\varepsilon^2>0$ gives
		\begin{equation}\label{eq:raw-moment-coupling}
			A\le f(\varepsilon)(n-2)b,
			\qquad f(\varepsilon)\le15/32.
		\end{equation}
		In this range ${(n-1)}a>2$, so \eqref{eq:newton-radial-second} gives $b>0$;
		also $b\le1$ by $s\ge1$.
		
		\step{Step 2. Keep the two losses together.}
		Newton's inequality $\widehat e_3(R)\le b^2/a$,
		\eqref{eq:newton-coefficients}, and Lemma~\ref{lem:newton-combined} give
		\begin{equation}\label{eq:combined-signed-gap}
			b(1-b/a)\le\mathcal E-2u+4\mathcal T,
		\end{equation}
		where $\mathcal T$ is an upper bound for $|\operatorname{Re} \widehat e_3(V)|$.
		The two linear terms in $\mathcal E$ combine exactly, because
		$(n-3)+[(3a-1){(n-1)}+2]=3a{(n-1)}$. Using \eqref{eq:common-defect},
		\[
		\mathcal E\le6C_3a^2d+3C_3(2+3a)d^2.
		\]
		Since $|V_i|\le\sqrt{(n-1)A}$, the third Newton identity gives
		\begin{equation}\label{eq:newton-raw-third}
			\mathcal T\le C_3\left[
			u^3+3u\beta^2+\frac{3uA+6|\beta|\sqrt{(n-1)A}\,c}{n-1}
			+\frac{6(n-1)Ac}{(n-1)^2}\right].
		\end{equation}
		Indeed $\widehat e_3(V)=C_3[(\E V)^3-3(\E V)(\E V^2)/{(n-1)}+2\E V^3/(n-1)^2]$;
		use $|\E V^2|\le A$, $|\operatorname{Im}\E V^2|\le2\sqrt{(n-1)A}\,c$,
		and $|\operatorname{Re}\E V^3|\le3(n-1)Ac$.
		
		Set $v=\delta A-u\ge0$, so that $c\le v$ by
		\eqref{eq:common-defect}. Substitute $d=2u-\delta$ and
		$\beta^2\le(1+a)d/2$ into \eqref{eq:newton-raw-third}.
		The terms $u^3$, $u(2u-\delta)$, and $(2u-\delta)^2$ are
		nondecreasing for $u\ge\delta/2$. Bound them at $u=\delta A$,
		use $u=\delta A-v$ in the linear term, and retain the factor $v$
		in every term involving $c$. Combining the result with
		\eqref{eq:newton-combined} yields
		\begin{align*}
			\mathcal E-2u+4\mathcal T
			&\le\delta A(12C_3a^2-2)+\frac{12C_3\delta A^2}{n-1}
			+12C_3(3+4a)\delta^2A^2+4C_3\delta^3A^3-6C_3a^2\delta\\
			&\quad+v\left[2-12C_3a^2+\frac{12C_3A}{n-1}
			+24C_3A\sqrt{\frac{{(1+a)}\delta}{n-1}}\right].
		\end{align*}
		The coefficient of $v$ is negative, since
		\eqref{eq:raw-moment-coupling} and $b\le1$ give
		\[
		\frac1{6C_3}+\frac{A}{n-1}(1+2\sqrt{{(1+a)}\varepsilon})
		\le\left(1-\frac1{(n-1)}\right)
		\left[\frac16+\frac{15}{32}\left(1+\frac34\right)\right]
		=\frac{379}{384}\left(1-\frac1{(n-1)}\right)
		<1-\frac1{(n-1)}<a^2.
		\]
		Here $\sqrt{{(1+a)}\varepsilon}<3/8$ and $2\varepsilon<1$.
		Since $v\ge0$ and $\delta>0$, we may discard the nonpositive
		$v$-term and the strictly negative term $-6C_3a^2\delta$.
		Using $a\le1$, inequality \eqref{eq:combined-signed-gap} gives
		\begin{equation}\label{eq:gap-endpoint}
			b(1-b/a)<\delta A(12C_3-2)+\frac{12C_3\delta A^2}{n-1}
			+84C_3\delta^2A^2+4C_3\delta^3A^3.
		\end{equation}
		Insert \eqref{eq:raw-moment-coupling} into \eqref{eq:gap-endpoint}
		and divide by $b$, which is positive by \eqref{eq:newton-radial-second}.
		The result is \eqref{eq:analytic-newton-gap}, since
		$12(n-1)/(n-3)-2(n-2)/(n-1)=10+24/(n-3)+2/(n-1)$.
		On $0\le\varepsilon\le7/100$, the denominator in \eqref{eq:gap-f}
		is positive and decreasing. Thus $f$ is positive and increasing.
		All the terms defining $\Phi_n$ in \eqref{eq:gap-phi} are
		nonnegative and nondecreasing in $\varepsilon$ and $b\ge0$.
	\end{proof}
	
	\begin{cor}\label{cor:explicit-boundary}
		If $n\ge21$, the two inequalities
		\begin{equation}\label{eq:two-boundary-comparisons}
			{(n-1)}\delta\le1/100,\qquad 6{(n-1)}(n-2)\delta\le4(s-1)
		\end{equation}
		exclude an exact-level interior configuration.
		For every $n\ge7$, the region $0<\delta\le1/(20(n-1)^2)$ is excluded.
	\end{cor}
	\begin{proof}
		When $\varepsilon\le1/100$, \eqref{eq:gap-f} gives $f\le7/20$.
		Substituting $f\le7/20$, $b\le1$ and
		$\varepsilon\le1/100$ into \eqref{eq:gap-phi} gives
		\begin{equation}\label{eq:boundary-gap-constants}
			\frac{\Phi_n(\varepsilon,b)}{\varepsilon}\le
			\begin{cases}
				\dfrac{49}{3}\dfrac7{20}
				+\left(15+\dfrac{21}{20}\right)\left(\dfrac7{20}\right)^2
				+\dfrac1{2400}\left(\dfrac7{20}\right)^3<8,&n\ge7,\\[3pt]
				\dfrac{343}{30}\dfrac7{20}
				+\left(\dfrac{38}{3}+\dfrac{133}{150}\right)\left(\dfrac7{20}\right)^2
				+\dfrac{361}{900000}\left(\dfrac7{20}\right)^3<6,&n\ge21.
			\end{cases}
		\end{equation}
		By \eqref{eq:newton-radial-second} and $(1+a)^2\ge4a$,
		\begin{equation}\label{eq:boundary-gap-lower}
			1-b/a=\delta+\frac{(1+a)^2(s-1)}{a(n-2)}
			\ge\frac{4(s-1)}{n-2}.
		\end{equation}
		For $n\ge21$, combining \eqref{eq:analytic-newton-gap},
		\eqref{eq:boundary-gap-constants}, and \eqref{eq:boundary-gap-lower}
		contradicts the second inequality in \eqref{eq:two-boundary-comparisons}.
		
		If $\delta\le1/(20(n-1)^2)$, then $\varepsilon\le1/(20{(n-1)})<1/100$.
		With $u<1/50$, $T\le(n-1)/25$, and $6n\delta\le7/100$,
		the inequality $(3-6n\delta)A\le(n-1)(1+u^2)+T$ in the
		proof of \eqref{eq:newton-preliminary-A} gives
		$A\le2601(n-1)/7325<(n-1)/2$.
		Consequently $1-x=d/{(1+a)}\le {(n-1)}\delta/{(1+a)}\le3\varepsilon/5$.
		Lemma~\ref{lem:cluster} gives
		$s-1\ge1/10-(33/25)\varepsilon\ge1/10-33/(500{(n-1)})$, and hence
		\[
		1-b/a\ge\frac{2/5-33/(125{(n-1)})}{n-2}>\frac2{5{(n-1)}}
		\ge8\varepsilon,
		\]
		contrary to \eqref{eq:analytic-newton-gap} and the first case of
		\eqref{eq:boundary-gap-constants}.
	\end{proof}
	
	The last assertion also gives a direct statement for an arbitrary
	marked zero, without the enclosing-circle normalization:
	if $n\ge7$ and $1-1/(20(n-1)^2)\le|a|<1$, then $\E|q|>1$.
	Indeed, if $S=\E|q|\le1$, the contraction $z\mapsto a+S(z-a)$
	keeps every zero in the unit disk, fixes $a$, and makes the first
	moment exactly one. Corollary~\ref{cor:explicit-boundary} then applies.
	
	\subsection{A rational rule for the boundary cover}
	
	Let $n\ge21$, and consider a closed box with upper width $\delta_+$ and
	moment interval $[s_-,s_+]$. Suppose $\epsilon={(n-1)}\delta_+\le7/100$, and put
	\[
	\bar s=\max\{s_-,1,(11/10)(1-\epsilon)^2\},\qquad
	\bar b=1-\frac{4(\bar s-1)}{n-2}.
	\]
	If $\bar s>\min(s_+,({(n-1)}+3)/4)$ or $\bar b\le0$, the box is empty.
	Otherwise it is excluded by the single rational comparison
	\begin{equation}\label{eq:rational-gap-test}
		\Phi_n(\epsilon,\bar b)\le1-\bar b.
	\end{equation}
	Indeed the cluster and reflection bounds give $s\ge\bar s$, while
	\[
	0<b\le b/a\le1-\frac{4(s-1)}{n-2}\le\bar b,
	\qquad 1-b/a\ge1-\bar b.
	\]
	Monotonicity in Proposition~\ref{prop:analytic-newton-gap} proves
	the claim. Each integer degree in a degree interval is checked.
	The comparison is evaluated by exact rational arithmetic;
	the rule requires no square root, logarithm, integration, or subdivision.
	
	All 409 boundary bands satisfy the simpler comparisons
	\eqref{eq:two-boundary-comparisons}. For a band of upper width
	$\delta_+=2^{-m}$, the comparisons reduce to
	\[
	100(n-1)\le2^m,\qquad
	6{(n-1)}(n-2)\le2^{m+2}(s_--1).
	\]
	The smallest margins in $1/100-{(n-1)}\delta_+$ and
	$4(s_--1)/(n-2)-6{(n-1)}\delta_+$ are respectively
	\[
	\frac3{12800},\qquad
	\frac{36545017728203}{67553994410557440}>0.
	\]
	Thus the boundary bands are excluded without further subdivision.
	The comparison \eqref{eq:rational-gap-test} is also used in the interior
	cover, with the closed-set containment checks described in
	Appendix~\ref{sec:replay} and Appendix~\ref{cert:S.C}.
	
	\section{Analytic inequalities for the finite interval rules}
	\label{sec:native-derivations}
	
	We derive the analytic inequalities used by the finite verification in
	Section~\ref{sec:finite}. The basic geometry and integral identities are
	established in Sections~\ref{sec:normal}--\ref{sec:constraints}.
	We use the notation of Section~\ref{sec:notation}, with $r_j=|q_j|$
	in estimates involving only moduli. Unless stated otherwise, we work
	at the level $\E|q|=1$. Some estimates also hold when $\E|q|\le1$;
	that weaker hypothesis is stated explicitly. Appendix~\ref{sec:replay}
	describes the arithmetic implementation.
	
	\subsection{Polynomial identities and a matrix representation}
	
	Assume that $p$ is monic and $0<a<1$. For reference in the interval
	rules, we collect the identities \eqref{eq:overview-primitive} and
	\eqref{eq:J} in the form
	\begin{equation}\label{native:eq:primitive}
		F(w)=\frac{p'(a-w)}{p'(a)},\qquad
		J(w)=-\frac{p(a-w)}{p'(a)}=w\prod_{i=1}^{n-1}(1-wd_i).
	\end{equation}
	Equation \eqref{eq:overview-trace-product} gives
	$\mu=2\E d$ and $P=n\prod_{i=1}^{n-1}|d_i|$.
	Under Lemma~\ref{lem:normalize}, there are nonnegative weights
	$\alpha_i$ supported on the unmarked zeros on the unit circle, with
	$\sum_{i=1}^{n-1}\alpha_i=1$,
	$\sum_{i=1}^{n-1}\alpha_i z_i=0$, and $\alpha_i\le1/2$.
	The last bound follows from the triangle inequality, as in the
	proof of the contact constraints following Lemma~\ref{lem:normalize}.
	The disk constraints \eqref{eq:disk} read
	\begin{equation}\label{native:eq:disk}
		|1-aq_j|\le r_j,\quad
		r_j+a\operatorname{Re}q_j\ge1,\quad
		hr_j^2+2a\operatorname{Re}q_j\ge1,\quad r_j\ge\ell.
	\end{equation}
	Lemma~\ref{lem:reflect} gives the two product inequalities
	\begin{align}
		\prod_{j=1}^{n-1}|a+hq_j|
		&\ge1+(n-1)h(1-ax/2),\label{native:eq:reflection}\\
		\prod_{j=1}^{n-1}
		\frac{|1-(a-\gamma)q_j|}{|\gamma+(1-a\gamma)q_j|}
		&\le\frac1{1+(n-1)(1-a\gamma)},\label{native:eq:automorphism}
	\end{align}
	where $\gamma\in(0,a)$ is determined by
	$a-\gamma=\gamma(1-a\gamma)/(1+(n-1)(1-a\gamma))$.
	
	The determinant version of \eqref{native:eq:automorphism} will be
	used in Section~\ref{sec:determinant-pick}. Let
	$Z=\operatorname{diag}(z_1,\ldots,z_{n-1})$,
	$K=(I+\mathbf1\mathbf1^*)^{-1/2}$, where $\mathbf1$ is the all-ones
	column vector, and put $A=aI-K(aI-Z)K$.
	Since
	\[
	K^{-1}(zI-A)K^{-1}=zI-Z+(z-a)\mathbf1\mathbf1^*,
	\]
	the matrix determinant lemma and $\det K^2=1/n$ give
	$\det(zI-A)=p'(z)/n$. Thus the eigenvalues of $A$ are
	$\zeta_1,\ldots,\zeta_{n-1}$, counted with multiplicity. Since
	$K^2=I-\mathbf1\mathbf1^*/n$, we have
	$K^{-1}AK=aI-(aI-Z)K^2=Z-(Z-aI)\mathbf1\mathbf1^*/n$.
	This is the $D$-companion matrix of Cheung and Ng \cite[Theorem~1.1]{CN06}.
	Set
	\[
	C=I+(1-a\gamma)\mathbf1\mathbf1^*,\qquad
	X=\gamma C^{-1}=\gamma I-(a-\gamma)\mathbf1\mathbf1^*.
	\]
	The second expression for $X$ follows from the defining equation
	for $\gamma$. Direct multiplication gives
	\[
	K^{-1}(A-\gamma I)K^{-1}=Z-X,\qquad
	K^{-1}(I-\gamma A)K^{-1}=C(I-XZ).
	\]
	Taking determinants yields
	\begin{equation}\label{native:eq:matrix-reflection}
		\frac{\det(A-\gamma I)}{\det(I-\gamma A)}
		=\frac1{\det C}\frac{\det(Z-X)}{\det(I-XZ)},
		\qquad \det C=1+(n-1)(1-a\gamma).
	\end{equation}
	The matrix $X$ is self-adjoint with eigenvalues $\gamma$ and
	$\gamma/[1+(n-1)(1-a\gamma)]$. In particular, $\|X\|<1$,
	so the denominator in \eqref{native:eq:matrix-reflection} is nonzero.
	
	For $c\in\mathbb C$, differentiate $(1-wc)F(w)$ and use
	$(1-wq_j)F_j(w)=F(w)$. Integration from $0$ to $w$ gives
	\begin{equation}\label{native:eq:tilt}
		1=(1-wc)F(w)+({(n-1)}\mu+c)J(w)
		+\int_0^w t\sum_j q_j(q_j-c)F_j(t)\,dt .
	\end{equation}
	For $c=\mu$, the derivative identity underlying \eqref{native:eq:tilt}
	is particularly useful. For every $\xi\in\mathbb C$,
	\begin{equation}\label{native:eq:center}
		(1-t\xi)\big[(1-t\mu)F(t)+n\mu J(t)\big]'
		=-t\sum_{j=1}^{n-1}(q_j-\mu)(q_j-\xi)F_j(t).
	\end{equation}
	Indeed, the derivative of the expression in brackets is
	$-\sum_{j=1}^{n-1}(q_j-\mu)F_j(t)$ by Lemma~\ref{lem:pair}.
	Multiplying by $1-t\xi=(1-tq_j)+t(q_j-\xi)$ and using
	$\sum_{j=1}^{n-1}(q_j-\mu)=0$ proves \eqref{native:eq:center}.
	The parameter $\xi$ may be chosen separately on each integration panel.
	
	Let $g(z)=p(z)/(z-a)$ and reflect $p'$ in degree $n-1$.
	On $|z|=1$, logarithmic differentiation gives
	\begin{equation}\label{native:eq:schurcolumn}
		|p'(z)|^2-|zp'(z)-np(z)|^2
		=nh|g(z)|^2+n\sum_{i=1}^{n-1}(1-|z_i|^2)
		\left|\frac{p(z)}{z-z_i}\right|^2 .
	\end{equation}
	For $p(z)\ne0$, multiply
	\[
	2\operatorname{Re}\frac{zp'(z)}{p(z)}-n
	=\frac{h}{|z-a|^2}+\sum_{i=1}^{n-1}\frac{1-|z_i|^2}{|z-z_i|^2}
	\]
	by $n|p(z)|^2$ to obtain \eqref{native:eq:schurcolumn}.
	Continuity gives the identity at boundary zeros of $p$.
	By Gauss--Lucas, $(p')^*$ is nonzero in the open disk.
	Divide $zp'-np$ and the polynomials occurring on the right of
	\eqref{native:eq:schurcolumn}, with their square-root weights,
	by $(p')^*$. The resulting vector has norm one on the unit circle,
	where the denominator is nonzero. Its boundary singularities are
	removable because each numerator is bounded in modulus by the
	denominator on the circle. The maximum modulus principle applied
	to every scalar projection onto a unit vector shows that the vector
	has norm at most one throughout the disk.
	\subsection{Radial convex hulls at fixed variance and exact integral cancellation}
	
	The joint coefficient constraints use the generating lists from
	Lemma~\ref{lem:slice}. The following theorem gives an explicit integral bound
	for the radial product estimate \eqref{eq:overview-scalar-cancel}.
	
	\begin{thm}\label{native:thm:radcancel}
		Suppose $\E|q|=1$, $0<a<1$, and $n\ge3$. Set
		$\rho=\sqrt{(n-2)(s-1)}$ and $f(t)=1-t+t\ell$.
		The radial majorant in Lemma~\ref{lem:hermite} is
		$B(t)=(1+\rho t)(1-\rho t/(n-2))^{n-2}$. Then
		\begin{equation}\label{native:eq:radcancel}
			1-a^2\le
			\bigl(|1-a\mu|+a|\mu|-a^2\bigr) B(1)
			+a^2{(n-1)}(1-|\mu|^2)\int_0^1\frac{t B(t)}{f(t)^2}\,dt .
		\end{equation}
		If $\rho>2\log(1+a)$, the integral on the right is at most
		\[
		\frac{3\rho-2\log(1+a)}{(\rho-2\log(1+a))^3}.
		\]
	\end{thm}
	\begin{proof}
		The inequality \eqref{native:eq:radcancel} is exactly
		\eqref{eq:overview-scalar-cancel}, with
		$f(t)=1-at/(1+a)$ and
		$B(t)=(1+\rho t)(1-\rho t/(n-2))^{n-2}$.
		Its proof follows from the radial cancellation
		\eqref{eq:overview-radial} and Lemma~\ref{lem:hermite}.
		For the closed-form bound, use $1-y\le e^{-y}$ to obtain
		$B(t)\le(1+\rho t)e^{-\rho t}$. Convexity of $-\log f(t)$ gives
		$-\log f(t)\le t\log(1+a)$ on $[0,1]$.
		If $\rho>2\log(1+a)$, it follows that
		\[
		\int_0^1\frac{tB(t)}{f(t)^2}\,dt
		\le\int_0^\infty t(1+\rho t)e^{-[\rho-2\log(1+a)]t}\,dt
		=\frac{3\rho-2\log(1+a)}{[\rho-2\log(1+a)]^3}.
		\]
	\end{proof}
	
	\subsubsection{An angular integral without separate factorwise maximization}
	Assume $\E|q|=1$. Let $A(t),d(t)$ be the functions in
	Proposition~\ref{prop:angle}, and let $B(t)$ be the radial majorant
	in Lemma~\ref{lem:hermite}. For the panel estimates in this
	subsubsection, write
	\[
	w(t)=A(t)^2-(A(t)-d(t))_+^2.
	\]
	The following necessary condition involves only the real mean, the second radial moment and the marked radius:
	\begin{equation}\label{native:eq:weighted-angle}
		1-a^2\ \le\
		\left(\min\{1,\sqrt{1-2ax+a^2}\}+a-a^2\right)B(1)
		+ a^2{(n-1)}\int_0^1 t B(t) w(t)\,dt .
	\end{equation}
	Here $0\le x\le1$ because $\E(r+a\operatorname{Re} q)\ge1$. For all parameters,
	$0\le w(t)\le1$.
	
	Inequality \eqref{native:eq:weighted-angle} is
	\eqref{eq:angle} in the notation of the interval rule.
	Proposition~\ref{prop:angle} sums the angular terms before applying
	the common moment bound; no separate maximization of the deleted
	factors is needed.
	
	Inequality \eqref{native:eq:weighted-angle} can be checked by integer arithmetic. For positive $\rho$ take a dyadic rational lower bound
	$r$. The quantity $B(t)$ decreases with $\rho$, as does $A(t)$ with $\rho$, because
	$\rho^2/[(1+\rho t)(1-\rho t/(n-2))]$ increases.
	On each subinterval $[u,v]$, bound the product by $B(u)$, use $(v^2-u^2)/2$
	as the exact weight for $t\,dt$, and use a rational upper bound for $w(t)$. The accompanying program
	\texttt{weighted\_radial\_exact.py} implements outward rounding at each step.
	For example, take $n=72$, $235/256\le a\le59/64$,
	$15/2\le s\le17/2$ and $27/32\le x\le1$. Dividing the integral into $64$ equal panels,
	the program gives a lower bound of $615/4096$ for the left side of \eqref{native:eq:weighted-angle},
	and an upper bound for the right side of
	\begin{equation}\label{native:eq:weighted-angle-example}
		\frac{7500145370535513}{2^{56}}
		<\frac7{64}<\frac{615}{4096}.
	\end{equation}
	Thus the entire closed box is excluded. Every number in this example is reproducible by integer arithmetic.
	
	Suppose instead that $\E|q|\le1$, and take $0<t\le1$.
	For this estimate write $d=1-\E|q|$ and $f(v)=1-v+v\ell$.
	Integrating the centered identity only to $at$ gives
	\begin{align}
		h\ \le\ &
		\bigl(|1-at\mu|-a^2(1-dt)\bigr)H(t)+a|\mu|P
		+na|\mu|\int_t^1H(v)\,dv \notag\\
		&+a^2{(n-1)}({(\E|q|)}^2-|\mu|^2)\int_0^t\frac{vH(v)}{f(v)^2}\,dv
		-na^2d\int_0^tH(v)\,dv .\label{native:eq:prefixcancel}
	\end{align}
	Indeed, applying Lemma~\ref{lem:pair} to the real list
	$1-r_i$, whose mean is $d$, shows that the radial integral from $0$
	to $t$ equals exactly
	$1-(1-dt)H(t)-nd\int_0^tH(v)\,dv$. For the complex critical points, use
	$|J(at)|\le aP/n+a\int_t^1H(v)\,dv$ to obtain the stated prefix estimate.
	For each $v$,
	\begin{align*}
		H(v)&\ge (1+v[\ell+{(n-1)}({(\E|q|)}-\ell)-1])(1+v[\ell-1])^{n-2},\\
		H(v)&\le (1+v[{(\E|q|)}-1+\rho])(1+v[{(\E|q|)}-1-\rho/(n-2)])^{n-2},
		\qquad\rho=\sqrt{(n-2)(s-{(\E|q|)}^2)} .
	\end{align*}
	The lower bound follows by minimizing the product at fixed sum:
	transfer mass between two coordinates from the smaller to the larger
	until the smaller reaches $\ell$. For the upper bound, apply the
	Hermite interpolation argument in Lemma~\ref{lem:hermite} at the two
	radii $\E|q|-\rho/(n-2)$ and $\E|q|+\rho$, which have the prescribed
	first and second moments with multiplicities $n-2$ and one.
	Each extremal product has a concave logarithm whose derivative at zero
	is $(n-1)(\E|q|-1)\le0$. Both products are therefore nonincreasing in
	$v$, and their endpoint values give interval bounds for the integrals
	in \eqref{native:eq:prefixcancel}.
	
	\subsubsection{Integration retaining the radial derivative}
	
	For $0\le t\le1$, write $f_t(r)=1+t(r-1)$, as in
	Lemma~\ref{lem:hermite}. By \eqref{native:eq:disk},
	$|1-atq_j|\le f_t(r_j)$ and $H_j(t)=H(t)/f_t(r_j)$.
	Define the logarithmic loss and the total deleted-factor loss by
	\[
	\chi_j(t)=\log\frac{f_t(r_j)}{|1-atq_j|},\qquad
	Z(t)=\sum_i\frac{r_i^2}{f_t(r_i)}
	\left[1-\exp\!\left(-\sum_{j\ne i}\chi_j(t)\right)\right].
	\]
	At a zero factor the exponential term is interpreted by the continuous product quotient.
	\begin{prop}\label{native:prop:signedradial}
		For any value of $\E|q|$, the identity
		\[
		\int_0^1 t\sum_i r_i^2 |F_i(at)|\,dt
		=1+\int_0^1\!\left[(n+1)t+{(n-1)}({(\E|q|)}-1)-2-tZ(t)\right]H(t)\,dt .
		\]
		Consequently, multiplying this identity by $a^2$ and adding $|F(a)|+a {(n-1)}|\mu|P/n$ gives a quantity at least $1$.
	\end{prop}
	\begin{proof}
		Write $b_i=r_i-1$. From $\sum b_i={(n-1)}({(\E|q|)}-1)$ and $(1+t b_i)H_i=H$ we obtain
		\[
		\sum_iH_i={(n-1)}H-tH',\qquad \sum_i b_iH_i=H',\qquad
		t\sum_i b_i^2H_i={(n-1)}({(\E|q|)}-1)H-H'.
		\]
		Substituting $r_i^2=(1+b_i)^2$ gives
		$t\sum_i r_i^2H_i={(n-1)}(t+{(\E|q|)}-1)H-(1-t)^2H'$.
		Integration by parts gives an endpoint contribution of exactly $1$. Each $|F_i(at)|/H_i(t)$ is precisely the exponential term in the definition of $Z$. Finally, take $w=a$ and $c=0$ in \eqref{native:eq:tilt} and use $|J(a)|\le aP/n$.
	\end{proof}
	
	On a time interval there is a direct pointwise lower bound for $\chi_j$. Write
	$D_j=r_j-1+a\operatorname{Re} q_j$ and $B_j=hr_j^2+2a\operatorname{Re} q_j-1$. Both are nonnegative, and
	\begin{equation}\label{native:eq:factor-defect}
		f_t(r_j)^2-|1-atq_j|^2=2t(1-t)D_j+t^2B_j .
	\end{equation}
	Thus one may take a lower tangent to $-\frac12\log(1-v)$, where $v$ is the right side divided by $f_t(r_j)^2$.
	After deleting the $i$-th term, apply the lower bound to every remaining term and sum to bound the sum of the remaining $\chi_j$ below, omitting the $i$-th term.
	When the sum of logarithmic losses is bounded below by an affine
	function on a trapezoid, concavity of $v\mapsto1-e^{-v}$ gives an
	interpolated lower bound from its values at the four vertices.
	When $\E|q|\le1$, the derivative of $\log H$ decreases and equals ${(n-1)}({(\E|q|)}-1)$ at zero. Hence $H$ is nonincreasing. In integrating the signed coefficient on the right of Proposition~\ref{native:prop:signedradial}, one can therefore use different endpoints for its positive and negative parts.
	
	\subsubsection{Integral bounds for the first-stage tests}\label{native:sec:nativepre}
	For the first-stage tests, assume $\E|q|\le1$. Use the segment $u=at$, $0\le t\le1$, and the radial product
	$H(t)$ from Section~\ref{sec:notation}. Write
	$f(t)=1+t(\ell-1)$, with $M\ge\max r_i$. Let $M_k(u)$ denote the largest modulus obtained from $F(u)$
	by deleting any $k$ factors, where $0\le k\le2$. Write
	\[
	d=\sqrt{(s-{(\E|q|)}^2)/(n-2)},\qquad L={(\E|q|)}-d,\qquad U={(\E|q|)}+(n-2)d .
	\]
	The Hermite interpolation argument in Lemma~\ref{lem:hermite}
	applies at mean $\E|q|$ and second moment $s$, giving
	$H(t)\le B(t)=[1+t(U-1)][1+t(L-1)]^{n-2}$.
	For $0\le k\le2$ and $k<n-1$, the following bounds hold simultaneously:
	\begin{equation}\label{native:eq:deleted-envelopes}
		\begin{aligned}
			M_k(at)&\le \frac{B(t)}{f(t)^k}\exp[-D_k(t)],\\
			M_k(at)&\le
			\left(1+\frac{-2at{(n-1)}x+(at)^2{(n-1)}s+k[1-(1-atM)_+^2]}{{(n-1)}-k}\right)^{({(n-1)}-k)/2},\\
			M_k(at)&\le \frac{P[1+a(1-t)]^{{(n-1)}-k}}{\ell^k}.
		\end{aligned}
	\end{equation}
	For the second bound use arithmetic--geometric mean on the squared moduli of the surviving factors, using
	$|1-atq|\ge(1-atM)_+$ to control the deleted part. The third follows from $|1-atq|=r\,|a(1-t)-\zeta|$. In the first bound one may take
	\begin{align*}
		D_k(t)&=\frac{t(1-t)A_k+t^2 C_k/2}{[1+t(M-1)]^2},\\
		A_k&=[{(n-1)}({(\E|q|)}-1+ax)-k((1+a)M-1)]_+,\\
		C_k&=[{(n-1)}(hs+2ax-1)-k(hM^2+2aM-1)]_+ .
	\end{align*}
	Apply $1-v\le e^{-v}$ to the squared-factor difference
	\eqref{native:eq:factor-defect}.
	The program may also replace $e^{-D}$ by the upper bound $(1+D+D^2/2)^{-1}$.
	
	For a real integration endpoint $0<A\le a$, put
	\[
	\mathcal C_2(u)=\frac u{(n-1)}\sum_{i<j}(q_i-q_j)^2 F_{ij}(u),\qquad
	\mathcal C_1(u)=u\sum_i q_i^2 F_i(u).
	\]
	The two linear differential identities are
	\[
	F'+{(n-1)}\mu F=-\mathcal C_1,\qquad
	(1-u\mu)F'+{(n-1)}\mu F=-\mathcal C_2 .
	\]
	Solve the two first-order differential equations by variation of
	constants, then integrate the solutions for $F$ from $0$ to $A$.
	Using $F(0)=1$ and $J(0)=0$ gives
	\begin{align}
		1&=e^{-{(n-1)}\mu A}+{(n-1)}\mu J(A)+
		\int_0^A(1-e^{-{(n-1)}\mu(A-u)})\mathcal C_1(u)\,du,\label{native:eq:ordinary-variable-endpoint}\\
		1&=(1-A\mu)^n+n\mu J(A)+
		\int_0^A\left[1-\left(\frac{1-A\mu}{1-u\mu}\right)^n\right]\mathcal C_2(u)\,du.\label{native:eq:centered-variable-endpoint}
	\end{align}
	Equation \eqref{native:eq:centered-variable-endpoint} is first
	used when $1-u\mu\ne0$ on $[0,A]$. Under $\E|q|\le1$ and $a<1$,
	this is automatic because $|u\mu|\le a<1$.
	At degenerate endpoints, the corresponding integral estimate is
	interpreted by continuity. By \eqref{eq:primitive-short} and the deleted-product bounds in \eqref{native:eq:deleted-envelopes}, we have
	$|J(A)|\le aP/n+\int_A^aM_0(u)\,du$,
	$|\mathcal C_1(u)|\le u{(n-1)}sM_1(u)$, $|\mathcal C_2(u)|\le u{(n-1)}(s-|\mu|^2)M_2(u)$.
	If $x>0$, the modulus of the bracket in the first formula is at most
	$\min(1+e^{-{(n-1)}x(A-u)},{(n-1)}|\mu|(A-u))$.
	If $A|\mu|^2\le x$, put $b=(1-A\mu)/(1-u\mu)$. Then $|b|\le1$,
	and the modulus of the bracket in the second formula is at most $\min(1+|b|^n,n|\mu|(A-u)/|1-u\mu|)$.
	The first-stage and verification programs apply
	\eqref{native:eq:ordinary-variable-endpoint} and
	\eqref{native:eq:centered-variable-endpoint} with the stated
	bounds for $J$ and the two error integrals.
	In addition, put $g=p/(z-a)$. At $A=a$ the centered endpoint uses
	\[
	\bigl[(1-a\mu)F(a)+n\mu J(a)\bigr]p'(a)
	=(1+{(n-1)}a\mu)g(0)-a(1-a\mu)g'(0).
	\]
	Thus $|g(0)|\le1$, $|g'(0)|\le {(n-1)}$ and $1/|p'(a)|=P/n$ can be used simultaneously.
	
	For the test that retains one maximal reciprocal $Q=q_{j_0}$,
	let $\nu$ be the mean of the remaining $n-2$ reciprocals and
	$T(u)=F_{j_0}(u)$. Set
	\[
	\mathcal C_T(u)=\frac{u}{n-2}
	\sum_{\substack{1\le i<j\le n-1\\i,j\ne j_0}}
	(q_i-q_j)^2T_{ij}(u).
	\]
	Put
	\[
	\varphi(u)=n\nu-Q-{(n-1)}\nu Q u,\qquad A_0={(n-1)}n\nu^2 .
	\]
	Since ${(n-1)}\nu\varphi-(1-u\nu)\varphi'=A_0(1-uQ)$,
	differentiating $\varphi(u)(1-u\nu)T(u)$ gives
	\[
	\varphi(0)=A_0J(a)+\varphi(a)(1-a\nu)T(a)
	+\int_0^a\varphi(u)\mathcal C_T(u)\,du .
	\]
	When $n|\nu|>|Q|$, divide the identity by $\varphi(0)$. Set
	$\beta={(n-1)}\nu Q/(n\nu-Q)$, so that $\varphi(u)/\varphi(0)=1-u\beta$,
	$|\beta|\le {(n-1)}|\nu|\,|Q|/(n|\nu|-|Q|)$.
	If additionally $\operatorname{Re}\nu\ge v>0$ and $nv>|Q|$, then $\beta$ belongs to the closed disk whose real diameter is
	\[
	\left[-\frac{{(n-1)}|Q|}{n},\,\frac{{(n-1)}v|Q|}{nv-|Q|}\right].
	\]
	Indeed, put $R=|Q|$, $c=1/(2v)$ and $k=n/R-c>c$. Since
	$|1/\nu-c|\le c$ and $(n-1)/\beta=n/Q-1/\nu$, we have
	$|(n-1)/\beta+c|\ge k$. After squaring, this becomes
	\[
	(k^2-c^2)|\beta|^2-2(n-1)c\operatorname{Re}\beta\le(n-1)^2.
	\]
	The two real endpoints are $-(n-1)/(k+c)$ and $(n-1)/(k-c)$,
	as asserted.
	For real $u\ge0$, the upper bound on $|1-u\beta|$ can be calculated at the two endpoints of this diameter.
	After deleting $Q=q_{j_0}$, the first two moments of the remaining
	moduli are
	\[
	\frac{1}{n-2}\sum_{j\ne j_0}|q_j|
	=\frac{(n-1)\E|q|-|Q|}{n-2},\qquad
	\frac{1}{n-2}\sum_{j\ne j_0}|q_j|^2
	=\frac{(n-1)s-|Q|^2}{n-2}.
	\]
	
	\subsubsection{An integral identity with an arbitrary set of distinguished critical points}
	The following formula applies with one, two or more distinguished critical points. The error from the other critical points is controlled by their own variance.
	\begin{prop}\label{native:prop:many-deletions}
		Choose an index set $I$ whose complement has $m\ge1$ elements. Put
		\[
		A(u)=\prod_{j\in I}(1-uq_j),\quad T(u)=\prod_{j\notin I}(1-uq_j),\quad
		\nu=m^{-1}\sum_{j\notin I}q_j .
		\]
		When $\nu\ne0$, define the polynomial
		\[
		C(u)=\nu^{-1}\int_0^1 t^m
		A\!\left(\frac{1-t}{\nu}+tu\right)\,dt .
		\]
		If $T_{ij}$ is obtained from $T$ by deleting the $i,j$ factors, then for any complex $b$,
		\[
		C(0)=J(b)+(1-b\nu)C(b)T(b)
		+\int_0^b \frac{u C(u)}m
		\sum_{\substack{i<j\\ i,j\notin I}}(q_i-q_j)^2 T_{ij}(u)\,du .
		\]
	\end{prop}
	\begin{proof}
		Apply Lemma~\ref{lem:deletion} with $S=A$, where the index set
		of the factors of $T$ is the complement of $I$.
		The polynomial $C$ in Lemma~\ref{lem:deletion} is exactly the
		polynomial defined in the proposition, so the identity in Proposition~\ref{native:prop:many-deletions} follows.
	\end{proof}
	
	Take $b=a$ and integrate along the real segment. Set $H_{T,2}(u)=\max_{i<j}|T_{ij}(u)|$ (interpreted as zero when $m=1$).
	Using $\sum_{i<j}|q_i-q_j|^2=m\sum_{j\notin I}|q_j-\nu|^2$,
	we obtain the following necessary condition for every admissible configuration:
	\begin{equation}\label{native:eq:many-deletions-bound}
		|C(0)|\le \frac{aP}{n}+|(1-a\nu)C(a)T(a)|
		+\sum_{j\notin I}|q_j-\nu|^2\int_0^a u|C(u)|H_{T,2}(u)\,du .
	\end{equation}
	The left side is computed exactly by one finite sum. Put $k=|I|$ and denote the rising factorial by
	$(b)^{\overline j}=b(b+1)\cdots(b+j-1)$. Then
	\[
	(m+1)\nu C(0)=
	\sum_{j=0}^k\frac{(-1)^j j!\,e_j((q_i/\nu)_{i\in I})}
	{(m+2)^{\overline j}} .
	\]
	Each coefficient comes from $\int_0^1t^m(1-t)^jdt$. When all the remaining reciprocals equal
	$\nu$, the variance error vanishes exactly.
	
	For $\E|q|=1$ and $I$ containing just one index, let $Q$ denote its reciprocal, and set $R=|Q|$ and $m={(n-1)}-1\ge3$. Put
	\[
	B=(m+2)\nu-Q,\quad D=(m+1)\nu Q,\quad
	g=\frac{R-3+2\ell}{m-2},\quad V=\sum_{i\notin I}|q_i-\nu|^2 .
	\]
	If $g>0$, the integral error in \eqref{native:eq:many-deletions-bound}, multiplied by
	$(m+1)(m+2)|\nu|^2$, is at most
	\[
	\frac{a^2 V}{m(m-1)g^2}
	\sqrt{\left|B-\frac{2aD}{(m+1)g}\right|^2
		+\frac{2(m-1)a^2|D|^2}{(m+1)^2(m+2)g^2}} .
	\]
	Indeed, $(m+1)(m+2)\nu^2 C(u)=B-uD$.
	On $0\le t\le1$ apply arithmetic--geometric mean to the remaining $m-2$ radial factors,
	giving $H_{T,2}(at)\le(1-gt)^{m-2}$, where $0<g\le1-\ell$.
	Extend the nonnegative integral with weight $t(1-gt)^{m-2}$ to $1/g$; its total mass is
	$1/[m(m-1)g^2]$. Under the normalized weight, the mean of $at$ is $2a/[(m+1)g]$,
	and its variance is $2(m-1)a^2/[(m+1)^2(m+2)g^2]$. Apply Cauchy--Schwarz to $|B-atD|$. The square retains the relative arguments of $B,D$.
	
	\subsubsection{Scalar envelopes with two fixed moments}
	Fix $\sum r_j={(n-1)}{(\E|q|)}$ and $r_j\ge\ell$. On this simplex, any linear combination of elementary symmetric functions
	$\sum c_k e_k(r)$ attains its maximum at a configuration with ${(n-1)}-k$ coordinates equal to $\ell$ and the other $k$ equal to one another.
	Among maximizers maximize $e_2$. If two unequal coordinates are both strictly greater than $\ell$, keep their sum fixed.
	The objective is affine in their product. A nonzero slope contradicts maximality; if the slope is zero,
	replacing the two coordinates by their average increases $e_2$. Thus it suffices to check $k=1,\ldots,{(n-1)}$.
	On this simplex, $s$ equals ${(n-1)}{(\E|q|)}^2-2e_2(r)/{(n-1)}$. Consequently the same argument applies after subtracting any real multiple of $s$ from the objective. For example, $\int_0^1H(t)\,dt$ is such a linear combination,
	and integration by parts in the proof of Proposition~\ref{native:prop:signedradial} puts $\int_0^1 t\sum_i r_i^2H_i(t)\,dt$ in the same form.
	This gives the finite upper envelope used to compute an intercept as a function of $s$ in the first-stage program; any trial slope gives a valid bound.
	
	There is also a directly verifiable product bound
	$P\le {(\E|q|)}^{n-1}\exp[-{(n-1)}(s-{(\E|q|)}^2)/(2{(\E|q|)}M)]$, since for $u>0$,
	$u-1-\log u\ge (u-1)^2/(2\max(1,u))$.
	For a real function $f_0$ with nonnegative third derivative, use quadratic Hermite interpolation with double node $L$ and single node $U$.
	The sign of the remainder is that of $(r-L)^2(r-U)\le0$, so
	$\sum f_0(r_j)\le f_0(U)+(n-2)f_0(L)$.
	This inequality applies to $\log(a+hr)$ and to
	$\log[(\gamma+(1-a\gamma)r)/(1-(a-\gamma)r)]$, with the additional assumption
	$1-(a-\gamma)U>0$.
	
	Finally, using $\epsilon_i=r_i-\operatorname{Re} q_i$ and $w_i=ah/(a+hr_i)^2$,
	the individual logarithmic losses in the reflected product are exactly
	$-\frac12\log(1-2w_i\epsilon_i)$. Suppose $\epsilon_i\le e_i$ and $w_i\ge b_i>0$.
	For every trial slope $\lambda>b_i$ we have
	\[
	\lambda\epsilon_i+\tfrac12\log(1-2w_i\epsilon_i)
	\le\min\!\left((\lambda-b_i)e_i,\
	\tfrac12[\lambda/b_i-1-\log(\lambda/b_i)]\right).
	\]
	The right-hand side is obtained by maximizing the concave function on the left over the nonnegative half-line after dropping $w_i-b_i$.
	When $\lambda\le b_i$, the upper bound zero may be used.
	For the reciprocal of the factor in \eqref{native:eq:automorphism},
	put $w=a-\gamma$, $d=1-a\gamma$, $q=q_i$, $r=|q|$ and
	$\epsilon=r-\operatorname{Re}q$. Under $1-wU>0$ the radial loss is
	\[
	\log\frac{\gamma+dr}{1-wr}-\log\frac{|\gamma+dq|}{|1-wq|}
	=-\tfrac12\log\!\left(1-\frac{2\gamma d\epsilon}{(\gamma+dr)^2}\right)
	+\tfrac12\log\!\left(1+\frac{2w\epsilon}{(1-wr)^2}\right).
	\]
	For the first loss the preceding estimate for $\lambda\epsilon$
	minus that loss applies with $w_i=\gamma d/(\gamma+dr)^2$.
	For $r\le M$, the derivative of
	the second term with respect to $\epsilon$ is at least $w/(1+wM)^2$,
	since $0\le\epsilon\le2r$. Thus this term contributes at least
	$w\epsilon/(1+wM)^2$.
	Order $r_i$ in decreasing order. An upper bound for the $i$-th largest radius gives each $b_i,e_i$.
	After summation, $\sum\epsilon_i={(n-1)}({(\E|q|)}-x)$ justifies the bisection improvement of the lower bound on $x$ in the first-stage program.
	
	\subsubsection{Radial bounds and constraints for the trapezoid construction}
	Fix $0<a<1$ and $\E|q|\le1$ and write $c=1-ax/2>0$. For a given index $j$ put
	$u_i=r_i-\ell$ and $X=\sum_{i\ne j}u_i$. Since $a+h\ell=1$,
	\[
	1+{(n-1)}hc\le\prod_i(a+hr_i)
	\le [1+{(n-1)}h({(\E|q|)}-\ell)-hX]\exp(hX).
	\]
	If $hX<1$, bound the exponential by $(1-hX)^{-1}$ and rearrange; if $hX\ge1$, use the bound directly. Both cases give
	\[
	r_j\le \ell+{(n-1)}({(\E|q|)}-\ell)-\frac{1-({(\E|q|)}-\ell)/c}{h}.
	\]
	If $\bar r_k$ is the $k$-th largest modulus, the sum and sum-of-squares constraints also give
	\[
	\bar r_k\le\min\!\left(\ell+\frac{{(n-1)}({(\E|q|)}-\ell)}k,\ {(\E|q|)}+\sqrt{\frac{{(n-1)}-k}{k}(s-{(\E|q|)}^2)}\right).
	\]
	The second bound follows by replacing the first $k$ entries and the remaining entries by their respective averages. At most $k-1$ entries can therefore strictly exceed the displayed upper bound.
	
	Fix $v_i=\operatorname{Re} q_i$ and $M\ge\max r_i$. The mass and centroid of the contact measure give $|\sum_i z_i|\le {(n-1)}-2$. The zeros and the critical points share their centroid, so
	\[
	\frac{{(n-1)}a-(n-3)}{n}\le\E\frac{v}{r^2}\le\frac{{(n-1)}a+{(n-1)}-2}{n}.
	\]
	We also have
	\begin{equation}\label{native:eq:reciprocal-moment-general}
		\E\!\left(r^{-2}-2av r^{-2}\right)
		\le (1-1/n)h-\frac{s-{(\E|q|)}^2}{(n-2)M^4}.
	\end{equation}
	For the variance bound, apply Schoenberg's inequality in
	Lemma~\ref{lem:schoenberg} and the centroid identity in
	Lemma~\ref{lem:gl}. Since the zeros and the critical points have the
	same centroid, the difference between their mean squared moduli
	is at least $\operatorname{Var}(\zeta)/(n-2)$. Also
	\[
	\operatorname{Var}(\zeta)
	=\frac1{2(n-1)^2}\sum_{i,j=1}^{n-1}
	\left|\frac1{q_i}-\frac1{q_j}\right|^2
	\ge\frac{s-(\E|q|)^2}{M^4}.
	\]
	The lower bound follows from
	$|1/q_i-1/q_j|\ge|r_i-r_j|/M^2$.
	The mean squared modulus of all zeros is at most $1-h/n$.
	Substitute $\zeta_j=a-1/q_j$ in the resulting upper bound for
	$\E|\zeta|^2$ to obtain \eqref{native:eq:reciprocal-moment-general}.
	
	The zeros also give a product bound that does not require the centroid. Put $b_i=\log(|d_i|/\ell)\ge0$. The disk condition and $\E d=\mu/2$ give
	$\E|d|^2\ge(1-ax)/h$. Since $\sum_i(e^{2b_i}-1)\le e^{2\sum_i b_i}-1$, we obtain
	\[
	P\ge n\ell^{n-1}\sqrt{1+{(n-1)}\left(\frac{1-ax}{h\ell^2}-1\right)_+}.
	\]
	Finally, in a trapezoid with prescribed moduli one may also use $v_i\ge r_i-{(n-1)}({(\E|q|)}-x)$ and
	$a v_i\le1-r_i+{(n-1)}({(\E|q|)}-1+ax)$. The first compares $r_i-v_i$ to its nonnegative sum, and the second compares $r_i-1+av_i$ to its nonnegative sum.
	
	\subsubsection{A variance estimate retaining the two-dimensional spread of the zeros}
	In this subsubsection, let $z_1,\ldots,z_n$ denote all the zeros of
	$p$, counted with multiplicity, and put
	$G=\frac1n\sum_{i=1}^n z_i=\E\zeta$. Assume $n\ge3$ and define
	\[
	V_0=\frac1n\sum_{i=1}^n|z_i-G|^2,\qquad
	t_0=\frac1n\sum_{i=1}^n(z_i-G)^2,\qquad
	V_\zeta=\E|\zeta-G|^2.
	\]
	Let $d_\zeta=\max_{i,j}|\zeta_i-\zeta_j|$ denote the diameter of the
	critical points. Then
	\begin{equation}\label{native:eq:normal-defect}
		d^2:=(n-2)V_0-(n-1)V_\zeta\ge0,\qquad
		\sqrt{V_0^2-|t_0|^2}\le d_\zeta d+d^2.
	\end{equation}
	In particular, when all zeros lie in the closed unit disk,
	\begin{equation}\label{native:eq:two-dimensional-variance}
		(n-1)V_\zeta\le(n-2)V_0-\frac{V_0^2-|t_0|^2}{6}.
	\end{equation}
	The quantity $V_0^2-|t_0|^2$ equals four times the determinant of
	the covariance matrix of the real and imaginary parts of the zeros.
	It vanishes exactly when the zeros are collinear. In this case $d=0$;
	conversely, \eqref{native:eq:normal-defect} shows that $d=0$ implies
	collinearity.
	
	To prove \eqref{native:eq:normal-defect}, let $u=n^{-1/2}\mathbf1$,
	$\Pi=I-uu^*$, and consider the compression
	$A=\Pi\operatorname{diag}(z_i-G)\Pi|_{u^\perp}$.
	Its eigenvalues are $\zeta_j-G$. This follows by the cofactor identity:
	the characteristic polynomial of $A$ equals $p'(z+G)/n$ when $p$ is monic.
	Write $v=\Pi\operatorname{diag}(z_i-G)u$. A direct calculation gives
	\[
	[A^*,A]=vv^*-\bar v v^{\mathsf T},\qquad
	\|[A^*,A]\|_{\mathrm F}^2=2(V_0^2-|t_0|^2).
	\]
	The second identity follows from $\|v\|^2=V_0$ and
	$v^{\mathsf T}v=t_0$. Since the diagonal entries have mean zero,
	$\|A\|_{\mathrm F}^2=(n-2)V_0$.
	By Schur triangularization, $A$ is unitarily similar to $L+U$, where
	$L$ is diagonal with entries $\zeta_j-G$, and $U$ is strictly upper
	triangular. In particular, $\|U\|_{\mathrm F}^2=d^2$.
	The matrices $[L^*,U]$ and $[U^*,L]$ are adjoints and are supported
	on disjoint strict triangles; hence the Frobenius norm of their sum
	is at most $\sqrt2\,d_\zeta d$.
	Furthermore, $U^*U$ and $UU^*$ are positive semidefinite, so their
	Frobenius inner product is nonnegative. It follows that
	$\|[U^*,U]\|_{\mathrm F}\le\sqrt2\,\|U\|_{\mathrm F}^2=\sqrt2\,d^2$.
	The triangle inequality now proves \eqref{native:eq:normal-defect}.
	If the zeros lie in the closed unit disk, $d_\zeta\le2$ and
	$\sqrt{V_0^2-|t_0|^2}\le V_0\le1$. Thus, writing
	$b=\sqrt{V_0^2-|t_0|^2}$, we have
	\[
	d\ge\sqrt{1+b}-1=\frac{b}{1+\sqrt{1+b}}
	\ge\frac{b}{1+\sqrt2}.
	\]
	Since $(1+\sqrt2)^2<6$, this gives
	\eqref{native:eq:two-dimensional-variance}. If the zeros are
	collinear, the centered compression is a Hermitian matrix multiplied
	by a unimodular constant, so its Schur defect is zero.
	
	Return now to the notation $a,z_1,\ldots,z_{n-1}$ for the zeros.
	Set $S=1-h/n-|G|^2$, where $G=a-\E q^{-1}$. Then $V_0\le S\le1$.
	Comparing the first two coefficients after translation by $G$ gives
	$t_0=\frac{n-1}{n-2}[\E q^{-2}-(\E q^{-1})^2]$.
	Because $(n-2)v-v^2/6$ is increasing on $[0,1]$, we may replace $V_0$
	by $S$ in \eqref{native:eq:two-dimensional-variance}. We obtain the
	critical-point constraint
	\[
	(n-1)\bigl(\E|q|^{-2}-|\E q^{-1}|^2\bigr)
	\le(n-2)S-\frac{S^2-|t_0|^2}{6}.
	\]
	
	\subsubsection{A second-order estimate for the reflected product near the boundary}
	When $\E|q|\le1$, write $m={(\E|q|)}-\ell>0$, $u_j=r_j-\ell$, $V=s-{(\E|q|)}^2$,
	$\Delta={(\E|q|)}^2+(n-2)m^2-s$ and $c=1-ax/2$. Put
	\[
	b=\frac{\Delta}{(n-2)m},\qquad
	H_{{(n-1)},k}(z)=\sum_{j=0}^{{(n-1)}-k}\frac{\binom{n-1}{k+j}}{\binom{n-1}k}z^j .
	\]
	For $n\ge5$, set $K=\min\{K_1,K_2\}$. Put
	$L=m-\sqrt{V/(n-2)}$ and $U=m+\sqrt{(n-2)V}$. Then
	\begin{align*}
		K_1&=\frac\Delta2H_{{(n-1)},2}(hb),\\
		K_2&=\frac\Delta2+\frac{(n-2)(n-3)}{(n-1)} hL^2
		\left[\frac{(n-4)L}{6}H_{{(n-1)}-1,3}(hL)
		+\frac U2 H_{{(n-1)}-1,2}(hL)\right] .
	\end{align*}
	If $M\ge\max_j r_j$, necessarily
	\begin{equation}\label{native:eq:stablevariance}
		(1-{(\E|q|)})(1+a/2)+h\frac{a+2}{2(1+a)^2}
		+a({(\E|q|)}-x)\left[\frac12+\frac{1+{(n-1)}hc}{(1+h(M-\ell))^2}\right]\le hK .
	\end{equation}
	\begin{proof}
		We have $\E u=m$ and $\widehat e_2(u)=\Delta/(n-2)$, where $\widehat e_j$ denotes the normalized elementary symmetric functions. Newton's inequalities give $\widehat e_j(u)\le \widehat e_2(u)b^{j-2}$, whence
		$\prod(1+hu_j)\le1+{(n-1)}hm+{(n-1)}h^2K_1$.
		Also $0\le u_j\le U$ and $L\ge0$. Interpolate $\log(1+hu)$ by a quadratic, matching value and derivative at $L$ and value at $U$. Its third derivative is positive, so the interpolation remainder has the sign of $(u-L)^2(u-U)$ and the quadratic is an upper bound. The two lists have equal first two moments, hence
		\[
		\prod(1+hu_j)\le(1+hU)(1+hL)^{n-2}=1+{(n-1)}hm+{(n-1)}h^2K_2 .
		\]
		The second-order coefficients on both sides equal ${(n-1)}\Delta/2$; expand the other terms by the binomial theorem. If $U=L$ the inequality holds directly.
		
		Since $a+hr_j=1+hu_j$ and $(a+hr_j)^2-|a+hq_j|^2=2ah(r_j-\operatorname{Re} q_j)$,
		\[
		\prod |a+h q_j|\le\prod(1+hu_j)\,
		\exp\!\left[-\frac{{(n-1)}ah({(\E|q|)}-x)}{(1+h(M-\ell))^2}\right].
		\]
		Combining this with \eqref{native:eq:reflection} and bounding $e^t$ below by $1+t$ gives
		$c-m+a({(\E|q|)}-x)(1+{(n-1)}hc)/(1+h(M-\ell))^2\le hK$.
		Finally use
		$c-m=(1-{(\E|q|)})(1+a/2)+h(a+2)/(2(1+a)^2)+a({(\E|q|)}-x)/2$ to obtain the conclusion.
	\end{proof}
	When $\E|q|=1$, equation \eqref{native:eq:stablevariance} directly supplies a lower bound for $x$ and an upper bound for $s$. In particular, if normalized endpoint configurations satisfy $a\to1$ with degree fixed, then
	\[
	\liminf_{a\to1}\left[1+(n-2)(1-\ell)^2-s\right]\ge\frac34 .
	\]
	Indeed, $K_1=\Delta(1+o(1))/2$ and $(a+2)/(2(1+a)^2)\to3/8$. This conclusion uses only the reflected product and the fixed-variance envelope.
	
	\subsubsection{The first three reflected moments and the variance of the zeros}
	Put $y_i=a+hd_i$, $u_i=1/y_i$, $w_j=1/(a+hq_j)$,
	$A_k=\E u^k$, $W_k=\E w^k$ and $K=\prod_i|y_i|$. The unit disk condition gives $|u_i|,|w_j|\le1$. For every positive integer $k$,
	\[
	|A_k-\overline{\E y^k}|\le (K^k-K^{-k})/{(n-1)} .
	\]
	Indeed the individual modulus differences are $2\sinh(k\log|y_i|)$, and $\sinh$ is superadditive on the nonnegative half-line. The power sums of the zeros are determined by
	\begin{equation}\label{native:eq:source-power-sums}
		\E d=\mu/2,\qquad
		3\E d^2=\E q^2-{(n-1)}\mu^2/4,\qquad
		4\E d^3=\E q^3-{(n-1)}\mu\,\E q^2/2
	\end{equation}
	Equation \eqref{native:eq:source-power-sums} follows from
	$\widehat e_j(q)=(j+1)\widehat e_j(d)$ and Newton's identities.
	
	Write $G_u(v)=\prod(1-vu_i)$ and $G_w(v)=\prod(1-vw_j)$. Make the substitution
	$z=(a-t)/(1-at)$ and express $p(z)$ as a constant times $t\prod(t-u_i)/(1-at)^n$.
	Differentiation and reversal of the polynomial give
	\[
	(n-a{(n-1)} A_1)G_w(v)=nG_u(v)+(a-v)G_u'(v).
	\]
	We also have $\prod(a+hq_j)=(\prod y_i)(n-a{(n-1)} A_1)$. Put
	$c_j=(A_j-aA_{j+1})/(n-a{(n-1)}A_1)$. Taking logarithms of $G_w/G_u=1+{(n-1)}\sum_{j\ge1}c_jv^j$ gives
	\begin{align*}
		W_1-A_1&=-c_1,\\
		W_2-A_2&=-2c_2+{(n-1)}c_1^2,\\
		W_3-A_3&=-3c_3+3{(n-1)}c_1c_2-{(n-1)}^2c_1^3 .
	\end{align*}
	Uniformly, $|c_j|\le\sqrt{1-2a\operatorname{Re} A_1+a^2}/|n-a{(n-1)}A_1|$ by Cauchy--Schwarz applied to
	$\E[u^j(1-au)]$. Since $|A_2-A_1^2|\le1-|A_1|^2$, the first moment also satisfies
	\[
	\left|W_1-(1-1/{(n-1)})A_1\right|
	\le [1/{(n-1)}+a(1-|A_1|^2)]/|n-a{(n-1)}A_1| .
	\]
	Besides the first three moment constraints, for each real $\theta$ one can use
	\[
	1+\tfrac32\cos\theta\,\operatorname{Re} A_1
	+\cos(2\theta)\,\operatorname{Re} A_2+\tfrac12\cos(3\theta)\,\operatorname{Re} A_3\ge0.
	\]
	The Fej\'er kernel $\frac14|1+e^{it}+e^{2it}+e^{3it}|^2$ is nonnegative.
	Its harmonic extension has the same cosine coefficients, with $r^k$
	multiplying the term of order $k$. Evaluate it at $e^{\pm i\theta}u_i$
	and average over the two signs and the indices $i$.
	The reflected moment identities and the bound for $|c_j|$ constrain
	power sums of points in the closed unit disk. Together with
	Proposition~\ref{native:prop:sourcequadrature} and the interval bound
	for $\log K$, they give linear constraints on the empirical
	distribution of the transformed zeros.
	
	\subsubsection{A positive lower bound for the second symmetric function in the boundary layer}
	Take $\E|q|=1$, $d=\sqrt{(s-1)/(n-2)}$ and $v=1-{(1+a)}d/a$.
	From $r_j\ge1/{(1+a)}$ and the upper bound at fixed variance, $0\le v\le1$. For $R_j={(1+a)}r_j-1$ we have
	$\widehat e_2(R)=a^2v(2-v)$. The contact-measure product bound and radial variance envelope give
	\[
	\frac{n {(1+a)}^2}{1+a^2}
	\le {(1+a)}^{n-1} P\le[1+{(n-1)}a-(n-2)av](1+av)^{n-2}
	\le(1+{(n-1)}a)e^{(n-2)av}.
	\]
	Hence the logarithm on the right gives a positive lower bound on $v$, which can be substituted into $\widehat e_2(R)$. This supplies the other end of the Newton gap
	$\widehat e_2(R)-\widehat e_3(R)$ near maximal variance.
	
	\subsubsection{Evaluation at the inverse of the reciprocal mean}
	Suppose $\mu\ne0$ and $b=a-1/\mu$, and write
	$\tau_j=q_j/\mu-1$, $t_j=|\tau_j|$, $A=\E t^2$ and $B=\E t$. Taking the original polynomial monic gives
	\begin{equation}\label{native:eq:inverse-mean}
		\left|1+\sum_{k=2}^{n-1}(-1)^k \widehat e_k(\tau)\right|={|\mu|}P\,|p(b)|.
	\end{equation}
	Indeed, $n\mu J(1/\mu)=n\int_0^1\prod_j(1-v-v\tau_j)\,dv$.
	Termwise beta integration gives coefficient $(-1)^k$ for $\widehat e_k(\tau)$, and $\widehat e_1(\tau)=0$.
	Use $|p'(a)|=n/P$ to conclude. With the contact measure of Lemma~\ref{lem:normalize} and ${(n-1)}>2$, applying arithmetic--geometric mean separately to the two portions of its mass gives
	\begin{equation}\label{native:eq:inverse-mean-product}
		{|\mu|}P|p(b)|\le P(1+|b|^2)
		\left(1+|b|^2-\frac{2}{n-3}\operatorname{Re}\!\left[
		b\overline{\vphantom{b}{(n-1)}a-n\E(1/q)}\right]\right)^{(n-3)/2}.
	\end{equation}
	Here we used $\sum_i z_i={(n-1)}a-n\E(1/q)$ and ${|\mu|}|b-a|=1$.
	For the terms on the left, $\sum\tau_i=0$ implies $k e_k(\tau)=-\sum_i\tau_i^2 e_{k-2}(\tau_{\ne i})$. Thus
	\begin{equation}\label{native:eq:inverse-mean-coefficients}
		|\widehat e_k(\tau)|\le\min\left\{B^k,\,
		\frac{k-1}{{(n-1)}-k+1}\E\left[t^2
		\left(\frac{{(n-1)}B-t}{n-2}\right)^{k-2}\right]\right\}.
	\end{equation}
	This retains the effect of deleting a large coordinate on the mean of the other factors.
	If $T\ge\max_i t_i$, then for $0<u<T$,
	\[
	\E[t^2\boldsymbol 1_{t<u}]\le
	\min\left(A,u^2,uB,\frac{u(TB-A)}{T-u}\right).
	\]
	The last term follows from $TB-A=\E[t(T-t)]\ge(T-u)\E[t\boldsymbol 1_{t<u}]$.
	Summation by parts using the truncated second-moment bound gives
	an upper bound for each term in \eqref{native:eq:inverse-mean-coefficients}.
	By the triangle inequality in \eqref{native:eq:inverse-mean}, a necessary
	condition is
	\[
	1\le |\mu|P|p(b)|+\sum_{k=2}^{n-1}|\widehat e_k(\tau)|.
	\]
	A strict upper bound below one for the right-hand side, obtained from
	\eqref{native:eq:inverse-mean-product} and
	\eqref{native:eq:inverse-mean-coefficients}, excludes the parameter box.
	
	\subsection{Half-plane criteria obtained from zeros in the disk}
	
	We use the normalized elementary symmetric functions defined in
	Section~\ref{sec:notation}. The translated variables
	$Q_j=(1+a)q_j-1$ and $V_i=(1+a)d_i-1$ are those of
	\eqref{eq:translated-coefficients}. The polynomial
	$\mathcal H(t)=\prod_{i=1}^{n-1}(1-tV_i)$ has all its zeros in a
	half-plane determined by $a$. The next theorem expresses this
	restriction using only the critical points.
	
	\begin{thm}\label{native:thm:hurwitz}
		Set $t_0=-(1-a)/2$ and define
		\[
		K_j=\sum_{u=0}^j(-1)^u\widehat e_u(Q),\qquad
		h_m=\sum_{d=0}^{{(n-1)}-m}\binom{n-1-m}{d}\frac{t_0^d}{m+d+1}K_{m+d}.
		\]
		For each $0\le m<{(n-1)}$ we have
		\begin{equation}\label{native:eq:hurwitz}
			\operatorname{Re}(h_{m+1}\overline{h_m})\le0 .
		\end{equation}
	\end{thm}
	\begin{proof}
		If $V_i\ne0$, its corresponding zero is
		\[
		X_i=\frac1{V_i}=\frac{a-z_i}{1+z_i}
		=-1+\frac{1+a}{1+z_i}.
		\]
		Since $|z_i|\le1$, we have $\operatorname{Re} X_i\ge t_0$. If $z_i=-1$, then $V_i=0$ and the factor is identically $1$. By Gauss--Lucas, all zeros of every derivative of $\mathcal H$ lie in the same half-plane. Thus at a real point $t<t_0$,
		$\operatorname{Re}[\mathcal H^{(m+1)}(t)/\mathcal H^{(m)}(t)]\le0$, since the logarithmic derivative is a sum of reciprocals with nonpositive real parts. Multiplying by $|\mathcal H^{(m)}(t)|^2$ and letting $t\uparrow t_0$ also handles boundary zeros. If a derivative is identically zero, the corresponding product vanishes.
		
		The translated coefficient identity \eqref{eq:translated-coefficients}
		gives $\widehat e_m(Q)=(m+1)\widehat e_m(V)+m\widehat e_{m-1}(V)$.
		Starting with $\widehat e_0(V)=1$ and iterating the recurrence gives $(-1)^m \widehat e_m(V)=K_m/(m+1)$. Expanding $\mathcal H$ at $0$ and differentiating at $t_0$ gives $\mathcal H^{(m)}(t_0)=(n-1)_m h_m$, where $(n-1)_m={(n-1)}(n-2)\cdots({(n-1)}-m+1)>0$. This proves \eqref{native:eq:hurwitz}.
	\end{proof}
	
	\begin{prop}\label{native:prop:halfplane-bezout}
		For $m\ge0$, if $\mathcal H^{(m)}$ is not identically zero, put
		$P_m(z)=\mathcal H^{(m)}(t_0-z)=\sum_{j=0}^d c_jz^j$,
		$P_m^\#(z)=\overline{P_m(-\bar z)}$. Then
		\[
		\mathcal B_m(z,w)=
		\frac{P_m(z)\overline{P_m(w)}-P_m^\#(z)\overline{P_m^\#(w)}}{z+\bar w}
		\]
		is a positive semidefinite polynomial kernel. In particular, with missing coefficients set to zero,
		\[
		A=\operatorname{Re}(c_1\bar c_0)\ge0,\qquad
		B=\operatorname{Re}(c_2\bar c_1-c_3\bar c_0)\ge0,\qquad
		AB\ge[\operatorname{Im}(c_2\bar c_0)]^2 .
		\]
		If the unmarked zeros determine the unit disk, the coefficient matrix of $\mathcal B_0$ has rank at most ${(n-1)}-2$.
	\end{prop}
	\begin{proof}
		By the half-plane condition established in Theorem~\ref{native:thm:hurwitz},
		we can write $P_m(z)=C\prod_{j=1}^d(z+u_j)$, where
		$\operatorname{Re}u_j\ge0$. Since
		$(z+u)(\bar w+\bar u)-(z-\bar u)(\bar w-u)
		=2\operatorname{Re} u\,(z+\bar w)$, telescoping the difference of the two products one factor at a time gives
		\[
		\mathcal B_m(z,w)=|C|^2\sum_j 2\operatorname{Re} u_j\,f_j(z)\overline{f_j(w)},\qquad
		f_j(z)=\prod_{k<j}(z-\bar u_k)\prod_{k>j}(z+u_k).
		\]
		For powers $1,z$, the diagonal entries of the coefficient matrix are $2A,2B$,
		and the modulus of the off-diagonal entry is $2|\operatorname{Im}(c_2\bar c_0)|$, by multiplying through by the denominator and comparing coefficients.
		When $m=0$, each $z_i\ne-1$ corresponds to a $u_i=X_i-t_0$, with
		\[
		\operatorname{Re} u_i=\frac{(1+a)(1-|z_i|^2)}{2|1+z_i|^2}.
		\]
		An unmarked zero at $-1$ contributes only a constant factor.
		Every nonzero rank-one summand of $\mathcal B_0$ therefore comes from
		an unmarked zero strictly inside the disk. Since the smallest enclosing
		disk is the closed unit disk, at least two distinct unmarked zeros
		lie on the unit circle. The rank is consequently at most $n-3$.
	\end{proof}
	
	At $a=1$, the coefficient identities give the equality classification in Lemma~\ref{lem:overview-endpoints}. The remainder of this section concerns interior marked zeros.
	
	To estimate \eqref{native:eq:hurwitz} using a small number of moments, now take $\E|q|=1$. Use $R_j,\eta_j,\tau_j$ from Section~\ref{sec:single-newton-boundary},
	so that $Q_j=R_j-\eta_j+i\tau_j$. Write $e=1-x$. Then
	\begin{align}
		\E R&=a,&\quad \E\eta&={(1+a)} e,&\quad \E|\tau|&\le {(1+a)}\sqrt{e(2-e)},\label{native:eq:loss}\\
		b:=\widehat e_2(R)&=a^2-\frac{{(1+a)}^2(s-1)}{n-2},&
		\widehat e_j(R)&\le b(b/a)^{j-2}\quad(j\ge2).\label{native:eq:rnewton}
	\end{align}
	Equation \eqref{native:eq:loss} uses $|\operatorname{Im} q|=\sqrt{(r-\operatorname{Re} q)(r+\operatorname{Re} q)}$ and Cauchy--Schwarz. The upper bound for $\widehat e_j(R)$ in \eqref{native:eq:rnewton}
	follows from Newton's inequalities for the nonnegative list $R$. In particular,
	\[
	\widehat e_2(R)-\widehat e_3(R)\ge b(1-b/a).
	\]
	If $\beta=\E\tau$, direct expansion of the second elementary symmetric function also retains the signed correction
	\[
	\operatorname{Re} \widehat e_2(Q)-b
	=\frac{{(n-1)}(-2a{(1+a)} e+{(1+a)}^2e^2-\beta^2)+2\E\tau^2-2{(1+a)}e}{n-2}.
	\]
	
	The higher-order errors are controlled as follows. The quantity $\widehat e_j(Q)$ is the expected product of a sample of $j$ entries drawn without replacement from ${(n-1)}$ indices. A term of the product expansion has $m$ factors of $R$, $v$ of $\eta$ and $u$ of $\tau$, where $m+v+u=j$. Retain the distinctness restriction on the $m$ indices of $R$, relax the distinctness requirement for the other indices, and take absolute values. The resulting upper bound for the term is
	\begin{equation}\label{native:eq:feature}
		\frac{{(n-1)}^{u+v}}{({(n-1)}-m)_{u+v}}\, \widehat e_m(R)\,(\E\eta)^v(\E|\tau|)^u .
	\end{equation}
	For terms with exactly two factors $\tau$, their negative part can also be estimated separately. With the other indices fixed, let $I$ denote the available index set. Then
	\[
	\sum_{\substack{j,k\in I\\j\ne k}}\tau_j\tau_k
	=\left(\sum_{j\in I}\tau_j\right)^2-\sum_{j\in I}\tau_j^2\ge-{(n-1)}\E\tau^2 .
	\]
	Replacing $(\E|\tau|)^2$ by $\E\tau^2/{(n-1)}$ in \eqref{native:eq:feature} gives another upper bound for this negative part.
	
	To control the signs of the higher-order terms in $h_m$, set $M=n-1-m$ and
	\[
	A_m'=\int_0^1 t^m(1+t_0t)^M\,dt .
	\]
	Interchanging the two sums in $h_m$ gives, for $-1<t_0\le0$,
	\[
	H_m:=h_m/A_m'=K_m+(-1)^m\sum_{j>m}c_{jm}\widehat e_j(Q),
	\qquad
	0\le c_{jm}\le\frac{\binom M{j-m}(-t_0)^{j-m}}{(j+1)A_m'} .
	\]
	Indeed, expand $(1+t_0t)^M$ in $-t_0$ at zero by Taylor's formula. The remainder beginning at order $j-m$ has the sign of its first term and modulus at most that of its first term. Multiply by $t^m$ and integrate. Taking expectation with density $(m+1)t^m$ also gives
	\[
	(m+1)A_m'\ge \left(1+t_0\frac{m+1}{m+2}\right)^M .
	\]
	In testing \eqref{native:eq:hurwitz}, cancellation of the same imaginary part between adjacent orders is important. If $\operatorname{Re} H_m\ge l>0$ and $\operatorname{Re} H_{m+1}\ge u>0$ have been proved, then
	\begin{equation}\label{native:eq:adjacent-halfplane-lower}
		\operatorname{Re}(H_{m+1}\overline{H_m})\ge
		lu-\tfrac14\bigl|\operatorname{Im}(H_{m+1}-H_m)\bigr|^2 .
	\end{equation}
	Since $K_{m+1}-K_m=(-1)^{m+1}\widehat e_{m+1}(Q)$,
	only the imaginary parts of the coefficients of order $m+1$ and higher
	enter the difference $H_{m+1}-H_m$. A strictly positive lower bound
	in \eqref{native:eq:adjacent-halfplane-lower} contradicts
	\eqref{native:eq:hurwitz} and excludes the parameter interval.
	
	\subsubsection{Two-point and derivative constraints for a common reflected function}
	
	Put $B=p'/(p')^*$ and $g=p/(z-a)$, and write
	\[
	\mathcal T f=(n-{(n-1)}az)f-z(1-az)f',\qquad \mathcal S(z)=\frac{\mathcal T g(z)}{(p')^*(z)}.
	\]
	The translated reflection estimate uses this Schur function. We use both its complex values at two points and its derivative at the marked zero. Polynomial reflections always use their specified fixed degrees.
	
	\begin{prop}\label{native:prop:reflected-pick}
		Let $\gamma$ be as in \eqref{native:eq:automorphism}. Put $d=1-a\gamma$, $w=a-\gamma$, $\sigma=w/d$, $C=1+{(n-1)}d$, and write
		\[
		T=\frac{B(\gamma)}{B(a)},\quad A=1+{(n-1)}h(1-a\mu/2),\quad
		\tau=\E\frac{a\bar q-1}{a+h\bar q}.
		\]
		If $M_2=\E q^2$, set
		\[
		V={(n-1)}h\left[-a+({(n-1)}h+2a^2)\frac{\mu}{2}
		-\frac{ah}{3}({(n-1)}\mu^2-M_2)+A\tau\right].
		\]
		In terms of $R=|B(a)|^{-2}$ we necessarily have
		\begin{align}
			|V|&\le \frac{R-|A|^2}{\sqrt R},\label{native:eq:refl-pick-deriv}\\
			\left|CT-\frac{1-\sigma^2}{1-\sigma^2|A|^2/R}\,A\right|
			&\le \frac{\sigma(R-|A|^2)}{\sqrt R\,(1-\sigma^2|A|^2/R)},\label{native:eq:refl-pick-finite}\\
			|CT-A+\sigma V|&\le
			\frac{\sigma^2}{\sqrt{1-\sigma^2}}\,\sqrt{R-|A|^2-|V|^2} .\label{native:eq:refl-pick-taylor}
		\end{align}
		Here $T$ admits the following expression retaining the individual disk defects:
		\begin{equation}\label{native:eq:pick-factor}
			T=\prod_j\left(1-\frac{w\,U_j}{\gamma+d\bar q_j}\right),
			\qquad U_j=h r_j^2+2a\operatorname{Re} q_j-1 .
		\end{equation}
	\end{prop}
	\begin{proof}
		The operator $\mathcal T$ is the one used in Lemma~\ref{lem:reflect}.
		In particular, the proof of that lemma shows
		$|\mathcal Tg(z)|\le|(p')^*(z)|$ throughout the disk.
		The denominator is nonzero in the open disk, so $\mathcal S$ is
		holomorphic there and has modulus at most one.
		
		At $a$ we have
		\[g(a)=p'(a),\quad g'(a)/g(a)={(n-1)}\mu/2,\quad g''(a)/g(a)=({(n-1)}^2\mu^2-{(n-1)} M_2)/3.\]
		Moreover, $((p')^*)'(a)/(p')^*(a)=-{(n-1)}\tau$.
		Substitution into $\mathcal T g$ and its derivative gives $\mathcal S(a)=A B(a)$ and $h\mathcal S'(a)=V B(a)$.
		At $z=\gamma$, using $w=\gamma d/(1+{(n-1)}d)$ gives
		$\mathcal T g(\gamma)=(1+{(n-1)}d)[g(\gamma)-w g'(\gamma)]=C p'(\gamma)$.
		For \eqref{native:eq:pick-factor}, the quotient of the values of each
		Blaschke factor at $\gamma$ and $a$ has the form
		\[
		\frac{(1-wq)(a+h\bar q)}{\gamma+d\bar q}
		=1-\frac{wU}{\gamma+d\bar q}.
		\]
		
		Apply the Schwarz--Pick lemma \cite[Ch.~I, \S1]{Gar07} to
		$\mathcal S((a+u)/(1+au))$. Its differential form at $0$ gives
		\eqref{native:eq:refl-pick-deriv}. Its two-point form at $0,-\sigma$,
		written as a Euclidean disk, gives \eqref{native:eq:refl-pick-finite}.
		After division by $B(a)$ the function has Taylor coefficients
		$c_0=A$ and $c_1=V$, and modulus at most $\sqrt R$. Parseval's
		identity on $|u|=\rho<1$ gives $\sum_{k\ge0}|c_k|^2\rho^{2k}\le R$.
		Letting $\rho\uparrow1$ and applying Cauchy--Schwarz to the terms
		of order at least two at $u=-\sigma$ gives \eqref{native:eq:refl-pick-taylor}.
	\end{proof}
	
	\subsubsection{Disk inequalities shared by all derivative orders}
	
	Retain $B=p'/(p')^*$, $g=p/(z-a)$, and $R=|B(a)|^{-2}$.
	Put $\widetilde p(z)=(z-a)g^*(z)$, reflecting $g$ in degree $n-1$.
	With the normalized elementary symmetric functions from
	Section~\ref{sec:notation}, put
	\[
	L_m=\sum_{j=0}^{m}\binom mj\frac{(-a)^j \widehat e_j(q)}{j+1},
	\qquad W_j=\frac{\bar q_j}{a+h\bar q_j}.
	\]
	\begin{prop}\label{native:prop:all-orders}
		For $1\le k\le n$ we have
		\[
		\big|(n-k)h L_k+k L_{k-1}\big|
		\ \le\ \sqrt R\,|\widehat e_{k-1}(W)|.
		\]
		When $k=n$, omit the first term. If all unmarked zeros lie on the unit circle, equality holds at every order.
	\end{prop}
	\begin{proof}
		For each $|t|<1$ the polynomial $(z-a)(g-tg^*)$ has degree $n$ and no zeros outside the unit disk. By Gauss--Lucas, each of its derivatives is nonzero at $1/a$. Thus, for $\widetilde p$, we have $|\widetilde p^{(k)}(1/a)|\le|p^{(k)}(1/a)|$. If every unmarked zero lies on the circle, $g$ and $g^*$ differ by a unimodular factor.
		
		Reflecting at $a$ and expanding the derivative on the left gives
		\[
		(\widetilde p^{(k)})^*(a)
		= k!\,g(a)\,[h\, e_k(1-a d)+ e_{k-1}(1-a d)] .
		\]
		Indeed, $\widetilde p^*(a)=h g(a)$, and its zeros contribute $1/h$ and $1/(1-a/z_i)=1-a d_i$, respectively, to the derivative quotient. If $z_i=0$ occurs, take the continuous limit. Starting with $p'$ on the right and differentiating gives
		\[
		(p^{(k)})^*(a)=(k-1)!\,(p')^*(a)\,e_{k-1}(W).
		\]
		Here we used $W_j=(1-a\bar\zeta_j)^{-1}$. By \eqref{native:eq:primitive}, $\widehat e_j(d)=\widehat e_j(q)/(j+1)$, so $\widehat e_m(1-a d)=L_m$. Comparing the moduli of the two expressions and dividing by $\binom{n-1}{k-1}$ proves the assertion.
	\end{proof}
	The case $k=1$ gives $|1+(n-1)h(1-a\mu/2)|\le\sqrt R$, and $k=n$ gives $n|J(a)|\le a P$. All intermediate inequalities hold simultaneously for the same critical-point configuration.
	
	\begin{prop}\label{native:prop:schur-chain}
		Let $p$ be monic, $\alpha=g(0)$, and write $S_k=(n-k)hL_k+kL_{k-1}$ and $e_j'=\widehat e_j(W)$. For $k=n$ omit the term $(n-k)hL_k$ as in Proposition~\ref{native:prop:all-orders}. The derivative orders satisfy the common two-point constraints
		\[
		|B(a)S_k-\alpha e_{k-1}'|\le a\,|e_{k-1}'-\bar\alpha B(a)S_k|.
		\]
		Adjacent orders also satisfy the following inequality for $1\le k<n$:
		\begin{equation}\label{native:eq:adjacent}
			(n-k)h\,|S_{k+1}e_{k-1}'-S_ke_k'|
			\le \frac{a}{\sqrt R}\bigl(R|e_{k-1}'|^2-|S_k|^2\bigr).
		\end{equation}
		When all unmarked zeros lie on the circle, every complex number $B(a)S_k/e_{k-1}'$ equals $\alpha$.
	\end{prop}
	\begin{proof}
		Put $D_k=(p^{(k)})^*$ and $H_k=(\widetilde p^{(k)})^*/D_k$. The Gauss--Lucas argument in Proposition~\ref{native:prop:all-orders} applies at any exterior point. Thus $H_k$ is analytic in the open disk and has modulus at most $1$. Comparing leading coefficients gives $H_k(0)=\alpha$ for all orders, while $H_k(a)=B(a)S_k/e_{k-1}'$. Schwarz--Pick at $0,a$ gives the first inequality. If $|\alpha|=1$, the maximum modulus principle gives the stated constant value.
		
		For any fixed $m$-degree polynomial $f$ we have $(f')^*=mf^*-z(f^*)'$. Applying this identity separately to numerator and denominator gives
		\[
		(H_{k+1}-H_k)D_{k+1}=-zH_k'D_k .
		\]
		The derivative formula in the proof of Proposition~\ref{native:prop:all-orders} gives $D_{k+1}(a)/D_k(a)=(n-k)e_k'/e_{k-1}'$. Substitute into $h|H_k'(a)|\le1-|H_k(a)|^2$ to obtain \eqref{native:eq:adjacent}. All $D_k(a)\ne0$ follow from Gauss--Lucas.
	\end{proof}
	
	To place the radial restrictions of different orders in a common convex hull, in $q_i=r_i e^{i\theta_i}$ write $\Delta_j=\widehat e_j(r)-\operatorname{Re} \widehat e_j(q)$ and $e={(\E|q|)}-x$. Then
	\[
	0\le\Delta_j\le\min\!\left(2\widehat e_j(r),
	\frac{j^2 {(n-1)}}{{(n-1)}-j+1}\,e\,\widehat e_{j-1}(r)\right).
	\]
	Indeed, $|1-\prod_{\nu=1}^j e^{i\theta_\nu}|^2\le j\sum_{\nu=1}^j |1-e^{i\theta_\nu}|^2$. Multiply by the product of the moduli, average over the sample drawn without replacement, and relax the restriction that the remaining $j-1$ indices differ from the selected one. This proves the bound. Moreover, $\Delta_1=e$, and
	\[
	(n-2)\Delta_2={(n-1)}\bigl({(\E|q|)}^2-x^2+(\operatorname{Im}\mu)^2\bigr)-2\E(\operatorname{Im} q)^2 .
	\]
	Since $|a+hq_i|\ge1$, for $\theta_i'=|W_i|/r_i$ we have $0\le\theta_i'\le1$. Summing $1-\prod\theta_i'\ge j^{-1}\sum(1-\theta_i')$ term by term gives
	\[
	\widehat e_j(|W|)\le \widehat e_j(r)-\ell^{j-1}\E(r-|W|).
	\]
	At fixed $\E|q|$ and $s$, the radial and angular moment bounds permit the real-part constraints in Proposition~\ref{native:prop:all-orders} to be imposed on the same nonnegative variables $\Delta_j$ and the same convex combination of two-level radial configurations.
	
	\subsection{A determinant Schwarz--Pick estimate}\label{sec:determinant-pick}
	
	Let $D_0,D_1$ be finite square matrices, $\|D_i\|\le1$, and suppose $\|D_1\|=b<1$. Write
	\[
	\mathcal D=\left|\frac{\det(D_0-D_1)}{\det(I-D_0^*D_1)}\right|.
	\]
	Then
	\begin{equation}\label{native:eq:detpick}
		|\det D_0|\ \le\ \frac{b+\mathcal D}{1+b\mathcal D}.
	\end{equation}
	If $b=0$ the assertion is immediate. Otherwise the bounded analytic function
	\[
	f(z)=\frac{\det(D_0-zD_1/b)}{\det(I-D_0^*zD_1/b)},\qquad |z|<1
	\]
	satisfies $|f(z)|\le1$. To see this, first assume $\|D_0\|<1$. For a strict contraction $U$, the matrix
	\[
	(I-D_0D_0^*)^{-1/2}(D_0-U)(I-D_0^*U)^{-1}(I-D_0^*D_0)^{1/2}
	\]
	is a contraction: subtracting its squared modulus from $I$ gives a quadratic form congruent to $I-U^*U$. The determinants of the two square roots cancel. Take $U=zD_1/b$ to obtain the required bound; general $D_0$ follows by continuity. Applying scalar Schwarz--Pick to $f(0)$ and $f(b)$ proves \eqref{native:eq:detpick}.
	
	Use the matrices $X,Z$ in \eqref{native:eq:matrix-reflection}. Set
	\[
	\mathcal D=(1+{(n-1)}(1-a\gamma))
	\prod_j\frac{|1-(a-\gamma)q_j|}{|\gamma+(1-a\gamma)q_j|}.
	\]
	For $|b|<1$ put $Z_b=(Z-bI)(I-bZ)^{-1}$ and $X_b=(X-bI)(I-bX)^{-1}$, where $b$ is real. The two matrix identities are
	\begin{align*}
		(I-bX)(Z_b-X_b)(I-bZ)&=(1-b^2)(Z-X),\\
		(I-bX)(I-X_b Z_b)(I-bZ)&=(1-b^2)(I-XZ).
	\end{align*}
	Taking determinants in the two identities and using
	\eqref{native:eq:matrix-reflection}, we obtain
	$|\det(Z_b-X_b)/\det(I-X_bZ_b)|=\mathcal D$.
	Since $X_b$ is self-adjoint, the denominator has the same modulus
	as $\det(I-Z_b^*X_b)$. Also $\|Z_b\|\le1$ and $\|X_b\|<1$.
	Define $T(b)=|\det Z_b|=|g(b)/g^*(b)|$ for real $|b|<1$.
	Applying \eqref{native:eq:detpick} to $Z_b$ and $X_b$ yields
	\[
	T(b)\le\frac{\|X_b\|+\mathcal D}{1+\|X_b\|\mathcal D}.
	\]
	$\|X_b\|$ is the maximum of the following expression at the two points $\xi=\gamma,\ \gamma/(1+{(n-1)}(1-a\gamma))$:
	$\big|(\xi-b)/(1-b\xi)\big|$. This gives a critical-point upper bound for the product of the zeros in \eqref{native:eq:source-reflect}.
	
	\subsection{Derivatives of a reflected function at the marked zero}
	
	Retaining the term of the marked zero in \eqref{native:eq:schurcolumn} gives a holomorphic map of the unit disk into the closed unit ball in $\mathbb C^2$. Its components are
	\[
	\Phi(z)=\frac{1}{(p')^*(z)}\left(zp'(z)-np(z),\sqrt{nh}\,\frac{p(z)}{z-a}\right).
	\]
	Since $a+hq_j=(1-a\zeta_j)/(a-\zeta_j)$, the assumptions
	$a<1$, $|\zeta_j|\le1$ and $p'(a)\ne0$ give $a+hq_j\ne0$.
	Put $\rho=\prod_j|a+hq_j|$, $\nu=\E(1/\overline{a+hq})$,
	$D=a^2+nh$ and $C=a^2+nh/2$.
	\begin{prop}\label{native:prop:ball}
		The following constraints depend only on the critical points:
		\begin{align*}
			{(n-1)}^2nh^3|1-a\mu/2|^2&\le D(\rho^2-D),\\
			{(n-1)}^2\bigl|-ah+Ch\mu-D(\nu-a)\bigr|^2
			&\le (1-D/\rho^2)
			\bigl[D(\rho^2-D)-{(n-1)}^2nh^3|1-a\mu/2|^2\bigr].
		\end{align*}
	\end{prop}
	\begin{proof}
		Use local coordinate $u=(z-a)/(1-az)$, so $dz/du=h$ at $u=0$. The value of the map and its derivative with respect to $u$ share the factor $p'(a)/(p')^*(a)$ of modulus $1/\rho$. After removing this factor, denote the two vectors by $v,w$. We have $v=(a,\sqrt{nh})$ and
		\[
		w={(n-1)}\left(h(-1+a\mu)-a(\nu-a),\
		\sqrt{nh}\,[h\mu/2-(\nu-a)]\right).
		\]
		Here $h((p')^*)'(a)/(p')^*(a)=(n-1)(\nu-a)$. Suppose first
		that $\rho^2>D$. Apply the ball automorphism taking $\Phi(a)$ to zero,
		then apply the Schwarz lemma to each scalar projection of the
		resulting map \cite[\S\S2.2, 8.1]{Rud80}. In the coordinate $u$ this gives
		\[
		(\rho^2-D)\|w\|^2+|\langle w,v\rangle|^2\le(\rho^2-D)^2 .
		\]
		Since $D=\|v\|^2$, we have
		\[
		D\|w\|^2=|\langle w,v\rangle|^2+|\det(v,w)|^2,\qquad
		\det(v,w)={(n-1)}\sqrt{nh}\,h(1-a\mu/2).
		\]
		Substitution gives both estimates. If $\rho^2=D$, then
		$\|\Phi(a)\|=1$. The scalar function
		$z\mapsto\Phi(a)^*\Phi(z)$ has modulus at most one
		and equals one at the interior point $a$. It is constant, and equality
		in Cauchy--Schwarz forces $\Phi(z)=\Phi(a)$ throughout the disk.
		Thus $w=0$, and both estimates follow in the boundary case as well.
	\end{proof}
	
	There is also an endpoint estimate valid along the entire diameter. Put $g=p/(z-a)$, take $b\in[-1,1]$, $w=a-b$, and define $T(b)=|g(b)/g^*(b)|$ (by the limit at removable singularities). Then
	\begin{equation}\label{native:eq:source-reflect}
		|J(w)|\le |w|\,T(b)\,
		\frac{\prod_j |b+(1-ab)q_j|}
		{1+{(n-1)}(1-ab)/(1+|b|)} .
	\end{equation}
	Indeed, $(p')^*(b)=g^*(b)[1+(1-ab)\sum_i(1-b\bar z_i)^{-1}]$. Taking the real part of the bracket gives the bound. If the real mean of the zeros $c=\operatorname{Re}\E z$ is known, the denominator can be improved to
	\[
	1+\frac{{(n-1)}(1-ab)}2
	\left(1+\frac{1-b^2}{1-2bc+b^2}\right).
	\]
	This follows by applying Jensen's inequality to $(1-2b\operatorname{Re} z_i+b^2)^{-1}$. If the limiting denominator vanishes, use \eqref{native:eq:source-reflect}.
	
	\subsubsection{Second-order coefficients in the orthogonal direction}
	
	Write $\nu=\E(1/\overline{a+hq})$, $R=\prod_j|a+hq_j|^2$, $D=a^2+nh$ and $M_2=\E q^2$. Put
	\[
	L=1-a\mu/2,\qquad B_1={(n-1)}(a+h\mu/2-\nu),\qquad
	C_0=a+(1-2a^2)\mu/2+a{(n-1)}h\mu^2/12 .
	\]
	\begin{prop}\label{native:prop:jet}
		Assume $h>0$, $L\ne0$ and $R>D$, and set $T=1-D/R$,
		and\[W=\frac{\sqrt{D(R-D)/(nh)}}{{(n-1)}h|L|}.\]
		Then $W\ge1$ and
		\[
		\left|B_1-\frac{a{(n-1)}h}{R}L
		-T\,\frac{C_0-ahM_2/3}{L}\right|
		\le T(W-W^{-1}).
		\]
		If $K=\prod_i|a+hd_i|$, one may additionally add $2Dnh\log K$ to the left side of the first inequality of Proposition~\ref{native:prop:ball}.
	\end{prop}
	
	\begin{proof}
		Put $z=(a+u)/(1+au)$. Multiplying both components of $\Phi(z)$ by a common unimodular constant gives $(A(u),\sqrt{nh}\,B(u))/\sqrt R$, where
		\[
		H(u)=\prod_j(1+u/\overline{a+hq_j}),\quad
		f(u)=\prod_j(1+u(a+hq_j))/H(u),\quad
		B(u)=\prod_i(1+u(a+hd_i))/H(u),
		\]
		\[
		A(u)=\frac{(a+u)f(u)-nhuB(u)}{1+au}.
		\]
		Subscripts below denote Taylor coefficients of $u$. Set $U=A-aB$. From $\E d=\mu/2$ and
		$3\E d^2=M_2-{(n-1)}\mu^2/4$ we obtain
		\[
		U_0=0,\quad U_1=-{(n-1)}hL,\quad U_2=U_1 B_1+{(n-1)}h(C_0-ahM_2/3).
		\]
		For example, the first-order coefficient in $\log(f/B)$ is $(n-1)h\mu/2$, and the second-order coefficient is
		\[
		-\frac{n-1}{2}\left(ah\mu+\frac{2h^2M_2}{3}+\frac{(n-1)h^2\mu^2}{12}\right).
		\]
		Substitution gives the stated formulas.
		
		Rotate the complex ball coordinates into the direction parallel to $(a,\sqrt{nh})$ and its orthogonal complement. Apply a ball automorphism taking the value at $u=0$ to zero. The orthogonal component of the resulting map divided by $u$ is a scalar Schur function. Write $K_0=\sqrt{D(R-D)/(nh)}$. After a common sign adjustment, its constant and linear coefficients are respectively
		\[
		\frac{U_1}{K_0},\qquad
		\frac1{K_0}\left[U_2+
		\frac{D B_1+a U_1}{R-D}\,U_1\right].
		\]
		Scalar Schwarz--Pick at the origin gives $W\ge1$ and the stated bound.
		
		Finally, retain every unmarked-zero component in \eqref{native:eq:schurcolumn}.
		After removing the common factor used in the proof of Proposition~\ref{native:prop:ball}, the $i$-th additional component has value zero at the origin and derivative $h\sqrt{n(1-|z_i|^2)}\,d_i$.
		Each such component adds $Dnh^2(1-|z_i|^2)|d_i|^2$ to the left side of the first inequality. The final assertion follows from
		$|a+hd_i|^2=1+h(1-|z_i|^2)|d_i|^2$ and $\log(1+v)\le v$.
	\end{proof}
	
	\subsection{Bounding the reflected mean by the first two angular moments of the zeros}
	In this subsection the averages over $z_i$ are taken over the
	$n-1$ unmarked zeros. Put $c=\operatorname{Re}\E z_i$,
	$m_2=(1+\operatorname{Re}\E z_i^2)/2$, and
	$A=\operatorname{Re}\E[(a-z_i)/(1-az_i)]$.
	The next proposition bounds the reflected mean $A$ in terms of
	$c$ and $m_2$.
	
	\begin{prop}\label{native:prop:sourcequadrature}
		Set $D(t)=1-2at+a^2$ and $f(t)=[2a-(1+a^2)t]/D(t)$. Take any $-1<t<1$ and put
		\[
		B_e(t)=f(t)-\frac{h^2}{D(t)^2}(c-t)-
		\frac{2ah^2}{D(t)^2D(e)}(m_2-2tc+t^2),\qquad e=\pm1.
		\]
		Then $B_1(t)\le A\le B_{-1}(t)$. For prescribed real angular moments $c,m_2$, the optimal choices of
		$t$ in the lower and upper bounds are
		$t=(c-m_2)/(1-c)$ and $t=(m_2+c)/(1+c)$, respectively. Degenerate cases are interpreted by continuity.
	\end{prop}
	\begin{proof}
		By the Poisson formula \cite[Ch.~I, \S3]{Gar07}, replace each interior $z_i$ by its Poisson harmonic measure on the unit circle, retaining each boundary point as its own unit point mass. The combined probability measure preserves the means of all analytic polynomials and of $(a-z)/(1-az)$. If its circle variable is $W$, put $T=\operatorname{Re} W$. Then $\E T=c$, $\E T^2=m_2$ and $\E f(T)=A$.
		Direct subtraction for $u\in[-1,1]$ gives
		\[
		f(u)=f(t)-\frac{h^2}{D(t)^2}(u-t)
		-\frac{2ah^2}{D(t)^2D(u)}(u-t)^2 .
		\]
		Since $D(1)\le D(u)\le D(-1)$ and the quadratic remainder is
		nonpositive, averaging gives $B_1(t)\le A\le B_{-1}(t)$.
		For $e=\pm1$, the two-point probability measure on
		$\{e,(m_2-ec)/(c-e)\}$ with mean $c$ has second moment $m_2$.
		Taking $t=(m_2-ec)/(c-e)$ makes the quadratic comparison an equality
		at both support points. The measure can be lifted symmetrically to
		the unit circle. This proves the claimed optimality; degenerate
		moments follow by continuity.
	\end{proof}
	
	To apply the proposition to critical points, compare the first two coefficients of the translated monic polynomial and its derivative to obtain
	\begin{align*}
		\E z_i&=a-\frac n{(n-1)} \E q^{-1},\\
		\E z_i^2&=a^2-\frac{2an}{{(n-1)}}\E q^{-1}+
		\frac{n}{n-2}\E q^{-2}-\frac{n}{{(n-1)}(n-2)}(\E q^{-1})^2 .
	\end{align*}
	Consequently the principal part of $B_e(t)$ is a linear combination of $\operatorname{Re} \E q^{-1},\operatorname{Re} \E q^{-2}$. The quadratic remainder can be enclosed using
	the restriction on the imaginary part supplied by $|\E z_i|\le1-2/{(n-1)}$. Since $f$ is decreasing and concave, and $f(t)\ge-t$, the contact portion of mass $2$ and centroid zero also gives
	\[
	-c\le A\le \frac{2f(0)+(n-3)f\bigl({(n-1)}c/(n-3)\bigr)}{(n-1)} .
	\]
	
	\subsubsection{Contact points on the right semicircle}
	
	By Lemma~\ref{lem:normalize}, at least one unmarked zero $w$ on the
	unit circle satisfies $\operatorname{Re}w\ge0$. If $p'(w)\ne0$,
	Lemma~\ref{lem:poisson} gives
	\[
	\sum_{j=1}^{n-1}P_{\zeta_j}(w)\ge n-1+\frac{2h}{|w-a|^2}.
	\]
	Substituting $\zeta_j=a-1/q_j$ in the Poisson kernel yields
	\begin{equation}\label{native:eq:contact-reciprocal}
		P_{\zeta_j}(w)=
		\frac{hr_j^2+2a\operatorname{Re}q_j-1}{|1+(w-a)q_j|^2}.
	\end{equation}
	When the contact is a multiple zero, use the denominator-free
	inequality \eqref{eq:closed-poisson}. A box in which a denominator
	in \eqref{native:eq:contact-reciprocal} may vanish cannot be excluded
	by that quotient without a separate pole-exclusion test.
	
	In the high-second-moment region the discrete empirical distribution also gives a gap. Put $u_j=r_j-\ell$, $T=\sum_j u_j$ and $Q=\sum_j u_j^2$. If $2Q>T^2$, exactly one $u_j$ is at least $(T+\sqrt{2Q-T^2})/2$ and every other entry is at most $(T-\sqrt{2Q-T^2})/2$. For each entry, $Q\le u_j^2+(T-u_j)^2$, and $\max_j u_j\ge Q/T>T/2$, proving the two assertions.
	
	\subsubsection{A right-half-plane rational form of the contact criterion}
	Write $w=(1+it)/(1-it)$ with $|t|\le1$. Set
	\[
	U_j=\frac{1+\zeta_j}{1-\zeta_j}
	=\frac{2q_j}{1+(1-a) q_j}-1,\qquad U_a=\frac{1+a}{1-a}.
	\]
	Before using the quotient, exclude $\zeta_j=1$; otherwise retain the box or use the denominator-free form. Write $U_j=u_j+i v_j$, where $u_j\ge0$. By
	$P_{\zeta_j}(w)=(1+t^2)u_j/|1+itU_j|^2$, the contact point in Lemma~\ref{lem:poisson} must satisfy
	\[
	\E\frac{u_j}{(1-tv_j)^2+t^2u_j^2}
	\ge \frac1{1+t^2}+\frac{2U_a}{{(n-1)}(1+t^2U_a^2)} .
	\]
	Put $f_t(u)=u/(1+t^2u^2)$. For all $u\ge0$ the exact tangent difference is
	\[
	f_t(1)+f_t'(1)(u-1)-f_t(u)
	=\frac{t^2(u-1)^2[2+(1-t^2)u]}{(1+t^2)^2(1+t^2u^2)}\ge0 .
	\]
	Thus in a general complex configuration satisfying $(1-a)\max r_j\le1$, one can explicitly retain the effect of the variance of $u_j$ on contact points. Indeed, for fixed $r=|q|$,
	$\operatorname{Re}[q/(1+(1-a) q)]=(\operatorname{Re} q+(1-a) r^2)/(1+2(1-a)\operatorname{Re} q+(1-a)^2r^2)$ is increasing in $\operatorname{Re} q$ when $(1-a) r<1$. By continuity,
	\[
	\E u_j\le 2{(\E|q|)}-1-\frac{2(1-a) s}{1+(1-a)\max r_j}.
	\]
	Here if $1+(1-a) q=0$ occurs, take the limit separately or retain the strict inequality $(1-a)\max r_j<1$.
	
	\section{Weighted determinant estimates for the integral}
	\label{sec:weighted-determinant-replacement}
	
	We derive the weighted determinant bounds used in
	Proposition~\ref{prop:finite}. Minkowski's determinant inequality
	first relates the weighted deleted-factor sum to a radial determinant
	and a reflected determinant. Lemma~\ref{lem:finite-moment-extrema}
	then bounds the radial determinant at fixed moments. In
	Lemma~\ref{lem:weighted-derivatives} we prove that
	$\theta\mapsto\det(I+\theta B)^{1/(n-2)}$ is concave for the
	compression $B$ defined there. Its second derivative gives the
	one-sided quadrature bound on each closed panel.
	
	Let $n\ge3$ and assume $0<a<1$. For a nonnegative list
	$Z=(Z_1,\ldots,Z_{n-1})$, define
	\[
	T_q(Z)=\left[\frac1{(n-1)s}
	\sum_i|q_i|^2\prod_{j\ne i}Z_j\right]^{1/(n-2)}.
	\]
	Let $Q$ be an isometry from $\mathbb C^{n-2}$ onto the orthogonal
	complement of $(|q_1|,\ldots,|q_{n-1}|)^{\mathsf T}$ in $\mathbb C^{n-1}$.
	The cofactor identity gives
	$T_q(Z)=\det(Q^*\operatorname{diag}(Z_j)Q)^{1/(n-2)}$.
	In particular, Minkowski's determinant inequality \cite[Theorem~7.8.21]{HJ13} gives
	$T_q(Z+Z')\ge T_q(Z)+T_q(Z')$ for nonnegative lists $Z,Z'$.
	Write $V_j=|a+hq_j|^2$ and let $\beta\le T_q(V)$ be a lower bound.
	The identity
	\[
	|1-atq_j|^2+\frac{t}{h}V_j
	=\left(1+\frac{a^2t}{h}\right)(1+ht|q_j|^2)
	\]
	gives, by Minkowski's determinant inequality,
	\[
	T_q(|1-atq|^2)\le
	\left(1+\frac{a^2t}{h}\right)T_q(1+ht|q|^2)-\frac{t\beta}{h}.
	\]
	Applying Cauchy--Schwarz to the sum of deleted products yields
	\[
	\sum_i|q_i|^2\prod_{j\ne i}|1-atq_j|
	\le(n-1)s
	\left[\left(1+\frac{a^2t}{h}\right)T_q(1+ht|q|^2)
	-\frac{t\beta}{h}\right]^{(n-2)/2}.
	\]
	The bracket is nonnegative for actual admissible data. In particular, taking $\beta=T_q(V)$ gives
	\begin{equation}\label{eq:overview-weighted-determinant}
		\begin{aligned}
			&\sum_{i=1}^{n-1}|q_i|^2|F_i(at)|\\
			&\qquad\le(n-1)s\left[\left(1+\frac{a^2t}{h}\right)T_q(1+ht|q|^2)-\frac{t}{h}T_q(|a+hq|^2)\right]^{(n-2)/2}.
		\end{aligned}
	\end{equation}
	The arguments of $T_q$ in \eqref{eq:overview-weighted-determinant} denote the corresponding lists of $n-1$ nonnegative numbers. A lower bound for $T_q(|a+hq|^2)$ and an upper bound for
	$T_q(1+ht|q|^2)$ in \eqref{eq:overview-weighted-determinant}
	therefore give an upper bound for the integral in
	\eqref{eq:overview-first}. A closed parameter box is excluded when
	the resulting upper bound for the full right-hand side of
	\eqref{eq:overview-first} is strictly less than one.
	
	\subsection{Reflection and the weighted inverse sum}
	\begin{lem}[Scalar reflection inequality]\label{lem:joint-scalar}
		For every $u\ge1$ and $0\le a\le1$,
		\[
		\boxed{\quad
			(u+a)^2\frac{u^2-1}{u^2}
			\le \frac{43}{40}(u^2-1)
			+2\left[(1+a)^2-\frac{43}{40}\right]\log u.
			\quad}
		\]
	\end{lem}
	\begin{proof}
		Put $t=\log u$ and
		\[
		A=e^{2t}-1-2t,\qquad
		B=e^t-e^{-t}-2t,\qquad
		D=2t-1+e^{-2t}.
		\]
		Direct expansion reduces the assertion to
		$2aB-a^2D\le3A/40$. It is immediate at $t=0$.
		
		For $0<t\le2$, completing the square gives
		$2aB-a^2D\le B^2/D$. The even Taylor expansion is
		\[
		AD-\frac{40}{3}B^2
		=\sum_{k=2}^{\infty}
		\frac{(4k-86/3)4^k+(640/3)k}{(2k)!}\,t^{2k}.
		\]
		The coefficient at $k=2$ is four; the coefficients at $k=3,\ldots,7$ are
		negative; all subsequent coefficients are positive. Therefore
		\[
		\frac{AD-(40/3)B^2}{t^4}
		\ge 4-\frac{16}{27}2^2-\frac8{135}2^4
		-\frac{61}{28350}2^6-\frac{19}{510300}2^8
		-\frac{17}{157172400}2^{10}
		=\frac{5246924}{9823275}>0.
		\]
		Thus $B^2/D<3A/40$ in this range.
		
		For $t\ge2$, one has $B>D$. Indeed $e^2>29/4$ by its Taylor
		sum through order five, whence
		\[
		(B-D)|_{t=2}
		>\frac{29}{4}-\frac4{29}-7-\frac{16}{841}>0,
		\]
		and $(B-D)'=e^t+e^{-t}-4+2e^{-2t}>0$ thereafter.
		Consequently $2aB-a^2D$ increases with $a\in[0,1]$ and is at most
		$2B-D$. With $u=e^t>7$, forty times the remaining difference is
		\[
		\Phi(u)=3u^2-80u+\frac{80}{u}+\frac{40}{u^2}
		+234\log u-43.
		\]
		For all $u\ge7$,
		\[
		\Phi''(u)=6+\frac{160}{u^3}+\frac{240}{u^4}-\frac{234}{u^2}>1.
		\]
		Also $\Phi'(9)=-800/729$, and $\Phi(9)>3$. The bound $\Phi(9)>3$ follows from
		$\log3>549/500$, proved by the first four terms of
		$\log3=2\sum_{j\ge0}2^{-(2j+1)}/(2j+1)$.
		Integrating $\Phi''(u)>1$ between $9$ and $u$ gives
		\[
		\Phi(u)\ge \Phi(9)+\Phi'(9)(u-9)+\frac{(u-9)^2}{2}
		>3-\frac12\left(\frac{800}{729}\right)^2>0.
		\]
		This proves the assertion for every $t\ge2$ as well.
	\end{proof}
	
	The inequality of Lemma~\ref{lem:joint-scalar} holds with $43/40$ replaced by every
	$\chi\ge43/40$, since the increase in its right side is
	$(\chi-43/40)(u^2-1-2\log u)\ge0$.
	We use the constants $43/40$ and $9/8$.
	
	Let $m\ge2$, $0<a<1$, and $h=1-a^2$. For a list of $m$ reciprocals, suppose
	\[
	q_j=(a-\zeta_j)^{-1},\quad |\zeta_j|\le1,\quad
	r_j=|q_j|,\quad \E r=1,\quad \E r^2=s.
	\]
	Fix any $\chi\ge43/40$. Put
	\[
	V_j=|a+hq_j|^2,\quad d=\E V,\quad
	P_V=\prod_{j=1}^mV_j,
	\]
	and suppose $P_V\ge P_0\ge1$ is a proved reflection lower
	bound. Define
	\[
	C=\frac{\chi}{h^2},\qquad
	B=\frac{(1+a)^2-\chi}{h^2},\qquad
	A=s-C(d-1),\qquad p_0=\frac{\log P_0}{m},
	\]
	\[
	S_0=A-Bp_0,\qquad b=\frac1d.
	\]
	
	\begin{prop}[Joint product and inverse estimate]\label{prop:joint-reflection}
		The weighted reflection determinant satisfies
		\begin{equation}\label{eq:joint-reflection-2}
			\frac1{ms}\sum_{i=1}^m r_i^2\prod_{j\ne i}V_j
			\ge \frac1s\,\mathcal R,
		\end{equation}
		where the following explicit choice is valid:
		\begin{equation}\label{eq:joint-reflection-3}
			\mathcal R=
			\begin{cases}
				P_0 b,&S_0\le b,\\
				P_0S_0,&S_0>b\text{ and }B\le m/d,\\
				\min\{P_0S_0,\ b\exp(m(A-b)/B)\},
				&S_0>b\text{ and }B>m/d.
			\end{cases}
		\end{equation}
		In particular, whenever $B\le m/d$,
		\begin{equation}\label{eq:joint-reflection-4}
			\boxed{\quad
				\frac1{ms}\sum_{i=1}^m r_i^2\prod_{j\ne i}V_j
				\ge\frac{P_0}{s}\max\left\{\frac1d,
				s-\frac{\chi}{h^2}(d-1)
				-\frac{(1+a)^2-\chi}{h^2}\frac{\log P_0}{m}
				\right\}.
				\quad}
		\end{equation}
		Every case in \eqref{eq:joint-reflection-3} is at least the separated Cauchy bound
		$P_0/d$. Thus taking the $(m-1)$st root of \eqref{eq:joint-reflection-2} never weakens
		that reflection factor.
	\end{prop}
	\begin{proof}
		The disk condition gives $V_j\ge1$. The triangle inequality
		$h r_j\le\sqrt{V_j}+a$ and Lemma~\ref{lem:joint-scalar}, with $u=\sqrt{V_j}$, give
		\[
		r_j^2\left(1-\frac1{V_j}\right)
		\le C(V_j-1)+B\log V_j.
		\]
		Consequently, if $t=m^{-1}\log P_V\ge p_0$, then
		\begin{equation}\label{eq:joint-reflection-5}
			S:=\E\frac{r^2}{V}\ge A-Bt.
		\end{equation}
		Cauchy--Schwarz also gives
		\begin{equation}\label{eq:joint-reflection-6}
			S\ge\frac{(\E r)^2}{\E V}=b.
		\end{equation}
		The left side of \eqref{eq:joint-reflection-2} is exactly $e^{mt}S/s$. By \eqref{eq:joint-reflection-5} and \eqref{eq:joint-reflection-6} it
		suffices to minimize $e^{mt}\max\{b,A-Bt\}$ over $t\ge p_0$.
		If $S_0\le b$, \eqref{eq:joint-reflection-6} gives the first line of \eqref{eq:joint-reflection-3}. If $S_0>b$
		and $B\le0$, $t\mapsto e^{mt}\max\{b,A-Bt\}$ is increasing and its
		value at $p_0$ is $P_0S_0$.
		
		Suppose $S_0>b$ and $B>0$. The affine term reaches $b$ at
		$t_*=(A-b)/B>p_0$. On $[p_0,t_*]$ the derivative of
		$e^{mt}(A-Bt)$ has the sign of $m(A-Bt)-B$, a decreasing
		affine function. Thus an interior critical point can only be
		a maximum, and the minimum is at one of the two endpoints.
		For $t\ge t_*$, the expression equals $be^{mt}$ and increases.
		This proves the last line of \eqref{eq:joint-reflection-3}. If additionally $B\le m/d$,
		the derivative on the entire affine segment is nonnegative,
		since $m(A-Bt)-B\ge mb-B\ge0$. This gives the second line of
		\eqref{eq:joint-reflection-3} and hence \eqref{eq:joint-reflection-4}.
		Finally both endpoint values in the last line are at least
		$P_0b$, because $S_0>b$ and $t_*>p_0$.
	\end{proof}
	
	\subsection{Radial moment bounds and quartic correction}
	\begin{lem}[A squared-radius comparison]\label{lem:squared-radius}
		Let $n\ge3$, $r_j\ge\ell>0$, $\E r=1$, $s=\E r^2$,
		$w=\operatorname{Var}(r^2)$ and $t=\sqrt{w/(n-2)}$. For $\theta\ge0$,
		\begin{equation}\label{eq:canonical-squared}
			W_r(\theta):=\sum_j r_j^2\prod_{i\ne j}(1+\theta r_i^2)
			\le {(n-1)}[1+\theta(s-t)]^{n-3}
			[s+\theta(s-t)(s+(n-2)t)].
		\end{equation}
		For fixed $s$ the right side is nonincreasing in $t$, and its quotient
		by ${(n-1)}s$ is nondecreasing in $s$ for fixed $t$ in the positive domain.
	\end{lem}
	\begin{proof}
		Set $y_j=r_j^2$. Their mean is $s$ and their variance is $w$.
		The Hermite upper comparison of Lemma~\ref{lem:hermite}, rescaled
		from mean one to mean $s$, applies to $\log(1+\theta y)$ and
		$y/(1+\theta y)$, since both third derivatives are nonnegative on
		$y\ge0$. Both upper bounds are attained at the same list, consisting
		of ${(n-1)}-1$ copies of $s-t$ and one copy of $s+(n-2)t$.
		Multiplying the product and reciprocal-sum bounds gives
		\eqref{eq:canonical-squared}. The lower canonical radius $s-t$ is at
		least $\ell^2$, by the second-moment range bound (or by
		$\sum_j(y_j-\ell^2)^2\le[\sum_j(y_j-\ell^2)]^2$).
		Differentiation of the right side gives
		\[
		-{(n-1)}(n-2)\theta t[1+\theta(s-t)]^{n-4}[2+{(n-1)}\theta(s-t)]\le0.
		\]
		After division by ${(n-1)}s$, the two factors depend on $s$ through
		$s-t$ and $s+(n-3)t-(n-2)t^2/s$, both increasing. This proves the
		asserted monotonicities.
	\end{proof}
	
	For later use put $w_*(s,\ell)=\E[(r^-(s,\ell))^4]-s^2$, the minimum
	variance of the squared radii. It is nondecreasing in $\ell$, because
	increasing the floor shrinks the feasible set. At fixed $\ell$, on
	each interval on which the ceiling in Lemma~\ref{lem:finite-moment-extrema}
	is constant, let $u<v$ be the two positive interior radii.
	Differentiating the two moment constraints gives
	\begin{equation}\label{eq:minimum-fourth-monotone}
		\frac{d}{ds}\E[(r^-)^4]=2(u^2+uv+v^2),\qquad
		\frac{d}{ds}w_*=2(u^2+uv+v^2-s)>0,
	\end{equation}
	since all entries are at most $v$ and $s\le v^2$. At ceiling transitions
	the smaller entry meets the floor or the two values coalesce; the
	multiset is continuous. Thus the monotonicity holds on the entire
	feasible interval, with the limiting interpretation at $s=1$.
	
	Throughout the remainder of this section assume $n\ge3$,
	$r_i\ge\ell>0$, $\E r=1$, and $\E r^2=s$.
	Use $W_r$ from \eqref{eq:canonical-squared}. For convenience in the
	one-variable integration, write
	\[
	G_r(\theta):=T_q(1+\theta r^2)
	=\left(\frac{W_r(\theta)}{(n-1)s}\right)^{1/(n-2)}.
	\]
	Thus $G_r$ is the radial specialization of the determinant $T_q$,
	not a different determinant or an independently optimized quantity.
	Lemma~\ref{lem:finite-moment-extrema} gives the lower extremizing list $r^-(s,\ell)$.
	
	\begin{lem}[Continuation in the second moment]\label{lem:weighted-continuation}
		Fix $\ell$ and an interval of feasible second moments. Let
		$M_f(s)={(n-1)}^{-1}\sum_i f(r_i^-(s,\ell))$. If $f'''\ge0$ and
		$f''\ge2c$ on the union of the feasible radial intervals, then
		\[
		M_f(s_1)\ge M_f(s_0)+c(s_1-s_0)\qquad(s_1\ge s_0).
		\]
	\end{lem}
	\begin{proof}
		On an interval where the integer $k$ in Lemma~\ref{lem:finite-moment-extrema}
		is constant, let the two interior radii be $u<v$. Their multiplicities
		are one and $k-1$. Differentiating the first and second moment
		constraints gives $u'+(k-1)v'=0$ and
		$2uu'+2(k-1)vv'=n-1$. Hence
		\[
		M_f'(s)=\frac{f'(v)-f'(u)}{2(v-u)}\ge c.
		\]
		The derivative formula has the limiting value $f''(u)/2$ when the values
		coalesce. At a ceiling transition, the smaller value meets the floor
		and the new extremizing list has the same limiting multiset. The
		objective is consequently continuous. Integrating the piecewise
		inequality proves the claim, including the endpoint $s_0=1$, where
		all radii equal one.
	\end{proof}
	
	\begin{thm}[Two bounds at a variance split]\label{thm:weighted-split}
		Let $r^- =r^-(s,\ell)$, and put
		\[
		M_4=\E[(r^-)^4],\quad w_*=M_4-s^2,\quad
		F_-=\prod_i(1+\theta(r_i^-)^2),\quad
		S_-=\sum_i\frac{(r_i^-)^2}{1+\theta(r_i^-)^2}.
		\]
		For $\theta\ge0$ set $\kappa_L=\theta^2/648$ and
		$\kappa_S=27\theta/2048$. For any $w\ge w_*$ define
		\[
		B(w)=F_-e^{{(n-1)}\kappa_L(w-w_*)}
		\{S_-+{(n-1)}\kappa_S(w-w_*)\}.
		\]
		For $t=\sqrt{w/(n-2)}$ and $0\le t<s$, define
		\[
		C(w)={(n-1)}[1+\theta(s-t)]^{n-3}
		[s+\theta(s-t)(s+(n-2)t)].
		\]
		If the actual squared-radius variance is $w$, then
		\[
		W_r(\theta)\le\min\{B(w),C(w)\}.
		\]
		The first bound increases with $w$, and the second decreases with
		$w$ on the feasible range. In particular any chosen $w_0\ge w_*$
		with $\sqrt{w_0/(n-2)}<s$ gives
		\begin{equation}\label{eq:quartic-1}
			W_r(\theta)\le\max\{B(w_0),C(w_0)\}.
		\end{equation}
		No assertion that $w_0$ is an optimal split is needed.
	\end{thm}
	\begin{proof}
		Writing $z=\theta r^2$, direct differentiation gives
		\[
		\frac{d^3}{dr^3}\log(1+\theta r^2)
		=\frac{4\theta^2 r(z-3)}{(1+z)^3},\qquad
		\frac{d^3}{dr^3}\frac{r^2}{1+\theta r^2}
		=\frac{24\theta r(z-1)}{(1+z)^4}.
		\]
		The functions $(z-3)/(1+z)^3$ and $(z-1)/(1+z)^4$ reach
		positive maxima at $z=5$ and $z=5/3$, respectively. Therefore
		\[
		\left(\kappa_L r^4-\log(1+\theta r^2)\right)'''\ge0,
		\qquad
		\left(\kappa_S r^4-\frac{r^2}{1+\theta r^2}\right)'''\ge0.
		\]
		Apply the lower comparison in Lemma~\ref{lem:finite-moment-extrema}
		to $\kappa_Lr^4-\log(1+\theta r^2)$ and
		$\kappa_Sr^4-r^2/(1+\theta r^2)$. Since $\E r^4=w+s^2$, this gives
		\[
		\sum_i\log(1+\theta r_i^2)
		\le\log F_-+{(n-1)}\kappa_L(w-w_*),
		\]
		\[
		\sum_i\frac{r_i^2}{1+\theta r_i^2}
		\le S_-+{(n-1)}\kappa_S(w-w_*).
		\]
		Multiplying proves $W_r\le B(w)$. Lemma~\ref{lem:squared-radius} gives $W_r\le C(w)$ and
		$C'(w)\le0$. Split into $w\le w_0$ and $w\ge w_0$ to obtain
		\eqref{eq:quartic-1}. If $w_0$ exceeds the actual feasible variance range, only
		its first case is used; this causes no difficulty.
	\end{proof}
	
	\begin{thm}[Bounds on a closed parameter box]\label{thm:weighted-box}
		Suppose $\ell\ge\ell_0$, $0<\ell_0<1$ and $1\le s_0\le s\le s_1$.
		Compute $r^-=r^-(s_0,\ell_0)$ once, and use its $M_4,F_-,S_-$.
		Choose any $w_0\ge0$ with $t_0=\sqrt{w_0/(n-2)}<s_1$, and set
		\[
		\Delta=(w_0+s_1^2-M_4)_+,\qquad \sigma=s_1-s_0,
		\]
		\[
		B_0=F_-\exp({(n-1)}\kappa_L\Delta+{(n-1)}\theta\sigma)
		[S_-+{(n-1)}\kappa_S\Delta+{(n-1)}\sigma],
		\]
		\[
		C_0=[1+\theta(s_1-t_0)]^{n-3}
		\left[1+\theta\frac{(s_1-t_0)(s_1+(n-2)t_0)}{s_1}\right].
		\]
		Then every list in the box satisfies
		\begin{equation}\label{eq:quartic-2}
			\boxed{\quad
				G_r(\theta)\le\left[\max\left\{\frac{B_0}{{(n-1)}s_0},C_0\right\}\right]^{1/(n-2)}.
				\quad}
		\end{equation}
	\end{thm}
	\begin{proof}
		For $f=\kappa_L r^4-\log(1+\theta r^2)$ we have
		$f'''\ge0$ and $f''\ge-2\theta$. For
		$f=\kappa_S r^4-r^2/(1+\theta r^2)$ we have $f'''\ge0$
		and $f''\ge-2$. Apply Lemma~\ref{lem:weighted-continuation} with
		$c=-\theta$ and $c=-1$ respectively, keeping the relaxed fixed
		floor $\ell_0$. Lemma~\ref{lem:finite-moment-extrema} at the actual second
		moment and Lemma~\ref{lem:weighted-continuation} give
		\[
		\log\prod_i(1+\theta r_i^2)
		\le\log F_-+{(n-1)}\kappa_L(\E r^4-M_4)+{(n-1)}\theta(s-s_0),
		\]
		\[
		\sum_i\frac{r_i^2}{1+\theta r_i^2}
		\le S_-+{(n-1)}\kappa_S(\E r^4-M_4)+{(n-1)}(s-s_0).
		\]
		If $w=\operatorname{Var}(r^2)\le w_0$, use
		$\E r^4=w+s^2\le w_0+s_1^2$ and $s\ge s_0$ to bound
		$G_r^{n-2}$ by $B_0/({(n-1)}s_0)$. If $w\ge w_0$, then $s>\sqrt{w/(n-2)}\ge t_0$
		because the actual canonical lower squared radius is positive. Thus
		the entire comparison occurs in the positive domain. First apply the
		canonical squared-radius bound at the actual $s,w$, then
		its monotonicities in $w$ and $s$ to get $G_r^{n-2}\le C_0$.
		The cases $w\le w_0$ and $w\ge w_0$ together give \eqref{eq:quartic-2}.
	\end{proof}
	
	\paragraph{Tighter valid constants.}
	If all radii in the relevant feasible sets are at most $U$, the proof of Theorem~\ref{thm:weighted-split} allows
	\[
	\kappa_L=\frac{\theta^2}{6}
	\left[\frac{v_L-3}{(1+v_L)^3}\right]_+,\quad
	v_L=\min\{\theta U^2,5\},
	\]
	\[
	\kappa_S=\theta
	\left[\frac{v_S-1}{(1+v_S)^4}\right]_+,\quad
	v_S=\min\{\theta U^2,5/3\}.
	\]
	The common box radius bound $U=1+\sqrt{(n-2)(s_1-1)}$ is valid
	both for actual lists and for all continuation extremizers.
	
	\paragraph{Rigorous time panels.}
	For each actual list, $G_r(\theta)$ increases with $\theta$, since
	it is the determinant root of a positive compression of
	$I+\theta\operatorname{diag}(r_i^2)$. Thus on a panel
	$0<h_0\le h\le h_1\le1$, $0\le t_0\le t\le t_1\le1$, \eqref{eq:quartic-2} evaluated at the single
	upper endpoint $\theta_1=h_1t_1$ gives a constant $U_G$ with
	$G_r(ht)\le U_G$. The usual weighted interpolation bracket obeys
	\[
	(1-t)G_r(ht)+\frac t h(G_r(ht)-R)
	\le U_G+t\left(\frac{U_G-R_0}{h}-U_G\right),
	\]
	where $R=T_q(|a+hq|^2)\ge R_0$. The right side has its maximum at one of the
	four $(h,t)$ corners. This proves a rigorous panel rule for \eqref{eq:quartic-2}
	without a concavity assumption on its optimized right side as a function
	of $\theta$. The interval evaluation verifies \eqref{eq:quartic-2}
	for the chosen value of $w_0$.
	
	\begin{thm}[A joint quartic correction]\label{thm:weighted-joint}
		Use the notation of Theorem~\ref{thm:weighted-box}, and suppose $\theta>0$.
		Choose $A_0>0$ and $w_0\ge0$ satisfying
		$\sqrt{w_0/(n-2)}<s_1$, as in Theorem~\ref{thm:weighted-box}. Put
		\[
		c=\frac{6}{A_0\theta},\qquad
		T=\frac{10c+20}{\sqrt{9c^2-8c+144}+3c-8},
		\]
		\[
		\kappa=\frac{\theta^2}{6}
		\frac{T^2+(c-2)T-c-3}{(1+T)^4}.
		\]
		Then $5/3<T<5$, $\kappa>0$, and the bound \eqref{eq:quartic-2} remains valid with
		$B_0$ replaced by
		\begin{equation}\label{eq:quartic-3}
			B_J=F_-\exp\left\{\log A_0-1+\frac{S_-}{A_0}
			+{(n-1)}\kappa\Delta+{(n-1)}\left(\theta+\frac1{A_0}\right)\sigma\right\}.
		\end{equation}
		For $\theta=0$ we have $G_r(0)=1$. For $\theta>0$ the bound holds
		for any numerical choice of $A_0>0$ and $0\le w_0<(n-2)s_1^2$
		satisfying the stated hypotheses.
	\end{thm}
	\begin{proof}
		Let $g(r)=r^2/(1+\theta r^2)$ and
		$f(r)=\log(1+\theta r^2)+g(r)/A_0$. With $z=\theta r^2$,
		\[
		\frac{f'''(r)}{24r}=\frac{\theta^2}{6}
		\frac{z^2+(c-2)z-c-3}{(1+z)^4}.
		\]
		The numerator of the derivative of the last rational function is
		\[
		-2z^2+(8-3c)z+5c+10.
		\]
		It has exactly one positive root. Solving the quadratic and
		rationalizing gives the formula for $T$ in Theorem~\ref{thm:weighted-joint}.
		Evaluating the derivative numerator at $5/3$ and $5$ yields
		$5/3<T<5$. Hence $\kappa$ is
		the positive global maximum of $f'''(r)/(24r)$ for $r\ge0$.
		Thus $\kappa r^4-f(r)$ has nonnegative third derivative.
		Furthermore, $(\kappa r^4-f(r))''\ge-2\theta-2/A_0$.
		Lemmas~\ref{lem:finite-moment-extrema} and~\ref{lem:weighted-continuation}
		therefore give
		\[
		\sum_i f(r_i)\le\log F_-+\frac{S_-}{A_0}
		+{(n-1)}\kappa(\E r^4-M_4)
		+{(n-1)}\left(\theta+\frac1{A_0}\right)(s-s_0).
		\]
		The elementary tangent inequality $\log y\le\log A_0-1+y/A_0$
		for $y>0$ implies
		\[
		\log W_r
		=\sum_i\log(1+\theta r_i^2)+\log\sum_i g(r_i)
		\le \log A_0-1+\sum_i f(r_i).
		\]
		If $w\le w_0$, then $\E r^4-M_4\le\Delta$ and
		$s-s_0\le\sigma$ by the definitions in Theorem~\ref{thm:weighted-box}.
		It follows that $W_r\le B_J$. If $w\ge w_0$, the proof of
		Theorem~\ref{thm:weighted-box} gives $G_r^{n-2}\le C_0$.
		Combining the two cases proves \eqref{eq:quartic-2} with
		$B_0$ replaced by \eqref{eq:quartic-3}.
	\end{proof}
	\paragraph{Comparison with the separate corrections.}
	Always $\kappa\le\kappa_L+\kappa_S/A_0$. In exact arithmetic,
	choosing $A_0=S_-+{(n-1)}\kappa_S\Delta+{(n-1)}\sigma$ therefore makes
	$B_J\le B_0$. A numerical choice of $A_0$ is permissible because the bound holds for every positive $A_0$; its evaluation is enclosed by directed arithmetic.
	
	\begin{thm}[Continuation through the variance minimum]\label{thm:weighted-sharp-continuation}
		The bounds in Theorems~\ref{thm:weighted-box} and
		\ref{thm:weighted-joint} remain valid after the simultaneous
		replacements
		\[
		\Delta\longmapsto\Delta_v=(w_0-w_*(s_0,\ell_0))_+,
		\qquad
		\theta\sigma\longmapsto c_L\sigma,
		\qquad \sigma\longmapsto c_S\sigma
		\]
		in the separate correction, where
		\[
		c_L=\left[\frac{\theta(1-\theta\ell_0^2)}
		{(1+\theta\ell_0^2)^2}\right]_+,
		\qquad
		c_S=\left[\frac{1-3\theta\ell_0^2}
		{(1+\theta\ell_0^2)^3}\right]_+.
		\]
		In the joint correction, replace $\Delta$ by $\Delta_v$ and
		$(\theta+1/A_0)\sigma$ by $(c_L+c_S/A_0)\sigma$.
		Thus the stronger joint numerator is
		\begin{equation}\label{eq:quartic-4}
			F_-\exp\left\{\log A_0-1+\frac{S_-}{A_0}
			+{(n-1)}\kappa\Delta_v+{(n-1)}\left(c_L+\frac{c_S}{A_0}\right)\sigma\right\}.
		\end{equation}
		The simpler choices $c_L=\theta$ and $c_S=1$ are also valid.
		All earlier, larger bounds remain valid as immediate consequences.
	\end{thm}
	\begin{proof}
		The reference-path identity
		\[
		\frac{d}{ds}\frac1{(n-1)}\sum_i f(r_i^-(s,\ell_0))
		=\frac{f'(v)-f'(u)}{2(v-u)}
		\]
		holds for every $C^2$ function $f$, independently of the sign of
		its third derivative: it follows just by differentiating the two
		constraints. The reference objective is continuous across the finitely
		many ceiling transitions, and the derivative estimate holds on each
		intervening interval; continuity of the derivative at a transition
		is not required. Therefore an upper bound $f''\le2c$ implies
		an upper continuation bound $M_f(s)-M_f(s_0)\le c(s-s_0)$.
		Direct differentiation gives
		\[
		(\log(1+\theta r^2))''
		=\frac{2\theta(1-\theta r^2)}{(1+\theta r^2)^2},\qquad
		\left(\frac{r^2}{1+\theta r^2}\right)''
		=\frac{2(1-3\theta r^2)}{(1+\theta r^2)^3}.
		\]
		On $r\ge\ell_0$, the displayed $2c_L,2c_S$ are upper bounds.
		Consequently
		\[
		\log F_-(s)\le\log F_-(s_0)+{(n-1)}c_L\sigma,
		\quad S_-(s)\le S_-(s_0)+{(n-1)}c_S\sigma.
		\]
		Equation~\eqref{eq:minimum-fourth-monotone} gives monotonicity of $w_*(s,\ell_0)$ in $s$. Apply the pointwise quartic corrections at
		the actual $s$, and then use
		$w-w_*(s,\ell_0)\le w-w_*(s_0,\ell_0)$ together with the upper continuation bounds for $\log F_-(s)$ and
		$S_-(s)$. The two variance cases give \eqref{eq:quartic-4}
		and the analogous separate formula. Finally
		$\Delta_v\le\Delta$, $c_L\le\theta$, and $c_S\le1$, so every
		earlier weaker bound still follows.
	\end{proof}
	
	\subsection{Validated time integration}
	\begin{lem}[Derivative bounds for the actual compression]\label{lem:weighted-derivatives}
		Let $r_i\ge\ell>0$ and $n\ge3$, with $s=\E r^2$.
		Put $v_i=r_i/\sqrt{{(n-1)}s}$, choose an isometry $Q$ onto $v^\perp$,
		and let $B=Q^*\operatorname{diag}(r_i^2)Q$. Then
		\[
		G_r(\theta)=\det(I+\theta B)^{1/(n-2)}
		=\left[\frac1{{(n-1)}s}\sum_i r_i^2\prod_{j\ne i}
		(1+\theta r_j^2)\right]^{1/(n-2)}
		\]
		satisfies, for $\theta\ge0$,
		\[
		G_r''(\theta)\le0,\qquad \ell^2\le G_r'(\theta)\le s,
		\qquad G_r(\theta)\ge1+\theta\ell^2.
		\]
	\end{lem}
	\begin{proof}
		The cofactor identity gives the determinant specialization
		$G_r(\theta)=T_q(1+\theta r^2)$.
		Let $\lambda_1,\ldots,\lambda_{n-2}$ be the eigenvalues of $B$.
		Since $B\ge\ell^2I$, each $\lambda_i\ge\ell^2$. Logarithmic
		differentiation gives
		\[
		\frac{G_r'(\theta)}{G_r(\theta)}=
		\frac1{n-2}\sum_{i=1}^{n-2}\frac{\lambda_i}{1+\theta\lambda_i},
		\qquad
		\frac{G_r''(\theta)}{G_r(\theta)}=
		\left(\frac1{n-2}\sum_{i=1}^{n-2}\frac{\lambda_i}{1+\theta\lambda_i}\right)^2
		-\frac1{n-2}\sum_{i=1}^{n-2}\left(\frac{\lambda_i}{1+\theta\lambda_i}\right)^2\le0.
		\]
		Also $G_r\ge1+\theta\ell^2$ and
		$\lambda_i/(1+\theta\lambda_i)\ge\ell^2/(1+\theta\ell^2)$, proving $G_r'\ge\ell^2$.
		Finally
		\[
		\operatorname{tr}B={(n-1)}s-\frac{\sum_i r_i^4}{{(n-1)}s}
		\le {(n-1)}s-s=(n-2)s
		\]
		by Cauchy--Schwarz, so concavity gives $G_r'(\theta)\le G_r'(0)\le s$.
	\end{proof}
	
	\begin{thm}[Validated midpoint upper quadrature]\label{thm:weighted-midpoint}
		Suppose $n\ge7$, $0<h\le1$, and $R_0\le T_q(|a+hq|^2)$. Set $\lambda=(n-2)/2$.
		For $0\le t\le1$ let
		\[
		A(t)=1-t+t/h,\qquad b(t)=A(t)G_r(ht)-tR_0/h,
		\qquad \mathcal I(t)=t{(n-1)}s[b(t)_+]^\lambda.
		\]
		On a time panel $[t_0,t_1]$, assume rigorously proved constants
		\[
		b(t)\le B_{\max},\qquad |b'(t)|\le M_1,\qquad
		b((t_0+t_1)/2)\le B_{\mathrm{mid}},
		\]
		where $B_{\max},B_{\mathrm{mid}},M_1\ge0$. Put
		$\delta=t_1-t_0$, $t_m=(t_0+t_1)/2$, and $K=2(1-h)s$.
		Then
		\begin{equation}\label{eq:midpoint-1}
			\int_{t_0}^{t_1}\mathcal I(t)\,dt
			\le \delta\,t_m{(n-1)}s B_{\mathrm{mid}}^\lambda+\frac{\delta^3}{24}M,
		\end{equation}
		where
		\[
		M={(n-1)}s\left[2\lambda B_{\max}^{\lambda-1}M_1+t_1\left\{
		\lambda(\lambda-1)B_{\max}^{\lambda-2}M_1^2+\lambda B_{\max}^{\lambda-1}K\right\}\right].
		\]
		Inequality \eqref{eq:midpoint-1} holds uniformly on a parameter box if every
		quantity on the right is replaced by a valid common upper bound.
	\end{thm}
	\begin{proof}
		Differentiation, with the derivatives of $G_r$ evaluated at $ht$, and Lemma~\ref{lem:weighted-derivatives} give
		\begin{equation}\label{eq:weighted-b-derivative}\begin{gathered}
				b'=\frac{(1-h)G_r-R_0}{h}+[h+(1-h)t]G_r',\\
				\qquad
				b''=2(1-h)G_r'+A(t)h^2G_r''\le K.
		\end{gathered}\end{equation}
		Since $\lambda>2$, the function $u\mapsto(u_+)^\lambda$ is twice
		continuously differentiable, including at $u=0$. From
		\eqref{eq:weighted-b-derivative} and the bounds on $b$ and $b'$,
		we obtain
		\[
		\begin{aligned}
			\mathcal I''(t)\le(n-1)s\bigl[&2\lambda B_{\max}^{\lambda-1}M_1\\
			&+t\{\lambda(\lambda-1)B_{\max}^{\lambda-2}M_1^2
			+\lambda B_{\max}^{\lambda-1}K\}\bigr]\le M.
		\end{aligned}
		\]
		Taylor's inequality about $t_m$ gives
		$\mathcal I(t)\le\mathcal I(t_m)+\mathcal I'(t_m)(t-t_m)
		+M(t-t_m)^2/2$. Integrate on $[t_0,t_1]$; the linear term has
		integral zero, and $\int_{t_0}^{t_1}(t-t_m)^2\,dt=\delta^3/12$.
		Using the bound on $b(t_m)$ proves \eqref{eq:midpoint-1}.
	\end{proof}
	
	\paragraph{How to obtain the constants without enumerating radii.}
	For a box $h\in[h_0,h_1]\subset(0,1]$, $s\le s_1$, and
	$r_i\ge\ell_0$, a rigorous quartic-correction bound for
	$G_r(h_1t_m)$ supplies a constant $U_m$. Then
	\[
	B_{\mathrm{mid}}=\max_{h\in\{h_0,h_1\}}
	\left[U_m+t_m\{(U_m-R_0)/h-U_m\}\right]_+
	\]
	is valid. The four-corner panel bound following \eqref{eq:quartic-2} supplies $B_{\max}$; any other proved bound may also be used. To obtain $M_1$, enclose $b'$ in \eqref{eq:weighted-b-derivative}
	using
	\[
	h\in[h_0,h_1],\quad t\in[t_0,t_1],\quad
	G_r\in[1+h_0t_0\ell_0^2,U_1],\quad
	G_r'\in[\ell_0^2,s_1],
	\]
	where $U_1$ is a proved upper bound for $G_r(h_1t_1)$, and take the
	largest absolute interval endpoint. A valid box value for $K$ is
	$2(1-h_0)s_1$. All derivative bounds come from Lemma~\ref{lem:weighted-derivatives}
	and \eqref{eq:weighted-b-derivative}, not from differentiating an
	optimized upper-bound curve.
	Once $M_1$ is available, the mean value theorem also gives
	$b(t)\le B_{\mathrm{mid}}+M_1\delta/2$. Thus one may replace any
	previous $B_{\max}$ by
	$\min\{B_{\max},B_{\mathrm{mid}}+M_1\delta/2\}$, often sharply
	reducing the remainder in \eqref{eq:midpoint-1}.
	
	\subsection{Scope of the certified weighted computation}
	The weighted determinant bound is applied to the 4,382 complete
	application boxes of rule W in the sixty proof graphs of
	Proposition~\ref{prop:finite}. The 4,382 application boxes involve 2,993 distinct
	arithmetic claims. The closed subdivision contains 874,558 arithmetic
	nodes, including 398,867 leaves accepted by the integral test. The program
	\TZfile{new4/matrix/verify_no_profiles.py}{\texttt{verify\_no\_profiles.py}}
	checks the subdivision and its uses in all sixty graphs. With
	\texttt{--full-arithmetic} it reads
	\TZfile{new4/matrix/audit/delivery_manifest.json}{\texttt{delivery\_manifest.json}}
	and recomputes contractions and leaf bounds using the verifier for each family.
	Nine families use
	\TZfile{new4/matrix/corrected_kernel/replay_trace.py}{\texttt{corrected\_kernel/replay\_trace.py}},
	five use
	\TZfile{new4/matrix/joint_corrected_kernel/replay_trace.py}{\texttt{joint\_corrected\_kernel/replay\_trace.py}},
	and sixteen use
	\TZfile{new4/matrix/midpoint_kernel/replay_trace.py}{\texttt{midpoint\_kernel/replay\_trace.py}}.
	The subdivision has no unresolved leaves.
	Section~\ref{sec:native-derivations} and Appendix~\ref{cert:S.D}
	give the other rules and their required residual unions.
	
	\section{The finite verification and completion of the proof}\label{sec:finite}
	By Lemma~\ref{lem:degrees}, a normalized configuration can occur only
	when $21\le n\le80$. We now prove Proposition~\ref{prop:finite} using
	the analytic inequalities of Sections~\ref{sec:native-derivations}
	and~\ref{sec:weighted-determinant-replacement}. We first specify the
	remaining parameter domain and then give the closed-cover argument.
	
	Consider now the exact level \(\E|q|=1\) from Lemma~\ref{lem:normalize}.
	By \eqref{eq:disk}, \eqref{eq:range} and Lemmas~\ref{lem:small-radius}, \ref{lem:variance-cut}
	and~\ref{lem:cluster},
	its parameters in degrees \(21\le n\le80\) belong to
	
	\begin{equation}\label{eq:domain}
		\begin{gathered}
			1667/5000\le a<1,\qquad
			21/20\le s\le1+(n-2)\bigl(1-(1+a)^{-1}\bigr)^2,\\[-1pt]
			0\le x\le1,\qquad x^2\le10s/11 .
		\end{gathered}
	\end{equation}
	We include the lower endpoints in the finite calculation.
	
	Each exclusion in Proposition~\ref{prop:finite} is a strict inequality
	on a closed parameter box, not a test of individual polynomials.
	For example, the degree-$72$ box in \eqref{native:eq:weighted-angle-example}
	is excluded by a certified upper bound for the angular integral.
	The other rules use the reflected product
	\eqref{eq:ref}, the Newton gap \eqref{eq:analytic-newton-gap},
	\eqref{eq:overview-weighted-determinant}, or the joint moment
	constraints described in Section~\ref{sec:native-derivations}.
	
	\subsection{Enclosing all the possible critical points}
	Three real coordinates describe the domain \eqref{eq:domain}, but a
	nonlinear test on such a box still involves all \({(n-1)}\) complex
	reciprocals. To bound it, retain the joint distribution in the coordinates
	\((r,v)=(|q|,\operatorname{Re} q)\). For a configuration at \(\E|q|=1\) its support is in
	\(\ell\le r\le U,\ -r\le v\le r\). Equation
	\eqref{eq:disk} gives \(v\ge(1-hr^2)/(2a)\). In addition
	\(v\ge r-{(n-1)}(1-x)\) and \(av\le1-r+{(n-1)}ax\), by comparing the nonnegative
	quantities \(r-v\) and \(r-1+av\) with their respective sums.
	
	Subdivide the interval for \(r\). On each subinterval \([l,u]\) use an
	affine minorant of the lower boundary and an affine majorant of the
	upper boundary. The chord of \((1-hr^2)/(2a)\) is a minorant. At a
	fixed \(r\), interpolate linearly between the lower and upper edges of
	the resulting trapezoid. Linear interpolation along each edge gives
	nonnegative weights on its four vertices, reproducing both \(r\) and
	\(v\). A zero-width vertical section is handled by either edge. The
	empirical distribution of the \({(n-1)}\) reciprocals therefore gives a
	vector of weights \(\pi_i\ge0\) on the vertices with \(\sum_i\pi_i=1\). The choice
	of weights for any one critical point is kept the same across all rows.
	
	For instance, interpolation of \(r^2\) gives \(r^2+(r-l)(u-r)\).
	Subtracting \((u-l)^2/4\) gives a lower bound. Tangents and chords of
	the logarithm give upper and lower bounds on positive intervals.
	The mean constraints, \eqref{eq:ref}, \eqref{eq:translated} and
	\eqref{eq:moment} give linear inequalities after choosing affine bounds
	in the required direction. Collect their coefficients in a matrix \(A\)
	and their upper bounds in a vector \(b\), so that \(A\pi\le b\).
	Let $f$ be the vector of coefficients of an affine majorant of
	an objective on the trapezoids. Thus the objective averaged over the
	reciprocals is at most $f^{\mathsf T}\pi$. For every nonnegative
	multiplier vector $y$, we have
	\begin{equation}\label{eq:dual}
		f^{\mathsf T}\pi\le y^{\mathsf T}b+
		\max_i\bigl(f_i-(y^{\mathsf T}A)_i\bigr).
	\end{equation}
	Indeed,
	$f^{\mathsf T}\pi=y^{\mathsf T}A\pi+(f^{\mathsf T}-y^{\mathsf T}A)\pi$.
	Since $\pi_i\ge0$, $\sum_i\pi_i=1$, and $A\pi\le b$, bounding the
	residual by its largest coefficient proves \eqref{eq:dual}.
	Taking \(f=0\) also tests feasibility. Floating-point optimization
	proposes \(y\). A box is excluded only after evaluating an outward upper
	bound for the right side with nonnegative multipliers.
	
	For a product with one factor deleted, take \(f\) to majorize the
	logarithm of a single factor on a time panel. Let \(\lambda\) be the
	trapezoid weights for the deleted entry and let
	\(M=\max_i(f_i-(y^{\mathsf T}A)_i)\). The remaining weights \({(n-1)}\pi-\lambda\)
	are nonnegative with mass \({(n-1)}-1\). The sum of the remaining logarithms
	is therefore at most \({(n-1)} y^{\mathsf T}b+(n-2)M-y^{\mathsf T}A\lambda\).
	Exponentiation is convex, giving another affine upper bound in
	\(\lambda\). If a nonnegative multiplier for the deleted entry also occurs,
	majorize its logarithm before adding it to this exponent. Jensen's
	inequality is then applied to the combined exponent with the same
	weights $\lambda$. Thus the procedure does not multiply two unrelated
	affine upper bounds. The contributions from all time panels can now be
	added before applying \eqref{eq:dual} to the deleted entries.
	When a factor can vanish, one may take a constant upper bound on its
	modulus or a positive upper bound before taking its logarithm.
	
	The tests using \eqref{eq:closed-poisson} must also accommodate a
	critical point coinciding with the contact \(w\). In the test with
	\({(n-1)}(1-x)<207/1000\) such a coincidence is impossible. Indeed if
	\(\zeta=w,\ \operatorname{Re} w\ge0\), then \(r\ge1/\sqrt{1+a^2}\) and
	\(\operatorname{Re} q=(1-hr^2)/(2a)\). The difference
	\(r-\operatorname{Re} q=r+(hr^2-1)/(2a)\) is increasing in \(r\). Thus
	\[
	r-\operatorname{Re} q\ \ge\ \frac{\sqrt{1+a^2}-a}{1+a^2}
	\ \ge\ \frac{\sqrt2-1}{2}>\frac{207}{1000}.
	\]
	It cannot exceed the sum \({(n-1)}(1-x)\) of the nonnegative differences.
	In the other Poisson tests a cell with a possible zero denominator
	is either retained as unresolved or discarded only after
	\eqref{eq:dual} gives an upper bound strictly below one on the
	\emph{number} of entries in the union of such cells. The count is an
	integer. A certified upper bound below one therefore proves that
	no reciprocal lies in the union of possible pole cells.
	The Cayley test also requires \((1-a)\max_j|q_j|<1\) before
	dividing by \(1-\zeta_j\). Hence neither a multiple unmarked zero nor
	a critical point at a pole is excluded by an undefined quotient.
	
	\subsection{The finite verification}
	Proposition~\ref{prop:finite} is the computational part of the proof.
	Sections~\ref{sec:native-derivations} and~\ref{sec:weighted-determinant-replacement}
	derive the inequalities used in the verification. Appendix~\ref{cert:S.D}
	describes the proof graphs. The archive gives each rule's input box
	and the residual boxes it returns.
	
	\begin{proof}[Proof of Proposition~\ref{prop:finite}]
		\step{Step 1. Cover the initial domain.}
		For each fixed degree start with \(0\le a\le1\) and
		\(1\le s\le1+(n-2)(1-\ell)^2\). The initial real-part interval is
		\([-1,1]\). The first-stage program uses the product and integral tests
		of Sections~\ref{sec:integral} and~\ref{sec:constraints}. It returns a
		closed rectangle in \(a,s\) for each unresolved portion. Its input
		partition and all returned endpoints are given in binary hexadecimal.
		For each degree the verifier clips the returned rectangles to
		$1667/5000\le a\le1$ and $21/20\le s\le(n+2)/4$,
		keeping $-1\le x\le1$. These bounds enclose \eqref{eq:domain} since
		$a/(1+a)\le1/2$. Of the 12,874 rectangles, 10,679 survive this
		clipping. The first-stage program \TZfile{proof/replay.py}{\texttt{replay.py}}
		compares rectangle multiplicities as well as endpoints.
		
		\step{Step 2. Exclude the boundary bands.}
		The 409 closed degree--moment bands carry the radial restriction
		$1-2^{-e}\le a<1$, where $12\le e\le18$.
		The case $a=1$ was settled in Lemma~\ref{lem:overview-endpoints}.
		The program \TZfile{new/replacements/verify_boundary.py}{\texttt{verify\_boundary.py}}
		verifies both comparisons in \eqref{eq:two-boundary-comparisons}
		on every band, as required by Corollary~\ref{cor:explicit-boundary}.
		
		\step{Step 3. Check every residual box.}
		For a rule applied to a closed box $U$, let $H_i$ denote the returned
		closed residual boxes. Their union must contain every admissible
		parameter in $U$ not excluded by the rule. To use the rule at a node
		with box $C$, let $C_j$ be its stored children. The verifier checks
		\[
		C\subseteq U\cup\bigcup_j C_j,\qquad
		C\cap U\cap H_i\subseteq\bigcup_j C_j\quad\text{for every }i .
		\]
		It checks coverage on the intervals between successive box endpoints
		and on the endpoint faces themselves, at the fixed integer degree.
		Every child has a smaller index than its parent. If an admissible
		point belongs to $C$, the first inclusion either places it in a child
		or puts it in $U$. In the latter case the rule puts it in some $H_i$,
		and the second inclusion places it in a child. This proves exclusion
		by induction, including nodes with no children. Each nonempty clipped
		root rectangle from Step~1 lies in its designated node. The counts are
		
		\begin{center}
			\begin{tabular}{@{}rrrr@{}}
				\toprule
				Degree \(n\)&Initial rectangles&Nodes&Rule entries\\
				\midrule
				21--30&1,909&1,909&1,909\\
				31--40&2,076&2,779&2,643\\
				41--50&2,141&18,093&15,460\\
				51--60&2,185&24,203&19,489\\
				61--70&2,259&27,613&22,116\\
				71--80&2,304&34,276&27,855\\
				\midrule
				Total&12,874&108,873&89,472\\
				\bottomrule
			\end{tabular}
		\end{center}
		
		Appendix~\ref{sec:replay} and Appendix~\ref{cert:S.D} specify the
		finite calculation. The program
		\TZfile{review/check_closed_cover.py}{\texttt{check\_closed\_cover.py}}
		checks the root intersections and the containment conditions
		in Step~3 for all 60 graphs. For each local rule the arithmetic
		obligation is to show that its returned union contains every feasible
		point of its input box. A recomputed residual union can therefore
		replace the stored one whenever it is contained in the stored union.
		When the stored union is empty, the recomputed union must also be empty.
		There are 89,472 rule entries and 46,551 distinct source claims.
		Appendices~\ref{cert:S.D}--\ref{cert:S.W} give the rule data and
		the replacements used in this induction.
	\end{proof}
	
	Theorem~\ref{thm:main} now follows from Lemmas~\ref{lem:overview-endpoints}, \ref{lem:normalize}, \ref{lem:degrees}, and Proposition~\ref{prop:finite}, as shown at the end of Section~\ref{sec:overview}.

	\appendix
	\section{Arithmetic and reproduction}\label{sec:replay}
	
	Table~\ref{tab:certificates} identifies the computational certificates used
	in the proof. Appendices~\ref{cert:S.R0}--\ref{cert:S.W} specify the
	analytic estimates and parameter domains for the individual certificates.
	The commands for each appendix are listed in
	\TZfile{REPRODUCTION.tsv}{\texttt{REPRODUCTION.tsv}}. File names link
	directly to the cited revision. Every interval in the verification is
	closed unless an endpoint is excluded analytically.
	
	We use the notation of Section~\ref{sec:notation}. To facilitate comparison
	with the archived certificate files, we retain $N=n-1$ as the number of
	critical points and write $r_j=|q_j|$ in estimates involving the moduli.
	The following correspondence explains the local coordinates used in the
	original arithmetic records:
	\begin{center}
		\begin{tabular}{@{}ll@{}}
			\toprule
			Certificate coordinate & Mathematical meaning \\
			\midrule
			\texttt{Y} & $s=\E|q|^2$ \\
			First-moment field \texttt{s} & $\E|q|$ \\
			Origin-range field \texttt{x} & $x/a=\operatorname{Re}\mu/a$ \\
			Large-degree mass $H$ & $\|q\|_2$ \\
			Scaled deviations $d_j$ & $b_j=(|q_j|-1)/(a\|q\|_2)$ \\
			Entropy coordinate $D$ & $E=-\log P$ \\
			\bottomrule
		\end{tabular}
	\end{center}
	In the mathematical derivations, $\E$ denotes arithmetic averaging and
	$E$ denotes entropy. The coordinate conventions do not alter any input
	interval, field name, or arithmetic operation in the archived programs.
	
	\begin{table}[htbp]
		\centering\small
		\caption{Certificates used in the proof.}\label{tab:certificates}
		\begin{tabular}{@{}lll@{}}
			\toprule
			Entry & Assertion & Range or record \\
			\midrule
			R0 & Lemma~\ref{lem:small-radius} & $0<a\le1/10$, every degree \\
			R1 & Lemma~\ref{lem:small-radius} & 36 jobs, $21\le n\le251$ \\
			V & Lemma~\ref{lem:variance-cut} & Six closed degree intervals \\
			L & Lemma~\ref{lem:degrees}, Step 1 & $6\le n\le20$, indexed by degree \\
			B & Lemma~\ref{lem:degrees}, Step 3 & $n\ge1401$, $1/10\le a\le1/2$ \\
			U & Lemma~\ref{lem:degrees}, Steps 3 and 4 & $n\ge1001$, $1/2\le a<1$ \\
			M & Lemma~\ref{lem:degrees}, Step 4 & 4,038 middle-annulus slabs, $251\le n\le1401$ \\
			H & Lemma~\ref{lem:degrees}, Step 4 & Outer joins, $251\le n\le1001$ \\
			G & Lemma~\ref{lem:degrees}, Step 5 & $81\le n\le251$, $6/25\le a<1$ \\
			D & Proposition~\ref{prop:finite} & 60 degree files and rule indices \\
			C & Proposition~\ref{prop:finite} & One Newton test, 409 bands \\
			W & Weighted determinant rule & 4,382 complete graph applications \\
			\bottomrule
		\end{tabular}
	\end{table}
	
	Section~\ref{sec:weighted-determinant-replacement} derives the weighted
	integral rule W. As an example of the degree-indexed certificate L, the
	entry for $n=13$ and $a\in[27/32,28/32]$ in Appendix~\ref{cert:S.L} uses
	the translated determinant inequality, whereas the adjacent interval
	$[26/32,27/32]$ uses the concavity inequality. For each degree in
	Appendix~\ref{cert:S.D}, the verification data specify the input domain,
	arithmetic settings, and residual union of every indexed rule. The proof
	graph records the applications of the rules, allowing the same rule to be
	applied at several nodes.
	
	\subsection{Interval arithmetic}
	
	The elementary operations use closed outward enclosures. Binary64
	arithmetic is performed without fast-math reassociation or contraction.
	Each interval operation either widens correctly rounded endpoints or uses
	an explicit error bound. Square roots are restricted to the nonnegative
	part of an interval only when the quantity being enclosed is known to be
	nonnegative. The reference implementation uses MPFR \cite{FHLPZ07} with
	directed rounding for transcendental functions. The accelerated
	implementation uses dyadic table entries enclosed by downward and upward
	MPFR evaluations.
	
	The local error bounds for the accelerated logarithm and exponential do
	not require a system logarithm or exponential. For $|v|\le1/64$, the
	Taylor polynomial of degree eight for $\log(1+v)/v$ has absolute remainder
	at most $|v|^9/[10(1-|v|)]$, with the continuous interpretation at $v=0$.
	On an exponential table interval of length $1/64$, the Taylor polynomial
	of degree six has absolute remainder at most $e^{1/64}(1/64)^7/7!$.
	
	The coefficients of both polynomials have absolute value at most one.
	For binary64 let $u=2^{-53}$. A degree-eight Horner evaluation uses
	at most sixteen rounded arithmetic operations along any coefficient
	path. Allowing one more rounding for the coefficient itself, the
	usual product bound in the Horner estimate \cite[\S5.1, (5.3)]{Hig02}
	gives the following absolute error bound:
	\begin{equation}\label{cert:eq:horner-error}
		\frac{20u}{1-20u}\sum_{k=0}^8 64^{-k}<2^{-48},
	\end{equation}
	apart from subnormal rounding. With gradual underflow an operation
	can be written with relative error at most $u$ and an additional
	absolute error at most $2^{-1075}$. Each additive error is propagated
	through at most sixteen factors of magnitude at most $1+u$, since
	the Horner argument has modulus at most $1/64$. Their total is less
	than $40\cdot2^{-1074}$. The reduced exponential argument is
	rounded with absolute error at most $2^{-58}$, which changes the
	exponential by at most $e^{1/64}2^{-58}$. Together with
	\eqref{cert:eq:horner-error} and the two Taylor remainder bounds
	above, these errors are covered by widening each polynomial value
	by $2^{-47}$. The local enclosures are combined with the enclosed
	table entries by interval arithmetic. The directed polynomial bounds
	are implemented in the arithmetic source listed under certificate D.
	Optimizer stopping tolerances do not enter the dual bound \eqref{eq:dual}.
	
	\subsection{Reproducing the exclusions}
	
	Appendix~\ref{cert:S.D} specifies the first-stage integral computation
	and the closed-box induction used in Proposition~\ref{prop:finite}.
	For each application of a local arithmetic rule, the archive records
	the exact input box, the returned residual union, and the inclusion
	required by the induction.
	\begin{itemize}
		\item All 409 boundary bands satisfy \eqref{eq:two-boundary-comparisons}
		with rational endpoints. The interior cover uses
		\eqref{eq:rational-gap-test} for 161 distinct local records, comprising
		189 applications. Their certified residual unions satisfy the
		containment conditions required by the cover.
		\item For the 447 source claims that used the earlier angular test,
		the program \TZfile{new2/angular_disabled/verify_chain.py}{\texttt{verify\_chain.py}}
		checks the residual inclusions with that test disabled.
		The program \TZfile{new2/audit/audit_angular_applications.py}{\texttt{audit\_angular\_applications.py}}
		verifies all 1,366 uses in the graphs. The replacement trees contain
		14,346 arithmetic nodes.
		\item The weighted determinant rule of
		Section~\ref{sec:weighted-determinant-replacement} is used in 4,382
		applications, corresponding to 2,993 distinct arithmetic claims.
	\end{itemize}
	\TZfile{README.md}{\texttt{README.md}} gives the commands for reproducing
	the arithmetic. The default run of \TZfile{verify.py}{\texttt{verify.py}}
	checks the digests in \TZfile{SHA256SUMS}{\texttt{SHA256SUMS}}, the fixed
	comparisons, and the closed covers. For family W it verifies the stored
	arithmetic reports. The option \texttt{--full-arithmetic} also recomputes
	the contractions and integral leaves of W. Other local rules have separate
	replay commands. A proposed multiplier from a floating-point optimizer
	is used only after directed arithmetic verifies
	the required bound.
	
	\begingroup
	\certificatefont
	\setlength{\emergencystretch}{3em}
	\section{The origin range}\label{cert:S.R0}
	
	\noindent\textit{Certificate family R0.}
	We establish the part of Lemma~\ref{lem:small-radius} concerning
	$0<a\le1/10$. The proof applies even under the weaker assumption
	$\sum_{j=1}^N|q_j|\le N$. The case $a=0$ follows directly from
	Lemma~\ref{lem:overview-endpoints}.
	
	Assume throughout Appendix~\ref{cert:S.R0} that $0<a\le1/10$ and
	$S:=\sum_{j=1}^N r_j\le N$. For the unit directions of the reciprocal
	critical points, set
	\[
	u_j=\frac{q_j}{r_j},\qquad c_j=\operatorname{Re}u_j,
	\qquad m=\operatorname{Re}\E u^2,\qquad X=\frac{x}{a}.
	\]
	Thus $X$ is the rescaled real mean denoted by \texttt{x} in certificate R0.
	Put
	\[
	A=a\sqrt N,\qquad \rho_j=|a+hq_j|,
	\qquad L=\log(1+N(1-a)),
	\qquad B=\{j:r_j\le3\}.
	\]
	The sum of the moduli outside $B$ is denoted by
	$E_*:=\sum_{j\notin B}r_j$. Define the nonnegative disk defect
	$g_j=(1+ac_j)r_j-1$. By \eqref{eq:disk},
	\begin{equation}\label{r0:eq:disk-slack}
		\sum_{j=1}^N g_j\le A^2X,\qquad
		r_j\ge r_{0,j}:=\frac1{ac_j+\sqrt{1-a^2(1-c_j^2)}}\ge\ell.
	\end{equation}
	The subscript $0$ indicates the modulus for which the corresponding
	critical point lies on the unit circle.
	
	By \eqref{eq:input-reflected-product}, $\sum_{j=1}^N\log\rho_j\ge L$.
	For completeness, the identity underlying this bound is obtained by
	evaluating $p'$ at $1/a$:
	\[
	\frac{\prod_{j=1}^N(a+hq_j)}{\prod_{i=1}^N(1-az_i)/(a-z_i)}
	=1+h\sum_{i=1}^N\frac1{1-az_i}.
	\]
	The modulus of the denominator on the left is at least one, and the real
	part of the right side is at least $1+N(1-a)$.
	
	Define
	\[
	\theta=\frac{1-m}{4(1+a)},\qquad y=X-\theta,
	\qquad \beta=\left(1-a-\frac13-\frac{a^2}{6(1+a)}\right)^{-1}.
	\]
	At $r=r_{0,j}$ one has $|a+hr_{0,j}u_j|=1$ and
	\[
	(1+ac_j)r_{0,j}-1\ge\frac{a^2(1-c_j^2)}{2(1+a)}.
	\]
	The triangle inequality and $\log t\le t-1$ give
	\[
	\log\rho_j\le h(r_j-r_{0,j})
	\le(1+a)\bigl[g_j-((1+ac_j)r_{0,j}-1)\bigr].
	\]
	Summing, using $\E c_j^2=(1+m)/2$ and \eqref{r0:eq:disk-slack}, yields
	the bound \eqref{eq:small-radius-drift} in the present notation:
	\begin{equation}\label{r0:eq:drift}
		A^2y\ge\frac{L}{1+a}>0.
	\end{equation}
	For $r_j>3$,
	\[
	g_j-\frac{a^2(1-c_j^2)}{2(1+a)}
	\ge r_j\left(1-a-\frac13-\frac{a^2}{6(1+a)}\right).
	\]
	The summands on the left are nonnegative for all $j$, by
	\eqref{r0:eq:disk-slack} and the lower bound for the defect at $r_{0,j}$.
	Consequently,
	\begin{equation}\label{r0:eq:tail-mass}
		E_*\le\beta A^2y,\qquad \beta a<0.177.
	\end{equation}
	Put $\lambda=1-2\beta a>0.646$ and $\ell_1=\theta+\lambda y$.
	Since $a\operatorname{Re}\sum_{j=1}^N q_j=A^2X$, we obtain
	\begin{equation}\label{r0:eq:bounded-drift}
		a\left(\operatorname{Re}\sum_{j\in B}q_j-E_*\right)
		\ge A^2\ell_1,\qquad X\le1/a.
	\end{equation}
	
	For $k=2,3$, let $Q_k=N^{-1}\sum_{j\in B}r_j^k$. On $B$,
	$0\le g_j\le2+3a$ and
	\[
	r_j-1=\frac{g_j-ac_j}{1+ac_j},\qquad
	\sum_{j\in B}(r_j-1)\le0.
	\]
	It follows that
	\[
	\frac1N\sum_{j\in B}(r_j-1)^2
	\le\frac{a^2[1+(2+5a)X]}{(1-a)^2}.
	\]
	Indeed, $(g_j-ac_j)^2\le(2+5a)g_j+a^2$, and the sum of $g_j$ is
	bounded by \eqref{r0:eq:disk-slack}. Expanding $r_j^2$ and $r_j^3$ about
	$r_j=1$, and using $r_j+2\le5$ on $B$, gives
	\begin{equation}\label{r0:eq:bounded-moments}
		\begin{aligned}
			Q_2&\le1+\frac{a^2[1+(2+5a)X]}{(1-a)^2},\\
			Q_3&\le1+\frac{5a^2[1+(2+5a)X]}{(1-a)^2}.
		\end{aligned}
	\end{equation}
	In particular, $Q_2\le1.013+0.031X$ and $Q_3\le1.062+0.155X$.
	The following upper bounds follow directly from \eqref{r0:eq:bounded-moments}:
	\begin{equation}\label{r0:eq:moment-table}
		\begin{array}{c|cc}
			\text{Condition} & Q_2\text{ upper bound}&Q_3\text{ upper bound}\\ \hline
			X\le0.5&1.028&1.14\\
			X\le2&1.075&1.371\\
			X\le1/a&1.322&2.607
		\end{array}
	\end{equation}
	
	\subsection{The signed second moment on the bounded radii}\label{cert:S.R0.1}
	
	Let $v=(1+m)/2=\E c^2$ and $d=\E c$. Since
	$\operatorname{Re}\E q=aX$, equation \eqref{r0:eq:disk-slack} gives
	\begin{equation}\label{r0:eq:direction-mean}
		|d|\le aX+\E|(r-1)c|
		\le aX+\frac{av+a^2X}{1-a}
		=\frac{a(v+X)}{1-a}.
	\end{equation}
	For $d<1$, applying the inequality $(1-c_j)(c_j-z)^2\ge0$ with
	$z=(d-v)/(1-d)$ yields
	\[
	\E c^3\le v-\frac{(v-d)^2}{1-d}.
	\]
	The case $d=1$ follows by continuity. Since $\operatorname{Re}u_j^2=2c_j^2-1$,
	\begin{equation}\label{r0:eq:direction-cubic}
		\E[c\operatorname{Re}u^2]=2\E c^3-d\le2v(1-v)+|d|.
	\end{equation}
	To verify the last inequality, subtract $2v(1-v)$ from
	$2v-2(v-d)^2/(1-d)-d$. The difference is
	$d[1-2(1-v)^2/(1-d)]$. For $d\ge0$ it is at most $d$; for $d<0$
	the factor in brackets lies in $[-1,1]$.
	
	The identity $r_j=(1+g_j)/(1+ac_j)$ gives the expansion
	\begin{equation}\label{r0:eq:radius-expansion}
		r_j^2=1-2ac_j+
		\frac{a^2c_j^2(3+2ac_j)}{(1+ac_j)^2}
		+\frac{(2+g_j)g_j}{(1+ac_j)^2}.
	\end{equation}
	Set $\nu=N^{-1}\operatorname{Re}\sum_{j\in B}q_j^2$.
	Multiply \eqref{r0:eq:radius-expansion} by $\operatorname{Re}u_j^2$
	and sum over $B$. The contribution of the first two terms over all
	indices is at least $m-2a[2v(1-v)+|d|]$ by
	\eqref{r0:eq:direction-cubic}. Omitting the indices outside $B$ costs at
	most $(1+2a)E_*/(3N)$. For the third term, use
	$c_j^2(1-2c_j^2)_+\le1/8$; for the fourth, use
	$g_j\le2+3a$ on $B$ and \eqref{r0:eq:disk-slack}. Combining the bounds
	with \eqref{r0:eq:direction-mean} and \eqref{r0:eq:tail-mass}, we obtain
	\begin{equation}\label{r0:eq:signed-moment}
		\begin{aligned}
			\nu\ge{}&m-2a\left[\frac{1-m^2}{2}
			+\frac{a(v+X)}{1-a}\right]\\
			&-\frac{a^2(3+2a)}{8(1-a)^2}
			-\frac{(4+3a)a^2X}{(1-a)^2}
			-\frac{(1+2a)\beta a^2y}{3}.
		\end{aligned}
	\end{equation}
	
	\subsection{The origin interval for \texorpdfstring{$N\ge10{,}000$}{N >= 10,000}}\label{cert:S.R0.2}
	
	We first establish the product estimates and the centered integral
	identity valid for every $N$. The lower bound $N\ge10{,}000$ is used only
	in the numerical comparisons at the end of this subsection.
	
	\subsubsection{Reflection and angular slack}\label{cert:S.R0.2-section-4}
	
	For $N\ge10{,}000$, the definition of $L$ gives $L>9.10$. In particular,
	\eqref{r0:eq:drift} gives
	\begin{equation}\label{r0:eq:large-drift}
		A^2y>8.27.
	\end{equation}
	The change of variable $w=u/\sqrt N$ in $J(a)$ and the bound
	$|J(a)|\le aP/n$ from \eqref{eq:J} give
	\begin{equation}\label{r0:eq:scaled-primitive}
		\left|\sqrt N\mu\int_0^A F(u/\sqrt N)\,du\right|\le a,
		\qquad
		\left|\int_0^A F(u/\sqrt N)\,du\right|\le\frac An.
	\end{equation}
	Here $P\le1$ and $|\mu|\le1$ by $S\le N$. In the range $N\ge10{,}000$,
	$A/n\le0.001$.
	
	\subsubsection{Two bounds for the same product}\label{cert:S.R0.2-section-14}
	
	For $0\le t\le1$, set
	\[
	U(t)=\log\left|\prod_{j\in B}(1-atq_j)\right|+atE_*.
	\]
	Since $a r_j\le3/10$ on $B$, the logarithm has no singularity there.
	For $j\notin B$, the triangle inequality gives
	$|1-atq_j|\le e^{atr_j}$. Hence $|F(at)|\le e^{U(t)}$ and
	\begin{equation}\label{r0:eq:deleted-product}
		\sum_{j=1}^N r_j^2|F_j(at)|
		\le\left[N\left(Q_2+\frac{atQ_3}{1-3a}\right)+E_*^2\right]e^{U(t)}.
	\end{equation}
	For $j\in B$, the bound follows from
	\[
	\frac{r_j^2}{|1-atq_j|}
	\le r_j^2+\frac{at r_j^3}{1-3a}.
	\]
	For $j\notin B$, omitting the $j$th factor leaves an exponential bound
	no larger than $e^{U(t)}$, and $\sum_{j\notin B}r_j^2\le E_*^2$.
	
	Define $V=\nu-2aQ_3/[3(1-3a)]$, where $\nu$ is the signed moment in
	\eqref{r0:eq:signed-moment}. The Taylor expansion of the logarithm through
	the quadratic term, together with \eqref{r0:eq:bounded-drift}, gives
	\begin{equation}\label{r0:eq:quadratic-envelope}
		U(t)\le-A^2\left(\ell_1t+\frac V2t^2\right),\qquad 0\le t\le1.
	\end{equation}
	For $m\ge0$, substitution of \eqref{r0:eq:bounded-moments} into
	\eqref{r0:eq:signed-moment} gives
	\begin{equation}\label{r0:eq:V-lower}
		V\ge m-0.1(1-m^2)-0.129-0.091X-0.008y.
	\end{equation}
	Indeed, apart from $a(1-m^2)$, the five loss terms are bounded respectively
	by $0.02223(1+X)$, $0.00494$, $0.05309X$, $0.00708y$, and
	$0.10113+0.01471X$, by $a\le1/10$ and \eqref{r0:eq:tail-mass}.
	Their sums give the rounded coefficients in \eqref{r0:eq:V-lower}.
	
	A second upper bound retains the loss at the endpoint $t=1$. Use the
	entropy function $\phi(z)=z-\log(1+z)$ from Section~\ref{sec:input}.
	The scalar inequality \eqref{eq:scalar-reflected-entropy}, together with
	\eqref{eq:reflected-factor-square}, gives
	\[
	\phi(r_j-1)+1-|\zeta_j|\ge\frac89\log\rho_j.
	\]
	For $r_j>3$, one also has
	\begin{equation}\label{r0:eq:large-radius-loss}
		(1-a)r_j-1\ge\frac89\log\rho_j+\frac{r_j}{5}.
	\end{equation}
	Indeed, $\rho_j\le r_j+0.1$; the inequality follows by evaluating the
	resulting scalar comparison at $r_j=3$ and differentiating for $r_j\ge3$.
	Using $|1-aq_j|=r_j|\zeta_j|$, we obtain
	\begin{equation}\label{r0:eq:endpoint-envelope}
		\begin{aligned}
			-U(1)\ge{}&N-S+\sum_{j\in B}[\phi(r_j-1)+1-|\zeta_j|]\\
			&+\sum_{j\notin B}[(1-a)r_j-1]\\
			\ge{}&\frac89L+\frac15E_*.
		\end{aligned}
	\end{equation}
	A zero endpoint factor is interpreted by a limiting inequality. In the
	range $N\ge10{,}000$, \eqref{r0:eq:endpoint-envelope} gives $|F(a)|<0.00031$.
	
	Interpolation at $0,0,1$ gives a second product envelope. For $j\in B$,
	\[
	\log|1-atq_j|=-\operatorname{Re}\sum_{k=1}^\infty
	\frac{(aq_j)^k t^k}{k}.
	\]
	The difference between this function and
	$t^2\log|1-aq_j|-(t-t^2)a\operatorname{Re}q_j$ is bounded above by
	\[
	t^2(1-t)|aq_j|^3
	\sum_{k=3}^\infty\frac{k-2}{k}|aq_j|^{k-3}
	\le\frac{t^2(1-t)|aq_j|^3}{3(1-3a)^2}.
	\]
	The linear term $atE_*$ has zero interpolation error. Therefore,
	\eqref{r0:eq:bounded-drift}, \eqref{r0:eq:endpoint-envelope}, and
	$0\le t\le1$ give
	\begin{equation}\label{r0:eq:interpolated-envelope}
		U(t)\le-\alpha t(1-t)-\left(\frac89L+\frac15E_*\right)t^2,
	\end{equation}
	where
	\begin{equation}\label{r0:eq:alpha}
		\alpha=A^2(\ell_1-\omega),\qquad
		\omega=\frac{aQ_3}{3(1-3a)^2}\le0.073+0.011X.
	\end{equation}
	
	\subsubsection{The range $m\ge0$, $X\le2$}\label{cert:S.R0.2-section-34}
	
	We use the variable $u=w\sqrt N$. Suppose first that $V<0$. By
	\eqref{r0:eq:quadratic-envelope}, $U(u/A)\le-cu$ for $0\le u\le A$,
	where $c=A(\ell_1+V/2)$. Equation \eqref{r0:eq:V-lower} gives
	\[
	\theta+V/2\ge0.9545\theta+m/2-0.1145-0.0495y
	\ge0.102-0.0495y.
	\]
	The last comparison uses $\theta\ge(1-m)/4.4$ and $m\ge0$. Since
	$\lambda>0.646$, we have
	\begin{equation}\label{r0:eq:negative-V-drift}
		c\ge A(0.102+0.596y).
	\end{equation}
	For $N\ge10{,}000$, equation \eqref{r0:eq:large-drift} gives
	$c>2\sqrt{0.102\cdot0.596\cdot8.27}>1.418$.
	Integrating \eqref{eq:overview-ordinary} and using
	\eqref{r0:eq:scaled-primitive}, \eqref{r0:eq:deleted-product}, and
	\eqref{r0:eq:moment-table}, we find that the contribution other than the
	primitive term is at most
	\[
	\frac{1.075+0.1\cdot1.371/0.7}{c^2}
	+\left(\frac{0.177}{0.596}\right)^2+|F(a)|<0.73.
	\]
	Adding the primitive bound $a\le0.1$ contradicts the integrated identity.
	
	Suppose next that $V\ge0$ and put $c=A\ell_1$. For $0.5\le X\le2$,
	\eqref{r0:eq:large-drift} and $\ell_1\ge\lambda X$ give
	$c\ge\lambda\sqrt{8.27X}>1.313$. Integrating \eqref{eq:overview-ordinary} and applying
	\eqref{r0:eq:deleted-product} gives an upper bound for the nonprimitive terms of
	\[
	\frac{1.271}{1.313^2}+\left(\frac{0.177}{0.646}\right)^2+0.00031
	<0.82.
	\]
	Again the primitive term is at most $0.1$.
	
	For $X\le0.5$, equation \eqref{r0:eq:large-drift} gives
	\begin{equation}\label{r0:eq:positive-V-drift}
		c\ge2\sqrt{\lambda\theta\cdot8.27}\ge2.20\sqrt{1-m},
	\end{equation}
	with a strict last inequality for $m<1$. If $m\le0.4$, the linear
	exponential bound already gives a contradiction: use
	$c\ge2.20\sqrt{0.6}$, $Q_2\le1.028$, and $Q_3\le1.14$ in
	\eqref{r0:eq:deleted-product}. We may therefore assume
	$0.4\le m\le1$ and $X\le0.5$. By \eqref{r0:eq:V-lower},
	\begin{equation}\label{r0:eq:V-positive-range}
		V\ge0.821-1.2(1-m)>0.
	\end{equation}
	
	We now center the integration variable in the second-moment contribution.
	For $u\ge0$, set $K(u)=e^{-cu-Vu^2/2}$ and
	\begin{equation}\label{r0:eq:kernel-def}
		I_k=\int_0^\infty u^k K(u)\,du,\qquad k=0,1,2.
	\end{equation}
	Writing $\xi=N^{-1}\sum_{j\in B}q_j^2$, integration of
	\eqref{eq:overview-ordinary} gives the exact identities
	\begin{equation}\label{r0:eq:centered-integral}
		\begin{aligned}
			1={}&\sqrt N\mu\int_0^A F(u/\sqrt N)\,du+F(a)\\
			&+\frac1N\sum_{j=1}^N q_j^2\int_0^A uF_j(u/\sqrt N)\,du,\\
			\frac1N\sum_{j\in B}q_j^2 F_j(u/\sqrt N)
			={}&\xi F(u/\sqrt N)
			+\frac{u}{N^{3/2}}\sum_{j\in B}q_j^3F_j(u/\sqrt N).
		\end{aligned}
	\end{equation}
	The second identity follows from $(1-wq_j)F_j(w)=F(w)$.
	Subtract the constant $I_0/2$ from $u$ in the term with coefficient $\xi$.
	By \eqref{r0:eq:scaled-primitive}, the cost of the subtraction is at most
	$0.001Q_2I_0/2$. Since $0\le K\le1$,
	\[
	\int_0^\infty|u-I_0/2|K(u)\,du\le I_1-I_0^2/4.
	\]
	Consequently, \eqref{r0:eq:centered-integral} and
	\eqref{r0:eq:quadratic-envelope} imply
	\begin{equation}\label{r0:eq:centered-upper}
		\begin{aligned}
			1\le{}&a+\frac{A}{n}\frac{I_0Q_2}{2}+|F(a)|
			+Q_2\left(I_1-\frac{I_0^2}{4}\right)\\
			&+\frac{Q_3 I_2}{\sqrt N(1-3a)}
			+\left(\frac{0.177}{0.646}\right)^2.
		\end{aligned}
	\end{equation}
	The last term follows from \eqref{r0:eq:tail-mass} and $c\ge A\lambda y$,
	using $\int_0^\infty ue^{-cu}\,du=c^{-2}$.
	
	The integrals $I_0,I_1,I_2$ satisfy
	\begin{equation}\label{r0:eq:kernel-moments}
		I_1\le I_0^2\le2I_1,\qquad
		1=cI_0+VI_1,\qquad
		I_2\le\min\left\{2I_0I_1,\sqrt{\frac\pi2}V^{-3/2}\right\}.
	\end{equation}
	The first lower bound and $I_2\le2I_0I_1$ follow from
	$K(u)K(v)\ge K(u+v)$ and convolution. The upper bound $I_0^2\le2I_1$
	follows by integrating over $0\le v\le u$ and using $K(v)\le1$.
	Integration of $-K'=(c+Vu)K$ gives the middle identity, and comparison
	with the Gaussian gives the last bound.
	
	For $0.4\le m\le0.97$, write $b=\sqrt{1-m}$. By
	\eqref{r0:eq:positive-V-drift} and \eqref{r0:eq:V-positive-range},
	\[
	0.88V+\sqrt{0.88}\,c
	\ge0.88(0.821-1.2b^2)+2.20\sqrt{0.88}\,b>1.
	\]
	The quadratic on the right is concave, and it exceeds one at both
	endpoints of $[\sqrt{0.03},\sqrt{0.6}]$. Equation
	\eqref{r0:eq:kernel-moments} implies $I_1\le0.88$ and
	$I_1-I_0^2/4\le0.66$. Thus the right side of
	\eqref{r0:eq:centered-upper} is less than
	\[
	0.1+0.001+0.00031+1.028\cdot0.66
	+\frac{1.14}{70}\,2\sqrt2\,(0.88)^{3/2}+0.0751<0.90.
	\]
	
	If $m>0.97$, then $V>0.785$. For $c\ge0.30$,
	\eqref{r0:eq:kernel-moments} gives $I_1\le1$. The upper bound in
	\eqref{r0:eq:centered-upper} is therefore less than
	\[
	0.1+0.001+0.00031+1.028\cdot0.75
	+\frac{1.14}{70}\frac{\sqrt{\pi/2}}{0.785^{3/2}}+0.0751<0.98.
	\]
	If $c<0.30$, equations \eqref{r0:eq:large-drift} and
	\eqref{r0:eq:positive-V-drift} give
	$A>17.8$, $X<0.0261$, and $m>0.9814$. Since $0<y\le X$,
	\eqref{r0:eq:V-lower} gives
	\[
	V>0.9814-0.1(1-0.9814^2)-0.129-0.099\cdot0.0261>0.846.
	\]
	A sharper convolution comparison is
	\begin{equation}\label{r0:eq:strong-convolution}
		I_0^2\ge I_1(1+VI_1/3).
	\end{equation}
	Indeed, writing $z=u+v$ in the double integral for $I_0^2$ and applying
	$e^{Vu(z-u)}\ge1+Vu(z-u)$ gives
	$I_0^2\ge I_1+(V/6)\int_0^\infty z^3K(z)\,dz$. In the double integral
	for $I_1^2$, use polar coordinates $u=z\cos\vartheta$,
	$v=z\sin\vartheta$, $0\le\vartheta\le\pi/2$. Since
	$u+v\ge z$ and $\int_0^{\pi/2}\cos\vartheta\sin\vartheta\,d\vartheta=1/2$,
	we obtain $I_1^2\le\frac12\int_0^\infty z^3K(z)\,dz$, proving
	\eqref{r0:eq:strong-convolution}.
	It follows that $I_1-I_0^2/4\le3I_1/4-VI_1^2/12\le2/(3V)$,
	since $I_1\le1/V$. By \eqref{r0:eq:bounded-moments}, $Q_2<1.014$ and
	$Q_3<1.067$; moreover $\sqrt N>178$. Thus the right side of
	\eqref{r0:eq:centered-upper} is less than
	\[
	\begin{aligned}
		&0.1+0.001+0.00031+\frac{1.014\cdot2}{3\cdot0.846}\\
		&\qquad+\frac{1.067}{178\cdot0.7}
		\frac{\sqrt{\pi/2}}{0.846^{3/2}}+0.0751<0.992.
	\end{aligned}
	\]
	This completes the exclusion when $m\ge0$ and $X\le2$.
	
	\subsubsection{The remaining parameters}\label{cert:S.R0.2-section-52}
	
	It remains to consider (i) $m<0$, $X\le2$, and (ii) $X>2$.
	We use \eqref{r0:eq:interpolated-envelope} with the constants in
	Table~\ref{tab:r0:large-constants}; in both cases put $v=8.08$.
	Here $s_0$ is a scalar lower-bound constant, not the second moment $s$.
	
	\begin{table}[htbp]
		\centering
		\caption{Constants for the remaining ranges with $N\ge10{,}000$.}
		\label{tab:r0:large-constants}
		\begin{tabular}{@{}lrrrrr@{}}
			\toprule
			Case & $d$ & $s_0$ & $R$ & $K$ & $K_0$\\
			\midrule
			(i) & 0.15 & 5.25 & 0.28 & 1.275 & 1.155\\
			(ii) & 0.4 & 2.64 & 0.303 & 1.70 & 1.472\\
			\bottomrule
		\end{tabular}
	\end{table}
	
	The constants satisfy
	\begin{equation}\label{r0:eq:large-constants}
		\alpha\ge dA^2+s_0,\qquad aE_*\le R\alpha,
		\qquad \frac89L\ge v.
	\end{equation}
	Indeed, \eqref{r0:eq:alpha} and $\lambda>0.646$ give
	\begin{equation}\label{r0:eq:alpha-lower}
		\ell_1-\omega\ge0.989\theta+0.635y-0.073.
	\end{equation}
	In case (i), $\theta>1/4.4$, so the right side is at least
	$0.15+0.635y$, and $0.635\cdot8.27>5.25$. In case (ii), $X>2$
	and $y>1.5$, so \eqref{r0:eq:alpha-lower} is at least both
	$0.4+0.32y$ and $0.586y$. Now \eqref{r0:eq:large-drift} and
	\eqref{r0:eq:tail-mass} give the bounds for $\alpha$ and $aE_*$ in
	\eqref{r0:eq:large-constants}. The bound for $L$ follows from $L>9.10$.
	Moreover, \eqref{r0:eq:moment-table} gives
	\begin{equation}\label{r0:eq:large-integrand-constants}
		Q_2+\frac{atQ_3}{1-3a}\le
		\begin{cases}
			K_0,&0\le t\le0.4,\\
			K,&0\le t\le1.
		\end{cases}
	\end{equation}
	For example, the bound in case (ii) for $t\le0.4$ follows from
	$1.322+0.4\cdot0.1\cdot2.607/0.7<1.472$.
	
	By \eqref{r0:eq:large-integrand-constants}, \eqref{r0:eq:deleted-product},
	and \eqref{r0:eq:centered-integral}
	(the first identity without centering), it suffices to bound the
	integral of
	\[
	t\left(KA^2+(aE_*)^2\right)e^{U(t)},
	\]
	using $K_0$ in place of $K$ on $[0,0.4]$. We also retain the primitive
	bound $a\le0.1$ and the endpoint bound $|F(a)|<0.00031$.
	
	On $[0,0.4]$, extending the linear exponential integral to infinity
	and using \eqref{r0:eq:large-constants} gives the upper bound
	\begin{equation}\label{r0:eq:early-large}
		\frac{K_0(\alpha-s_0)/d+R^2\alpha^2}
		{\min\{\alpha,0.6\alpha+0.4v\}^2}.
	\end{equation}
	The expression in \eqref{r0:eq:early-large} is less than $0.64$ in
	case (i) and less than $0.45$ in case (ii). To verify the comparisons
	on $s_0\le\alpha\le v$, maximize $(\alpha-s_0)/\alpha^2$ at
	$\min\{v,2s_0\}$, whenever the interval is nonempty. On $\alpha\ge v$,
	subtract the numerator from $q(0.6\alpha+0.4v)^2$, with $q=0.64$
	or $q=0.45$, respectively. Both resulting quadratics have positive
	leading coefficients and negative discriminants.
	
	On a panel $[b,c]\subset(0,1)$, use the inequalities
	\[
	t(1-t)(\alpha-s_0)e^{-(\alpha-s_0)t(1-t)}\le e^{-1},
	\qquad
	\alpha^2 e^{-\alpha t(1-t)}\le\frac4{e^2t^2(1-t)^2}.
	\]
	Since $s_0t(1-t)+vt^2\ge kt$, where $k=s_0+(v-s_0)b$ in the
	panels under consideration, and $t^2\ge b^2+2b(t-b)$, the two
	contributions on the panel are bounded by
	\begin{align}
		B_{b,c}&=\frac{K(e^{-kb}-e^{-kc})}{de(1-c)k},
		\label{r0:eq:middle-bounded}\\
		H_{b,c}&=\frac{4R^2e^{-vb^2}(1-e^{-2vb(c-b)})}
		{e^2\min\{b(1-b)^2,c(1-c)^2\}\,2vb}.
		\label{r0:eq:middle-tail}
	\end{align}
	For the panels $[0.4,0.7]$ and $[0.7,0.9]$, the upper bounds for
	$(B_{b,c},H_{b,c})$ are respectively $(0.109,0.025)$ and
	$(0.021,0.008)$ in case (i), and $(0.121,0.029)$ and
	$(0.020,0.009)$ in case (ii).
	
	On $[0.9,1]$, use $t(1-t)\ge0.9(1-t)$ in
	\eqref{r0:eq:interpolated-envelope}. The bounded-radius contribution
	is at most $Ke^{-0.81v}/(0.9d)<0.014$ in both cases. For the other
	contribution, maximize the function $u^2 e^{-0.2\cdot0.81u}$ over
	$u\ge0$. Since $a^2\le0.01$, the omitted-radius contribution is at most
	\[
	0.1e^{-0.81v}\frac{0.01\cdot4}{e^2(0.2\cdot0.81)^2}<0.00004.
	\]
	Adding the bounds for the four panels, the primitive, and the endpoint
	gives a total less than one in both cases. This contradicts
	\eqref{r0:eq:centered-integral} and completes the proof for
	$N\ge10{,}000$.
	
	\subsection{The origin interval for \texorpdfstring{$N<10{,}000$}{N < 10,000}}\label{cert:S.R0.3}
	
	The product inequalities \eqref{r0:eq:deleted-product},
	\eqref{r0:eq:quadratic-envelope}, and \eqref{r0:eq:interpolated-envelope},
	as well as the centered identity \eqref{r0:eq:centered-integral}, hold
	for every $N$. The lower bound on $N$ in Appendix~\ref{cert:S.R0.2} was
	used only to obtain \eqref{r0:eq:large-drift} and the numerical integral
	bounds. In the present subsection we use
	\eqref{r0:eq:drift} directly.
	
	Since $P\le1$, equation \eqref{eq:overview-trace-product} and
	$|a-z_i|\le1+a$ imply $n\le(1+a)^N\le1.1^N$. The function
	$\log(N+1)/N$ decreases for positive $N$. Evaluating at $N=38$ gives
	$N\ge39$, and hence $L>3.58$. If $y\le Y$, the definition of $L$
	and \eqref{r0:eq:drift} give
	\begin{equation}\label{r0:eq:finite-L}
		\frac{e^L-1}{L}\ge\frac{0.9}{0.011Y}.
	\end{equation}
	Indeed, $L\le1.1A^2y\le0.011NY$ and $e^L-1=N(1-a)\ge0.9N$.
	The function $(e^L-1)/L$ is increasing in $L>0$. The corresponding
	lower bounds obtained from \eqref{r0:eq:finite-L} are
	\begin{equation}\label{r0:eq:L-table}
		\begin{array}{c|rrrrrrr}
			Y&0.098&0.2&0.43&0.5&1&2&4\\ \hline
			L\text{ lower bound}&8.91&8.10&7.22&7.05&6.23&5.40&4.54
		\end{array}
	\end{equation}
	
	\subsubsection{Nonnegative $m$}\label{cert:S.R0.3-section-6}
	
	If $V<0$, use $c=A(\ell_1+V/2)$ and
	\eqref{r0:eq:negative-V-drift}. On the four intervals
	$(0,0.5]$, $[0.5,1]$, $[1,2]$, and $[2,\infty)$, take the lower
	bounds $L_0=7.05,6.23,5.40,3.58$, respectively. Equation
	\eqref{r0:eq:drift} gives
	\[
	c\ge(0.102+0.596y)\sqrt{\frac{L_0}{1.1y}}.
	\]
	The minimum occurs at $y=0.102/0.596$, if that point lies in the
	interval, and otherwise at the nearer endpoint. Also $X\le y+0.25$.
	Substituting into \eqref{r0:eq:bounded-moments}, with the universal
	bounds from \eqref{r0:eq:moment-table} on the last interval, gives the
	following comparisons:
	\begin{equation}\label{r0:eq:negative-V-table}
		\begin{array}{c|ccc}
			y\text{ interval}&c\text{ lower bound}&
			Q_2+aQ_3/(1-3a)\text{ upper bound}&\text{Total upper bound}\\ \hline
			(0,0.5]&1.248&1.205&0.965\\{}
			[0.5,1]&1.346&1.232&0.873\\{}
			[1,2]&1.546&1.285&0.735\\{}
			[2,\infty)&1.650&1.697&0.854
		\end{array}
	\end{equation}
	The last column bounds the right side of the necessary inequality
	obtained from \eqref{r0:eq:centered-integral}; it is computed by adding
	\[
	0.1+e^{-8L_0/9}
	+\frac{Q_2+aQ_3/(1-3a)}{c^2}
	+\left(\frac{0.177}{0.596}\right)^2.
	\]
	Every total in \eqref{r0:eq:negative-V-table} is below one.
	
	Suppose that $V\ge0$. Put $c=A\ell_1$. For $y\ge1$, use
	$c\ge0.646\sqrt{yL/(1+a)}$. On $[1,2]$ and $[2,\infty)$, this gives
	$c>1.431$ and $c>1.648$, respectively. The linear exponential
	bound, with the tail contribution $(0.177/0.646)^2$, gives totals
	less than $0.812$ and $0.843$, respectively.
	
	We may now assume $y\le1$ and $V\ge0$. By \eqref{r0:eq:L-table},
	$L>6.23$, and hence $\sqrt N>22.5$. Also $X\le1.25$, so
	\eqref{r0:eq:bounded-moments} gives $Q_2<1.052$ and $Q_3<1.257$.
	By \eqref{r0:eq:drift},
	\begin{equation}\label{r0:eq:finite-positive-drift}
		c\ge2\sqrt{\frac{\lambda\theta L}{1+a}}
		\ge1.82\sqrt{1-m}.
	\end{equation}
	If $m\le0.6$, then $c>1.15$. Use the centered identity
	\eqref{r0:eq:centered-integral} with the subtraction point
	$t_0=(\log2)/c$ in the normalized variable $u$.
	Since $K(u)\le e^{-cu}$,
	\[
	\int_0^\infty |u-t_0|e^{-cu}\,du=\frac{\log2}{c^2}.
	\]
	The resulting bound is
	\[
	\begin{aligned}
		1\le{}&0.1+\frac{0.1t_0Q_2}{22.5}+e^{-8\cdot6.23/9}
		+\frac{Q_2\log2}{c^2}\\
		&+\frac{2Q_3}{0.7\cdot22.5c^3}
		+\left(\frac{0.177}{0.646}\right)^2<0.84.
	\end{aligned}
	\]
	
	Suppose finally that $m>0.6$ and $N<10{,}000$. Set $b=\sqrt{1-m}$.
	By \eqref{r0:eq:V-lower}, $y\le1$, and $X\le1.25$,
	\begin{equation}\label{r0:eq:finite-V}
		V\ge0.749-1.2b^2.
	\end{equation}
	If $c<0.48$, then $c\ge A\lambda y$ and \eqref{r0:eq:drift} imply
	$y<c^2/[\lambda^2 L/(1+a)]<0.098$. Equation \eqref{r0:eq:L-table}
	then gives $L>8.91$. Since $A<10$, we obtain
	$c\ge\lambda L/[(1+a)A]>0.646\cdot8.91/11>0.52$, a contradiction.
	Together with \eqref{r0:eq:finite-positive-drift}, this proves
	$c\ge\max\{0.48,1.82b\}$.
	
	Use the integrals $I_0,I_1,I_2$ defined in
	\eqref{r0:eq:kernel-def}. We claim that $I_1\le0.65$ if $c\ge1$
	and $I_1\le0.88$ if $c<1$. For $(j,c_0)=(0.65,1)$ or $(0.88,0.48)$,
	respectively, check
	\[
	j(0.749-1.2b^2)+\sqrt j\,\max\{c_0,1.82b\}>1
	\]
	at $b=0$, $b=c_0/1.82$, and $b=\sqrt{0.4}$. Between adjacent test
	points the left side is a concave quadratic. By
	\eqref{r0:eq:kernel-moments} and \eqref{r0:eq:finite-V},
	$c\sqrt{I_1}+VI_1\le1$, which proves the claimed upper bounds for
	$I_1$.
	
	If $c<1$, then $y<0.424$, by $c\ge A\lambda y$ and
	\eqref{r0:eq:drift}. Therefore \eqref{r0:eq:L-table} gives
	$L>7.22$, $\sqrt N>36.9$, $Q_2<1.035$, and $Q_3<1.168$.
	In both ranges, center at $I_0/2$ and apply
	$I_0\le\sqrt{2I_1}$, $I_2\le2\sqrt2 I_1^{3/2}$ from
	\eqref{r0:eq:kernel-moments}. For the corresponding upper bound $j$
	on $I_1$, equation \eqref{r0:eq:centered-upper} gives a total at most
	\begin{equation}\label{r0:eq:finite-centered-total}
		\begin{aligned}
			&0.1+\frac{0.1Q_2\sqrt{2j}}{2\sqrt N}+e^{-8L/9}
			+\frac34jQ_2\\
			&\qquad+\frac{2\sqrt2 Q_3j^{3/2}}{0.7\sqrt N}
			+\left(\frac{0.177}{0.646}\right)^2.
		\end{aligned}
	\end{equation}
	Substituting the bounds for $L,N,Q_2,Q_3$ into \eqref{r0:eq:finite-centered-total}
	yields a value less than
	$0.815$ if $c\ge1$ and less than $0.970$ if $c<1$. Thus no
	configuration with $m\ge0$ satisfies $S\le N$.
	
	\subsubsection{Negative $m$}\label{cert:S.R0.3-section-19}
	
	The argument in this subsection is uniform in $N$. Since $m<0$,
	$0.227<1/4.4<\theta\le0.5$. Use the interpolated envelope
	\eqref{r0:eq:interpolated-envelope} and the lower bound
	\eqref{r0:eq:alpha-lower}. Table~\ref{tab:r0:negative-m-constants}
	gives constants satisfying
	\[
	\begin{gathered}
		\alpha\ge dA^2+s_0,\qquad aE_*\le R\alpha,\qquad v\le8L/9,\\
		Q_2+\frac{atQ_3}{1-3a}\le K\quad(0\le t\le1),\qquad
		0.694Q_2+\frac{0.05Q_3}{1-3a}\le K_0.
	\end{gathered}
	\]
	
	\begin{table}[htbp]
		\centering\small
		\caption{Constants for the negative-$m$ range.}
		\label{tab:r0:negative-m-constants}
		\setlength{\tabcolsep}{3pt}
		\begin{tabular}{@{}lrrrrrrrr@{}}
			\toprule
			$y$ & Lower $L$ & $k$ & $v$ & $d$ & $s_0$ & $R$ & $K$ & $K_0$\\
			\midrule
			$(0,0.2]$      &8.10&0.60&7.19&0.151&4.41&0.128&1.202&0.802\\
			$[0.2,0.5]$   &7.05&0.30&6.26&0.218&1.92&0.189&1.218&0.812\\
			$[0.5,1]$     &6.23&0.29&5.53&0.324&1.64&0.226&1.245&0.828\\
			$[1,2]$       &5.40&0.25&4.80&0.536&1.22&0.250&1.298&0.861\\
			$[2,4]$       &4.54&0.25&4.03&0.921&1.03&0.264&1.404&0.926\\
			$[4,\infty)$  &3.58&0.25&3.18&1.691&0.81&0.279&1.697&1.105\\
			\bottomrule
		\end{tabular}
	\end{table}
	
	For an interval with endpoints $Y_l,Y_u$, the entries for $d,s_0,R$
	are obtained using \eqref{r0:eq:drift}, \eqref{r0:eq:tail-mass}, and
	\eqref{r0:eq:alpha-lower}:
	\begin{align*}
		d&\le0.989\cdot0.227-0.073+(0.635-k)Y_l,\\
		s_0&\le kL/1.1,\\
		R&\ge\frac{0.177Y_u}{0.989\cdot0.227-0.073+0.635Y_u}.
	\end{align*}
	The last expression is interpreted by its limit when $Y_u=\infty$.
	The bounds for $K,K_0$ follow from \eqref{r0:eq:bounded-moments}
	with $X\le Y_u+0.5$, or the universal bounds in
	\eqref{r0:eq:moment-table}.
	
	Put $D_0=\min\{\alpha,(\alpha+v)/2\}$ and $z_0=(\log2)/D_0$.
	Since $D_0\ge s_0\ge0.81$, we have $0<z_0<1$. On $0\le t\le0.5$,
	\eqref{r0:eq:interpolated-envelope} gives $U(t)\le-D_0t$.
	Use \eqref{r0:eq:centered-integral}, now with $w=at$, and subtract
	$z_0$ from the integration variable in the term with coefficient
	$\xi=N^{-1}\sum_{j\in B}q_j^2$. The primitive contribution is bounded
	by $a+a^2z_0Q_2$ (using $N/n\le1$ and $|J(a)|\le aP/n$).
	On $[0.5,1]$, $|t-z_0|\le t$, so the bounded-radius terms are bounded
	by $KA^2t e^{U(t)}$. On $[0,0.5]$, the centered term contributes
	at most $Q_2 A^2\log2/D_0^2$, and the cubic term contributes at most
	$0.05 A^2Q_3/[(1-3a)D_0^2]$, using $t^2\le t/2$.
	Thus the early integral contribution is at most
	\begin{equation}\label{r0:eq:early-negative-m}
		\frac{K_0(\alpha-s_0)/d+R^2\alpha^2}{D_0^2}.
	\end{equation}
	On $s_0\le\alpha\le v$, the maximum of
	\eqref{r0:eq:early-negative-m} is at $\min\{v,2s_0\}$.
	For $\alpha\ge v$, writing $b_0=K_0/d$, its maximum occurs at
	\[
	\max\left\{v,\frac{b_0(v+2s_0)}{b_0-2R^2v}\right\}.
	\]
	All six denominators are positive for Table~\ref{tab:r0:negative-m-constants}.
	The next two panels, $[0.5,0.7]$ and $[0.7,0.9]$, are bounded using
	\eqref{r0:eq:middle-bounded} and \eqref{r0:eq:middle-tail} with the
	corresponding row constants. The final panel, including the additional
	damping $E_*t^2/5$, is bounded by
	\begin{equation}\label{r0:eq:negative-m-last}
		\left[\frac{K}{0.9d}+\frac{0.1\cdot0.01\cdot4}
		{e^2(0.2\cdot0.81)^2}\right]e^{-0.81v}.
	\end{equation}
	The primitive and endpoint contribution is at most
	\begin{equation}\label{r0:eq:negative-m-endpoint}
		0.1+\frac{0.01Q_2\log2}{s_0}+e^{-v}.
	\end{equation}
	The resulting upper bounds are given in Table~\ref{tab:r0:negative-m-totals}.
	
	\begin{table}[htbp]
		\centering\small
		\caption{Upper bounds for the integral, primitive, and endpoint in the negative-$m$ range.}
		\label{tab:r0:negative-m-totals}
		\begin{tabular}{@{}lrrrrr@{}}
			\toprule
			$y$ & Early & Two $B_{b,c}$ & Two $H_{b,c}$ & Last & Primitive and endpoint\\
			\midrule
			$(0,0.2]$     &0.491&0.104&0.006&0.028&0.104\\
			$[0.2,0.5]$  &0.522&0.204&0.018&0.041&0.107\\
			$[0.5,1]$    &0.442&0.202&0.036&0.050&0.110\\
			$[1,2]$      &0.393&0.193&0.062&0.057&0.116\\
			$[2,4]$      &0.330&0.178&0.101&0.067&0.127\\
			$[4,\infty)$ &0.327&0.180&0.178&0.089&0.155\\
			\bottomrule
		\end{tabular}
	\end{table}
	
	The largest row sum in Table~\ref{tab:r0:negative-m-totals} is
	$929/1000$. The program
	\TZfile{arithmetic/check_origin_negative.py}{\texttt{check\_origin\_negative.py}}
	verifies the thirty entries from the six rows in
	\TZfile{arithmetic/origin-negative.tsv}{\texttt{origin-negative.tsv}}.
	Each entry requires only the explicit one-variable
	rational or exponential expressions in \eqref{r0:eq:early-negative-m},
	\eqref{r0:eq:middle-bounded}, \eqref{r0:eq:middle-tail},
	\eqref{r0:eq:negative-m-last}, and \eqref{r0:eq:negative-m-endpoint}. Together with
	Appendix~\ref{cert:S.R0.2} and the nonnegative-$m$ case, this proves
	$\sum_{j=1}^N|q_j|>N$ for every $N$ and $0<a\le1/10$.
	For $a=0$, Lemma~\ref{lem:overview-endpoints} gives the same conclusion.
	No search over polynomial configurations or exhaustive interval
	subdivision is required for this part of the proof.
	\FloatBarrier
	
	\section{Closed small-radius intervals}\label{cert:S.R1}
	
	\noindent\textit{Certificate family R1.}
	The 36 jobs in certificate R1 cover the following closed ranges in
	Lemma~\ref{lem:small-radius}:
	\[
	\begin{array}{c|c|r}
		\text{Degree}&a\text{ interval}&\text{Cells}\\ \hline
		21\le n\le80 &[1/10,1667/5000]&4{,}140\\
		81\le n\le251 &[1/10,6/25]&5{,}130
	\end{array}
	\]
	The job index in the accompanying archive specifies the closed degree and
	radius endpoints, the step size, and the source of each arithmetic record.
	Appendices~\ref{cert:S.R1.1}--\ref{cert:S.R1.6} derive the estimates used by the jobs.
	
	\subsection{Loss under reflection}\label{cert:S.R1.1}
	
	Assume $0<a\le1/3$, $N=n-1\ge(1+a)/(1-a)$, and
	$\sum_{j=1}^N r_j=N$. Retain $h=1-a^2$, $\ell=(1+a)^{-1}$, and
	$\rho_j=|a+hq_j|$. Define the reflected variables
	\[
	X_j=a+hq_j,\qquad Y_i=a+hd_i,
	\qquad P_q=\prod_{j=1}^N|X_j|,\qquad P_d=\prod_{i=1}^N|Y_i|.
	\]
	All $X_j,Y_i$ lie outside the open unit disk by the disk condition.
	The reflected products $P_q,P_d$ are denoted by $D,W$ in the original
	R1 records; we use $P_q,P_d$ to distinguish them from the global
	parameters $D,W$. Put $B=1+N(1-a)$. We claim that
	\begin{align}
		\log P_q&\ge\log B+\log P_d,
		\label{r1:eq:product-reflection}\\
		4a\sinh(\log P_d)&\ge(1-3a)\log P_q+
		\frac{1+a}{2N}(\log P_q)^2,
		\label{r1:eq:entropy-reflection}\\
		\left(\frac{nP_d}{P}\right)^{2/N}&\le
		h+\frac{2an}{N}\operatorname{Re}\E(1/q).
		\label{r1:eq:product-centroid}
	\end{align}
	In particular, given a lower bound $L$ for $\log P_q$, define
	\[
	l=\operatorname{arsinh}\left(
	\frac{(1-3a)L+(1+a)L^2/(2N)}{4a}\right).
	\]
	Equation \eqref{r1:eq:entropy-reflection} gives $\log P_d\ge l$, and
	\eqref{r1:eq:product-reflection} permits the update
	$L\leftarrow\max\{L,\log B+l\}$. Each finite iteration therefore
	preserves the lower-bound property. A stronger, unrelaxed bound is
	given by \eqref{r1:eq:unrelaxed-reflection}.
	
	\paragraph{Proof of \eqref{r1:eq:product-reflection} and
		\eqref{r1:eq:entropy-reflection}.}
	Use the monic polynomials $\mathcal P(z)=\prod_{j=1}^N(z-X_j)$ and
	$\mathcal Q(z)=\prod_{i=1}^N(z-Y_i)$. Substituting
	$w=h/(z-a)$ into $F(w)=J'(w)$ and \eqref{eq:J} gives
	\begin{equation}\label{r1:eq:exterior-companion}
		\mathcal P(z)=n\mathcal Q(z)-(z-a)\mathcal Q'(z).
	\end{equation}
	Let
	\[
	m=\E Y,\qquad v=\E(1/\overline Y),\qquad
	v_2=\E(1/\overline Y^2),\qquad
	f=\frac{v-av_2}{1+1/N-av}.
	\]
	Comparison of the leading coefficients in
	\eqref{r1:eq:exterior-companion} gives $\sum_{j=1}^N X_j=N(2m-a)$.
	Logarithmic differentiation at zero gives
	$\sum_{j=1}^N1/\overline X_j=Nv-f$. Consequently,
	\begin{align}
		\sum_{j=1}^N(X_j-2/\overline X_j+a)&=2N(m-v)+2f,
		\label{r1:eq:exterior-sum}\\
		P_q&=P_d|n-aN\bar v|\ge P_d B.
		\label{r1:eq:exterior-product}
	\end{align}
	The second inequality follows from $|v|\le1$ and proves
	\eqref{r1:eq:product-reflection}. By \eqref{eq:disk} and $\E r=1$, we
	have $x\ge0$, and $\mu=2\E d$ gives $\operatorname{Re}m\ge a$.
	Moreover, since $|Y_i|\ge1$ and $\sinh$ is superadditive on
	$[0,\infty)$,
	\begin{equation}\label{r1:eq:exterior-mean-loss}
		N|m-v|\le\sum_{i=1}^N(|Y_i|-|Y_i|^{-1})
		\le P_d-P_d^{-1}.
	\end{equation}
	
	We claim that
	\begin{equation}\label{r1:eq:exterior-signed-mean}
		N\operatorname{Re}(m-v)+\operatorname{Re}f\ge-(P_d-P_d^{-1}).
	\end{equation}
	To prove the claim, put $w=1-av$, $d=\operatorname{Re}v$, and
	$\delta=1/N$. The inequality $|v_2-v^2|\le1-|v|^2$ gives
	\begin{equation}\label{r1:eq:mean-f-lower}
		\begin{aligned}
			|w+\delta|^2\operatorname{Re}f\ge{}&
			|w|\,[d|w|-a(1-|v|^2)]\\
			&+\delta[\operatorname{Re}(vw)-a(1-|v|^2)].
		\end{aligned}
	\end{equation}
	Indeed, $v-av_2=vw-a(v_2-v^2)$ and
	$|w+\delta|\le|w|+\delta$. The second bracket equals
	$d-a+2a(\operatorname{Im}v)^2$. If $d\ge0$, the first bracket
	is at least $d-a$, since $|w|\ge1-ad$. If $d<0$, it is at least
	$(1+a)(d-a)$, since $|w|\le1+a$.
	
	If $d\ge a$, \eqref{r1:eq:mean-f-lower} gives $\operatorname{Re}f\ge0$,
	and \eqref{r1:eq:exterior-mean-loss} proves
	\eqref{r1:eq:exterior-signed-mean}. If $d<a$, both brackets in
	\eqref{r1:eq:mean-f-lower} are at least $(1+a)(d-a)$. Also
	$|w+\delta|^2\ge(1-a)(|w|+\delta)$, since both $|w|$ and
	$\operatorname{Re}w$ are at least $1-a$. It follows that
	\[
	\operatorname{Re}f\ge\frac{1+a}{1-a}(d-a)\ge N(d-a).
	\]
	Since $\operatorname{Re}m\ge a$, the left side of
	\eqref{r1:eq:exterior-signed-mean} is nonnegative in this case.
	
	For $X=\rho e^{i\vartheta}$ with $\rho\ge1$, the projection bound
	$|X-a|\ge\rho-a\cos\vartheta$ gives
	\begin{equation}\label{r1:eq:projection-reflection}
		\begin{aligned}
			|X-a|-h-a\operatorname{Re}(X-2/\bar X+a)
			&\ge\rho-1-a(\rho+1-2/\rho)\cos\vartheta\\
			&\ge(1-a)\rho+2a/\rho-(1+a).
		\end{aligned}
	\end{equation}
	Define $\psi(t)=(1-a)e^t+2ae^{-t}-(1+a)$ for $t\ge0$.
	Since $\sum_{j=1}^N|X_j-a|=hN$, summing
	\eqref{r1:eq:projection-reflection} and applying
	\eqref{r1:eq:exterior-sum} and \eqref{r1:eq:exterior-signed-mean} gives
	\begin{equation}\label{r1:eq:unrelaxed-reflection}
		4a\sinh(\log P_d)=2a(P_d-P_d^{-1})
		\ge\sum_{j=1}^N\psi(\log|X_j|).
	\end{equation}
	For $a\le1/3$, write
	$\psi(t)=(1-3a)\sinh t+(1+a)(\cosh t-1)$.
	The inequalities $\sinh t\ge t$ and $\cosh t-1\ge t^2/2$ for
	$t\ge0$, followed by Cauchy--Schwarz, yield
	\[
	\sum_{j=1}^N\psi(\log|X_j|)
	\ge(1-3a)\log P_q+\frac{1+a}{2N}(\log P_q)^2.
	\]
	This proves \eqref{r1:eq:entropy-reflection}.
	For $a$ up to $1667/5000$, we use \eqref{r1:eq:unrelaxed-reflection}
	without replacing $\psi$ by its quadratic lower bound. The proof of
	\eqref{r1:eq:unrelaxed-reflection} requires only $0<a<1$ and
	$N\ge(1+a)/(1-a)$. In particular, Jensen's inequality gives the lower
	bound $N\psi((\log P_q)/N)$ for its right side.
	
	\paragraph{Proof of \eqref{r1:eq:product-centroid}.}
	By \eqref{eq:overview-trace-product},
	$nP_d/P=\prod_{i=1}^N|1-az_i|$. The centroid identity for the zeros
	and critical points gives
	$\sum_{i=1}^N(a-z_i)=n\E(1/q)$. Since $|z_i|\le1$,
	\[
	\frac1N\sum_{i=1}^N|1-az_i|^2
	\le1+a^2-\frac{2a}N\operatorname{Re}\sum_{i=1}^N z_i
	=h+\frac{2an}N\operatorname{Re}\E(1/q).
	\]
	The arithmetic--geometric mean inequality for the squared moduli
	proves \eqref{r1:eq:product-centroid}.
	
	\subsection{Linear lower bounds under reflection}\label{cert:S.R1.2}
	
	\subsubsection{Pointwise linear loss}\label{cert:S.R1.2-section-2}
	
	Let $q=(a-\zeta)^{-1}$, $r=|q|$, and $\rho=|a+hq|$.
	For $|u|=1$, the identity $|1-au|=|a-u|$ holds. Taking $u$ in the
	direction of $\zeta$ (and any unit $u$ if $\zeta=0$), the triangle
	inequality gives
	\[
	|1-a\zeta|-|a-\zeta|\le(1+a)(1-|\zeta|).
	\]
	Multiplying by $r$ yields
	\begin{equation}\label{r1:eq:linear-reflection-loss}
		r(1-|\zeta|)\ge\ell(\rho-1),\qquad \ell=\frac1{1+a}.
	\end{equation}
	By the triangle inequality along the segment from $1$ to $1-aq$,
	\begin{equation}\label{r1:eq:reflected-chord}
		|1-atq|\le1+t(r|\zeta|-1),\qquad 0\le t\le1.
	\end{equation}
	Combining \eqref{r1:eq:linear-reflection-loss} with
	\eqref{r1:eq:reflected-chord} and $\log u\le u-1$ gives
	\begin{equation}\label{r1:eq:linear-log-loss}
		\begin{aligned}
			\log|1-atq|&\le t(r|\zeta|-1)\\
			&\le t(r-1)-\ell t(\rho-1)\\
			&\le t(r-1)-\ell t\log\rho.
		\end{aligned}
	\end{equation}
	The inequality is understood by continuity if $1-atq=0$.
	Under $\E r=1$, if $\log P_q\ge L$, then summing
	\eqref{r1:eq:linear-log-loss} at $t=1$ gives
	\begin{equation}\label{r1:eq:linear-endpoint}
		|F(a)|\le e^{-\ell L}.
	\end{equation}
	
	\subsection{Radial majorant}\label{cert:S.R1.3}
	
	Assume $0<a<1$, $N\ge(1+a)/(1-a)$, and $\E r=1$.
	Use the reflected products $P_q,P_d$ from
	Appendix~\ref{cert:S.R1.1} and the pointwise loss
	\eqref{r1:eq:linear-log-loss}. In addition to $B=1+N(1-a)$, set
	$B_2=1+Nh(1-a/2)$. The initial lower bounds are
	\[
	L=\max\{\log B,\log B_2\},\qquad w=0.
	\]
	Here $L\le\log P_q$ follows from \eqref{r1:eq:product-reflection}
	and \eqref{eq:ref}, and $w\le\log P_d$ follows from $P_d\ge1$.
	The following recursion improves the lower bounds without imposing
	any additional restriction on the polynomial.
	
	Set $z=e^{L/N}$. Whenever $(1-a)z^2\ge2a$, update
	\[
	w\leftarrow\max\left\{w,\operatorname{arsinh}\left(
	\frac{N}{4a}\max\{0,(1-a)z+2a/z-(1+a)\}\right)\right\}.
	\]
	Indeed, the function $u\mapsto(1-a)u+2a/u-(1+a)$ is nondecreasing
	for $u\ge z$ under the stated condition. The update follows from
	\eqref{r1:eq:unrelaxed-reflection} and Jensen's inequality for the
	convex function $\psi(t)=(1-a)e^t+2ae^{-t}-(1+a)$.
	Equation \eqref{r1:eq:product-reflection} then gives the update
	\[
	L\leftarrow\max\{L,\log B+w\}.
	\]
	
	If $2B-B_2>2a$, a further valid update is
	\begin{equation}\label{r1:eq:enhanced-L-update}
		L\leftarrow\max\left\{L,\log\max\{Bu,B_2u-a(u^2-1)\}\right\},
		\qquad u=e^w.
	\end{equation}
	To see this, use $m,v$ from \eqref{r1:eq:exterior-sum} and
	\eqref{r1:eq:exterior-mean-loss}. Since $x\le1$,
	\[
	N\operatorname{Re}v\le N\operatorname{Re}m+P_d-P_d^{-1}
	\le N(a+h/2)+P_d-P_d^{-1}.
	\]
	Together with \eqref{r1:eq:exterior-product}, this gives
	\[
	P_q\ge P_d\max\{B,B_2-a(P_d-P_d^{-1})\}.
	\]
	The function $u\mapsto\max\{Bu,B_2u-a(u^2-1)\}$ is increasing on
	$[1,\infty)$. Indeed, if the second branch is active at $u=1$,
	its intersection with the first branch occurs at the unique $u_0\ge1$
	satisfying $a(u_0-u_0^{-1})=B_2-B$. At that point its derivative is
	$B_2-2au_0\ge2B-B_2-2a>0$, using $u_0^{-1}\le1$. The derivative is
	larger before the intersection, and the first branch is increasing
	after the intersection. If the second branch is not active at $u=1$,
	only the first branch is needed. This proves
	\eqref{r1:eq:enhanced-L-update}. The verifier uses five iterations
	of the lower-bound updates; each iteration separately preserves the
	required inequalities.
	
	Write $r_j=\ell+v_j$, where $v_j\ge0$ and
	$\sum_{j=1}^N v_j=N(1-\ell)$. For a scalar $v\ge0$, define
	\begin{equation}\label{r1:eq:deletion-drift}
		k(v)=\ell L+\ell-1+v-\ell\log(1+hv),\qquad k_0=k(0).
	\end{equation}
	Since $\rho_j\le a+h r_j=1+hv_j$, summing
	\eqref{r1:eq:linear-log-loss} over the indices other than $j$ gives
	\begin{equation}\label{r1:eq:deleted-exponential}
		|F_j(at)|\le e^{-k(v_j)t},\qquad 0\le t\le1.
	\end{equation}
	The function $k$ is increasing on $[0,\infty)$ because
	$k'(v)=1-\ell h/(1+hv)>0$. For $k>0$, set
	\begin{equation}\label{r1:eq:I-k}
		I(k)=\int_0^1t e^{-kt}\,dt=\frac{1-(1+k)e^{-k}}{k^2}.
	\end{equation}
	We denote the weighted integral in \eqref{eq:firstibp} by
	\[
	\mathcal I=\sum_{j=1}^N r_j^2\int_0^1t|F_j(at)|\,dt.
	\]
	Equations \eqref{r1:eq:linear-endpoint} and \eqref{eq:firstibp} give
	\begin{equation}\label{r1:eq:master}
		1\le e^{-\ell L}+\frac{N}{n}aP+a^2\mathcal I.
	\end{equation}
	We use the minimum of the valid upper bounds for $\mathcal I$ in
	\eqref{r1:eq:master}.
	
	For any $u\ge0$, concavity of $\log(1+hv)$ gives
	$k(v)\ge b+\lambda v$, where
	\[
	\lambda=1-\frac{\ell h}{1+hu},\qquad
	b=k_0-\ell\log(1+hu)+\frac{\ell hu}{1+hu}.
	\]
	Suppose that $b,\lambda>0$ and $m=\lambda\ell/b<1$. Then
	\begin{equation}\label{r1:eq:affine-radial}
		\frac{(\ell+v)^2}{(b+\lambda v)^2}
		\le\frac{\ell^2}{b^2}+\frac{(1+m)^2}{4\lambda b}v,
		\qquad v\ge0.
	\end{equation}
	For the proof, substitute $y=\lambda v/b$ and clear the positive
	denominators. After cancellation the required inequality becomes
	\[
	4(1-m)[2m+(1+m)y]\le(1+m)^2(1+y)^2.
	\]
	The difference between the right and left sides is
	$[(1+m)y-(1-3m)]^2\ge0$. Since $\E v=1-\ell$,
	\eqref{r1:eq:affine-radial} bounds the arithmetic mean of the
	infinite-time radial integrals.
	
	A sharper bound retains part of the finite upper limit in
	\eqref{r1:eq:I-k}. For every $y>0$, at least the proportion
	$(1-(1-\ell)/y)_+$ of the indices satisfy $v_j\le y$. On those indices,
	\begin{equation}\label{r1:eq:finite-tail-subtraction}
		(\ell+v_j)^2\frac{(1+b+\lambda v_j)e^{-b-\lambda v_j}}
		{(b+\lambda v_j)^2}
		\ge\ell^2\frac{(1+b+\lambda y)e^{-b-\lambda y}}
		{(b+\lambda y)^2}.
	\end{equation}
	The inequality follows because $(1+t)e^{-t}/t^2$ decreases for $t>0$.
	Subtracting the guaranteed contribution in
	\eqref{r1:eq:finite-tail-subtraction} from \eqref{r1:eq:affine-radial}
	and summing gives
	\begin{equation}\label{r1:eq:affine-integral-bound}
		\begin{aligned}
			\mathcal I\le N\bigg[&\frac{\ell^2}{b^2}
			+\frac{(1+m)^2}{4\lambda b}(1-\ell)\\
			&-\left(1-\frac{1-\ell}{y}\right)_+
			\ell^2\frac{(1+b+\lambda y)e^{-b-\lambda y}}
			{(b+\lambda y)^2}\bigg].
		\end{aligned}
	\end{equation}
	The verifier tries a finite rational list of $u$ and $y$ satisfying the
	stated conditions. Every choice gives a valid upper bound, so no
	optimality claim concerning the list is needed.
	
	A second bound uses the entropy $E=-\log P=\sum_{j=1}^N\phi(r_j-1)$,
	where $\phi(t)=t-\log(1+t)$. If $E\le\phi(m)$ for some $m>0$, then
	$r_j-1\le m$ for every $j$. Since
	\[
	\frac{\phi(t)}{t^2}=\int_0^1\frac{u}{1+ut}\,du
	\]
	is decreasing on $(-1,\infty)$, with the continuous interpretation at
	$t=0$, it follows that
	$\sum_{j=1}^N(r_j-1)^2\le m^2 E/\phi(m)\le m^2$.
	Hence \eqref{r1:eq:deleted-exponential} gives
	\begin{equation}\label{r1:eq:entropy-integral-bound}
		\mathcal I\le(N+m^2)I(k_0).
	\end{equation}
	For a finite entropy interval, the verifier uses the smaller of
	\eqref{r1:eq:affine-integral-bound} and
	\eqref{r1:eq:entropy-integral-bound}. It uses the lower entropy endpoint
	to bound $aP=ae^{-E}$ in \eqref{r1:eq:master}. In the final interval,
	which has no entropy upper bound, only
	\eqref{r1:eq:affine-integral-bound} is required.
	
	\subsection{Largest radius and first angular moment}\label{cert:S.R1.4}
	
	The program \TZfile{radius/finite.cpp}{\texttt{finite.cpp}} strengthens the radial integral
	bound by retaining a largest reciprocal modulus
	$R=\max_{1\le j\le N}r_j$. Since $\E r=1$ and $r_j\ge\ell$,
	\begin{equation}\label{r1:eq:max-radius-range}
		1\le R\le1+(N-1)(1-\ell).
	\end{equation}
	The first trial uses the entire interval in \eqref{r1:eq:max-radius-range}.
	If the trial fails to exclude the box, the interval is covered by
	consecutive closed intervals of width $1/4$ up to $3$ and width $1/2$
	afterwards. Each estimate in Appendix~\ref{cert:S.R1.4} applies to any interval containing $R$.
	
	Write $s_j=\log\rho_j\ge0$. If $r_j=R$, then
	$s_j\ge s_0:=\log\max\{1,hR-a\}$ by the reverse triangle inequality.
	Recall $\psi(t)=(1-a)e^t+2ae^{-t}-(1+a)$. Define
	\[
	s_*:=\max\left\{0,\frac12\log\frac{2a}{1-a}\right\},\qquad
	z=\max\{s_0,L/N,s_*\},\qquad
	y=\max\{s_*,(L-z)/(N-1)\}.
	\]
	If $\sum_{j=1}^N s_j\ge L$ and at least one $s_j\ge s_0$, then
	\begin{equation}\label{r1:eq:largest-reflected-entropy}
		\sum_{j=1}^N\psi(s_j)\ge\psi(z)+(N-1)\psi(y).
	\end{equation}
	Indeed, $s_*$ minimizes $\psi$ on $[0,\infty)$. Replacing any entry below
	$s_*$ by $s_*$ can only decrease the objective and cannot violate the
	lower bound on the sum. With the distinguished entry fixed, Jensen's
	inequality minimizes the contribution from the other $N-1$ entries
	by taking them equal, subject to their lower bound $s_*$. If the sum
	constraint is active, differentiation of the resulting one-variable
	function shows that the unconstrained minimum occurs when all entries
	are $L/N$; the objective increases after the distinguished entry
	exceeds that value. This proves \eqref{r1:eq:largest-reflected-entropy}.
	Moreover,
	$\partial\psi(t)/\partial a=-e^t+2e^{-t}-1\le0$ for $t\ge0$,
	so the upper endpoint of the radius interval gives a valid lower bound
	when evaluating the objective over a box. Substitution of
	\eqref{r1:eq:largest-reflected-entropy} into
	\eqref{r1:eq:unrelaxed-reflection} strengthens the lower bound for
	$\log P_d$.
	
	For an index with modulus $R$, retain the explicit contribution
	$R^2 I(k(R-\ell))$ from \eqref{r1:eq:deleted-exponential}. The sum of
	$v_j=r_j-\ell$ over the other indices is
	\[
	V=N(1-\ell)-(R-\ell).
	\]
	The number of other indices satisfying $v_j\le y$ is at least
	$(N-1-V/y)_+$. Applying the affine estimate
	\eqref{r1:eq:affine-radial} to those $N-1$ entries, with the tail
	subtraction \eqref{r1:eq:finite-tail-subtraction}, gives, with $b,\lambda,m$ as in \eqref{r1:eq:affine-radial},
	\begin{equation}\label{r1:eq:largest-affine-bound}
		\begin{aligned}
			\mathcal I\le{}&R^2I(k(R-\ell))+(N-1)\frac{\ell^2}{b^2}
			+\frac{(1+m)^2V}{4\lambda b}\\
			&-(N-1-V/y)_+\,\ell^2
			\frac{(1+b+\lambda y)e^{-b-\lambda y}}{(b+\lambda y)^2}.
		\end{aligned}
	\end{equation}
	
	The fixed maximum $R$ also gives a second-moment bound:
	\begin{equation}\label{r1:eq:variance-from-maximum}
		N(s-1)=\sum_{j=1}^N(r_j-1)^2\le N(1-\ell)(R-1).
	\end{equation}
	This follows by summing $(r_j-\ell)(R-r_j)\ge0$ and using $\E r=1$.
	The entropy satisfies $E\ge\phi(R-1)$. If $E\le E_1$, monotonicity of
	$\phi(t)/t^2$ gives the additional bound
	\begin{equation}\label{r1:eq:entropy-variance-from-maximum}
		N(s-1)\le E_1\frac{(R-1)^2}{\phi(R-1)}.
	\end{equation}
	In \eqref{r1:eq:entropy-variance-from-maximum}, any proved upper bound
	for $R$ may replace $R$. The ratio has continuous value $2$ at $R=1$
	and is less than $3$ for $0\le R-1\le10^{-6}$ by the integral
	representation of $\phi$. Convexity of $\phi$ also gives
	\begin{equation}\label{r1:eq:entropy-upper-maximum}
		E\le N\frac{(R-1)\phi(\ell-1)+(1-\ell)\phi(R-1)}{R-\ell}.
	\end{equation}
	Indeed, apply the secant of $\phi$ on $[\ell-1,R-1]$ to each
	$r_j-1$ and use $\sum_{j=1}^N(r_j-1)=0$. The same secant argument
	is valid with any upper bound for $R$. Equations
	\eqref{r1:eq:variance-from-maximum}--\eqref{r1:eq:entropy-upper-maximum}
	allow the verifier to exclude empty entropy intervals and bound $Ns$.
	A simple integral estimate retaining the largest modulus is
	\begin{equation}\label{r1:eq:largest-integral-bound}
		\mathcal I\le R^2I(k(R-\ell))+(Ns-R^2)I(k_0).
	\end{equation}
	
	For an angular estimate, the identity
	$\rho_j^2=a^2+2ah\operatorname{Re}q_j+h^2r_j^2$ gives
	\[
	2haNx=\sum_{j=1}^Ne^{2s_j}-Na^2-h^2Ns.
	\]
	With $z=\max\{s_0,L/N\}$ and $y=\max\{0,(L-z)/(N-1)\}$,
	convexity of the exponential yields
	\[
	2haNx\ge e^{2z}+(N-1)e^{2y}-Na^2-h^2Ns.
	\]
	The argument is the same constrained Jensen minimization as in the
	proof of \eqref{r1:eq:largest-reflected-entropy}, here with the
	increasing convex function $e^{2t}$. The logarithmic estimate
	$\log|1-atq_j|\le-at\operatorname{Re}q_j+a^2t^2r_j^2/2$ gives
	\begin{align}
		|F(a)|&\le\exp(-aNx+a^2Ns/2),\notag\\
		|F_j(at)|&\le\exp[-t(aNx-aR)+a^2Ns t^2/2].\label{r1:eq:gaussian-deleted}
	\end{align}
	For $0<\tau\le1$, set $k_1=aNx-aR-\tau a^2Ns/2$. If $k_1>k_0$,
	use the estimate $e^{-k_1t}$ from \eqref{r1:eq:gaussian-deleted} on
	$[0,\tau]$ and $e^{-k_0t}$ from \eqref{r1:eq:deleted-exponential}
	on $[\tau,1]$. Consequently,
	\begin{equation}\label{r1:eq:angular-integral-bound}
		\mathcal I\le Ns\bigl[I(k_0)-\tau^2I(\tau k_0)
		+\tau^2I(\tau k_1)\bigr].
	\end{equation}
	The verifier minimizes the right side over the valid choices
	$\tau=1/8,2/8,\ldots,1$ and takes the minimum with the upper bounds
	in \eqref{r1:eq:entropy-integral-bound}, \eqref{r1:eq:largest-affine-bound},
	and \eqref{r1:eq:largest-integral-bound}.
	
	\subsection{Affine majorants of the radial integral}\label{cert:S.R1.5}
	
	For the same program \TZfile{radius/finite.cpp}{\texttt{finite.cpp}}, one can strengthen
	\eqref{r1:eq:linear-log-loss} by retaining $\rho_j-1$ rather than
	$\log\rho_j$. By \eqref{r1:eq:linear-reflection-loss},
	$ r_j-|1-aq_j|\ge\ell(\rho_j-1)$. Jensen's inequality gives
	\[
	|F(a)|\le\exp[-\ell N(e^{L/N}-1)].
	\]
	After any single deletion, $\sum_{i\ne j}\log\rho_i\ge
	(L-\log(a+hR))_+$. Since $e^t-1\ge t+t^2/2$ for $t\ge0$,
	the Cauchy--Schwarz inequality gives
	\[
	\sum_{i\ne j}(\rho_i-1)
	\ge\sum_{i\ne j}\log\rho_i
	+\frac{(L-\log(a+hR))_+^2}{2(N-1)}.
	\]
	Hence we may increase the deletion drift in
	\eqref{r1:eq:deletion-drift} to
	\begin{equation}\label{r1:eq:improved-drift}
		k(v)=\ell L+\ell-1+v-\ell\log(1+hv)
		+\frac{\ell(L-\log(a+hR))_+^2}{2(N-1)}.
	\end{equation}
	The resulting bound \eqref{r1:eq:deleted-exponential} remains valid.
	In the remainder of Appendix~\ref{cert:S.R1.5} and
	Appendix~\ref{cert:S.R1.6}, $k$ denotes the strengthened function
	\eqref{r1:eq:improved-drift} and $k_0=k(0)$.
	
	For $0\le v\le R-\ell$, set $f(v)=(\ell+v)^2I(k(v))$.
	We seek a certified constant $C$ such that
	\begin{equation}\label{r1:eq:radial-secant}
		f(v)\le f(0)+Cv,\qquad 0\le v\le R-\ell.
	\end{equation}
	The verifier covers $[0,R-\ell]$ by closed scalar intervals. On
	$[u,v]$, since $k$ is increasing and $I$ is decreasing, one has
	for $u\le t\le v$ and $t>0$
	\[
	\frac{f(t)-f(0)}{t}\le
	\frac{(\ell+v)^2I(k(u))-f(0)}{t}.
	\]
	The right side is enclosed by interval arithmetic when $u>0$.
	An alternative bound, also valid in the limit at $t=0$, is
	\[
	\frac{f(t)-f(0)}{t}\le(2\ell+t)I(k_0),
	\]
	since $I(k(t))\le I(k_0)$. Take the smaller valid upper bound on
	each subinterval and their maximum as $C$. Retaining one largest
	modulus and summing \eqref{r1:eq:radial-secant} over the other entries
	then yields
	\begin{equation}\label{r1:eq:secant-integral}
		\mathcal I\le (N-1)f(0)+[N(1-\ell)-(R-\ell)]C+R^2I(k(R-\ell)).
	\end{equation}
	The estimate \eqref{r1:eq:secant-integral} applies to the same
	integral as \eqref{r1:eq:largest-integral-bound} and
	\eqref{r1:eq:angular-integral-bound}; taking their minimum is therefore
	valid.
	
	\subsection{Finite product on each radius interval}\label{cert:S.R1.6}
	
	Before replacing the chord by an exponential, retain the affine
	bound \eqref{r1:eq:reflected-chord}. The sum estimate used in
	\eqref{r1:eq:improved-drift} gives
	\[
	\sum_{i\ne j}(|1-aq_i|-1)\le-k(v_j).
	\]
	Applying the arithmetic--geometric mean inequality to the $N-1$
	nonnegative chord factors yields
	\begin{equation}\label{r1:eq:finite-deletion}
		|F_j(at)|\le\left(1-\frac{tk(v_j)}{N-1}\right)^{N-1}.
	\end{equation}
	In particular, for an integer $M\ge1$ and $0<k<M$, define
	\begin{equation}\label{r1:eq:finite-I}
		\begin{aligned}
			I_M(k)&=\int_0^1t\left(1-\frac{kt}{M}\right)^M\,dt\\
			&=\frac{M^2}{k^2(M+1)(M+2)}\left[1-
			\left(1-\frac{k}{M}\right)^{M+1}
			\left(1+\frac{(M+1)k}{M}\right)\right].
		\end{aligned}
	\end{equation}
	The equality follows by substituting $u=1-kt/M$ and integrating.
	For $M=N-1$, equations \eqref{r1:eq:finite-deletion} and \eqref{r1:eq:finite-I} allow
	$I_{N-1}(k(v_j))$ in place of $I(k(v_j))$ whenever
	$0<k(v_j)<N-1$. Otherwise the verifier uses the exponential integral.
	Since $I_M$ is decreasing on its domain, the secant construction in
	Appendix~\ref{cert:S.R1.5} also applies to the finite-product integral.
	For the separate angular correction \eqref{r1:eq:angular-integral-bound},
	the program retains the original full exponential integral before
	subtracting its exponential initial piece.
	
	Finally, the same arithmetic--geometric mean inequality and
	\eqref{r1:eq:linear-reflection-loss} give
	\begin{equation}\label{r1:eq:finite-endpoint}
		|F(a)|\le[1-\ell(e^{L/N}-1)]^N.
	\end{equation}
	For admissible data, the bracket in \eqref{r1:eq:finite-endpoint}
	is nonnegative because it bounds the arithmetic mean of the moduli
	$|1-aq_j|$. The recorded computations evaluate a positive bracket.
	
	The 36 jobs are listed in
	\TZfile{radius/radius-trial.jsonl}{\texttt{radius-trial.jsonl}}.
	The verifier \TZfile{radius/check_radius.py}{\texttt{check\_radius.py}}
	checks the degree and radius coverage, the failure count and the reported
	strict upper bound for each job. The two groups contain 4,140 and 5,130
	cells. Their largest reported bounds, rounded for display, are
	$0.998012573$ and $0.999974254$, respectively. The native verifier tests
	the upper endpoint against one before formatting the output.
	This proves the remaining small-radius assertions of Lemma~\ref{lem:small-radius}.
	\FloatBarrier

	\section{Lower second-moment bound}\label{cert:S.V}
	
	\noindent\textit{Certificate family V.}
	The interval verification in Lemma~\ref{lem:variance-cut} uses
	\eqref{eq:moment-direct}, the reflected moment inequality
	\eqref{eq:small-variance-reflection}, and the determinant bound
	$n\le(1+a)^{n-1}$. No deformation of the integration contour is needed.
	The certified domain includes every integer $20\le n\le100$ (that is,
	$19\le N\le99$ in the archive), with $0<a<1$, $s\le21/20$, and
	$|\mu|\le\sqrt{21/22}$. Each integral is enclosed using 112 panels,
	and the maximum bisection depth is 22.
	The six closed degree intervals have, respectively,
	183, 346, 717, 961, 1,891, and 4,536 terminal boxes. All 8,634
	terminal boxes are excluded. The
	program \TZfile{new2/variance_direct/verify_direct.cpp}{\texttt{verify\_direct.cpp}}
	uses the three inequalities above on these six degree intervals.
	
	\section{Degrees \texorpdfstring{$6\le n\le20$}{6 <= n <= 20}}\label{cert:S.L}
	
	\noindent\textit{Certificate family L.}
	We give the analytic and Bernstein coefficient arguments for $6\le n\le9$
	and the inequalities used in the interval verification for $10\le n\le20$.
	For $10\le n\le20$, the 271 dyadic entries identify the source program,
	normalization, integration resolution, bisection depth, and transcript
	for each interval with left endpoint $k/32$. The regular boundary regions
	are excluded by Corollary~\ref{cor:regular-corners-uniform}, using
	$n(1-a)\le1/10$ and $s\le11/10$. The archive records the closed-set
	containments of the original regular regions and the input and output
	records for the remaining dyadic intervals.
	
	We use the notation of Section~\ref{sec:notation} and retain $N=n-1$
	for comparison with the certificate records. The endpoints $a=0,1$
	are covered by Lemma~\ref{lem:overview-endpoints}. For the interior
	case it suffices to consider $\E r=1$, where $r_j=|q_j|$:
	if $0<\E r\le1$, multiplication of all zeros and critical points by
	$\E r$ preserves the unit disk and simplicity of the marked zero,
	and makes the first absolute moment equal to one. The marked zero
	remains interior. In Appendix~\ref{cert:S.L}, write
	\begin{equation}\label{low:eq:notation}
		\delta=1-a,\quad e=1-x,\quad d=1-|\mu|,\quad
		u=s-1,\quad v=s-|\mu|^2=u+2d-d^2,\quad D_a=|1-a\mu|.
	\end{equation}
	In particular, $0\le d\le e\le1$. The fields \texttt{U}, \texttt{V}
	and \texttt{D} of the degree-indexed programs correspond to $u$, $v$
	and $D_a$, respectively. For the analytic bounds at a different
	integration endpoint $w$, write $D_w=|1-w\mu|$.
	All sums and products in Appendix~\ref{cert:S.L} are over the $N$
	critical points unless a different index set is specified; unmarked
	zeros are indexed by $1\le i\le N$. All integrals without specified
	limits are over $[0,1]$.
	
	The necessary conditions used throughout Appendix~\ref{cert:S.L}
	follow from \eqref{eq:extint}, \eqref{eq:overview-primitive},
	\eqref{eq:overview-trace-product}, and \eqref{eq:input-reflected-product}:
	\begin{equation}\label{low:eq:basic}
		\begin{gathered}
			1\le\int_0^1\prod_{j=1}^N|a+htq_j|\,dt,\qquad
			1+N\delta\le\prod_{j=1}^N|a+hq_j|,\\
			n\left|\int_0^1F(at)\,dt\right|\le P.
		\end{gathered}
	\end{equation}
	By \eqref{eq:disk} and Lemma~\ref{lem:peak},
	\begin{equation}\label{low:eq:radius}
		\ell\le r_j\le\frac{Na}{1+a},\qquad |1-aq_j|\le r_j.
	\end{equation}
	Neither \eqref{low:eq:basic} nor \eqref{low:eq:radius} requires the
	smallest-enclosing-disk condition in Lemma~\ref{lem:normalize}.
	
	\subsection{Degree six}\label{cert:S.L.1}
	
	Let $n=6$. Define
	\[
	I(y)=\int_0^1(a+hty)^5\,dt.
	\]
	The first inequality in \eqref{low:eq:basic} and the
	arithmetic--geometric mean inequality give $I(1)\ge1$.
	Direct expansion yields
	\begin{equation}\label{low6:eq:I}
		I(1)-1=-\frac{\delta^2}{6}B(\delta),
	\end{equation}
	where
	\begin{equation}\label{low6:eq:B}
		\begin{aligned}
			B(\delta)={}&\delta^8-4\delta^7+\delta^6+12\delta^5
			-6\delta^4-18\delta^3+4\delta^2+20\delta-5.
		\end{aligned}
	\end{equation}
	For $a\le1/2$, the integrand in $I(1)$ increases with $a$,
	and its integral at $a=1/2$ is less than one. For
	$0.26\le\delta\le0.5$, equation \eqref{low6:eq:B} gives
	$B(0.26)>0.1$ and
	$B'(\delta)\ge20-54/4-24/8-28/64>0$.
	Thus \eqref{low6:eq:I} implies $0<\delta<0.26$.
	On this interval,
	\[
	B(\delta)+5-19\delta
	\ge\delta(1+4\delta-18\delta^2-6\delta^3-4\delta^6)>0.
	\]
	
	By Maclaurin's inequalities \cite[\S2.22, Theorem~52]{HLP52}, $\widehat e_k(r)\le1-u/4$
	for $2\le k\le5$, since $\widehat e_2(r)=1-u/4$.
	Expanding the product in \eqref{low:eq:basic} and integrating gives
	\begin{equation}\label{low6:eq:variance}
		u\le\frac{4(I(1)-1)}{I(1)-a^5-5a^4h/2}\le\frac14.
	\end{equation}
	Indeed, the second comparison is equivalent to
	$16-15I(1)-a^5-5a^4h/2\ge0$, whose left-hand side is
	\[
	\begin{aligned}
		\frac{\delta^3}{2}\bigl(&5\delta^7-20\delta^6+5\delta^5
		+60\delta^4-25\delta^3\\
		&-118\delta^2+80\delta+40\bigr)>0.
	\end{aligned}
	\]
	For $0<\delta<0.26$, the absolute sum of the negative terms in the
	parentheses is less than ten. By Cauchy--Schwarz and \eqref{low6:eq:variance},
	$r_j\le1+2\sqrt u\le2$.
	
	Put $\lambda=a/(a+2h)$. Factoring the difference of the squared
	moduli gives
	\[
	|a+htq_j|\le a+htr_j-
	\frac{aht(r_j-\operatorname{Re}q_j)}{a+htr_j}.
	\]
	Consequently, \eqref{low:eq:basic} implies $I(1-\lambda e)\ge1$.
	By \eqref{low6:eq:I} and $B(\delta)\ge-5+19\delta$,
	\[
	I(1)-1\le\frac{\delta^2(5-19\delta)}6
	<\frac{\lambda\delta h}{2}.
	\]
	The strict comparison reduces to
	$1-5\delta+70\delta^2-38\delta^3>0$ on $[0,0.26]$.
	For $1-\lambda\delta/5\le y\le1$, Jensen's inequality with density
	$2t$ gives
	\[
	I'(y)\ge\frac{5h}{2}(a+2hy/3)^4\ge\frac{5h}{2},
	\]
	since $(2/3)(1+a)y\ge(2/3)1.74(1-0.26/5)>1$.
	Thus $I(1-\lambda\delta/5)<1$, and monotonicity of $I$ implies
	\begin{equation}\label{low6:eq:phase}
		e<\delta/5,\qquad d\le\delta/5,\qquad
		v\le u+2d,\qquad D_a^2\le\delta^2+2a\delta/5.
	\end{equation}
	In particular, $D_a^6\le0.012\delta$ and $|\mu|\ge0.948$.
	For $1/2\le r\le2$, one has $\phi(r-1)\ge0.3(r-1)^2$,
	where $\phi(t)=t-\log(1+t)$. Hence $P\le\exp(-1.5u)$ and,
	by \eqref{low6:eq:variance},
	\[
	1-P\ge(1.5-1.125u)u\ge39u/32.
	\]
	Using $|\mu|\ge0.948$, we obtain
	\begin{equation}\label{low6:eq:deficit}
		1-a|\mu|P\ge\delta+ad+1.15au.
	\end{equation}
	
	To bound the other side of \eqref{low6:eq:deficit}, expand $F$ about
	$\mu$. For $w_j=q_j-\mu$, the normalized coefficients satisfy
	\begin{equation}\label{low6:eq:coefficients}
		|\widehat e_j(w)|\le c_jv^{j/2},\qquad
		(c_2,c_3,c_4,c_5)=(1/4,1/3,0.7,1).
	\end{equation}
	For $j=2,3$, use $e_2(w)=-\frac12\sum_{i=1}^5w_i^2$,
	$e_3(w)=\frac13\sum_{i=1}^5w_i^3$, and
	$\max_i|w_i|\le2\sqrt v$. The case $j=5$ follows from the
	arithmetic--geometric mean inequality. For $j=4$, Cauchy's coefficient
	formula on $|z|=2/\sqrt v$ and
	$|\prod_{i=1}^5(1+zw_i)|\le(1+|z|^2v)^{5/2}$ give
	\eqref{low6:eq:coefficients}; $v=0$ is immediate.
	
	We shall also use the elementary beta identity
	\begin{equation}\label{low:eq:beta}
		n\binom Nj\int_0^1t^j(1-t+tD)^{N-j}\,dt
		=\sum_{k=0}^{N-j}\binom{j+k}{j}D^k,
		\qquad 0\le j\le N.
	\end{equation}
	Here $D$ is a nonnegative argument of the beta integral. The identity follows by expanding $(1-t+tD)^{N-j}$ and integrating each term.
	Using $|1-at\mu|\le1-t+tD_a$ and
	$6a\mu\int_0^1(1-at\mu)^5\,dt=1-(1-a\mu)^6$,
	we deduce from \eqref{low:eq:basic} and \eqref{low6:eq:coefficients} that
	\begin{equation}\label{low6:eq:primitive}
		1-a|\mu|P\le D_a^6+avK,
	\end{equation}
	where
	\begin{equation}\label{low6:eq:K}
		K=\sum_{j=2}^5c_ja^jv^{(j-2)/2}
		\sum_{k=0}^{5-j}\binom{j+k}{j}D_a^k.
	\end{equation}
	In \eqref{low6:eq:primitive}, the factor $|\mu|$ in the coefficient
	errors has been bounded by one.
	
	The rational bounds in Table~\ref{low6:tab:K} follow from
	\eqref{low6:eq:phase}, \eqref{low6:eq:variance}, and \eqref{low6:eq:K}:
	use the left endpoint for $\delta$, the right endpoint for $a$, and
	then substitute the upper bounds for $D_a$ and $\sqrt v$ into
	\eqref{low6:eq:K}.
	\begin{table}[htbp]
		\centering
		\caption{Upper bounds for the coefficient error in degree six.}
		\label{low6:tab:K}
		\begin{tabular}{@{}lrrr@{}}\toprule
			$a$ & $D_a$ & $\sqrt v$ & $K$\\\midrule
			$[0.74,0.78]$ &0.381&0.595&1.245\\
			$[0.78,0.82]$ &0.343&0.582&1.272\\
			$[0.82,0.86]$ &0.303&0.568&1.281\\
			$[0.86,0.90]$ &0.261&0.554&1.273\\
			$[0.90,0.94]$ &0.215&0.539&1.238\\
			$[0.94,0.97]$ &0.162&0.524&1.133\\
			$[0.97,1]$ &0.112&0.512&1.046\\\bottomrule
		\end{tabular}
	\end{table}
	Combining \eqref{low6:eq:deficit} and \eqref{low6:eq:primitive} gives
	\[
	\delta+ad+1.15au\le0.012\delta+aK(u+2d).
	\]
	If $\delta\ge0.06$, Table~\ref{low6:tab:K} gives $K<1.29$, so
	$0.988\delta\le0.14/4+1.58\delta/5$. This is impossible because
	$0.672\cdot0.06>0.035$. If $\delta\le0.06$, then $K<1.14$, and the
	same inequality gives $0.988\delta\le1.28\delta/5$, again impossible.
	This proves the interior assertion for $n=6$.
	
	\subsection{Degree seven}\label{cert:S.L.2}
	
	Let $n=7$. By \eqref{low:eq:radius}, $1/2\le r_j\le3$.
	Averaging $(3-r_j)(r_j-1/2)\ge0$ gives $u\le1$.
	
	\subsubsection{The reflected integral couples phase and radial variance}
	\label{cert:S.L.2-section-8}
	
	Put $I=\int_0^1(a+ht)^6\,dt$. By \eqref{low:eq:basic}, $I\ge1$.
	In fact, $a>3/5$. The integral is increasing for $0<a\le1/2$
	by pointwise monotonicity. For $1/2\le a\le3/5$, its derivative is
	nonnegative: after removing positive factors, it suffices to bound
	$\int_0^1(5-6t)(a/h+t)^5\,dt$ from below by zero.
	In the binomial expansion, the integrals equal
	$\int_0^1(5-6t)t^k\,dt=(4-k)/[(k+1)(k+2)]$; the sole negative term
	($k=5$) is dominated by the term $(a/h)^2/2$ for $k=3$.
	At $a=3/5$, direct integration gives
	$1-I=124704/1708984375>0$.
	Thus $0<\delta<2/5$.
	
	Put $R=6a/(1+a)$ and $\lambda=a/(a+hR)=1/(1+6\delta)$.
	For each index $j$, let $y_j=r_j-\lambda(r_j-\operatorname{Re}q_j)$.
	The difference of squares used in the proof of \eqref{low6:eq:phase}
	gives $|a+htq_j|\le a+hty_j$. Moreover, \eqref{eq:disk} gives
	\[
	r_j-\operatorname{Re}q_j
	\le(r_j-\ell)\left(1+\frac{h(r_j+\ell)}{2a}\right)
	\le\frac{r_j-\ell}{\lambda},
	\]
	so $y_j\ge\ell$. Replacing $r_j$ by $y_j$ one factor at a time
	therefore decreases the product by at least
	$6\lambda hte(a+ht\ell)^5$.
	
	Maclaurin's inequalities give
	$\widehat e_j(r)\le(1-u/5)^{j/2}$ for $2\le j\le6$.
	For $0\le z\le1/5$, convexity and the chord joining $z=0$ and
	$z=1/5$ yield
	\[
	(1-z)^{j/2}\le1-\left(1+\frac{j-2}{3}\right)z,
	\qquad 2\le j\le6.
	\]
	The endpoint comparisons at $z=1/5$ follow by squaring for odd $j$
	and by direct calculation for even $j$. Expanding and integrating the
	reflected product in \eqref{low:eq:basic} now gives
	\begin{equation}\label{low7:eq:reflection}
		1\le I-Bu-\frac A\delta e,
	\end{equation}
	where
	\begin{align*}
		B&=\frac15\sum_{j=2}^6\binom6j
		\frac{a^{6-j}h^j}{j+1}\left(1+\frac{j-2}{3}\right),
		\\
		A&=\delta\lambda\sum_{j=1}^6\binom6j
		\frac{ja^{6-j}h^j\ell^{j-1}}{j+1}.
	\end{align*}
	For $0<\delta<2/5$, one has $I-1\le B/2$ and $I-1\le3A/5$.
	Indeed, expanding $210(1+B/2-I)/[\delta^3(2-\delta)]$ yields
	\[
	\begin{aligned}
		35+700\delta-448\delta^2-372\delta^3+132\delta^4
		+246\delta^5-67\delta^6-62\delta^7+23\delta^8,
	\end{aligned}
	\]
	which is positive, since $700\delta$ dominates the negative terms.
	Similarly, expanding
	$35(1+6\delta)(1+3A/5-I)/[\delta^2(2-\delta)]$ gives
	\[
	\begin{aligned}
		&28-245\delta+595\delta^2+322\delta^3-279\delta^4
		-528\delta^5\\
		&\qquad+145\delta^6+320\delta^7-75\delta^8
		-85\delta^9+30\delta^{10}>0.
	\end{aligned}
	\]
	The quadratic formed by the first three terms is positive, and the
	negative terms of higher degree are dominated by $322\delta^3$.
	As $B,A>0$, substitution into \eqref{low7:eq:reflection} gives
	\begin{equation}\label{low7:eq:phase}
		0\le u\le\frac12,\qquad
		e\le\frac35\delta(1-2u).
	\end{equation}
	
	\subsubsection{The primitive at the origin}\label{cert:S.L.2-section-28}
	
	We first establish the product deficit
	\begin{equation}\label{low7:eq:product}
		1-P\ge\frac65u.
	\end{equation}
	For $u>0$, put $\rho=\sqrt{u/5}$. Lemma~\ref{lem:hermite}
	with $\phi(r)=\log r$ gives $P\le(1+5\rho)(1-\rho)^5$.
	Direct expansion gives
	\[
	1-(1+5\rho)(1-\rho)^5-6\rho^2
	=\rho^2(9-40\rho+45\rho^2-24\rho^3+5\rho^4).
	\]
	The polynomial in parentheses decreases on $[0,1/\sqrt{10}]$;
	its value at $1/\sqrt{10}$ is $271/20-212/(5\sqrt{10})>0$.
	This proves \eqref{low7:eq:product}, including $u=0$.
	
	For $w_j=q_j-\mu$, use
	$|\widehat e_j(w)|\le c_jv^{j/2}$, where
	\[
	(c_2^2,c_3^2,c_4^2,c_5^2,c_6^2)
	=(1/25,1/20,81/400,1296/3125,1).
	\]
	For $j=2,3$, the coefficient identities and
	$\max_j|w_j|\le\sqrt{5v}$ suffice. For $j\ge4$, use Cauchy's
	coefficient formula and
	$|\prod_{i=1}^6(1+zw_i)|\le(1+|z|^2v)^3$, optimizing the radius;
	for $j=6$, let the radius tend to infinity.
	By \eqref{low:eq:beta} and the primitive inequality in
	\eqref{low:eq:basic},
	\begin{equation}\label{low7:eq:primitive}
		1\le D_a^7+a(1-d)(P+vK),
	\end{equation}
	where
	\begin{equation}\label{low7:eq:K}
		K=a^2\sum_{k=0}^4\sum_{j=0}^k c_{j+2}\binom{k+2}{j+2}
		D_a^{k-j}(a\sqrt v)^j.
	\end{equation}
	The term of order zero is integrated using
	$7a\mu\int_0^1(1-at\mu)^6\,dt=1-(1-a\mu)^7$.
	
	We verify $K<6/5$ by a univariate polynomial comparison. Put
	$b=\delta(\delta+6a/5)$ and $B=\max\{b,a^2/2+5a\delta/12\}$.
	By \eqref{low7:eq:phase},
	\[
	D_a^2+a^2v=\delta^2+2ae+a^2u
	\le b+(a^2-12a\delta/5)u.
	\]
	Since $u\le v$ and $u\le1/2$, it follows that
	\begin{equation}\label{low7:eq:ellipse}
		\frac{D_a^2}{b}+\frac{a^2v}{B}\le1.
	\end{equation}
	Set $(\omega_0,\ldots,\omega_4)=(10,16,21,24,29)/100$.
	Cauchy--Schwarz in each homogeneous degree in \eqref{low7:eq:K},
	using \eqref{low7:eq:ellipse}, followed by Cauchy--Schwarz with
	weights $\omega_k$, gives $K^2\le U(a)$, where
	\begin{equation}\label{low7:eq:bernstein-polynomial}
		U(a)=a^4\sum_{k=0}^4\sum_{j=0}^k
		\frac{c_{j+2}^2\binom{k+2}{j+2}^2b^{k-j}B^j}
		{\omega_k\binom kj}.
	\end{equation}
	On $[3/5,12/17]$ one has $B=b$, and on $[12/17,1]$ one has
	$B=a^2/2+5a\delta/12$. After affine rescaling to $[0,1]$,
	the Bernstein basis is nonnegative
	and sums to one. Thus its smallest coefficient bounds the polynomial
	from below. The same argument applies to the tensor-product basis on
	a rectangle \cite[\S3, (5), p.~26]{TG17}. For $U$ in
	\eqref{low7:eq:bernstein-polynomial}, the floors of 1000 times the
	degree-12 Bernstein coefficients of $36/25-U(a)$ on the two
	intervals are, respectively,
	\begin{equation}\label{low7:eq:bernstein-coefficients}
		\begin{gathered}
			135,133,134,138,144,152,162,175,189,205,224,243,265,\\
			265,234,209,191,179,172,169,170,174,181,189,199,211.
		\end{gathered}
	\end{equation}
	For verification on an interval $[l,r]$, write
	$36/25-U(l+(r-l)t)=\sum_{i=0}^{12}c_i't^i$.
	Its $k$th degree-12 Bernstein coefficient is
	$\sum_{i=0}^kc_i'\binom ki/\binom{12}i$.
	The positivity in \eqref{low7:eq:bernstein-coefficients} proves
	$U(a)<36/25$, as required.
	
	By \eqref{low7:eq:phase},
	\[
	D_a^7\le[\delta(6/5-\delta/5)]^{7/2}<\frac4{25}\delta.
	\]
	Indeed, $\delta^{5/2}(6/5-\delta/5)^{7/2}$ is increasing up to
	$2/5$, where its square is $(2/5)^5(28/25)^7<(4/25)^2$.
	Now \eqref{low7:eq:product}, \eqref{low7:eq:primitive}, and
	$K<6/5$ give
	\[
	\begin{aligned}
		1&<\frac4{25}\delta+a(1-d)(1+12d/5)\\
		&\le\frac4{25}\delta+a+\frac75ad
		\le\frac4{25}\delta+a+\frac{21}{25}a\delta<1,
	\end{aligned}
	\]
	where the last two comparisons use \eqref{low7:eq:phase} and
	$a=1-\delta$. This proves the assertion for $n=7$.
	The rational Bernstein coefficients in \eqref{low7:eq:bernstein-coefficients}
	can be recomputed by \TZfile{degrees/finite/degree7.py}{\texttt{degree7.py}}.
	
	\subsection{Degree eight}\label{cert:S.L.3}
	
	Let $n=8$. We use \eqref{low:eq:notation}--\eqref{low:eq:radius}.
	The reflected integral requires $\int_0^1(a+ht)^7\,dt\ge1$.
	For $a\le1/2$, the integral is increasing with $a$, and at $a=1/2$
	it equals $130123/131072<1$. Hence $1/2<a<1$.
	
	\subsubsection{The phase and radial variance}\label{cert:S.L.3-section-4}
	
	Put $u_0=3/4-\delta/2$, $\rho=\sqrt{u/6}$, and define
	\begin{equation}\label{low8:eq:profile}
		\begin{gathered}
			\Phi(t,u)=(a+ht(1+6\rho))(a+ht(1-\rho))^6,\\
			P_0(u)=(1+6\rho)(1-\rho)^6,
			\qquad I(u)=\int_0^1\Phi(t,u)\,dt.
		\end{gathered}
	\end{equation}
	Lemma~\ref{lem:hermite}, applied to $\log(a+htr)$ and $\log r$,
	gives $\prod_{i=1}^7(a+htr_i)\le\Phi(t,u)$ and $P\le P_0(u)$.
	The moment range \eqref{eq:range} ensures $\rho\le1-\ell<1/2$.
	Consequently $I(u)\ge1$. Differentiation gives
	\[
	\frac{\partial\Phi(t,u)}{\partial u}
	=-\frac72(ht)^2(a+ht(1-\rho))^5,
	\]
	so $I$ is decreasing and convex in $u$.
	We claim that
	\begin{equation}\label{low8:eq:phase}
		u<u_0,\qquad e<\delta(u_0-u).
	\end{equation}
	
	For the proof, divide the variance interval into
	$[0,25/96]$ and $[25/96,3/4]$. On a respective interval $[l,r]$,
	set $S=5/24$ or $S=99/280$, $B=1+6S$, $A=1-S$, and $Z=a+hB$.
	In both intervals $S\ge\sqrt{r/6}$, so $r_i\le B$.
	Define
	\[
	\begin{gathered}
		K=\int_0^1 t(a+htA)^6\,dt,\qquad
		L=\int_0^1t(1-t)(a+htA)^6\,dt,\\
		M=\frac{7ah}{Z^2}
		\left(1-\frac{7\delta(u_0-l)}{8B}\right)(ZK+hBL).
	\end{gathered}
	\]
	We establish the four endpoint comparisons
	\begin{equation}\label{low8:eq:phase-endpoints}
		M\delta(u_0-u)>I(u)-1,
		\qquad u=l,r,
	\end{equation}
	by rational polynomial arithmetic below. At $u=3/4$,
	$u_0-u<0$, so \eqref{low8:eq:phase-endpoints} gives $I(3/4)<1$.
	By monotonicity of $I$, one has $u<3/4$. Convexity of $I$ extends
	\eqref{low8:eq:phase-endpoints} to the two entire intervals.
	Since $I(u)\ge1$, it follows that $u<u_0$.
	
	To prove the second assertion of \eqref{low8:eq:phase}, put
	$\varepsilon=\delta(u_0-u)>0$ and suppose $e\ge\varepsilon$.
	The squared factor identity and \eqref{low8:eq:profile} give
	\begin{equation}\label{low8:eq:phase-loss}
		\prod_{i=1}^7|a+htq_i|
		\le\Phi(t,u)\exp\left(-\frac{7aht\varepsilon}{(a+htB)^2}\right).
	\end{equation}
	The absolute value of the exponent is at most $7\varepsilon/(4B)$.
	Using $1-e^{-x}\ge x(1-x/2)$ for $x\ge0$, together with
	$\Phi(t,u)\ge(a+htB)(a+htA)^6$ and
	\[
	\frac1{a+htB}\ge\frac1Z+\frac{hB(1-t)}{Z^2},
	\]
	we bound the reflected integral by $I(u)-M\varepsilon<1$,
	contrary to \eqref{low:eq:basic}. The lower bound for $\Phi$
	follows from its monotonicity in $\rho$, which also holds up to
	$\rho=99/280$. The contradiction proves \eqref{low8:eq:phase}.
	
	Here are the coefficient checks for \eqref{low8:eq:phase-endpoints}.
	Set $T=2\delta$ and
	$\mathcal Q=Z^2[M\delta(u_0-u)+1-I(u)]/\delta^2$.
	At $u=3/4$ replace $I(u)$ by the rational upper bound obtained by
	expanding $(C+6b\rho)(C-b\rho)^6$, where $C=a+ht$ and $b=ht$,
	using $\rho^2=1/8$ and $\rho\le99/280$ in the three positive
	odd powers. In this last row divide $\mathcal Q$ by $\delta$ as well.
	The resulting polynomials have degree at most 19 in $T$.
	Table~\ref{low8:tab:phase-coefficients} gives lower bounds for the
	first eight coefficients and for the sum of the negative parts of
	the coefficients of orders $8,\ldots,19$ (with the sign retained).
	\begin{table}[htbp]
		\centering\small\setlength{\tabcolsep}{3pt}
		\caption{Rational coefficient lower bounds for \eqref{low8:eq:phase-endpoints}.}
		\label{low8:tab:phase-coefficients}
		\begin{adjustbox}{max width=\linewidth}
			\begin{tabular}{@{}lrrrrrrrrr@{}}\toprule
				Interval and endpoint & $c_0$ & $c_1$ & $c_2$ & $c_3$ & $c_4$ & $c_5$ & $c_6$ & $c_7$ & Negative tail\\\midrule
				$[0,25/96],0$ &1.75&-1.21&-14.04&27.18&-11.94&2.00&-3.68&2.12&-0.50\\
				$[0,25/96],25/96$ &1.14&0.10&-5.44&20.61&-13.88&2.30&-1.44&1.48&-0.34\\
				$[25/96,3/4],25/96$ &1.14&-1.63&-16.67&52.37&-30.85&0.62&-0.38&3.44&-1.36\\
				$[25/96,3/4],3/4$ &2.56&21.37&41.46&-54.96&9.49&4.69&1.63&-1.92&-0.04\\\bottomrule
			\end{tabular}
		\end{adjustbox}
	\end{table}
	To reproduce the table, integrate each monomial $t^j$ as $1/(j+1)$,
	using $C^m=\sum_{j=0}^m\binom mj a^{m-j}(ht)^j$ and
	$h=\delta(2-\delta)$. The product expansion is
	\[
	\begin{aligned}
		(C+6b\rho)(C-b\rho)^6={}&C^7-21C^5(b\rho)^2
		+70C^4(b\rho)^3-105C^3(b\rho)^4\\
		&+84C^2(b\rho)^5-35C(b\rho)^6+6(b\rho)^7.
	\end{aligned}
	\]
	Since $0\le T\le1$, a negative coefficient of degree $j$ can be
	absorbed into degree $j-1$. The quartic lower bounds have the first
	four entries of each row and fourth-degree coefficients
	$-13.62,-13.88,-30.85,9.49$, respectively.
	The second quartic is bounded below by
	$1.14-5.44T^2+6.73T^3>0$, as is seen by differentiating.
	For the fourth quartic,
	$21.37T+41.46T^2\ge62.83T^3$.
	The third has degree-four Bernstein coefficients exceeding $0.037$
	and $0.775$ on the two halves of $[0,1]$, respectively.
	For the first quartic the coefficients on $[0,1/2]$ exceed $0.18$;
	on $[1/2,1]$ they are
	\[
	(29/160,-9/320,1/40,271/800,3/50).
	\]
	The negative term is absorbed by its two neighbors by the
	arithmetic--geometric mean inequality, since the Bernstein basis
	satisfies $B_{4,1}^2=(8/3)B_{4,0}B_{4,2}$ and
	$(8/3)(9/320)^2<4(29/160)(1/40)$.
	This establishes all four comparisons in \eqref{low8:eq:phase-endpoints}.
	
	\subsubsection{The primitive}\label{cert:S.L.3-section-26}
	
	Using the centered identity \eqref{eq:overview-centered} and
	$\sum_{1\le i<j\le7}|q_i-q_j|^2=49v$, we obtain
	\begin{equation}\label{low8:eq:primitive}
		1\le a(1-d)P+D_a|F(a)|+\mathcal I(u+2d-d^2),
	\end{equation}
	where
	\[
	\mathcal I=7a^2\int_0^1t\max_{1\le i<j\le7}|F_{ij}(at)|\,dt.
	\]
	We prove the bound
	\begin{equation}\label{low8:eq:I-bound}
		\mathcal I\le a(1+\delta)=1-\delta^2.
	\end{equation}
	Put $g_0(y)=(y^2+y^3)/2\ge y^{5/2}$ for $y\ge0$ and
	$\varepsilon=\delta(u_0-u)$. By \eqref{low8:eq:phase}, the
	arithmetic--geometric mean inequality for five retained squared
	factors gives
	\begin{equation}\label{low8:eq:five-factors}
		|F_{ij}(w)|\le
		g_0\left(\frac75[(1-w)^2+w^2u+2w\varepsilon]\right),
		\qquad 0\le w\le a.
	\end{equation}
	For $w\le27/50$, write $b=1-w/2$. Since
	$r_j\le1+3/\sqrt2<25/8$ by \eqref{low8:eq:phase},
	$|1-wr_j|\le b$. The identity
	$|1-wq_j|^2=(1-wr_j)^2+2w(r_j-\operatorname{Re}q_j)$ then gives
	\begin{equation}\label{low8:eq:five-factors-small}
		|F_{ij}(w)|\le g_0(b^2+14w\varepsilon/5).
	\end{equation}
	
	First suppose $u\le1/2$. Apply \eqref{low8:eq:five-factors-small}
	for $t\le2/5$ and \eqref{low8:eq:five-factors} for $t\ge2/5$,
	with $w=at$. Define
	\begin{equation}\label{low8:eq:small-variance-integral}
		\begin{aligned}
			\mathcal D(a,u,A)={}&7\int_0^{2/5}t\,
			g_0\left((1-at/2)^2+14tA/5\right)dt\\
			&+7\int_{2/5}^1t\,
			g_0\left(\frac75[(1-at)^2+a^2t^2u+2tA]\right)dt.
		\end{aligned}
	\end{equation}
	Then $\mathcal I/a^2\le\mathcal D(a,u,a\varepsilon)$.
	Since the arguments of $g_0$ are nonnegative affine functions of $u$,
	the right side is convex in $u$. It suffices to show
	$\mathcal D(a,u,a\varepsilon)\le(1+\delta)/(1-\delta)$ for
	$u=0,1/2$. For either endpoint, the function
	\[
	a\varepsilon=\delta(1-\delta)(3/4-u-\delta/2)
	\]
	is concave for $0\le\delta\le1/2$. Replace it by its tangent
	at $\mu_0$ from Table~\ref{low8:tab:integral-small}; the resulting
	upper bound for $\mathcal D$ is convex in $\delta$, because its
	integrand is an increasing convex function of nonnegative convex
	quadratics. Replace $(1+\delta)/(1-\delta)$ by its lower tangent
	at $\nu_0$. The endpoint values in the table then suffice.
	\begin{table}[htbp]
		\centering\small
		\caption{Endpoint comparisons for \eqref{low8:eq:small-variance-integral}.}
		\label{low8:tab:integral-small}
		\begin{tabular}{@{}cccccc@{}}\toprule
			$u$ & $\delta$ interval & $\mu_0$ & $\nu_0$ & Upper values & Lower values\\\midrule
			$0$ & $[0,1/2]$ & $3/8$ & $1/4$ & $0.702,\ 2.490$ & $7/9,\ 23/9$\\
			$1/2$ & $[0,1/4]$ & $0$ & $0$ & $0.957,\ 1.441$ & $1,\ 3/2$\\
			$1/2$ & $[1/4,1/2]$ & $1/4$ & $1/4$ & $1.135,\ 1.674$ & $5/3,\ 23/9$\\\bottomrule
		\end{tabular}
	\end{table}
	Every upper value is below the corresponding lower value, which proves
	\eqref{low8:eq:I-bound} for $u\le1/2$.
	
	Now suppose $u\ge1/2$ and let
	$\varepsilon_*=\delta(1/4-\delta/2)\ge\varepsilon$.
	For $w\ge27/50$, we claim
	\begin{equation}\label{low8:eq:five-factors-large}
		|F_{ij}(w)|\le\frac{43}{200}
		g_0(1+14w(1+3w)\varepsilon_*/5).
	\end{equation}
	Indeed, set $b_i=\max\{b,wr_i-1\}$ with $b=1-w/2$.
	The arithmetic--geometric mean inequality bounds the five-factor
	product by
	\[
	\prod_{k\notin\{i,j\}}b_k
	\left(1+\frac{14w\varepsilon_*}{5b^2}\right)^{5/2}.
	\]
	By convexity on $[0,1]$, $b^{-2}\le1+3w$.
	Also $\sum_{i=1}^7w(r_i-1/2)=7w/2$. If $j$ retained factors exceed
	$b$, their product times the remaining factors is at most
	$b^{5-j}(7w/(2j)-b)^j$. For $z=w/(2-w)\le1$, the case $j=3$
	is bounded by the larger of the cases $j=0,2$: when $7z/3-1\ge1$,
	we have $7z/3-1\le4/3$ and $7z/2-1\ge(3/2)(7z/3-1)$.
	The cases $j\ge4$ are bounded by $j=0$. For $j=1$ use $r_i<25/8$.
	Thus it suffices to bound
	\[
	b^5,\qquad b^4((25/8)w-1)_+,\qquad b^3((9/4)w-1)_+^2.
	\]
	For $w\in[27/50,1]$, the first is below $43/200$, the second
	attains its maximum at $82/125$, and the third increases to
	$25/128$ at $w=1$. Each is at most $43/200$.
	This proves \eqref{low8:eq:five-factors-large}.
	
	Put $m=27/50$ and $c=43/200$. For $a\ge m$ define
	\begin{equation}\label{low8:eq:large-variance-integral}
		\begin{aligned}
			\mathcal H(a,\varepsilon)={}&7\int_0^m w\,
			g_0((1-w/2)^2+14w\varepsilon/5)\,dw\\
			&+7c\int_m^a w\,
			g_0(1+14w(1+3w)\varepsilon/5)\,dw.
		\end{aligned}
	\end{equation}
	Equations \eqref{low8:eq:five-factors-small} and
	\eqref{low8:eq:five-factors-large} give
	$\mathcal I\le\mathcal H(a,\varepsilon_*)$.
	For $a\le m$, use only the first integral up to $a$.
	On that range $\varepsilon_*\le1/100$ and
	$g_0((1-w/2)^2+14w\varepsilon_*/5)\le(1-4w/5)^2$.
	The integral multiplied by seven, up to $m$, is less than $0.53$,
	which is below $1-\delta^2$.
	
	For $a\ge m$, direct integration gives
	$\mathcal H(1,0)<0.944$ and
	$\mathcal H(a,0)=\mathcal H(1,0)-7c(1-a^2)/2$.
	On an interval $[l,r]$ for $\delta$, let $\varepsilon_0$ be an
	upper bound for $\varepsilon_*$ and put
	\[
	C(a)=\frac{\mathcal H(a,\varepsilon_0)-\mathcal H(a,0)}{\varepsilon_0}.
	\]
	Convexity in $\varepsilon$ gives
	$\mathcal H(a,\varepsilon_*)\le\mathcal H(a,0)+\varepsilon_*C(a)$.
	The function $C(a)$ is convex in $a$, since its derivative for
	$a\ge m$ is a polynomial with nonnegative coefficients.
	Table~\ref{low8:tab:integral-large} gives the rational bounds
	for its endpoint values, used to form an affine upper bound.
	\begin{table}[htbp]
		\centering
		\caption{Upper endpoint values for the secant correction to \eqref{low8:eq:large-variance-integral}.}
		\label{low8:tab:integral-large}
		\begin{tabular}{@{}lrrr@{}}\toprule
			$[l,r]$ & $\varepsilon_0$ & $C(1-l)$ & $C(1-r)$\\\midrule
			$[0,1/10]$ & $1/50$ & $323/25$ & $431/50$\\
			$[1/10,23/50]$ & $1/32$ & $909/100$ & $34/25$\\\bottomrule
		\end{tabular}
	\end{table}
	After substituting the affine upper bounds in
	$1-\delta^2-\mathcal H(a,\varepsilon_*)$, the resulting lower
	polynomials on the two intervals are, respectively,
	\[
	\begin{aligned}
		&\frac7{125}-\frac{69}{40}\delta
		+\frac{6183}{400}\delta^2-\frac{43}2\delta^3,\\
		&\frac7{125}-\frac{9391}{7200}\delta
		+\frac{11081}{1200}\delta^2-\frac{773}{72}\delta^3.
	\end{aligned}
	\]
	In the first polynomial, replace $\delta^3$ by $\delta^2/10$;
	the resulting quadratic has negative discriminant and positive
	leading coefficient. The derivative of the second polynomial
	is concave and positive at both endpoints, and the polynomial
	is positive at $\delta=1/10$. Hence both polynomials are positive.
	This proves \eqref{low8:eq:I-bound}.
	
	\subsubsection{Endpoint comparisons}\label{cert:S.L.3-section-58}
	
	Let $\mathcal I_0=1-\delta^2\ge a$ and
	$\varepsilon=\delta(u_0-u)$. Since $0\le d\le\varepsilon$,
	$P\le P_0(u)\le1$, and $2\mathcal I_0\ge aP_0(u)$,
	\eqref{low8:eq:primitive}--\eqref{low8:eq:I-bound} give
	\begin{equation}\label{low8:eq:final-test}
		1\le a(1-\varepsilon)P_0(u)+D_a|F(a)|
		+\mathcal I_0(u+2\varepsilon).
	\end{equation}
	For $0<u\le3/4$, differentiation of $P_0$ from
	\eqref{low8:eq:profile} gives
	\[
	P_0'(u)=-\frac72(1-\rho)^5,\qquad
	\frac{P_0''(u)}{-P_0'(u)}=\frac5{12\rho(1-\rho)}\ge\frac53.
	\]
	As $\varepsilon\le1/4$ and $\delta\le1/2$,
	$(1-\varepsilon)P_0(u)$ is convex in $u$.
	Furthermore $D_a\le1$ and
	$|F(a)|\le\min\{P,Y^{7/2}\}$, where
	$Y=\delta^2+2a\varepsilon+a^2u$.
	
	For $u\le1/2$, replace $D_a|F(a)|$ by $(Y^3+Y^4)/2$.
	The right side of \eqref{low8:eq:final-test} is then convex in $u$,
	so it suffices to check $u=0,1/2$.
	At $u=0$, $P_0=1$ and $Y=\delta(3/2-3\delta/2+\delta^2)$.
	The margin before adding $(Y^3+Y^4)/2$ is
	\[
	\delta[1-u_0(1+\delta-2\delta^2)]>3\delta/16.
	\]
	Both $Y^3/\delta$ and $Y^4/\delta$ increase on $(0,1/2]$:
	for the first the derivative has the sign of
	$3-15\delta/2+8\delta^2>0$, and $Y$ itself increases.
	Evaluation at $\delta=1/2$ gives $(Y^3+Y^4)/(2\delta)\le3/16$.
	At $u=1/2$, one has $P_0<9/25$ and
	$Y=1/2-\delta/2+\delta^3\le1/2$. The available margin is at least
	$0.14-0.14\delta+\delta^2>3/32$, whereas $(Y^3+Y^4)/2\le3/32$.
	Both endpoints contradict \eqref{low8:eq:final-test}.
	
	For $1/2\le u\le u_0$, take $y=\delta+1/8$ and
	$D_y=(\delta^2+2a\varepsilon+y^2)/(2y)\ge D_a$.
	Then $[a(1-\varepsilon)+D_y]P_0(u)$ is convex in $u$:
	the coefficient of $P_0(u)$ is positive affine and decreasing,
	while $P_0(u)$ is positive, decreasing, and convex. As $|F(a)|\le P$,
	it suffices to check $u=1/2,u_0$ in \eqref{low8:eq:final-test}.
	At $u=1/2$, $\delta^2+2a\varepsilon\le\delta/2$, and
	$D_y\le\delta+3/16$, since
	$\delta^2-\delta/8+1/32>0$. Hence the right side is at most
	\[
	\frac{19}{16}\frac9{25}+\frac12+\frac1{16}<1.
	\]
	At $u=u_0$, $\varepsilon=0$ and
	$D_y=\delta+1/(128y)\le\delta+1/16$.
	Convexity and the endpoint bounds $P_0(1/2)<9/25$ and
	$P_0(3/4)<23/100$ give
	$P_0(u)\le(31-26u)/50$ on $[1/2,3/4]$.
	The right side of \eqref{low8:eq:final-test} is therefore at most
	$(17/16)(31-26u_0)/50+u_0$, whose maximum at $u_0=3/4$ is less
	than one. This completes the proof for degree eight. The exact
	rational phase and primitive comparisons are evaluated by
	\TZfile{degrees/finite/low_exact.py}{\texttt{low\_exact.py}}, with argument 8, and recorded in
	\TZfile{arithmetic/degree8.txt}{\texttt{degree8.txt}}.
	
	\subsection{Degree nine}\label{cert:S.L.4}
	
	Let $n=9$. We use \eqref{low:eq:notation}--\eqref{low:eq:radius}.
	The proof uses a finite certificate consisting of rational
	Bernstein coefficient comparisons.
	
	\subsubsection{Reflection and the angular budget}\label{cert:S.L.4-section-4}
	
	The first inequality in \eqref{low:eq:basic} requires
	$\int_0^1(a+ht)^8\,dt\ge1$. For $a\le2/5$, the integral is
	increasing in $a$, and at $a=2/5$ its value is
	$139886889739/152587890625<1$. Thus $a>2/5$.
	Put $\rho=\sqrt{u/7}$, $\alpha=1-\rho$, $\beta=1+7\rho$,
	$Z=a+h\beta$, and
	\[
	\Phi(t)=(a+ht\beta)(a+ht\alpha)^7,\qquad
	P_0=\beta\alpha^7,\qquad I=\int_0^1\Phi(t)\,dt.
	\]
	Lemma~\ref{lem:hermite} gives $r_i\le\beta$,
	$\prod_{i=1}^8(a+htr_i)\le\Phi(t)$, and $P\le P_0$.
	Also $\rho\le1-\ell<1/2$. The same squared-factor estimate as in
	\eqref{low8:eq:phase-loss} gives
	\begin{equation}\label{low9:eq:reflection}
		\prod_{i=1}^8|a+htq_i|
		\le\Phi(t)\exp\left(-\frac{8ahte}{(a+ht\beta)^2}\right).
	\end{equation}
	Set $\varepsilon=(7/8)\delta(a-7\rho^2)$. We claim
	\begin{equation}\label{low9:eq:phase}
		\rho<1/\sqrt7,\qquad u<a,\qquad 0\le e<\varepsilon.
	\end{equation}
	To verify the first inequality, note that $I\ge1$ and that $I$
	decreases with $\rho$. Define $\mathcal F(\delta,\rho)=(1-I)/\delta^2$,
	using its continuous polynomial extension at $\delta=0$.
	One has $\mathcal F(0,\rho)=(16/3)(7\rho^2-1)$.
	The Bernstein coefficients of
	$[\mathcal F(\delta,\rho)-\mathcal F(0,\rho)]/\delta$ on
	$[0,3/5]\times[3/8,19/50]$ exceed $2.88$.
	Therefore $I<1$ at $\rho=1/\sqrt7$, as claimed.
	
	For the remaining two inequalities, define
	\begin{equation}\label{low9:eq:phase-polynomial}
		\begin{gathered}
			I_k=\int_0^1t(1-t)^k(a+ht\alpha)^7\,dt,\qquad
			K=\sum_{k=0}^2Z^{2-k}(h\beta)^k I_k,\\
			\mathcal G(\delta,\rho)=
			\frac{8\beta Z^3(1-I)+8ah\varepsilon(8\beta-8\varepsilon)K}{\delta^2}.
		\end{gathered}
	\end{equation}
	The Bernstein coefficients of $\mathcal G$ on
	$[0,3/10]\times[0,3/16]$, $[0,3/10]\times[3/16,3/8]$, and
	$[3/10,3/5]\times[0,3/8]$ exceed $3.57$, $0.64$, and $4.10$,
	respectively. On $[0,3/5]\times[3/8,19/50]$ the Bernstein
	coefficients of $[\mathcal G(\delta,\rho)-\mathcal G(0,\rho)]/\delta$
	exceed $23.13$, where
	$\mathcal G(0,\rho)=(40/3)\beta(1-7\rho^2)$.
	Hence $\mathcal G>0$ on $0<\delta<3/5$ and $0\le\rho<1/\sqrt7$.
	If $\varepsilon\le0$, then $I\ge1$ would make both summands in the
	numerator of \eqref{low9:eq:phase-polynomial} nonpositive.
	Thus $\varepsilon>0$, or equivalently $u<a$.
	
	If $e\ge\varepsilon$, then \eqref{low9:eq:reflection},
	$1-e^{-x}\ge x(1-x/2)$, and
	$8aht\varepsilon/(a+ht\beta)^2\le2\varepsilon/\beta$ give
	\[
	\int_0^1\prod_{i=1}^8|a+htq_i|\,dt
	\le I-8ah\varepsilon(1-\varepsilon/\beta)
	\int_0^1\frac{t(a+ht\alpha)^7}{a+ht\beta}\,dt.
	\]
	The last integral is at least $K/Z^3$ by retaining the first
	three terms of the geometric series in $h\beta(1-t)/Z$.
	Since $\mathcal G>0$, the right side is less than one,
	contradicting \eqref{low:eq:basic}. This proves \eqref{low9:eq:phase}.
	The exact coefficient comparisons in \eqref{low9:eq:phase-polynomial}
	are implemented in \TZfile{degrees/finite/cert9a.py}{\texttt{cert9a.py}}.
	
	\subsubsection{Direct error bound from the differentiated product}
	\label{cert:S.L.4-section-19}
	
	By \eqref{eq:overview-centered}, the primitive inequality in
	\eqref{low:eq:basic}, and $\sum_{1\le i<j\le8}|q_i-q_j|^2=64v$,
	\begin{equation}\label{low9:eq:primitive}
		1\le a(1-d)P+D_a|F(a)|
		+8a^2v\int_0^1t\max_{1\le i<j\le8}|F_{ij}(at)|\,dt.
	\end{equation}
	Set $F_0=(\delta^2+2a\varepsilon+a^2u)^4$ and
	$D_y=(\delta^2+2a\varepsilon+y^2)/(2y)$ with $y=1/3$.
	The disk condition and the arithmetic--geometric mean inequality give
	$|F(a)|\le\min\{P,F_0\}$ and $D_a\le D_y$.
	For any upper bound $\mathcal I$ for the integral including the factor
	$8a^2$ in \eqref{low9:eq:primitive}, and either choice $L=F_0,P_0$,
	it is sufficient to check
	\begin{equation}\label{low9:eq:linear-test}
		H_z(\mathcal I,L):=1-a(1-z)P_0-(u+2z)\mathcal I-D_yL>0,
		\qquad z=0,\varepsilon.
	\end{equation}
	Indeed $H_z$ is affine in $z$, while $0\le d\le e<\varepsilon$ and
	$v\le u+2d$. If \eqref{low9:eq:linear-test} holds at both endpoints,
	substituting $z=d$ contradicts \eqref{low9:eq:primitive}.
	
	Define
	\begin{equation}\label{low9:eq:retained-square}
		V(t)=(1-at)^2+a^2t^2u,\qquad
		H(t)=\left[\frac43(V(t)+2at\varepsilon)\right]^3.
	\end{equation}
	The arithmetic--geometric mean inequality for six squared factors
	gives $|F_{ij}(at)|\le H(t)$. Thus one admissible choice is
	$\mathcal I_0=8a^2\int_0^1tH(t)\,dt$.
	For $a\ge7/10$ we use the following stronger bound. Set $B=1-at/2$
	and
	\[
	T_1=[0,3/10],\quad T_2=[3/10,17/20],\quad
	T_3=[17/20,23/25],\quad T_4=[23/25,1].
	\]
	For $k=6,7$ define
	\[
	\begin{gathered}
		C_{1,k}=B^k,\qquad C_{3,k}=B^{k-1}((9/2)at-1),
		\qquad C_{4,k}=(9/7)C_{3,k},\\
		\gamma_{1,k}=\frac{16}{k}\frac{400}{289},\qquad
		\gamma_{3,k}=\gamma_{4,k}=\frac{64}{k}.
	\end{gathered}
	\]
	For $0\le z\le1$, put $q_i(z)=r_i+z(q_i-r_i)$.
	For any set $S$ of $k$ retained indices, the claim is
	\begin{equation}\label{low9:eq:angular-retained}
		\prod_{i\in S}|1-atq_i(z)|
		\le C_{j,k}(1+\gamma_{j,k}atz\varepsilon)^{k/2},
		\qquad t\in T_j,\quad j=1,3,4.
	\end{equation}
	To prove \eqref{low9:eq:angular-retained}, write $w=at$,
	$y_i=w(r_i-1/2)$, $B=1-w/2$ and $b_i=\max\{B,y_i-B\}$.
	Since $\sum_{i=1}^8y_i=4w$,
	\[
	|1-wq_i(z)|^2\le b_i^2+2wz(r_i-\operatorname{Re}q_i).
	\]
	Hence the product is at most
	$\prod_{i\in S}b_i[1+16wz\varepsilon/(kB^2)]^{k/2}$.
	Put $\omega=w/(2-w)\le1$. If $l$ retained entries satisfy
	$y_i>2B$, the arithmetic--geometric mean inequality gives
	\[
	\prod_{i\in S}b_i\le B^k
	\max\{1,(8\omega/l-1)_+^l:1\le l\le k\}.
	\]
	For $l\ge4$ the displayed powers are at most one. For $l=3$,
	when $8\omega/3-1>1$, its cube is at most $(4\omega-1)^2$,
	since $8\omega/3-1\le5/3$ and
	$4\omega-1\ge(3/2)(8\omega/3-1)$.
	On $T_1$, $\omega\le3/17<1/4$ and $B\ge17/20$, giving
	$C_{1,k}$ and $\gamma_{1,k}$. On $T_3$, one has
	$w\ge(7/10)(17/20)>2/5$ and
	$\omega\le23/27<1/2+\sqrt2/4$, so
	$(4\omega-1)^2\le8\omega-1$ and $8\omega-1\ge1$.
	On $T_4$, the increasing ratio
	$(4\omega-1)^2/(8\omega-1)$ is at most $9/7$ for
	$\omega\in[1/4,1]$ (use the ratio only when $8\omega-1>0$).
	Since $B\ge1/2$, the three interval bounds prove
	\eqref{low9:eq:angular-retained}.
	Set
	\[
	\mathcal I_1=8a^2\int_0^1tH_1(t)\,dt,\qquad
	H_1(t)=\begin{cases}
		H(t),&t\in T_2,\\
		C_{j,6}(1+\gamma_{j,6}at\varepsilon)^3,&t\in T_j,\ j=1,3,4.
	\end{cases}
	\]
	Thus $\mathcal I_0$ is valid for the entire radius range, and
	$\mathcal I_1$ is valid for $a\ge7/10$.
	
	\subsubsection{Signed radial criterion}\label{cert:S.L.4-section-38}
	
	For $a\ge7/10$, apply the signed radial identity
	\eqref{low:eq:signed-radial} proved in Appendix~\ref{cert:S.L.5}.
	Write $c_j=\widehat e_j(2r-1)$ and use $W_j$ from
	\eqref{low:eq:signed-weights}. For $n=9$, one has
	$W_8=\delta(1-\delta^8)$ and $W_j\ge W_8$ for $j=2,3,5,7$.
	Indeed, on $[0,3/10]$ the Bernstein coefficients of
	$(W_j-W_8)/\delta$ exceed $0.59$, $0.27$, and $0.008$ for
	$j=3,5,7$, respectively; the coefficients of $W_2-W_8$ exceed $1.12$.
	Also $W_2\ge W_3$, $W_4\ge W_5$, and $W_6\ge W_7$,
	since $w_j<0$ for odd $j$.
	One has $c_2=1-4u/7$ and
	\[
	c_2-c_3\ge D_2:=\frac{8u}{7}(1-2\rho),
	\]
	by the bound $\E(r-1)^3\le6\rho u$, which follows from
	$(r_i-\beta)(r_i-\alpha)^2\le0$ and the prescribed moments.
	Abel summation in \eqref{low:eq:signed-radial} now gives
	\begin{equation}\label{low9:eq:signed-lower}
		a\left[9\int_0^1\prod_{i=1}^8(1-atr_i)\,dt-P\right]
		\ge S:=W_8c_2+W_1(1-c_2)+(W_2-W_8)D_2.
	\end{equation}
	
	Expand $\prod_{i=1}^8(1-atq_i(z))$ to first order at $z=0$ with
	integral second-derivative remainder. The real first-order term
	has nonnegative sign for $t\le1/4$, because $r_i\le\beta<4$.
	Using $\sum_{i=1}^8(r_i-\operatorname{Re}q_i)=8e$,
	\eqref{low9:eq:retained-square} and \eqref{low9:eq:angular-retained},
	the integrated first-order loss is at most
	\begin{equation}\label{low9:eq:linear-loss}
		A_1=72a\varepsilon\left[
		\int_{1/4}^{17/20}t\frac{(8V(t)/7)^3+(8V(t)/7)^4}{2}\,dt
		+\sum_{j=3}^4\int_{T_j}tC_{j,7}\,dt\right].
	\end{equation}
	For the second-order term,
	$\sum_{1\le i<j\le8}|q_i-r_i||q_j-r_j|\le56e$.
	The integrated second-order loss is at most
	\begin{equation}\label{low9:eq:quadratic-loss}
		A_2=504a^2\varepsilon\int_0^1t^2
		\int_0^1 2(1-z)K(t,z)\,dz\,dt,
	\end{equation}
	where
	\[
	K(t,z)=\begin{cases}
		[\frac43(V(t)+2atz\varepsilon)]^3,&t\in T_2,\\
		C_{j,6}(1+\gamma_{j,6}atz\varepsilon)^3,&t\in T_j,\ j=1,3,4.
	\end{cases}
	\]
	The first-order estimate \eqref{low9:eq:linear-loss} uses seven retained factors and
	\eqref{low9:eq:quadratic-loss} uses six. Consequently
	\eqref{low:eq:basic} is contradicted wherever
	\begin{equation}\label{low9:eq:signed-test}
		\Psi:=S-a(A_1+A_2)>0.
	\end{equation}
	
	\subsubsection{Certificate}\label{cert:S.L.4-section-50}
	
	The exact computations use \TZfile{degrees/finite/bp.py}{\texttt{bp.py}},
	\TZfile{degrees/finite/cert9a.py}{\texttt{cert9a.py}}, \TZfile{degrees/finite/cert9b.py}{\texttt{cert9b.py}},
	\TZfile{degrees/finite/final9cert.py}{\texttt{final9cert.py}}, and the list of rational rectangles in
	\TZfile{degrees/finite/d9cert.out}{\texttt{d9cert.out}}.
	On $[3/10,3/5]\times[0,19/50]$ in the coordinates $(\delta,\rho)$,
	both endpoint polynomials in \eqref{low9:eq:linear-test}, with
	$\mathcal I=\mathcal I_0$ and $L=F_0$, have Bernstein coefficients
	at least $0.176$.
	On $[0,3/10]\times[0,19/50]$, use \eqref{low9:eq:signed-test} and the three endpoint tests
	\begin{equation}\label{low9:eq:four-tests}
		\begin{gathered}
			\Psi>0,\qquad \min_{z\in\{0,\varepsilon\}}H_z(\mathcal I_1,F_0)>0,\\
			\min_{z\in\{0,\varepsilon\}}H_z(\mathcal I_1,P_0)>0,\qquad
			\min_{z\in\{0,\varepsilon\}}H_z(\mathcal I_0,F_0)>0.
		\end{gathered}
	\end{equation}
	Alternate midpoint subdivision in $\delta$ and $\rho$, starting
	with $\delta$. Accept a rectangle when one of the tests has
	nonnegative Bernstein coefficients in the bidegrees of its
	polynomials, with strict positivity on the required domain.
	The resulting 28 rectangles are listed in \TZfile{degrees/finite/d9cert.out}{\texttt{d9cert.out}}.
	All successful minima exceed $0.004$ except for the rectangle
	with lower left corner $(0,0)$. On that rectangle only the
	$(0,0)$ and $(0,1)$ coefficients vanish in each $H_z$; hence
	$H_z>0$ for $\delta>0$. No filtering by $u\ge a$ is required.
	The recorded alternatives used in \eqref{low9:eq:four-tests} are
	\texttt{rad 0}, \texttt{pair 0}, \texttt{pair 1}, and \texttt{pair 4},
	in that order. The reflected coefficient checks and the strict
	boundary-face test are evaluated by \TZfile{degrees/finite/low_exact.py}{\texttt{low\_exact.py}},
	with argument 9, and recorded in \TZfile{arithmetic/degree9.txt}{\texttt{degree9.txt}}.
	Thus one of the contradictions in \eqref{low9:eq:four-tests} holds
	throughout \eqref{low9:eq:phase}.
	
	\subsection{Signed radial identity for degree nine}\label{cert:S.L.5}
	
	The identity used in \eqref{low9:eq:signed-lower} is valid for every
	degree. Suppose $N\ge1$, $n=N+1$, $r_i\ge1/2$,
	$\sum_{i=1}^N r_i\le N$, and $0<a<1$. Then
	\begin{equation}\label{low:eq:signed-radial-inequality}
		n\int_0^1\prod_{i=1}^N(1-atr_i)\,dt>\prod_{i=1}^N r_i.
	\end{equation}
	At $a=1$ the inequality is non-strict. If $N\ge3$ and
	$\sum_{i=1}^N r_i=N$, equality holds precisely when every $r_i=1$,
	or one entry equals $(N+1)/2$ and all the other entries equal $1/2$.
	
	For the proof, put $x_i=2r_i-1$ and $c_j=\widehat e_j(x)$.
	By Maclaurin's inequalities \cite[\S2.22, Theorem~52]{HLP52}, extended to $x_i=0$ by continuity, $1=c_0\ge c_1\ge\cdots\ge c_N\ge0$.
	Let $B\sim\operatorname{Bin}(n,a/2)$ and
	$B_0\sim\operatorname{Bin}(n,1/2)$.
	The substitution $s=at/2$ and the beta integral give
	\[
	an\int_0^1\prod_{i=1}^N(1-atr_i)\,dt
	=2\sum_{j=0}^N(-1)^jc_j\Pr(B>j).
	\]
	In fact,
	$2n\int_0^{a/2}s^j(1-s)^{N-j}\,ds
	=2\Pr(B>j)/\binom Nj$.
	Also $\prod_{i=1}^N r_i=2^{-N}\sum_{j=0}^N\binom Njc_j$.
	Define
	\begin{equation}\label{low:eq:signed-weights}
		w_j=2(-1)^j\Pr(B>j)-a2^{-N}\binom Nj,
		\qquad W_j=\sum_{k=0}^j w_k.
	\end{equation}
	For odd $j$, Pascal's identity gives
	\[
	W_j=2\bigl[\Pr(B\text{ odd},B\le j)
	-a\Pr(B_0\text{ odd},B_0\le j)\bigr].
	\]
	The likelihood ratio of the two binomial mass functions decreases
	with their integer argument. Consequently the ratio of the
	truncated odd masses is at least the ratio over all odd integers,
	namely $1-(1-a)^n>a$. Thus $W_j>0$ for odd $j$.
	For even $j<N$, $W_j>W_{j+1}$ because $w_{j+1}<0$.
	Also $W_N=1-(1-a)^n-a>0$, as can be seen by taking $r_i=1$.
	With $c_{N+1}=0$, Abel summation gives the signed identity
	\begin{equation}\label{low:eq:signed-radial}
		a\left[n\int_0^1\prod_{i=1}^N(1-atr_i)\,dt-P\right]
		=\sum_{j=0}^N W_j(c_j-c_{j+1})>0.
	\end{equation}
	The strict positivity proves \eqref{low:eq:signed-radial-inequality}.
	At $a=1$, all odd $W_j$ vanish, all even $W_j$ with $j<N$
	are positive, and $W_N=0$. Under $\sum_{i=1}^Nr_i=N$ and $N\ge3$,
	equality forces $c_2=c_3$. Since $c_3\le c_2^{3/2}$ and
	$0\le c_2\le1$, one has $c_2=0$ or $c_2=1$.
	The first case forces one $x_i=N$ and the rest zero; the second
	forces all $x_i=1$. Both lists attain equality directly.
	
	\subsection{Degree ten}\label{cert:S.L.6}
	
	We derive the interval tests first for arbitrary $N=n-1$ and then
	specify the parameters for $n=10$. The normalization and necessary
	conditions are \eqref{low:eq:notation}--\eqref{low:eq:radius}.
	If $R=\max_{1\le j\le N}r_j$, then
	\begin{equation}\label{low:eq:variance-range}
		\frac{(R-1)^2}{N-1}\le u\le(R-1)(1-\ell).
	\end{equation}
	The lower bound follows from Cauchy--Schwarz after removing one
	maximal entry, and the upper bound follows by averaging
	$(R-r_j)(r_j-\ell)\ge0$.
	
	\subsubsection{Radial convex hull}\label{cert:S.L.6-section-8}
	
	Fix $\ell,R$ and the sum $N$, with at least one entry equal to $R$.
	The convex hull of all elementary coefficient vectors is generated by
	the lists with $k\ge1$ copies of $R$, $j\ge0$ copies of $\ell$, and
	$m=N-k-j\ge1$ copies of
	\begin{equation}\label{low:eq:radial-profiles}
		b=\frac{N-kR-j\ell}{m}\in[\ell,R].
	\end{equation}
	Lists supported on the two endpoints are included separately, or by
	taking $b$ equal to an endpoint.
	To prove the assertion, maximize any real linear functional of the
	coefficient vector, with one maximal entry fixed. Among maximizers,
	choose one with the fewest entries strictly between $\ell$ and $R$.
	With the sum of any two unequal interior entries fixed, the objective
	is affine in their product. A nonzero slope contradicts maximality;
	if the slope is zero, one entry can be moved to an endpoint without
	changing the objective. Thus all interior entries must be equal.
	Compactness and convex separation now give the asserted hull.
	
	On the fixed-sum set, the variance $u$, the product $P$, and
	\[
	\mathcal S=n\int_0^1\prod_{i=1}^N(1-atr_i)\,dt-P
	\]
	are affine functions of the elementary coefficients. The same holds
	for the reflection integrals in \eqref{low:eq:reflection-excess} and
	\eqref{low:eq:reflection-moments} before applying Jensen's inequality.
	
	Suppose that the variance of profile $i$ is enclosed in $[l_i,h_i]$
	and its objective is at most $A_i$. For a target variance interval
	$[L,H]$, an upper bound is the upper boundary of the convex hull of
	$(l_i,A_i)$ and $(h_i,A_i)$ over $[L,H]$. Enumerate the vertices and
	pairs of vertices. For $A_i\ge A_j$ with $h_i<L\le h_j$, the candidate
	is
	\[
	A_j+(A_i-A_j)\frac{h_j-L}{h_j-h_i}.
	\]
	For $l_j\le H<l_i$, it is
	$A_j+(A_i-A_j)(H-l_j)/(l_i-l_j)$.
	Include $A_i$ whenever $[l_i,h_i]$ intersects $[L,H]$.
	Taking the largest candidate gives the upper bound. A lower bound
	is obtained by negating the objective.
	
	\subsubsection{Reflection and the angular budget}
	\label{cert:S.L.6-section-14}
	
	Define
	\[
	\Phi(t)=\prod_{i=1}^N(a+htr_i),\qquad
	B(t)=\frac{Naht}{(a+htR)^2}.
	\]
	The squared-factor identity gives
	$\prod_{i=1}^N|a+htq_i|\le\Phi(t)e^{-B(t)e}$.
	Set $y_i=(1+a)r_i-1\ge0$. Since $\sum_{i=1}^Ny_i=Na$ and
	$a+htr_i=a(1-t)+t(1+\delta y_i)$, expansion in the Bernstein
	basis gives the exact normalized excesses
	\begin{equation}\label{low:eq:reflection-excess}
		\begin{aligned}
			\mathcal H&:=\frac{\int_0^1\Phi(t)\,dt-1}{\delta^2}\
			=-\frac1n\sum_{m=0}^{N-1}(N-m)a^m
			+\frac1n\sum_{j=2}^N\delta^{j-2}\widehat e_j(y)
			\sum_{k=j}^N\binom kj a^{N-k},\\
			\mathcal H_1&:=\frac{\Phi(1)-1-N\delta}{\delta^2}
			=-N+\sum_{j=2}^N\delta^{j-2}e_j(y).
		\end{aligned}
	\end{equation}
	In the integral, the terms of orders zero and one in $y$, after
	subtracting one, equal
	$-\delta^2\sum_{m=0}^{N-1}(N-m)a^m/n$.
	For the loss terms put
	\begin{equation}\label{low:eq:reflection-moments}
		\begin{gathered}
			K=\frac1\delta\int_0^1 B(t)\Phi(t)\,dt,\qquad
			K_1=\frac{Na(1+a)\Phi(1)}{(a+hR)^2},\\
			M_i=\int_0^1t^i\Phi(t)\,dt.
		\end{gathered}
	\end{equation}
	Jensen's inequality with density $t\Phi(t)/M_1$ gives
	\[
	K\ge\frac{Na(1+a)M_1}{(a+hRM_2/M_1)^2}.
	\]
	Because $\Phi$ has nonnegative monomial coefficients,
	$M_2/M_1\le(N+2)/(N+3)$. For fixed $a,R$, the exact integral $K$
	is affine in the elementary coefficients; thus it can be bounded
	from below on the individual profiles in \eqref{low:eq:radial-profiles}.
	
	For a trial $e\ge\delta\varepsilon$ with $\varepsilon\ge0$, the
	first two inequalities in \eqref{low:eq:basic} imply
	\begin{equation}\label{low:eq:angular-budget}
		\begin{gathered}
			0\le\mathcal H-\varepsilon\mathcal L(\delta\varepsilon B_{\max})K,\\
			0\le\mathcal H_1-\varepsilon\mathcal L(\delta\varepsilon B(1))K_1,
		\end{gathered}
	\end{equation}
	where $B_{\max}=\min\{N/(4R),Nh/a\}$ and
	\[
	\mathcal L(z)=\frac{1+z/2+z^2/6+z^3/24}
	{1+z+z^2/2+z^3/6+z^4/24}.
	\]
	Indeed $(1-e^{-z})/z$ is decreasing for $z\ge0$ and is bounded
	below by $\mathcal L(z)$, using $e^z\ge\sum_{j=0}^4z^j/j!$.
	Its value at zero is interpreted continuously. If a conditional
	hull upper bound for either quantity in \eqref{low:eq:angular-budget}
	is negative, reject the trial. Bisection then gives an upper bound
	for $e$; if no improvement is certified, retain $e\le1$.
	Rejection at $\varepsilon=0$ excludes the entire box.
	
	\subsubsection{Necessary origin inequalities}
	\label{cert:S.L.6-section-27}
	
	For the centered coefficients, the argument used in
	\eqref{low6:eq:coefficients} gives
	\begin{equation}\label{low:eq:centered-coefficients}
		\begin{gathered}
			|\widehat e_j(q-\mu)|\le c_jv^{j/2},\qquad
			c_2=\frac1{N-1},\quad c_3=\frac2{(N-2)\sqrt{N-1}},\\
			c_j=\frac1{\binom Nj}\left[
			\frac{N^N}{j^j(N-j)^{N-j}}\right]^{1/2},
			\qquad 4\le j\le N,
		\end{gathered}
	\end{equation}
	with $c_N=1$. The last bound is obtained by minimizing the
	Cauchy coefficient estimate for $(1+|z|^2v)^{N/2}$.
	Expansion about $\mu$ in the primitive inequality in
	\eqref{low:eq:basic} gives
	\begin{equation}\label{low:eq:origin-centered}
		\begin{aligned}
			1\le{}&D_a^n+a(1-d)\left[P+n\sum_{j=2}^N\binom Nj
			c_jv^{j/2}a^j\right.\\
			&\hspace{35mm}\left.\times\int_0^1t^j|1-at\mu|^{N-j}\,dt\right].
		\end{aligned}
	\end{equation}
	For any real $w$,
	\[
	|1-w\mu|^2=(1-w)^2+2we-w^2(2d-d^2).
	\]
	The elementary beta identity \eqref{low:eq:beta} provides another
	way to bound the integral in \eqref{low:eq:origin-centered}.
	
	Integrating \eqref{eq:overview-centered} gives the exact identity
	\begin{equation}\label{low:eq:pair-identity}
		\begin{aligned}
			1={}&(1-a\mu)F(a)+na\mu\int_0^1 F(at)\,dt\\
			&+\frac{a^2}{N}\sum_{1\le i<j\le N}(q_i-q_j)^2
			\int_0^1tF_{ij}(at)\,dt.
		\end{aligned}
	\end{equation}
	In particular,
	\begin{equation}\label{low:eq:pair-bound}
		1\le a(1-d)P+D_a|F(a)|
		+Na^2v\int_0^1t\max_{1\le i<j\le N}|F_{ij}(at)|\,dt.
	\end{equation}
	By the radial cancellation \eqref{eq:overview-radial}, the error
	term in \eqref{low:eq:pair-bound} may alternatively be replaced by
	\begin{equation}\label{low:eq:radial-pair-error}
		a^2(1-P)+Na^2(2d-d^2)\int_0^1t\max_{1\le i<j\le N}|F_{ij}(at)|\,dt.
	\end{equation}
	Indeed the angular coefficients have sum $N^2(1-|\mu|^2)$ and the
	radial contribution is $a^2(1-P)$ by \eqref{eq:overview-radial}.
	
	For the signed radial comparison, define $q_i(z)=r_i+z(q_i-r_i)$
	for $0\le z\le1$. For any set $S$ of $k$ retained indices and
	$0\le w\le a$, put
	\begin{equation}\label{low:eq:retained-majorants}
		\begin{aligned}
			L_k(w,z)=\min\left\{\right.&
			\left[\frac{N((1-w)^2+w^2u+2wze)-(N-k)(1-wR)_+^2}{k}
			\right]^{k/2},\\
			&\left.C_k(w)\left(1+\frac{2wNze}{kb^2}\right)^{k/2}\right\},
			\qquad b=1-w\ell,
		\end{aligned}
	\end{equation}
	where
	\begin{equation}\label{low:eq:retained-C}
		C_k(w)=\max\left\{b^k,\ \max_{1\le j\le k}b^{k-j}
		\min\left\{(wR-1)_+,\left(\frac{wN(1-\ell)}j-b\right)_+\right\}^{j}\right\}.
	\end{equation}
	We claim $\prod_{i\in S}|1-wq_i(z)|\le L_k(w,z)$.
	For the first bound in \eqref{low:eq:retained-majorants}, use convexity
	of the squared modulus on the segment from $r_i$ to $q_i$, subtract
	$(1-wR)_+^2$ for every omitted index, and apply the arithmetic--geometric
	mean inequality. For the second bound, use
	\[
	|1-wq_i(z)|^2\le(1-wr_i)^2+2wz(r_i-\operatorname{Re}q_i).
	\]
	Bound $|1-wr_i|$ by $b_i=\max\{b,wr_i-1\}$. If $j$ of the
	$b_i$ exceed $b$, use $\sum_{i=1}^Nw(r_i-\ell)=wN(1-\ell)$ and the
	arithmetic--geometric mean inequality for their product. This yields
	\eqref{low:eq:retained-C}. Applying the arithmetic--geometric mean
	inequality to the angular multiplier proves the second bound, since
	$b_i\ge b>0$. In particular, $L_N(a,1)$ bounds $|F(a)|$ and
	$L_{N-2}(w,1)$ bounds every $|F_{ij}(w)|$.
	
	Taylor's formula in $z$ for $\prod_{i=1}^N(1-atq_i(z))$ and
	\eqref{low:eq:basic} imply the necessary signed inequality
	\begin{equation}\label{low:eq:signed-bound}
		\begin{aligned}
			\mathcal S\le{}&nNae\int_0^1t\boldsymbol1_{atR>1}L_{N-1}(at,0)\,dt\\
			&+nN(N-1)a^2e\int_0^1t^2\int_0^1
			2(1-z)L_{N-2}(at,z)\,dz\,dt.
		\end{aligned}
	\end{equation}
	The real linear term is nonnegative if $atR\le1$, and otherwise
	its absolute value is at most $NateL_{N-1}(at,0)$. For the remainder,
	use $|q_i-r_i|^2=2r_i\theta_i$, where
	$\theta_i=r_i-\operatorname{Re}q_i$. Cauchy--Schwarz and the
	identities $\sum_{i=1}^Nr_i=N$, $\sum_{i=1}^N\theta_i=Ne$ give
	\[
	\begin{aligned}
		\sum_{1\le i<j\le N}|q_i-r_i||q_j-r_j|
		&\le2\sqrt{\sum_{1\le i<j\le N}r_ir_j\sum_{1\le i<j\le N}\theta_i\theta_j}\\
		&\le N(N-1)e.
	\end{aligned}
	\]
	The hull in \eqref{low:eq:radial-profiles} bounds $\mathcal S$
	from below, using the identity
	$n\int_0^1\prod_{i=1}^N(1-atr_i)\,dt=\sum_{j=0}^N\widehat e_j(1-ar)$
	on each profile.
	
	\subsubsection{Analytic corners in degree ten}
	\label{cert:S.L.6-section-46}
	
	We now take $N=9$. For $a\le1/4$, the first inequality in
	\eqref{low:eq:basic} is contradicted by
	\[
	\int_0^1(1/4+15t/16)^9\,dt<1,
	\]
	since $(19/16)^{10}<150/16$ and $a+ht$ increases with $a$ on
	$[0,1/4]$.
	The regular boundary region $\delta\le1/100$, $u\le1/10$ is
	already excluded by Corollary~\ref{cor:regular-corners-uniform}.
	For comparison with the archived local proof, the binomial
	estimate uses $X=(2-\delta)t-1$ and
	$\Phi(t)\le(1+\delta X)^9$. Since
	$\int_0^1X\,dt=-\delta/2$, $\int_0^1X^2\,dt\le1/3$, and
	$\int_0^1|X|^k\,dt\le(200/199)/(k+1)$, it gives
	$\mathcal H<7.72$. The lower bound
	\[
	K\ge\frac{9\cdot0.99\cdot1.99\cdot0.99^9}{2\cdot1.08^2}>6.9
	\]
	follows from \eqref{low:eq:reflection-moments}, using
	$\Phi(t)\ge a^9$ and $a+hR\le1+8\delta$.
	At $e=1.3\delta$, the normalized reflected loss is at least
	$1.3\cdot6.9(1-0.003/2)>7.72$, since $B(t)e<0.003$.
	Thus $e\le1.3\delta$ and $D_a\le0.17$, $\sqrt v\le0.36$.
	
	Using \eqref{low:eq:beta} in \eqref{low:eq:origin-centered}, define
	\begin{equation}\label{low:eq:corner-coefficients}
		C=\sum_{j=2}^N c_j(0.36)^{j-2}
		\sum_{k=j}^N\binom kj(0.17)^{k-j}.
	\end{equation}
	For $N=9$, the ceilings of $1000c_j$ for $j=2,\ldots,9$ are
	$125,102,175,175,209,302,534,1000$. They give $C<0.39985<0.4$.
	The scalar entropy inequality
	$\log r\le r-1-(r-1)^2/(2R)$ gives
	\begin{equation}\label{low:eq:corner-product}
		1-P\ge\frac{Nu}{2R+Nu}\ge u
	\end{equation}
	when $2R+Nu\le N$. This condition holds here since
	$R\le1+\sqrt{8u}<1.9$ and $u\le1/10$.
	Also $D_a^{10}\le(2.61\delta)^5<\delta$.
	Thus \eqref{low:eq:origin-centered} gives
	\[
	1\le D_a^{10}+a(1-d)(P+0.4v)
	\le D_a^{10}+a(1-d)(1+0.8d)<1.
	\]
	This contradiction excludes the stated boundary range.
	
	\subsubsection{Interval verification}\label{cert:S.L.6-section-54}
	
	The implementation is \TZfile{degrees/finite/certified_audit.cpp}{\texttt{certified\_audit.cpp}}.
	For $8\le k\le31$, use the dyadic interval
	$a\in[k/32,(k+1)/32]$ with $R\in[1,9/2]$ and $u\in[0,7/4]$.
	The $t$-integrals are enclosed on 64 equal subintervals by integrating
	monomial weights exactly with outward rounding. The integral in $z$
	uses the right endpoints of eighths, since its upper majorant is
	nondecreasing. Each admissible interval for $d$ is divided into 12
	subintervals. Each surviving box is bisected on its longest
	normalized side, with maximum depth 27.
	Compile using
	\begin{quote}\small\ttfamily
		g++ -O3 -std=c++17 certified\_audit.cpp -o check
	\end{quote}
	and run \verb|./check 27 64 12| followed by the two exact dyadic
	endpoints for each $k$. Do not enable fast-math. All basic operations,
	including square root, use outward error bounds wider than one
	binary64 rounding unit. The endpoint $a=1$ enters only through the
	closed parameter enclosures and the continuous extensions of the
	normalized polynomials. This verification covers degree ten.
	
	\subsection{Degree eleven}\label{cert:S.L.7}
	
	Set $N=10$. Use \eqref{low:eq:basic}, \eqref{low:eq:angular-budget},
	\eqref{low:eq:origin-centered}, \eqref{low:eq:pair-bound}, and
	\eqref{low:eq:signed-bound}. The small-radius interval $a\le1/4$
	is excluded by $(19/16)^{11}<11\cdot15/16$.
	For $\delta\le0.005$, $u\le0.1$, the binomial estimate in
	Appendix~\ref{cert:S.L.6-section-46} gives $\mathcal H<10.16$ and
	\[
	K\ge\frac{10\cdot0.995\cdot1.995\cdot0.995^{10}}
	{2(1+9\cdot0.005)^2}>8.6.
	\]
	Substitution of $e=1.3\delta$ in the reflected-loss bound gives
	$e\le1.3\delta$. Consequently $D_a\le0.17$, $\sqrt v\le0.36$.
	The ceilings of $1000c_j$ for $j=2,\ldots,10$ are
	$112,84,138,127,138,177,272,509,1000$, which give $C<0.340$
	in \eqref{low:eq:corner-coefficients}.
	Since $R\le1+\sqrt{9u}<1.95$, equation \eqref{low:eq:corner-product}
	gives $1-P\ge u$. From $D_a^2\le2.61\delta$ we obtain
	$D_a^{11}<\delta$. Substitution into \eqref{low:eq:origin-centered}
	gives
	\[
	1\le D_a^{11}+a(1-d)(P+0.340v)
	\le D_a^{11}+a(1-d)(1+0.680d)<1.
	\]
	
	\subsubsection{Reflection with one distinguished maximal coordinate}
	\label{cert:S.L.7-section-4}
	
	After removing one entry equal to $R$, the mean and variance of the
	remaining radii are
	\[
	m=\frac{N-R}{N-1},\qquad
	u_0=\frac N{N-1}\left(u-\frac{(R-1)^2}{N-1}\right).
	\]
	The remaining maximum is therefore at most
	\begin{equation}\label{low:eq:second-largest}
		R_2=\min\{R,m+\sqrt{(N-2)u_0},N-R-(N-2)\ell\}.
	\end{equation}
	For $\theta_i=r_i-\operatorname{Re}q_i$, the angular multiplier
	of $\Phi(t)$ in the reflected product is
	\[
	\prod_{i=1}^N(1-b_i\theta_i)^{1/2},\qquad
	b_i=\frac{2aht}{(a+htr_i)^2}.
	\]
	Take $c_1=2aht/(a+htR)^2$ and
	$c_2=2aht/(a+htR_2)^2$. If $e\ge e_0\ge0$, the multiplier is at
	most
	\begin{equation}\label{low:eq:two-level-angular}
		\max_{0\le z\le Ne_0}
		\left[(1-c_1z)\left(1-\frac{c_2(Ne_0-z)}{N-1}\right)^{N-1}\right]^{1/2},
	\end{equation}
	where both bases must be nonnegative. Reduce the angular deficits to
	total $Ne_0$, assign $z$ to the maximal radius, and apply the
	arithmetic--geometric mean inequality to the remaining factors.
	If $c_1,c_2>0$, concavity of the logarithm gives the maximizer
	\[
	z=\frac{Ne_0+(N-1)(1/c_1-1/c_2)}{N},
	\]
	clipped to the feasible interval. If the total exceeds the available
	capacities the trial is impossible. A zero lower bound on $c_1$
	or $c_2$ permits the trivial multiplier one.
	
	Divide $[0,1]$ into 24 equal panels. The minimum of each $c_i(t)$
	on a panel is attained at one of its endpoints, because the function
	has a single maximum. Let $G_j$ bound \eqref{low:eq:two-level-angular}
	on panel $I_j$, and let $G_{\rm end}$ be the bound at $t=1$.
	For each radial profile, the necessary quantities after mixing are
	\begin{equation}\label{low:eq:two-level-reflection}
		\begin{gathered}
			\mathcal H-\frac1{\delta^2}\sum_{j=1}^{24}(1-G_j)
			\int_{I_j}\Phi(t)\,dt\ge0,\\
			\mathcal H_1-\frac{(1-G_{\rm end})\Phi(1)}{\delta^2}\ge0.
		\end{gathered}
	\end{equation}
	The integrals are computed by expanding $\Phi$ into monomials with
	nonnegative coefficients. This additional reflection test is used
	only for $\delta\ge0.002$.
	
	\subsubsection{Translation of the integration endpoint}
	\label{cert:S.L.7-section-14}
	
	For $\gamma\in\{9/10,3/4\}$, put $A=\gamma a$ and $b=a-A$.
	Let $B=\E(1/q)$ and $b_0=\E r^{-1}$. The centroid identity gives
	the unmarked-zero mean $Z=a-(n/N)B$. By \eqref{eq:overview-primitive}
	and the arithmetic--geometric mean inequality,
	\begin{equation}\label{low:eq:translated-primitive}
		n\left|\int_0^1F(At)\,dt\right|\le P\Omega(b),\qquad
		\Omega(b)=[1+b^2-2b\operatorname{Re}Z]^{N/2}.
	\end{equation}
	Since $b\ge0$, use $\operatorname{Re}B\le b_0$ and
	\begin{equation}\label{low:eq:inverse-mean-upper}
		b_0\le1+\frac{u}{\ell y},\qquad y=1+\frac{u}{1-\ell}.
	\end{equation}
	For \eqref{low:eq:inverse-mean-upper}, interpolate $1/r$ by a
	quadratic with a single node at $\ell$ and a double node at $y$.
	The third derivative of $1/r$ is negative, so the interpolation
	remainder is nonpositive on $[\ell,R]$. The two-point law on
	$\ell,y$ has mean one and variance $u$, giving the stated bound.
	The centered expansion \eqref{low:eq:origin-centered}, the pair
	estimate \eqref{low:eq:pair-bound}, and the alternative radial
	estimate \eqref{low:eq:radial-pair-error} can be used at $A$,
	with $P$ replaced by $P\Omega(b)$ in the primitive term only.
	The product estimates are evaluated at $w=A$. For the radial
	part the integrated contribution is at most
	\begin{equation}\label{low:eq:translated-radial}
		a^2[1-H(\gamma)]\le a^2(1-P),
		\qquad H(\gamma)=\prod_{i=1}^N(1-\gamma+\gamma r_i),
	\end{equation}
	by \eqref{eq:overview-radial} and $H(\gamma)\ge P^\gamma\ge P$.
	
	\subsubsection{Eliminating the derivative endpoint}
	\label{cert:S.L.7-section-18}
	
	Let $g(z)=p(z)/(z-a)$, with the fixed-degree reflection
	$g^*(z)=z^N\overline{g(1/\bar z)}$. Schwarz--Pick applied to $g/g^*$
	at zero gives $|(g/g^*)'(0)|\le1-|g(0)|^2$.
	Common boundary factors are removable. Set $I=J(a)/a$ and
	$C=1+Na^2-na\bar B$, where $B=\E(1/q)$. Since
	$g(0)=p'(a)I$, $p'(0)=p'(a)F(a)$ and $g^*(0)=1$,
	Schwarz--Pick gives
	\begin{equation}\label{low:eq:schur-origin}
		|CI-F(a)|\le\frac{aP}{n}\left(1-\frac{n^2|I|^2}{P^2}\right).
	\end{equation}
	Inserting \eqref{low:eq:schur-origin} in \eqref{low:eq:pair-identity}
	bounds the endpoint expression by
	\begin{equation}\label{low:eq:combined-endpoint}
		\begin{gathered}
			|(1-a\mu)F(a)+na\mu I|
			\le P\max\{|K'|,2aD_a/n\},\\
			K'=a\mu+(1-a\mu)(a^2+h/n-a\bar B).
		\end{gathered}
	\end{equation}
	Indeed, writing $z=n|I|/P\le1$, the bound is
	$P[z|K'|+(aD_a/n)(1-z^2)]$; use $1-z^2\le2(1-z)$.
	The pair-error bounds remain \eqref{low:eq:pair-bound} and
	\eqref{low:eq:radial-pair-error}.
	
	To enclose $B$, weighted Cauchy--Schwarz with weights $r_i/N$
	gives
	\begin{equation}\label{low:eq:inverse-covariance}
		|\bar B-b_0\mu|^2\le2d(\E r^{-3}-b_0^2).
	\end{equation}
	Apply it to $r_i^{-2}-b_0$ and $q_i/r_i-\mu/|\mu|$, using an
	arbitrary unit direction if $\mu=0$.
	With $x_*=1-u/(R-1)$ for $R>1$ and $x_*=1$ for $R=1$,
	Hermite interpolation gives
	\begin{equation}\label{low:eq:inverse-mean-bounds}
		\begin{gathered}
			1+\frac{u}{Rx_*}\le b_0\le1+\frac{u}{\ell y},\\
			\E r^{-3}\le\lambda\ell^{-3}+(1-\lambda)y^{-3},\qquad
			\lambda=\frac{u}{u+(1-\ell)^2},\quad y=1+\frac{u}{1-\ell}.
		\end{gathered}
	\end{equation}
	The lower comparison uses a double node at $x_*$ and a single
	node at $R$; the upper comparisons use $\ell$ and a double node
	at $y$. Comparing $r^{-2}$ to one in the weighted variance gives
	$\E r^{-3}-b_0^2\le u(1+\ell)^2/\ell^3$.
	Set $k=a^2+h/n$ and $w=1-\mu$. Replacing $\bar B$ by $b_0\mu$
	in $K'$ gives the polynomial $k_0+k_1w+k_2w^2$, where
	\begin{equation}\label{low:eq:K-polynomial}
		\begin{gathered}
			k_0=a+(1-a)(k-ab_0),\qquad
			k_1=a[k-1+(1-2a)b_0],\qquad k_2=a^2b_0.
		\end{gathered}
	\end{equation}
	By \eqref{low:eq:inverse-covariance}, the absolute error is at most
	$aD_a\sqrt{2d(\E r^{-3}-b_0^2)}$.
	Since $z=|w|^2=2(e-d)+d^2$ and $\operatorname{Re}w=e$, the squared
	modulus of the polynomial in \eqref{low:eq:K-polynomial} is
	\[
	k_0^2+k_1^2z+k_2^2z^2+2k_0k_1e
	+2k_0k_2(2e^2-z)+2k_1k_2ze.
	\]
	The real quantities $e,d,u,R,a$ therefore suffice to enclose
	\eqref{low:eq:combined-endpoint}.
	
	\subsubsection{Verification}\label{cert:S.L.7-section-28}
	
	Compile \TZfile{degrees/finite/certwater_audit.cpp}{\texttt{certwater\_audit.cpp}} with
	\verb|-O3 -std=c++17|, without fast-math. For each of the 24 dyadic
	radius intervals in Appendix~\ref{cert:S.L.6-section-54}, set the
	environment variable \verb|ORDER_N=10| and run the checker with
	depth 25, 48 integration subintervals, 8 angular subintervals,
	and the two exact dyadic endpoints. The initial parameter intervals
	are $R\in[1,5]$, $u\in[0,2]$. Every box is excluded by one of the
	necessary inequalities. The transcript is \TZfile{degrees/finite/cert11_assert.out}{\texttt{cert11\_assert.out}}.
	
	\subsection{Degree twelve}\label{cert:S.L.8}
	
	Set $N=11$. We use the interval tests developed in
	Appendices~\ref{cert:S.L.6} and~\ref{cert:S.L.7}. Two additional
	reflection estimates improve the upper bounds for the integral.
	
	\subsubsection{A sharper lower bound at the reflected point}
	\label{cert:S.L.8-section-4}
	
	The reflected product inequality \eqref{eq:ref} yields
	\begin{equation}\label{low:eq:strong-reflection}
		\begin{aligned}
			\prod_{j=1}^N|a+hq_j|&\ge1+Nh(1-ax/2)\\
			&=1+N\delta+\frac{Na}2\delta^2+\frac{Nah}2e.
		\end{aligned}
	\end{equation}
	Lemma~\ref{lem:reflect} proves \eqref{eq:ref} from the disk hypothesis.
	Section~\ref{sec:native-derivations} gives a determinant proof.
	For a trial $e\ge\varepsilon\delta$, the second inequality in
	\eqref{low:eq:angular-budget} can therefore be strengthened to
	\[
	0\le\mathcal H_1-\varepsilon\mathcal L(\delta\varepsilon B(1))K_1
	-\frac{Na}{2}-\frac{Na(1+a)}2\varepsilon.
	\]
	The same two subtractions apply to the endpoint in
	\eqref{low:eq:two-level-reflection}. The integral inequality
	in \eqref{low:eq:angular-budget} is unchanged.
	
	\subsubsection{A determinant bound for a product with two omitted factors}
	\label{cert:S.L.8-section-17}
	
	Let $0\le w\le a$ and let $S$ be a set of $k$ retained indices,
	where $k=N-2$ or $k=N$. Put $c=wh/a$ and
	\[
	\Lambda_S=\left[\prod_{j\in S}(1+cr_j^2)\right]^{1/k}.
	\]
	For every $j$, the squared-factor identity underlying
	\eqref{eq:overview-weighted-determinant} gives
	\[
	|1-wq_j|^2+\frac{w}{ah}|a+hq_j|^2
	=\left(1+\frac{aw}{h}\right)(1+cr_j^2).
	\]
	By homogeneity and concavity of the geometric mean, and
	\eqref{low:eq:strong-reflection} with $e\ge0$, we obtain
	\begin{equation}\label{low:eq:deleted-determinant}
		\begin{aligned}
			\left|\prod_{j\in S}(1-wq_j)\right|^{2/k}
			\le\Lambda_S+\frac{w}{ah}\left[
			a^2\Lambda_S-\left(
			\frac{1+N\delta+(Na/2)\delta^2}
			{\prod_{i\notin S}(a+hr_i)}\right)^{2/k}\right].
		\end{aligned}
	\end{equation}
	In the denominator we used $|a+hq_i|\le a+hr_i$ for the omitted
	indices. Equation \eqref{low:eq:deleted-determinant} bounds the
	endpoint and pair terms in \eqref{low:eq:pair-bound}, including the
	translated integration lengths in \eqref{low:eq:translated-primitive}.
	The parameters $a,h$ are kept fixed under translation.
	
	To bound $\Lambda_S$, observe that
	\[
	\left[\prod_{i=1}^N(1+cr_i^2)\right]^{1/2}
	=\left|\prod_{i=1}^N(1+i\sqrt c\,r_i)\right|
	\]
	is the modulus of an affine functional of the elementary coefficients
	(the imaginary unit is denoted by $i$ inside the factors).
	The triangle inequality and the hull \eqref{low:eq:radial-profiles}
	bound it by the conditional upper hull of its profile values.
	The value on each profile is evaluated by the expression on the left,
	with outward-enclosed square roots. Divide out the omitted factors
	$1+cr_i^2$ using lower bounds. For two omissions, order their radii
	$r\ge r'$. Then $\ell\le r\le R$ and $\ell\le r'\le R_2$, with $R_2$
	from \eqref{low:eq:second-largest}. Divide each interval into eight
	closed subintervals, discard disjoint rectangles inconsistent with
	$r\ge r'$, and bound both the retained product and the reflection
	factor in \eqref{low:eq:deleted-determinant} on the same rectangles.
	For the full set the denominator product is one. When $h$ is
	extremely small, the implementation may omit
	\eqref{low:eq:deleted-determinant} and use the other valid bounds.
	
	\subsubsection{The two elementary corners}\label{cert:S.L.8-section-31}
	
	For $a\le1/4$, the reflected integral is at most
	$\int_0^1(1/4+15t/16)^{11}\,dt<1$, since
	$(19/16)^{12}<12\cdot15/16$.
	For $0<\delta\le1/200$, $u\le1/10$, the binomial estimate used in
	Appendix~\ref{cert:S.L.6-section-46} gives
	\begin{equation}\label{low12:eq:corner-H}
		\mathcal H\le-\frac{11}{2}+\frac{55}{3}
		+\frac{400}{399}\sum_{j=3}^{11}\binom{11}j
		\frac{(1/200)^{j-2}}{j+1}<13.05.
	\end{equation}
	Here $\Phi(t)\le(1+\delta X)^{11}$ with $X=(2-\delta)t-1$,
	$\int_0^1 X\,dt=-\delta/2$, $\int_0^1 X^2\,dt\le1/3$, and
	$\int_0^1|X|^j\,dt\le400/[399(j+1)]$.
	Moreover, by \eqref{low:eq:reflection-moments},
	\[
	K\ge\frac{11\cdot0.995\cdot1.995\cdot0.995^{11}}
	{2(1+11\cdot0.005)^2}>9.28,
	\qquad B(t)\le11h/a<0.111.
	\]
	We used $\Phi(t)\ge a^{11}$ and $a+hR\le1+11\delta$.
	At $e=2\delta$, the normalized reflected loss is at least
	$2K(1-0.00111/2)>18.5$, contradicting \eqref{low12:eq:corner-H}.
	Hence $e\le2\delta$, and
	$D_a^2\le\delta^2+4\delta$, $v\le0.1+4\delta$.
	In particular $D_a\le0.17$, $\sqrt v\le0.36$.
	The ceilings of $1000c_j$ for $j=2,\ldots,11$ are
	\[
	100,71,112,96,96,112,153,247,486,1000.
	\]
	Their substitution in \eqref{low:eq:corner-coefficients} gives
	$C<0.291$. Since $R\le1+\sqrt{10u}\le2$, equation
	\eqref{low:eq:corner-product} implies $1-P\ge u$.
	Also $D_a^{12}\le(4.005\delta)^6<\delta$.
	We therefore have $P+0.291v\le1+0.582d$, which contradicts
	\eqref{low:eq:origin-centered}:
	\[
	1\le D_a^{12}+a(1-d)(P+0.291v)<\delta+a=1.
	\]
	At $\delta=0$, Lemma~\ref{lem:overview-endpoints} applies.
	
	\subsubsection{Reproduction and safeguards}\label{cert:S.L.8-section-45}
	
	Compile \TZfile{degrees/finite/certconcdual.cpp}{\texttt{certconcdual.cpp}} on a binary64 IEC 60559
	platform with correctly rounded basic operations and square root,
	without fast-math:
	\begin{quote}\small\ttfamily
		g++ -O3 -std=c++17 certconcdual.cpp -o certdual
	\end{quote}
	Use the 24 consecutive intervals $a\in[k/32,(k+1)/32]$,
	$8\le k\le31$, with maximum depth 24, 48 integration subintervals,
	and 8 angular subintervals. Initially $R\in[1,11/2]$ and
	$u\in[0,9/4]$. The two-deletion test uses an $8\times8$ cover of
	the omitted radii. To reproduce the verification, run
	\begin{quote}\small\ttfamily
		python runverify\_audit.py ./certdual 11 24 48 8
	\end{quote}
	The script \TZfile{degrees/finite/runverify_audit.py}{\texttt{runverify\_audit.py}} sets
	\verb|ORDER_N=11|, checks every return code and standard-error
	output, and prints the terminal-box counts. Division by an
	interval containing zero terminates the checker. Every positive
	$k$th root is verified at both endpoints by outward integer powers;
	the library power function only proposes a starting value.
	After a basic operation, each binary64 endpoint $x$ is widened
	outwards by $2\cdot10^{-15}|x|+10^{-28}$. The checker uses the
	inequalities in Appendices~\ref{cert:S.L.6}--\ref{cert:S.L.8},
	not unvalidated floating-point signs.
	The transcript \TZfile{degrees/finite/cert12_assert.out}{\texttt{cert12\_assert.out}} records
	111,792 visited boxes, 55,908 certified terminal boxes, and no
	unresolved boxes.
	
	\subsection{The translated determinant and integral}\label{cert:S.L.9}
	
	Use the notation of \eqref{low:eq:notation} and the translated
	primitive \eqref{low:eq:translated-primitive}. For $0<b<a$, put
	$w=a-b$ and
	\begin{equation}\label{low:eq:translated-parameters}
		\begin{gathered}
			I_w=J(w)/w,\qquad D_w=|1-w\mu|,\qquad
			L_b=\prod_{j=1}^N|b+(1-ab)q_j|,\\
			D_b'=\frac{b(1-ab)}w,\qquad C_b=n-Nab-D_b'.
		\end{gathered}
	\end{equation}
	The prime on $D_b'$ distinguishes this scalar from $D_w$.
	We claim
	\begin{equation}\label{low:eq:translated-determinant}
		|C_bI_w+D_b'F(w)|\le L_b.
	\end{equation}
	Indeed, the reflection operator in Lemma~\ref{lem:reflect} satisfies
	\[
	|(n-Nab)g(b)-b(1-ab)g'(b)|\le|(p')^*(b)|,
	\qquad g=p/(z-a).
	\]
	The proof by the maximum modulus principle applies to every real
	$b\in(0,a)$. By \eqref{eq:overview-primitive},
	$g(b)/p'(a)=I_w$ and $g'(b)/p'(a)=(I_w-F(w))/w$.
	Factoring $(p')^*$ gives $|(p')^*(b)/p'(a)|=L_b$.
	Substitution proves \eqref{low:eq:translated-determinant}.
	
	In the centered identity at $w$, the endpoint expression is
	$(1-w\mu)F(w)+nw\mu I_w$. Eliminating $F(w)$ by
	\eqref{low:eq:translated-determinant} and using
	\eqref{low:eq:translated-primitive} gives
	\[
	\begin{aligned}
		&|(1-w\mu)F(w)+nw\mu I_w|\\
		&\qquad\le\frac{D_w L_b}{D_b'}
		+\left|w\mu-\frac{C_b(1-w\mu)}{nD_b'}\right|P\Omega(b).
	\end{aligned}
	\]
	When $C_b>0$, eliminating $I_w$ instead yields
	\begin{equation}\label{low:eq:translated-I-elimination}
		\begin{aligned}
			&|(1-w\mu)F(w)+nw\mu I_w|\\
			&\qquad\le\frac{nw|\mu|L_b}{C_b}
			+\left|1-w\mu-\frac{nw\mu D_b'}{C_b}\right||F(w)|.
		\end{aligned}
	\end{equation}
	Combine either upper bound with the pair-error estimates in
	\eqref{low:eq:pair-bound} and \eqref{low:eq:translated-radial}.
	In this particular test the implementation weakens $a^2(1-P)$ to
	$a^2$, so no lower enclosure for $P$ is required.
	Equation \eqref{low:eq:translated-I-elimination} is used only
	if the interval lower bound for $C_b$ is positive.
	
	The three integration lengths are $w/a\in\{9/10,3/4,3/5\}$.
	The radial product $\prod_{j=1}^N[b+(1-ab)r_j]$ is bounded
	by the conditional hull \eqref{low:eq:radial-profiles}. For the angular
	multiplier use \eqref{low:eq:two-level-angular} with
	\[
	c_1=\frac{2b(1-ab)}{[b+(1-ab)R]^2},\qquad
	c_2=\frac{2b(1-ab)}{[b+(1-ab)R_2]^2}.
	\]
	The total angular deficit is at least $N$ times the lower bound
	for $d$, because $e\ge d$; a negative lower bound may be replaced by
	zero. For real coefficients $v_0,z_0$, evaluate
	\[
	|v_0+z_0\mu|^2=(v_0+z_0)^2-2v_0z_0e-z_0^2(2d-d^2).
	\]
	The range of $e$ is between the lower bound for $d$ and the upper
	bound from reflection. The translated estimates are implemented in
	\TZfile{degrees/finite/certtranslated.cpp}{\texttt{certtranslated.cpp}}, which retains every test of
	\TZfile{degrees/finite/certconcdual.cpp}{\texttt{certconcdual.cpp}}, including the safeguards for
	interval division and $k$th roots.
	
	\subsection{Degree thirteen}\label{cert:S.L.10}
	
	Set $N=12$. The inequalities of Appendices~\ref{cert:S.L.6}--
	\ref{cert:S.L.9} apply. Since $(19/16)^{13}<13\cdot15/16$,
	the radius range $a\le1/4$ is excluded.
	For $\delta\le0.005$, $u\le0.1$, the binomial estimate
	\eqref{low12:eq:corner-H}, with 11 replaced by 12, gives
	$\mathcal H<16.28$. Also
	\[
	K\ge\frac{12\cdot0.995\cdot1.995\cdot0.995^{12}}
	{2(1+12\cdot0.005)^2}>9.98,
	\qquad B(t)\le12h/a<0.121.
	\]
	At $e=2\delta$, the normalized reflected loss exceeds $19.9$.
	Consequently $e\le2\delta$, $D_a\le0.17$, and $\sqrt v\le0.36$.
	The ceilings of $1000c_j$ for $j=2,\ldots,12$ are
	$91,61,93,75,70,75,93,133,227,466,1000$, which give $C<0.256$
	in \eqref{low:eq:corner-coefficients}. Since
	$R\le1+\sqrt{11u}<2.05$, equation \eqref{low:eq:corner-product}
	gives $1-P\ge u$. The bound $D_a^{13}\le D_a^{12}<\delta$ and
	\eqref{low:eq:origin-centered} now give the same contradiction as
	in Appendix~\ref{cert:S.L.8-section-31}, with $C=0.256$.
	
	The transcript \TZfile{degrees/finite/cert13_assert.out}{\texttt{cert13\_assert.out}} covers the 24
	intervals $a\in[k/32,(k+1)/32]$, $8\le k\le31$, with
	$R\in[1,6]$, $u\in[0,5/2]$. It records 161,488 visited boxes,
	80,756 certified leaves, and no unresolved leaves.
	The certificate index assigns each bin to one of two implementations:
	\begin{itemize}
		\item For $8\le k\le26$ and $k=30,31$, compile
		\TZfile{degrees/finite/certconcdual.cpp}{\texttt{certconcdual.cpp}} as in
		Appendix~\ref{cert:S.L.8-section-45}, and run
		\verb|python runverify_audit.py ./certdual 12 25 64 16|
		followed by the required bin indices.
		\item For $k=27,28,29$, compile
		\TZfile{degrees/finite/certtranslated.cpp}{\texttt{certtranslated.cpp}} with \verb|-std=c++17 -O3|
		and output name \texttt{certtranslated}. Run
		\begin{quote}\small\ttfamily
			python runverify\_audit.py ./certtranslated 12 23 48 8 27 28 29
		\end{quote}
	\end{itemize}
	Both sets of successful rows are in \TZfile{degrees/finite/cert13_assert.out}{\texttt{cert13\_assert.out}}.
	
	\subsection{Degree fourteen}\label{cert:S.L.11}
	
	Set $N=13$. The proof uses the necessary inequalities in
	Appendices~\ref{cert:S.L.6}--\ref{cert:S.L.9}.
	The small-radius interval $a\le1/4$ is excluded by
	$(19/16)^{14}<14\cdot15/16$.
	For $\delta\le1/200$, $u\le1/10$, the binomial bound in
	\eqref{low12:eq:corner-H}, with 11 replaced by 13, gives
	$\mathcal H<19.87$. Moreover,
	\[
	K\ge\frac{13\cdot0.995\cdot1.995\cdot0.995^{13}}
	{2(1+13\cdot0.005)^2}>10.65,
	\qquad B(t)\le13h/a<0.131.
	\]
	The normalized loss at $e=2\delta$ is at least
	$2\cdot10.65(1-0.00131/2)>19.87$, so $e\le2\delta$.
	Hence $D_a^2\le\delta^2+4\delta$ and $v\le0.1+4\delta$;
	in particular $D_a\le0.17$, $\sqrt v\le0.36$.
	The ceilings of $1000c_j$ for $j=2,\ldots,13$ are
	$84,53,78,60,52,52,60,78,118,209,449,1000$.
	Equation \eqref{low:eq:corner-coefficients} gives $C<0.228$.
	Also $R\le1+\sqrt{12u}$ implies $1-P\ge u$ by
	\eqref{low:eq:corner-product}. Since
	$D_a^{14}\le(4.005\delta)^7<\delta$, equation
	\eqref{low:eq:origin-centered} contradicts
	$D_a^{14}+a(1-d)(P+0.228v)<1$.
	
	For the 24 dyadic intervals $a\in[k/32,(k+1)/32]$,
	$8\le k\le31$, compile \TZfile{degrees/finite/certtranslated.cpp}{\texttt{certtranslated.cpp}}
	with \verb|-O3 -std=c++17| and output name \texttt{certtranslated},
	and run
	\begin{quote}\small\ttfamily
		python runverify\_audit.py ./certtranslated 13 25 64 16
	\end{quote}
	The initial intervals are $R\in[1,13/2]$, $u\in[0,11/4]$.
	The 24 successful rows in \TZfile{degrees/allrange/nov26/n14-certified.out}{\texttt{n14-certified.out}}
	are matched to their programs and replay parameters in the dyadic
	index. Interval division and positive roots use the safeguards in
	Appendix~\ref{cert:S.L.8-section-45}. Every terminal box is excluded.
	
	\subsection{Degrees fifteen through seventeen}\label{cert:S.L.12}
	
	The analytic endpoints for $n=15,16,17$ are covered by
	Appendix~\ref{cert:S.L.13}, with the rational checks in
	\TZfile{degrees/allrange/nov26/corners.py}{\texttt{corners.py}}. The remaining intervals are
	$a\in[k/32,(k+1)/32]$, with $8\le k\le31$ for $n=15$ and
	$7\le k\le31$ for $n=16,17$. The output of \texttt{corners.py}
	identifies the available starting bin; an earlier bin only enlarges
	the requested cover.
	For $n=15$, the verifier \TZfile{degrees/finite/certtranslated.cpp}{\texttt{certtranslated.cpp}}
	uses Appendices~\ref{cert:S.L.6}--\ref{cert:S.L.9}.
	For $n=16,17$, \TZfile{degrees/allrange/nov26/moment_cert.cpp}{\texttt{moment\_cert.cpp}} also uses
	Appendix~\ref{cert:S.L.15}. The dyadic index records the source,
	bisection depth, two integration resolutions, and transcript line
	for every closed interval.
	The totals in the recorded transcripts are
	\begin{equation}\label{low:eq:15-17-counts}
		\begin{array}{c|rr}
			n & \text{Nodes} & \text{Certified leaves}\\\hline
			15 &359054&179539\\
			16 &296147&148086\\
			17 &585853&292939
		\end{array}
	\end{equation}
	The records for degrees 15 and 16 are
	\TZfile{degrees/allrange/nov26/n15-certified.out}{\texttt{n15-certified.out}} and
	\TZfile{degrees/allrange/nov26/n16-certified.out}{\texttt{n16-certified.out}}, respectively.
	For degree 17, the record is \TZfile{degrees/allrange/nov26/n17-certified.out}{\texttt{n17-certified.out}}.
	
	\subsection{Analytic ends of the dyadic cover}\label{cert:S.L.13}
	
	The following endpoint tests are implemented in
	\TZfile{degrees/allrange/nov26/corners.py}{\texttt{corners.py}}. Use \eqref{low:eq:notation},
	\eqref{low:eq:basic}, \eqref{low:eq:reflection-excess}, and
	\eqref{low:eq:origin-centered}. The script uses exact rational
	arithmetic, including integer square-root comparisons for the
	upper bounds on square roots.
	
	Choose $A=k/32\le1/2$ such that
	$(1+A-A^2)^n<n(1-A^2)$. For $0<a\le A$,
	$a+(1-a^2)t$ increases with $a$ for every $0\le t\le1$.
	Hence
	\begin{equation}\label{low:eq:small-corner}
		\int_0^1(a+ht)^N\,dt
		\le\frac{(A+1-A^2)^n-A^n}{n(1-A^2)}<1,
	\end{equation}
	contrary to the reflected integral in \eqref{low:eq:basic}.
	The left endpoint of the numerical cover need not be the largest
	admissible integer $k$ returned by the script.
	
	For the regular boundary region, suppose
	$0<\delta\le M=1/200$ and $u\le1/10$, and put $c=1-M$.
	By the binomial argument in \eqref{low12:eq:corner-H},
	\begin{equation}\label{low:eq:general-corner-H}
		\mathcal H\le-\frac N2+\frac13\binom N2
		+\frac2{2-M}\sum_{j=3}^N\binom Nj\frac{M^{j-2}}{j+1}.
	\end{equation}
	By \eqref{low:eq:reflection-moments},
	\begin{equation}\label{low:eq:general-corner-K}
		K\ge\frac{Nc(1+c)c^N}{2(1+NM)^2},\qquad
		B(t)\le B_*:=\frac{N(1-c^2)}c.
	\end{equation}
	Indeed, the integral of $|X|^j$ for $X=(2-\delta)t-1$ is at most
	$2/[(2-\delta)(j+1)]$, and $\Phi(t)\ge a^N$,
	$a+hR\le1+N\delta$. If $\varepsilon>0$ satisfies
	\begin{equation}\label{low:eq:general-corner-phase}
		\varepsilon K(1-B_*\varepsilon M/2)>\mathcal H
	\end{equation}
	after substituting the rational bounds
	\eqref{low:eq:general-corner-H} and \eqref{low:eq:general-corner-K},
	then $e\le\varepsilon\delta$. Otherwise, the normalized loss in
	the reflected integral would exceed $\mathcal H$.
	Thus $D_a^2\le\delta^2+2\varepsilon\delta$ and
	$\sqrt v\le\sqrt{1/10+2\varepsilon M}$. For upper bounds
	$X_0,Y_0$ on $D_a,\sqrt v$, respectively, define
	\[
	C=\sum_{j=2}^N c_jY_0^{j-2}\sum_{k=j}^N\binom kj X_0^{k-j},
	\]
	where $c_j$ are from \eqref{low:eq:centered-coefficients}.
	The beta integration \eqref{low:eq:beta} reduces
	\eqref{low:eq:origin-centered} to
	\[
	1\le D_a^n+a(1-d)(P+Cv).
	\]
	If $2[1+\sqrt{(N-1)/10}]+N/10\le N$, then
	\eqref{low:eq:corner-product} gives $1-P\ge u$.
	For $C<1/2$, it follows that
	$(1-d)(P+Cv)\le(1-d)(1+2Cd)\le1$.
	Finally $(M+2\varepsilon)^nM^{n-2}<1$ implies $D_a^n<\delta$.
	The two estimates contradict the centered inequality. The function
	\texttt{corners(N)} verifies \eqref{low:eq:small-corner},
	\eqref{low:eq:general-corner-phase}, and the last two comparisons,
	returning $k,\varepsilon,X_0,Y_0$ and an upper bound for $C$.
	The common boundary assertion also follows directly from
	Corollary~\ref{cor:regular-corners-uniform} in its stated range.
	
	\subsection{Extremal third and fourth radial moments}\label{cert:S.L.14}
	
	Consider $M$ real numbers in $[l,R]$ with prescribed mean $m$
	and variance $u$. A single admissible list maximizes the sum of
	$f$ for every continuous function $f$ with nonnegative distributional
	third derivative. If $u=0$, all entries equal $m$. Otherwise set
	\begin{equation}\label{low:eq:bounded-moment-profile}
		\begin{gathered}
			k=\left\lfloor\frac{Mu}{u+(R-m)^2}\right\rfloor,
			\qquad j=M-k,\\
			c=\frac{Mm-kR}{j},\qquad
			v=\frac Mj\left(u-\frac{k(R-m)^2}{j}\right).
		\end{gathered}
	\end{equation}
	The maximizing list consists of $k$ copies of $R$, one entry
	$y=c+\sqrt{(j-1)v}$, and $j-1$ copies of $x=c-\sqrt{v/(j-1)}$.
	When $j=1$, the remaining entry is $c$. The minimizing list is
	obtained by applying the maximizing construction to the negatives
	of the entries, with upper endpoint $-l$, and then negating.
	If one entry is prescribed to equal $R$, remove that entry and
	apply the minimizing construction to the remaining $M-1$ entries
	with their resulting mean and variance.
	
	For the proof, first assume $f\in C^3$ and $f'''>0$.
	At a maximizer, suppose that three entries satisfy $x<y<z<R$.
	On the circle defined by their fixed sum and fixed sum of squares,
	the tangent direction $(z-y,x-z,y-x)$ increases the objective
	strictly: the directional derivative is
	\[
	(y-x)(z-y)\left[
	\frac{f'(z)-f'(y)}{z-y}-\frac{f'(y)-f'(x)}{y-x}\right]>0.
	\]
	The smallest entry increases and the largest stays below $R$
	for sufficiently small positive displacement. Thus three distinct
	values below $R$ are impossible. If instead three entries have
	values $(x,y,y)$ with $x<y<R$, replace them by
	\[
	\left(x+t,\ y-\frac t2+\sqrt{(y-x)t-3t^2/4},\
	y-\frac t2-\sqrt{(y-x)t-3t^2/4}\right)
	\]
	for small $t>0$. The sum and the sum of squares are preserved.
	The coefficient of $t$ in the objective change is
	$f'(x)-f'(y)+(y-x)f''(y)>0$, by strict convexity of $f'$.
	This excludes a repeated larger value below $R$ when a smaller
	value is present. Hence a maximizing list has the stated form.
	Solving the moment equations gives \eqref{low:eq:bounded-moment-profile};
	$v\ge0$ and $y\le R$ imply
	\[
	k\le\frac{Mu}{u+(R-m)^2}\le k+1.
	\]
	At an integer transition the two representations give the same
	list. Compactness supplies a maximizer, so the resulting list
	also satisfies the lower endpoint constraint. For a continuous
	function with nonnegative distributional third derivative, use
	smooth convolution approximations (on a neighborhood of the
	support) and add a vanishing positive multiple of a cubic.
	Uniform convergence gives the non-strict comparison.
	
	\subsubsection{Joint positive-product envelope}
	\label{cert:S.L.14-section-13}
	
	Let $b,t>0$, $|q_i|=r_i$, and $\theta_i=r_i-\operatorname{Re}q_i$,
	with $\sum_{i=1}^M\theta_i=S$. Let $r^+$ be the maximizing list
	from \eqref{low:eq:bounded-moment-profile} and set
	$Y_i=(b+tr_i^+)^2$ in decreasing order. Then
	\begin{equation}\label{low:eq:water-filling}
		\prod_{i=1}^M|b+tq_i|^2\le\prod_{i=1}^M\min\{Y_i,L\},
		\qquad L=\max_{1\le j\le M}\frac{\sum_{i=1}^jY_i-2btS}{j}.
	\end{equation}
	For $S=0$, equation \eqref{low:eq:water-filling} is the radial
	product bound. In general, fix $\kappa>0$ and let $R_0=\sqrt{bt/\kappa}$
	for this scalar maximization. The maximum over $\theta\ge0$,
	with $(b+tr)^2-2bt\theta>0$, of
	\[
	\frac12\log((b+tr)^2-2bt\theta)+\kappa\theta
	\]
	is
	\[
	\begin{cases}
		\log(b+tr),&b+tr\le R_0,\\
		\log R_0+[(b+tr)^2/R_0^2-1]/2,&b+tr\ge R_0.
	\end{cases}
	\]
	Its second derivative in $r$ is increasing on the first interval,
	has an upward jump at the join, and is constant on the second.
	Thus the comparison in Appendix~\ref{cert:S.L.14} applies.
	Subtract $\kappa S$ and minimize over $\kappa$. Equivalently,
	maximize the product of nonnegative numbers bounded by $Y_i$
	with total deficit $2btS$. The maximizing allocation has all
	non-saturated entries equal to a common $L$, determined by
	$\sum_{i=1}^M(Y_i-L)_+=2btS$. This gives the formula for $L$
	in \eqref{low:eq:water-filling}. If a positive product is feasible,
	$2btS<\sum_{i=1}^M Y_i$, since the last sum is fixed by the
	first two moments. Zero products are handled by continuity.
	Only endpoints of the constant groups of the $Y_i$ need to be
	checked in the maximum.
	
	For a time panel in the reflected integral, the radial product
	is a polynomial in $t$ with nonnegative coefficients, so its
	trapezoidal integral is an upper bound. Its squared angular
	multiplier is bounded using
	$c_i(t)=2bht/(b+htr_i^+)^2$. Replace each $c_i$ by a lower
	bound on the panel, obtained from its two endpoint values.
	In decreasing order of radii, the true coefficients are nondecreasing,
	so the running maximum of the lower bounds remains valid.
	Apply \eqref{low:eq:water-filling} to the reciprocals of the positive
	lower bounds, with total deficit $S$ instead of $2btS$, and divide
	by their product. If a lower bound is zero, use multiplier one.
	The pointwise angular maximization allows the deficit allocation
	to vary with $t$, and hence is an upper bound for the actual integral.
	
	\subsubsection{Products containing $1-wq_i$}
	\label{cert:S.L.14-section-23}
	
	For $c>0$, set $f(z)=\log(1+z^2)$ and $z_0=\sqrt3$.
	Its third derivative is $4z(z^2-3)/(1+z^2)^3$. Define $f_+(z)=0$
	for $0\le z\le z_0$ and
	\[
	f_+(z)=f(z)-\log4-\frac{z_0}{2}(z-z_0)+\frac18(z-z_0)^2
	\qquad(z\ge z_0).
	\]
	The distributional third derivative of $f_+$ is nonnegative,
	while that of $f-f_+$ is nonpositive. Apply the extremal lists
	$r^+,r^-$ from Appendix~\ref{cert:S.L.14} to obtain
	\begin{equation}\label{low:eq:mixed-log-product}
		\prod_{i=1}^M(1+cr_i^2)
		\le\exp\left(\sum_{i=1}^Mf_+(\sqrt c\,r_i^+)
		+\sum_{i=1}^M(f-f_+)(\sqrt c\,r_i^-)\right).
	\end{equation}
	When every input lies on one side of $z_0$, the corresponding
	single extremal list suffices.
	
	Suppose $S$ is a set of $k$ indices, $w\ge0$, and
	$\sum_{i\in S}|1-wq_i|^2\le kH^2$ with $H>0$. Then
	\begin{equation}\label{low:eq:amgm-penalty}
		\prod_{i\in S}|1-wq_i|
		\le H^k\exp\left(-\frac{1}{2H^2}
		\sum_{i\in S}(|1-wr_i|-H)_+^2\right).
	\end{equation}
	Indeed $2\log z\le z^2-1-(z-1)_+^2$ for $z>0$:
	for $z\ge1$ it is $\log z\le z-1$, and for $z\le1$ it is
	$2\log z\le z^2-1$. Apply this to $z=|1-wq_i|/H$ and use
	$|1-wq_i|\ge|1-wr_i|$. To bound the penalty sum before deletion,
	write
	\[
	(|1-wr|-H)_+^2=(wr-1-H)_+^2+(1-H-wr)_+^2.
	\]
	The first term has nonnegative distributional third derivative,
	and the second has nonpositive distributional third derivative.
	The minimizing and maximizing lists, respectively, therefore
	provide lower bounds. For two omitted entries, subtract twice
	the maximum possible penalty on the radial interval.
	
	If an entry of radius $R$ is retained and $k\ge2$, its squared
	factor $y$ satisfies
	\[
	(1-wR)^2\le y\le(1-wR)^2+2wS_\theta,
	\qquad S_\theta=\sum_{i=1}^M(r_i-\operatorname{Re}q_i).
	\]
	For any upper bound $A$ on the sum of the $k$ retained squared
	factors, their product of moduli is at most
	\begin{equation}\label{low:eq:retained-maximum}
		\sqrt y\left(\frac{A-y}{k-1}\right)^{(k-1)/2}.
	\end{equation}
	The maximum is attained at $y=A/k$ clipped to the feasible
	interval, intersected with $[0,A]$. All bounds in
	\eqref{low:eq:mixed-log-product}--\eqref{low:eq:retained-maximum}
	are pointwise.
	
	\subsection{Sorted radii and deleted determinants}\label{cert:S.L.15}
	
	The following refinements of \eqref{low:eq:radial-profiles},
	\eqref{low:eq:translated-determinant}, and
	\eqref{low:eq:deleted-determinant} are used by
	\TZfile{degrees/allrange/nov26/moment_cert.cpp}{\texttt{moment\_cert.cpp}}. They hold for arbitrary $N=n-1$.
	The analytic endpoint ranges are covered by
	Appendix~\ref{cert:S.L.13}.
	
	\paragraph{Sorted radii.}
	Write the radii in decreasing order as $R,r_{(1)},\ldots,r_{(N-1)}$.
	For $1\le j<N-1$, the mean and variance of the remaining entries
	give
	\begin{equation}\label{low:eq:sorted-radii}
		\begin{gathered}
			r_{(j)}\le\min\left\{R,m+\sqrt{\frac{(N-1-j)u_0}{j}},
			\ell+\frac{N-R-(N-1)\ell}{j}\right\},\\
			m=\frac{N-R}{N-1},\qquad
			u_0=\frac N{N-1}\left(u-\frac{(R-1)^2}{N-1}\right).
		\end{gathered}
	\end{equation}
	For $j=N-1$, use $r_{(j)}\le m$.
	The variance term in \eqref{low:eq:sorted-radii} follows by splitting
	the remaining entries into the largest $j$ and the other $N-1-j$.
	If the first mean exceeds $m$, the between-block variance is
	$j/(N-1-j)$ times the squared excess. The full variance is at
	least the between-block variance.
	
	\paragraph{Angular multiplier.}
	For $b,t\ge0$,
	\[
	|b+tq_i|^2=(b+tr_i)^2
	\left[1-\frac{2bt(r_i-\operatorname{Re}q_i)}{(b+tr_i)^2}\right].
	\]
	Use \eqref{low:eq:sorted-radii} to obtain nondecreasing lower
	bounds for the angular coefficients. If the coefficients are
	positive, let $Y_i$ be the reciprocals of their lower bounds and
	$S=Ne_{\min}$ for a lower bound $e_{\min}$ on $e$. The squared
	multiplier is at most
	\[
	\frac{\prod_{i=1}^N\min\{Y_i,L\}}{\prod_{i=1}^N Y_i},
	\qquad L=\max_{1\le j\le N}\frac{\sum_{i=1}^jY_i-S}{j},
	\]
	by the allocation argument in \eqref{low:eq:water-filling}.
	If a coefficient vanishes, use multiplier one. For each reflected
	integral panel, $t/(a+thR)^2$ is minimized at an endpoint.
	The radial product is convex on every hull profile, so the
	trapezoidal rule gives an upper integral and the midpoint rule
	a lower integral. The resulting bounds for the angular product
	or angular loss can be combined with the conditional hull
	\eqref{low:eq:radial-profiles}.
	
	\paragraph{Translated pair error.}
	The radial part at $w=\gamma a$ is at most $a^2(1-H(\gamma))$
	by \eqref{low:eq:translated-radial}. The product $H(\gamma)$ is
	affine in the elementary coefficients, so a lower bound is
	available from the same hull. In the centered coefficient
	expansion at $w$, use $|1-wt\mu|\le1-t+tD_w$ and
	\eqref{low:eq:beta}, replacing $a$ by $w$ in
	\eqref{low:eq:origin-centered}.
	
	\paragraph{Deleted radii.}
	For two omitted radii $y,z$, the retained mean of $1+cr_i^2$
	in \eqref{low:eq:deleted-determinant} is exactly
	\[
	1+c\frac{N(1+u)-y^2-z^2}{N-2}.
	\]
	The sum of the retained squared factors $|1-wq_i|^2$ is at most
	\[
	N[(1-w)^2+w^2u+2we]-(1-wy)^2-(1-wz)^2.
	\]
	Intersect the resulting upper bounds with
	\eqref{low:eq:deleted-determinant}. A lower bound $e_{\min}$ for $e$
	increases the reflected endpoint lower bound to
	$1+N\delta+(Na/2)\delta^2+(Nah/2)e_{\min}$ by
	\eqref{low:eq:strong-reflection}.
	
	\paragraph{Two-point reflection.}
	Contract feasible boxes by \eqref{low:eq:variance-range} and
	\eqref{low:eq:radius}, and apply \eqref{low:eq:retained-maximum}
	when the entry of radius $R$ is retained. For an additional
	constraint, use the reflection operator $\mathcal T$ of
	Lemma~\ref{lem:reflect} and write
	\[
	U(b)=\frac{\mathcal Tg(b)}{p'(a)},\qquad
	B(b)=\frac{(p')^*(b)}{p'(a)},\qquad g=p/(z-a).
	\]
	The function $U/B$ maps the open disk into the closed disk.
	Set $L_a=|B(a)|$, $u_a=|U(a)|$ and
	$\eta=(a-b)/(1-ab)$ for $0<b<a$.
	If $u_a>\eta L_a$, Schwarz--Pick gives
	\[
	\left|\frac{U(b)}{B(b)}\right|
	\ge\frac{u_a/L_a-\eta}{1-\eta u_a/L_a}.
	\]
	Since $|\zeta_i|\le1$, factoring $(p')^*$ gives
	\[
	\frac{|B(b)|}{|B(a)|}
	=\prod_{i=1}^N\frac{|1-b\bar\zeta_i|}{|1-a\bar\zeta_i|}
	\ge\left(\frac{1+b}{1+a}\right)^N.
	\]
	Combining the two inequalities yields
	\[
	|U(b)|\ge\left(\frac{1+b}{1+a}\right)^N
	\frac{u_a-\eta L_a}{1-\eta u_a/L_a}.
	\]
	The right side increases in $u_a$ and decreases in $L_a$
	on the stated domain; one may also bound numerator and denominator
	separately. The explicit expression
	$U(b)=C_bI_w+D_b'F(w)$ from \eqref{low:eq:translated-parameters}
	and \eqref{low:eq:translated-determinant} supplies the opposing
	upper bounds.
	
	\subsubsection{Reproducible transcripts}\label{cert:S.L.15-section-17}
	
	The dyadic index specifies the program, depth, resolutions, and
	transcript location for each closed bin. The transcript totals
	for degrees sixteen and seventeen are given in
	\eqref{low:eq:15-17-counts}. The indexed rows for the subsequent
	degrees use the same validated inequalities, with the corresponding
	parameters recorded in certificate family L.
	
	\subsection{Least-disk contacts and inverse moments}\label{cert:S.L.16}
	
	Assume the normalization in Lemma~\ref{lem:normalize}, with $N>2$.
	The unmarked contact points have weights $\lambda_i\ge0$ supported
	on the unit circle, with $\sum_{i=1}^N\lambda_i=1$,
	$\sum_{i=1}^N\lambda_i z_i=0$, and $\lambda_i\le1/2$.
	The contact argument following Lemma~\ref{lem:normalize} establishes
	all three properties, including coincident unmarked zeros.
	Put $B=\E q^{-1}$, $b_0=\E r^{-1}$, and $b_2=\E r^{-2}$.
	The centroid and trace-product identities give
	\begin{equation}\label{low:eq:contact-centroid}
		\sum_{i=1}^N z_i=Na-nB,\qquad
		\prod_{i=1}^N|a-z_i|=\frac nP.
	\end{equation}
	For a real $b\in[0,a]$, split the unmarked counting measure
	into weights $2\lambda_i$ and $1-2\lambda_i$.
	The first part has mass two and barycenter zero; the second has
	mass $N-2$ and the original sum of the zeros. Applying the
	weighted arithmetic--geometric mean inequality to the squared
	distances in each part yields
	\begin{equation}\label{low:eq:contact-primitive}
		\prod_{i=1}^N|b-z_i|\le(1+b^2)
		\left(1+b^2-\frac{2b}{N-2}\operatorname{Re}
		\sum_{i=1}^Nz_i\right)^{(N-2)/2}.
	\end{equation}
	Also $|\sum_{i=1}^Nz_i|\le N-2$. At $b=a$, one can use the
	product bound in \eqref{eq:range}.
	By $\operatorname{Re}B=b_0-\E[(r-\operatorname{Re}q)/r^2]$
	we have $\operatorname{Re}B\le b_0-e/R^2$. Hence a lower bound
	for $e$ and an upper bound for $b_0$ give a lower bound for the
	real sum of the zeros in \eqref{low:eq:contact-primitive}.
	
	Schoenberg's inequality (Lemma~\ref{lem:schoenberg}) applied to
	the polynomial with zeros $0,a-z_1,\ldots,a-z_N$ and critical
	points $q_j^{-1}$ gives
	\[
	N b_2\le\left(1-\frac2n\right)\sum_{i=1}^N|a-z_i|^2
	+\frac1{n^2}\left|\sum_{i=1}^N(a-z_i)\right|^2.
	\]
	The disk condition and \eqref{low:eq:contact-centroid} imply
	$\sum_{i=1}^N|a-z_i|^2\le Nh+2an\operatorname{Re}B$.
	Substitution gives
	\[
	b_2+\frac{b_2-|B|^2}{N-1}\le\frac{Nh}{n}+2a\operatorname{Re}B.
	\]
	The pairwise variance identity gives
	$b_2-|B|^2\ge v/R^4$, since
	$|q_i^{-1}-q_j^{-1}|\ge|q_i-q_j|/R^2$.
	In addition,
	\[
	b_2\ge b_0^2,\qquad
	b_2\ge1+\frac{u(1+2R)}{R^2},\qquad b_0\ge1+\frac uR.
	\]
	For the second inequality use
	$r^{-2}-1+2(r-1)=(r-1)^2(1+2r)/r^2$ and the fact that
	$(1+2r)/r^2$ decreases. For the third, use
	$r^{-1}-1+(r-1)=(r-1)^2/r$.
	
	For $R>1$, put
	$m=1-u/(R-1)$, $y=1+u/(1-\ell)$, and
	$t=u/[u+(R-1)^2]$. Interpolate $f(r)=r^{-1}$ or $r^{-2}$
	quadratically at the double node $m$ and the single node $R$.
	Since $f'''\le0$ and $r\le R$, the interpolant is a lower bound,
	so
	\[
	\E f(r)\ge(1-t)f(m)+tf(R).
	\]
	The analogous upper comparison uses the single node $\ell$ and
	the double node $y$. For $f(r)=r^{-1}$ this recovers
	\eqref{low:eq:inverse-mean-bounds}. The moment interval
	\eqref{low:eq:variance-range} ensures $m\ge\ell$. The verifier
	uses outward enclosures and omits any optional division whose
	denominator cannot be certified positive.
	
	\subsection{Shortened integration after a deletion}\label{cert:S.L.17}
	
	Let $0\le A\le a$ and let $\Omega$ bound the product of the
	distances from $a-A$ to the unmarked zeros. Equation
	\eqref{eq:overview-primitive} gives
	\[
	n|J(A)|\le AP\Omega.
	\]
	For $0\le w\le a$, let $C(w)$ be an upper bound for every
	$|F_{ij}(w)|$. The right side of the centered differential
	identity \eqref{eq:overview-centered} has modulus at most
	$NwvC(w)$, because $\sum_{1\le i<j\le N}|q_i-q_j|^2=N^2v$.
	For $0\le B\le A$, integrate only up to $B$ and use
	$|J(B)|\le|J(A)|+\int_B^A|F(w)|\,dw$.
	We obtain
	\begin{equation}\label{low:eq:shortened-pair}
		\begin{aligned}
			1\le{}&A|\mu|P\Omega+|1-B\mu||F(B)|
			+n|\mu|\int_B^A|F(w)|\,dw\\
			&+Nv\int_0^BwC(w)\,dw.
		\end{aligned}
	\end{equation}
	The last term in \eqref{low:eq:shortened-pair} may alternatively be replaced by
	\begin{equation}\label{low:eq:shortened-radial}
		a^2[1-H(B/a)]+N(1-|\mu|^2)\int_0^BwC(w)\,dw.
	\end{equation}
	Indeed, the disk chord gives $|1-asq_j|\le1-s+sr_j$.
	Equation \eqref{eq:overview-radial}, before evaluating its
	integral at one, gives the radial contribution
	$a^2[1-H(B/a)]$. The sum of the angular coefficients is
	$N^2(1-|\mu|^2)$, proving \eqref{low:eq:shortened-radial}.
	The monotonicity of $H$ gives $H(B/a)\ge H(A/a)$.
	
	\section{The inner bridge}\label{cert:S.B}
	
	\noindent\textit{Certificate family B.}
	The certificate supports Step~3 of Lemma~\ref{lem:degrees} for
	$n\ge1401$ and $1/10\le a\le1/2$. Theorem~\ref{lem:uniform-inner-bridge}
	excludes the high-product ranges
	\[
	\begin{array}{c|c}
		a\text{ interval}&E\text{ upper bound}\\\hline
		{[1/10,1/5]}&3\\
		{[1/5,19/40]}&53/10\\
		{[19/40,1/2]}&461/50
	\end{array}
	\]
	Only the complementary small-product tests are needed in the proof
	of Lemma~\ref{lem:degrees}. To retain the original arithmetic record,
	we give both branches of the bridge calculation, including the 60
	indexed rows, 45 of which are small-product rows. The archive identifies
	the source programs, input intervals, and outputs by certificate
	family B.
	
	\subsection{Chord and early and late integral majorants}\label{cert:S.B.1}
	
	Throughout Appendix~\ref{cert:S.B}, assume $\sum_{i=1}^Nr_i=N$,
	where $r_i=|q_i|$. As in Appendix~\ref{cert:S.R0.2}, use the scale
	$A=a\sqrt N$ and put
	\[
	L=\log(1+N(1-a)),\qquad v=8L/9,\qquad
	\rho_i=|a+hq_i|,\qquad g_i=r_i-1+a\operatorname{Re}q_i.
	\]
	The scalar $v$ is used only in Appendix~\ref{cert:S.B} for the
	reflection bound, and is not the variance in \eqref{low:eq:notation}.
	By \eqref{eq:input-reflected-product}, $\sum_{i=1}^N\log\rho_i\ge L$.
	The disk condition gives $g_i\ge0$, and \eqref{eq:reflected-factor-square}
	gives
	\begin{equation}\label{inn:eq:slack}
		(r_i-1)^2+2g_i-a^2r_i^2
		=\frac{\rho_i^2-1}{h}\ge\frac{2\log\rho_i}{h}\ge2\log\rho_i.
	\end{equation}
	In the last inequality we used $h\le1$ and $\rho_i\ge1$.
	The entropy is always $E=-\log P=\sum_{i=1}^N\phi(r_i-1)$, where
	$\phi(t)=t-\log(1+t)$.
	
	\subsubsection{Chord and endpoint}\label{cert:S.B.1-section-4}
	
	Set $L_i(t)=1+t(r_i-1)$ for $0\le t\le1$ and
	$\varepsilon_i=1-|\zeta_i|^2$. The squared chord identity is
	\begin{equation}\label{inn:eq:squared-chord}
		L_i(t)^2-|1-atq_i|^2=2t(1-t)g_i+t^2r_i^2\varepsilon_i.
	\end{equation}
	Using $\log(1-z)\le-z$ in \eqref{inn:eq:squared-chord} gives
	\begin{equation}\label{inn:eq:log-chord}
		\begin{aligned}
			\log|1-atq_i|\le{}&t(r_i-1)-\phi(t(r_i-1))\\
			&-\frac{t(1-t)g_i}{L_i(t)^2}
			-\frac{t^2r_i^2\varepsilon_i}{2L_i(t)^2}.
		\end{aligned}
	\end{equation}
	By the scalar inequality \eqref{bridge:eq:bridge-scalar},
	\begin{equation}\label{inn:eq:reflection-chord}
		\phi(t(r_i-1))+
		\frac{t^2r_i^2\varepsilon_i}{2L_i(t)^2}
		\ge\frac89t^2\log\rho_i.
	\end{equation}
	For $r_i\ge1$, the proof uses
	$\phi(t(r_i-1))\ge t^2\phi(r_i-1)$ and $r_i\ge L_i(t)$
	in \eqref{eq:scalar-reflected-entropy}; for $r_i\le1$, use
	$L_i(t)\le1$ and $\log\rho_i\le r_i^2\varepsilon_i/2$.
	Summing \eqref{inn:eq:log-chord} at $t=1$ gives $|F(a)|\le e^{-v}$.
	On deleting a term in the reflection sum, the loss together with
	its linear term is at most $t(1-\ell)$, since
	$\log\rho_i\le h(r_i-\ell)$ and $(8/9)ht^2\le t$.
	
	We first give the high-product estimate for $N\ge10000$,
	$1/10\le a\le1/2$. Suppose $P>1/20$, so $E<3$.
	Take $B=\{i:r_i\le1.9\}$ and use the scalar bounds
	\begin{equation}\label{inn:eq:cutoff-entropy}
		\phi(r-1)\ge\frac{(r-1)^2}{3.14}\quad(\ell\le r\le1.9),
		\qquad \phi(r-1)\ge\frac r{7.37}\quad(r>1.9).
	\end{equation}
	The first follows from monotonicity of $(r-1)^2/\phi(r-1)$
	and the second from monotonicity of $r/\phi(r-1)$ for $r>1$.
	The comparisons at $r=1.9$ are elementary scalar comparisons.
	Let $Q=N^{-1}\sum_{i\in B}r_i^2$. From \eqref{inn:eq:cutoff-entropy},
	\[
	\sum_{i\in B}(r_i-1)^2<9.42,\qquad
	\sum_{i\notin B}r_i<22.11,\qquad
	Q\ge1-\frac2N\sum_{i\notin B}r_i>0.9955.
	\]
	Thus \eqref{inn:eq:slack} implies
	$\sum_{i\in B}g_i\ge(A^2Q-9.42)/2>0.4506A^2$.
	Deleting one index costs at most $1.9(1+a)-1\le1.85$, so the
	remaining sum exceeds $0.432A^2$, using $A\ge10$.
	Also $Ns\le N+9.42+22.11^2<1.05N$.
	Equations \eqref{eq:firstibp}, \eqref{inn:eq:log-chord}, and
	\eqref{inn:eq:reflection-chord} imply
	\begin{equation}\label{inn:eq:high-10000}
		1\le a+e^{-v}+1.05A^2\int_0^1t
		\exp\left[t(1-\ell)-vt^2
		-\frac{0.432A^2t(1-t)}{(1+0.9t)^2}\right]dt.
	\end{equation}
	For $a\le0.3$, use $A\ge10$, $v>7.86$, and $1-\ell\le0.231$;
	for $a\ge0.3$, use $A\ge30$, $v>7.57$, and $1-\ell\le1/3$.
	Divide $[0,1]$ at $0.3,0.6,0.8,0.9$. On the first interval,
	the integral multiplied by $A^2$ is at most $1/(A^2p_0^2)$, where
	\[
	p_0=\frac{0.432\cdot0.7}{1.27^2}-\frac{1-\ell}{A^2}>0.
	\]
	For a middle interval $[b,c]$, put
	$j_0=0.432\min\{b(1-b)/(1+0.9b)^2,c(1-c)/(1+0.9c)^2\}$.
	The contribution is bounded by
	\[
	\frac{c^2-b^2}{2}\exp((1-\ell)c-vb^2)
	\max_{z\ge A_{\min}^2}ze^{-j_0z},
	\]
	where $A_{\min}=10$ or $30$, respectively. The maximum is
	attained at $\max\{A_{\min}^2,1/j_0\}$. The endpoint choice for
	$j_0$ is valid because $t(1-t)/(1+0.9t)^2$ has one interior
	maximum. On $[0.9,1]$, the contribution is bounded by
	\[
	\frac{\exp(1-\ell-0.81v)}{0.432\cdot0.9/1.9^2}.
	\]
	The sum of the five bounds is less than $0.56$ in the first
	radius range and $0.075$ in the second. Substitution in
	\eqref{inn:eq:high-10000} gives a strict upper bound below one
	in both cases. This establishes the high-product assertion for
	$N\ge10000$.
	
	\subsubsection{The small product}\label{cert:S.B.1-section-16}
	
	For a cutoff $K>1$ specified in Tables~\ref{inn:tab:3000-small}, \ref{inn:tab:2000-small}, \ref{inn:tab:1500-small}, and \ref{inn:tab:1400-small}, set
	\begin{equation}\label{inn:eq:bounded-scale}
		B=\{i:r_i\le K\},\qquad Q=\frac1N\sum_{i\in B}r_i^2,
		\qquad X=A\sqrt Q,
	\end{equation}
	and use the integration variable $u=Xt$. Define
	$f(u)=F(au/X)$ and $f_i(u)=F_i(au/X)$, with
	$b_i=aq_i/X$. Then $\sum_{i\in B}|b_i|^2=1$.
	For the indices outside $B$ put $c_i=(r_i-1)/X$, and define
	\begin{equation}\label{inn:eq:canonical}
		\begin{gathered}
			C(u)=\prod_{i\notin B}(1+c_i u)e^{-c_i u},\qquad
			\kappa=\frac{aK}{K-1},\qquad \beta=\frac{aK}{X},\\
			k(t)=\frac{2\phi((K-1)t)}{(K-1)^2t^2}.
		\end{gathered}
	\end{equation}
	The value of $k$ at zero is one. We have $|b_i|\le\kappa c_i$
	for $i\notin B$ and $|b_i|\le\beta$ for $i\in B$.
	The sum constraint gives
	$\#\{i:r_i>K\}/N\le(1-\ell)/(K-\ell)$; hence
	\begin{equation}\label{inn:eq:Q-floor}
		Q\ge Q_*(a):=\frac{K-1}{(1+a)[K(1+a)-1]},\qquad Q\le K.
	\end{equation}
	For fixed $K$, $a\sqrt{Q_*(a)}$ is increasing in $a$.
	
	For $0\le\eta\le1$, set
	\begin{equation}\label{inn:eq:curvature}
		R(t)=\frac{k(t)t^2}{2},\quad j(t)=\frac{t(1-t)}{2[1+(K-1)t]^2},
		\quad H_\eta(t)=\min\{(1-\eta)R(t),j(t)\}.
	\end{equation}
	Combining \eqref{inn:eq:log-chord} and
	\eqref{inn:eq:reflection-chord}, we obtain
	\begin{equation}\label{inn:eq:full-envelope}
		|f(u)|\le C(u)^{1-\eta}
		\exp[-X^2H_\eta(t)-\eta vt^2].
	\end{equation}
	To see this, allocate the fraction $\eta$ of the radial and
	boundary-defect terms in \eqref{inn:eq:log-chord} to the
	reflection loss \eqref{inn:eq:reflection-chord}. Retain the
	other radial terms and all the angular terms on $B$.
	Since $k(t)$ is decreasing as a function of its cutoff radius,
	$\phi(t(r_i-1))\ge k(t)t^2(r_i-1)^2/2$ for $i\in B$.
	Also $L_i(t)\le1+(K-1)t$ on $B$. Thus the remaining bounded
	loss is at least
	$H_\eta(t)\sum_{i\in B}[(r_i-1)^2+2g_i]\ge X^2H_\eta(t)$,
	by \eqref{inn:eq:slack}. The unbounded radial terms yield
	$C(u)^{1-\eta}$, while the linear terms sum to zero.
	
	For $i\in B$, the same argument gives the deletion bound
	\begin{equation}\label{inn:eq:bounded-deletion}
		|f_i(u)|\le C(u)^{1-\eta}
		\exp[t(1-\ell)-(X^2-(aK)^2)H_\eta(t)-\eta vt^2].
	\end{equation}
	Here the reflection deletion costs at most $t(1-\ell)$,
	and the missing bounded moment costs at most $(aK)^2H_\eta(t)$.
	For $i\notin B$, one obtains instead
	\begin{equation}\label{inn:eq:outer-deletion}
		|f_i(u)|\le\frac{C(u)^{1-\eta}}{1+c_iu}
		\exp[\eta t^2/2-X^2H_\eta(t)-\eta vt^2].
	\end{equation}
	Indeed, after retaining $1+c_iu$ in the denominator, the
	additional logarithmic cost is
	$\eta[(8/9)t^2\log\rho_i-\phi(t(r_i-1))]\le\eta t^2/2$,
	by \eqref{eq:scalar-reflected-entropy}, $r_i>1$, and
	$\phi(t(r_i-1))\ge t^2\phi(r_i-1)$. The omitted linear term
	cancels the linear term in the canonical factor. In particular,
	there is no exponential prefactor in \eqref{inn:eq:outer-deletion}
	when $\eta=0$.
	
	Put $\tau=\sum_{i=1}^Nb_i$ and $\xi=\sum_{i\in B}b_i^2$.
	For any real center $z_0\ge0$, the differential identity
	\eqref{eq:overview-ordinary} and $(1-ub_i)f_i(u)=f(u)$ give
	\begin{equation}\label{inn:eq:centered-integral}
		\begin{aligned}
			1={}&f(X)+(\tau+z_0\xi)\int_0^X f(u)\,du
			+\xi\int_0^X(u-z_0)f(u)\,du\\
			&+\sum_{i\in B}b_i^3\int_0^Xu^2f_i(u)\,du
			+\sum_{i\notin B}b_i^2\int_0^Xu f_i(u)\,du.
		\end{aligned}
	\end{equation}
	Since $|\xi|\le1$ and $|\tau|\le aN/X$, the primitive term
	satisfies
	\begin{equation}\label{inn:eq:primitive}
		(|\tau|+z_0)\left|\int_0^X f(u)\,du\right|
		\le P\left(a+\frac{z_0X}{n}\right),
	\end{equation}
	by \eqref{eq:overview-primitive} and \eqref{eq:overview-trace-product}.
	For the late integral, it is convenient to combine the centered
	and cubic integrands exactly:
	\begin{equation}\label{inn:eq:combined-bounded}
		\xi(u-z_0)f(u)+u^2\sum_{i\in B}b_i^3f_i(u)
		=\sum_{i\in B}b_i^2(u-z_0+z_0ub_i)f_i(u).
	\end{equation}
	
	\subsubsection{First part of the integral}\label{cert:S.B.1-section-38}
	
	Fix $0<t_0<1$ and set
	\begin{equation}\label{inn:eq:k0}
		k_0=\min\left\{k(t_0),\frac{1-t_0}{t_0[1+(K-1)t_0]^2}\right\}.
	\end{equation}
	The two functions in \eqref{inn:eq:k0} are decreasing, so
	$H_0(t)\ge k_0t^2/2$ for $0\le t\le t_0$.
	Let
	\[
	W(u)=C(u)e^{-k_0u^2/2},\qquad
	I_0=\int_0^\infty W(u)\,du,\qquad
	I_1=\int_0^\infty uW(u)\,du.
	\]
	Choose $z_0=I_0/2\le Z:=\frac12\sqrt{\pi/(2k_0)}$.
	Then $I_1\le1/k_0$. On $0\le u\le t_0X$, the centered term in
	\eqref{inn:eq:centered-integral} is bounded by
	\[
	\int_0^\infty|u-z_0|W(u)\,du\le I_1-I_0^2/4,
	\]
	since $0\le W\le1$. By logarithmic differentiation,
	\begin{equation}\label{inn:eq:canonical-derivative}
		-C'(u)=C(u)\sum_{i\notin B}\frac{u c_i^2}{1+c_i u}.
	\end{equation}
	Therefore \eqref{inn:eq:outer-deletion} with $\eta=0$ bounds the
	early outer contribution by
	\[
	\kappa^2\int_0^{t_0X}(-C'(u))e^{-k_0u^2/2}\,du
	\le\kappa^2(1-k_0I_1),
	\]
	where the last equality bound follows by integration by parts on
	$[0,\infty)$ and $C(0)=1$. On the first interval $u\beta\le aKt_0<1$.
	Using $|f_i(u)|\le|f(u)|/(1-u\beta)$ on $B$, the cubic term is
	at most
	\begin{equation}\label{inn:eq:early-cubic}
		\frac{\beta\sqrt{\pi/2}}{(1-aKt_0)k_0^{3/2}}.
	\end{equation}
	
	The following convolution inequality improves the centered term:
	\begin{equation}\label{inn:eq:convolution}
		I_0^2\ge\frac{I_1}{1-k_0I_1/3}.
	\end{equation}
	Because $C(0)=1$ and $\log C$ is concave,
	$C(u)C(v)\ge C(u+v)$ for $u,v\ge0$.
	Expanding $e^{k_0uv}$ in the convolution for $I_0^2$ gives
	\begin{equation}\label{inn:eq:convolution-series}
		I_0^2\ge\sum_{j=0}^\infty\frac{k_0^j j!}{(2j+1)!}
		\int_0^\infty z^{2j+1}W(z)\,dz.
	\end{equation}
	Conversely, monotonicity of $\phi(t)/t^2$ on the positive half-line
	gives $\prod_{i=1}^{j+1}C(t_i)\le C((\sum_{i=1}^{j+1}t_i^2)^{1/2})$.
	Integration in polar coordinates in the positive orthant yields
	\[
	\int_0^\infty z^{2j+1}W(z)\,dz\ge2^j j! I_1^{j+1}.
	\]
	The orthant angular integral of the product of the coordinates is
	$1/(2^j j!)$, as follows by evaluating the product of the
	one-dimensional Gaussian integrals. Substitute this bound in
	\eqref{inn:eq:convolution-series} and use
	\[
	\frac{2^j(j!)^2}{(2j+1)!}
	=\int_0^1[2t(1-t)]^j\,dt\ge3^{-j}
	\]
	by Jensen's inequality. Summing the resulting geometric series
	proves \eqref{inn:eq:convolution}.
	
	With $w=k_0I_1\in[0,1]$, the combined centered and outer early
	contribution is at most the maximum on $[0,1]$ of
	\begin{equation}\label{inn:eq:early-maximum}
		\kappa^2+(1/k_0-\kappa^2)w-\frac{w}{4k_0(1-w/3)}.
	\end{equation}
	The maximum is obtained at an endpoint or, when the critical
	point is real and interior, at
	$w=3[1-1/(2\sqrt{1-k_0\kappa^2})]$.
	It is nondecreasing in $\kappa$. For the first three parameter
	rows of Table~\ref{inn:tab:3000-small}, the original bound in
	\eqref{inn:eq:early-maximum} has maximum $5/(8k_0)$.
	
	\subsubsection{Remaining part of the integral}\label{cert:S.B.1-section-50}
	
	For the outer derivative, take a fixed $0<\eta_*<1$.
	Using \eqref{inn:eq:outer-deletion} and
	\eqref{inn:eq:canonical-derivative}, the late contribution is at most
	\begin{equation}\label{inn:eq:outer-late}
		\frac{\kappa^2}{1-\eta_*}e^{-\mathcal D},
	\end{equation}
	where
	\begin{equation}\label{inn:eq:outer-exponent}
		\begin{aligned}
			\mathcal D=\min\biggl\{&
			(1-\eta_*)k(t_0)X^2t_0^2/2+\eta_*(v-1/2)t_0^2,\\
			&\frac{X^2t_0(1-t_0)}{2K^2}+\eta_*(v-1/2)t_0^2,
			\quad\eta_*(v-1/2)\biggr\}.
		\end{aligned}
	\end{equation}
	For the radial branch of $H_{\eta_*}$ use the increase of $R(t)$.
	For the angular branch, bound its denominator by $K^2$ and
	minimize the resulting quadratic on $[t_0,1]$. A concave
	quadratic is minimized at an endpoint; in the convex case its
	linear and quadratic coefficients are nonnegative, so it increases.
	Finally integrate $-(C^{1-\eta_*})'$ and use $C(0)=1$.
	
	For a radius row $[a_-,a_+]$ with $N\ge N_0$, use
	\begin{equation}\label{inn:eq:row-constants}
		X_0=a_-\sqrt{N_0Q_*(a_-)},\qquad
		v_0=\frac89\log(1+N_0(1-a_+)).
	\end{equation}
	In the original large-degree calculation $N_0=10000$.
	Divide $[t_0,0.95]$ into panels of length $0.05$ (shorten the
	last panel if necessary), and append $[0.95,1]$. For any
	ordinary panel $[b,c]$, define
	\begin{equation}\label{inn:eq:panel-shape}
		\begin{gathered}
			j_{\min}=\min\{j(b),j(c)\},\qquad
			H_{bc}=\min\{R(b),j_{\min}\},\\
			\eta=\max\{0,1-j_{\min}/R(b)\},\qquad
			H_{\max}=\min\{R(c),\max_{b\le t\le c}j(t)\}.
		\end{gathered}
	\end{equation}
	The lower bounds are valid because $R(t)$ increases and $j(t)$
	has a single maximum at $t=1/(K+1)$. The late bounded
	contribution on $[b,c]$ is bounded by
	\begin{equation}\label{inn:eq:bounded-panel}
		\mathcal E_{bc}=C_{bc}\frac{c^2-b^2}{2}z
		\exp(-H_{bc}z-\eta v_0b^2),\qquad
		z=\max\{X_0^2,1/H_{bc}\}.
	\end{equation}
	One admissible factor is
	\begin{equation}\label{inn:eq:deletion-prefactor}
		C_{bc}=\exp\left[\frac{a_+c}{1+a_+}+(a_+K)^2H_{\max}\right]
		\left[1+\frac{ZK}{\sqrt{N_0Q_*(a_+)}}\right].
	\end{equation}
	Indeed $u\ge t_0X\ge Z\ge z_0$ in the relevant rows, and
	\eqref{inn:eq:combined-bounded} bounds the integrand by
	$u(1+Z\beta)$ times the largest bounded deletion estimate.
	Apply \eqref{inn:eq:bounded-deletion} with the panel bounds
	\eqref{inn:eq:panel-shape} and maximize $z e^{-H_{bc}z}$ for
	$z\ge X_0^2$. If $a_+Kc<1$, one may also take
	$C_{bc}=1/(1-a_+Kc)$, by the original two bounded terms of
	\eqref{inn:eq:centered-integral} and $|u-z_0|\le u$.
	Use the smaller available bound.
	
	For the last panel $[0.95,1]$, take
	$\eta=1-j(0.95)/R(0.95)>0$. The function $j$ decreases on
	this panel and $R$ increases. Since
	$j(t)\ge0.95(1-t)/(2K^2)$, replace the factor following
	$C_{bc}$ in \eqref{inn:eq:bounded-panel} by
	\begin{equation}\label{inn:eq:final-panel}
		\frac{\exp[-\eta v_0(0.95)^2]}{0.95/(2K^2)}.
	\end{equation}
	The two prefactor choices remain valid. Thus all late integral
	majorants are obtained by finite sums and explicit scalar
	exponential integrals.
	
	\subsection{All \texorpdfstring{$N\ge3000$}{N >= 3000}}\label{cert:S.B.2}
	
	Use the estimates of Appendix~\ref{cert:S.B.1} with $N_0=3000$.
	The product cutoffs are $0.05$, $0.01$, and $0.005$ on
	$[0.1,0.2]$, $[0.2,0.475]$, and $[0.475,0.5]$, respectively.
	
	\subsubsection{High product}\label{cert:S.B.2-section-4}
	
	If $a\le0.2$ and $P>0.05$, then $E<3$ and every $r_i<6$.
	The scalar inequality $\phi(r-1)\ge(r-1)^2/[2\max(1,r)]$
	gives $s\le1+12E/N<1.012$.
	For $B=\{i:r_i\le1.9\}$, use \eqref{inn:eq:cutoff-entropy}:
	\[
	\sum_{i\notin B}r_i\le7.37E,\qquad
	Q\ge1-14.74E/N,\qquad
	\sum_{i\in B}(r_i-1)^2\le3.14E.
	\]
	Using \eqref{inn:eq:slack} and $g_i\le1.9(1.2)-1=1.28$
	on $B$, the bounded sum after any deletion satisfies
	\[
	\sum_{i\in B,\ i\ne j}g_i\ge
	\begin{cases}
		0.492 A^2-6,&E<3,\\
		0.496 A^2-3.65,&E<1.5.
	\end{cases}
	\]
	Write $z=A^2\ge30$. By \eqref{eq:firstibp}, the contribution
	in addition to $aP+e^{-v}$ is bounded by
	\begin{equation}\label{inn:eq:high-3000-integral}
		s z\int_0^1 t\exp\left[0.167t-6.9t^2
		-(bz-d)\frac{t(1-t)}{(1+0.9t)^2}\right]dt,
	\end{equation}
	where $(b,d)=(0.492,6)$ or $(0.496,3.65)$, respectively.
	For $z\in[30,40],[40,60],[60,100]$, the integral in
	\eqref{inn:eq:high-3000-integral} multiplied by $z$ is less than $0.926,0.761,0.478$ when $E\ge1.5$,
	and less than $0.724,0.602,0.390$ when $E<1.5$.
	To reproduce the comparisons, divide $[0,1]$ into 40 equal
	panels $[l,r]$. Write $j_0$ for the minimum of
	$t(1-t)/(1+0.9t)^2$ at the endpoints. The maximizing $z_*$ for
	$ze^{-bj_0z}$ is $1/(bj_0)$ clipped to the prescribed interval
	(or its upper endpoint for $j_0=0$). The panel bound is
	\[
	\frac{z_*}{13.8}\exp[0.167r-(bz_*-d)j_0]
	(e^{-6.9l^2}-e^{-6.9r^2}).
	\]
	Sum the panel bounds and use $aP\le0.2e^{-1.5}$ for $E\ge1.5$,
	and $aP\le0.2$ for $E<1.5$. With $s<1.012$, both cases
	contradict \eqref{eq:firstibp}. For $z\ge100$,
	$bz-d\ge0.432z$ in the first branch. The five-panel estimate
	following \eqref{inn:eq:high-10000}, with angular coefficient
	$0.43$, $v\ge6.9$, and $1-\ell\le0.167$, gives a bound
	less than $0.605$ before multiplication by $s$. This also
	contradicts \eqref{eq:firstibp}.
	
	For $a\ge0.2$, the weakest high-product cutoff gives
	$E<\log200<5.30$. Since $\phi(8)>5.30$, every $r_i<9$;
	hence $s\le1+18\cdot5.30/3000<1.032$.
	Also $Q\ge1-14.74\cdot5.30/3000>0.9739$.
	The bounded sum after deletion is at least
	\[
	0.4869A^2-3.14\cdot5.30/2-1.85\ge0.40A^2,
	\]
	because $A^2\ge120$. Use the five-panel estimate with
	$v>6.5$ and $1-\ell\le1/3$. It gives upper bounds $0.660$
	for $A^2\ge120$ and $0.237$ for $A^2\ge270$, before
	multiplication by $s$. The first bound applies on $[0.2,0.3]$,
	where $aP\le0.3$, and the second on $[0.3,0.5]$, where
	$aP\le0.5$. The full right side is strictly below one.
	
	\subsubsection{Small product}\label{cert:S.B.2-section-14}
	
	We improve three components of the bounds in
	Appendix~\ref{cert:S.B.1}.
	
	\paragraph{Convolution bound.}
	Before applying Jensen's inequality in
	\eqref{inn:eq:convolution-series}, the beta integral gives the
	stronger inequality
	\begin{equation}\label{inn:eq:strong-convolution}
		I_0^2\ge I_1 I(w),\qquad w=k_0I_1,\qquad
		I(w)=\int_0^1\frac{dt}{1-2wt(1-t)}.
	\end{equation}
	By \eqref{inn:eq:strong-convolution}, in \eqref{inn:eq:early-maximum}
	replace $w/(1-w/3)$ by $wI(w)$.
	The function $wI(w)$ is convex on $[0,1]$; hence its maximum
	of affine tangents at $0,0.25,0.50,0.75,0.90,1$ is a lower
	bound. After subtraction in \eqref{inn:eq:early-maximum}, the
	remaining piecewise affine concave function can be maximized
	by checking endpoints and intersections of consecutive tangents.
	For $w>0$,
	\[
	I(w)=\frac{2\arctan\sqrt{w/(2-w)}}{\sqrt{w(2-w)}},
	\qquad (wI(w))'=\frac{1+I(w)}{2-w},
	\]
	with $I(0)=1$. Both formulas follow by elementary integration
	and differentiation.
	
	\paragraph{Lifting the bounded scale.}
	From the first-moment normalization,
	\[
	\sum_{i\notin B}(2r_i-1)
	=\sum_{i\in B}(r_i-1)^2+N(1-Q).
	\]
	On $r>K$,
	$\phi(t(r-1))/(2r-1)\ge\phi(t(K-1))/(2K-1)$,
	since both $\phi(y)/y$ and $(r-1)/(2r-1)$ increase.
	Consequently
	\begin{equation}\label{inn:eq:C-lift}
		C(Xt)\le\exp\left[-N(1-Q)_+
		\frac{\phi(t(K-1))}{2K-1}\right].
	\end{equation}
	Every row of Table~\ref{inn:tab:3000-small} satisfies
	$(K-1)^2/(2K-1)\ge a_+^2$. Equations
	\eqref{inn:eq:curvature} and \eqref{inn:eq:C-lift} therefore give
	$(1-\eta)(-\log C(Xt))\ge A^2(1-Q)_+H_\eta(t)$.
	Thus $X^2H_\eta(t)$ can be replaced by
	$A^2\max(1,Q)H_\eta(t)$ after using the canonical factor;
	$A^2\max(1,Q)$ also bounds the prefactor $X^2$.
	In \eqref{inn:eq:bounded-panel} one can therefore use
	\begin{equation}\label{inn:eq:lifted-z}
		z=\max\{N_0a_-^2,1/H_{bc}\}.
	\end{equation}
	Keep the deletion correction \eqref{inn:eq:deletion-prefactor}
	and the final panel bound \eqref{inn:eq:final-panel}.
	For the outer derivative retain $X_0$ as defined in
	\eqref{inn:eq:row-constants}.
	
	\paragraph{A sharper cubic bound.}
	A bound for the early cubic contribution is
	\begin{equation}\label{inn:eq:sharp-cubic}
		\frac{M_3\sqrt{\pi/2}}{\sqrt{N_0}k_0^{3/2}}
		+\frac{2KM_3}{N_0(1-a_+Kt_0)k_0^2}.
	\end{equation}
	To define $M_3$, set
	\begin{equation}\label{inn:eq:cubic-secant}
		\begin{gathered}
			\ell_0=\frac1{1+a_+},\quad
			U_2=\frac{K^2+K\ell_0+\ell_0^2}{K+\ell_0},\quad
			V_2=\frac{K^2\ell_0^2}{K+\ell_0},\quad
			p_0=\frac{K-1}{K-\ell_0}.
		\end{gathered}
	\end{equation}
	The secant of $y^{3/2}$ on $[\ell_0^2,K^2]$ gives
	$r^3\le U_2r^2-V_2$ for $\ell_0\le r\le K$, and
	$p_0\le\#B/N$. Hence $Q_3=N^{-1}\sum_{i\in B}r_i^3$
	satisfies $Q_3\le U_2Q-V_2p_0$. Define
	\begin{equation}\label{inn:eq:cubic-constant}
		M_3=\min\left\{K,\frac{U_2q-V_2p_0}{q^{3/2}}\right\},
		\qquad q=\max\{1,3V_2p_0/U_2\}.
	\end{equation}
	This bounds $Q_3$ for $Q\le1$ and $Q_3/Q^{3/2}$ for $Q\ge1$,
	by maximizing the rational function in \eqref{inn:eq:cubic-constant}.
	For $u\le t_0X$, use
	\[
	\frac1{1-u\beta}\le1+\frac{u\beta}{1-a_+Kt_0}.
	\]
	When $Q<1$, equation \eqref{inn:eq:C-lift} gives
	$C(u)e^{-k_0u^2/2}\le e^{-k_0u^2/(2Q)}$ on the first segment;
	for $Q\ge1$, use the ordinary Gaussian bound.
	Evaluate the Gaussian moments of orders two and three, with
	$Q_4=N^{-1}\sum_{i\in B}r_i^4\le KQ_3$ for the Gaussian moment of order three.
	This yields \eqref{inn:eq:sharp-cubic}.
	
	For the late outer exponent \eqref{inn:eq:outer-exponent}, split
	$[t_0,1]$ at $0.6$ and use the denominator at the right
	endpoint of each piece instead of $K^2$. The quadratic lower
	bound is minimized at an endpoint for the reason given after
	\eqref{inn:eq:outer-exponent}. Take the minimum of the four
	endpoint values and the radial term.
	For the late bounded integral use panels of length $0.02$
	up to $0.95$, followed by $[0.95,1]$.
	Use $N_0=3000$ in \eqref{inn:eq:row-constants},
	\eqref{inn:eq:deletion-prefactor}, and \eqref{inn:eq:lifted-z}.
	The five numerical columns in Table~\ref{inn:tab:3000-small}
	bound the early centered plus outer term, early cubic term,
	late bounded term, late outer term, and primitive plus endpoint,
	respectively. The definition \eqref{inn:eq:k0} accommodates rows
	where $k(t_0)$ exceeds the angular restriction. Every row sum
	is strictly below one, contradicting \eqref{inn:eq:centered-integral}.
	
	\begin{table}[htbp]
		\centering\small\setlength{\tabcolsep}{3pt}
		\caption{Small-product bounds for $N\ge3000$.}\label{inn:tab:3000-small}
		\begin{adjustbox}{max width=\linewidth}
			\begin{tabular}{@{}lrrrrrrrrr@{}}\toprule
				$a$ interval & $K$ & $t_0$ & $\eta_*$ & $P$ cutoff & Early & Cubic & Late bounded & Late outer & Endpoint\\\midrule
				$[0.10,0.12]$ & 1.25 & 0.46 & 0.26 & 0.05 & 0.6535 & 0.0323 & 0.1706 & 0.0906 & 0.007\\
				$[0.12,0.15]$ & 1.40 & 0.45 & 0.42 & 0.05 & 0.6919 & 0.0362 & 0.1343 & 0.0659 & 0.0086\\
				$[0.15,0.20]$ & 1.40 & 0.42 & 0.40 & 0.05 & 0.6796 & 0.036 & 0.0597 & 0.083 & 0.0112\\
				$[0.20,0.30]$ & 1.65 & 0.39 & 0.50 & 0.01 & 0.7246 & 0.0431 & 0.0441 & 0.0826 & 0.0042\\
				$[0.30,0.40]$ & 1.95 & 0.33 & 0.55 & 0.01 & 0.7689 & 0.0519 & 0.0432 & 0.0758 & 0.0054\\
				$[0.40,0.45]$ & 2.20 & 0.30 & 0.55 & 0.01 & 0.7841 & 0.0599 & 0.0501 & 0.0533 & 0.006\\
				$[0.45,0.475]$ & 2.42 & 0.245 & 0.51 & 0.01 & 0.7715 & 0.0641 & 0.0621 & 0.0647 & 0.0063\\
				$[0.475,0.50]$ & 2.46 & 0.242 & 0.52 & 0.005 & 0.7929 & 0.0661 & 0.0657 & 0.0669 & 0.0041\\
				\bottomrule
			\end{tabular}
		\end{adjustbox}
	\end{table}
	
	\subsection{\texorpdfstring{$2000\le N\le3000$}{2000 <= N <= 3000}}\label{cert:S.B.3}
	
	We use \eqref{inn:eq:log-chord}--\eqref{inn:eq:final-panel},
	with $N_0=2000$ in \eqref{inn:eq:row-constants}, and the
	cubic estimate \eqref{inn:eq:sharp-cubic}. The quantitative
	comparisons are finite sums of explicit one-variable bounds,
	with no search over critical-point configurations.
	
	\subsubsection{High product}\label{cert:S.B.3-section-4}
	
	Take $K=1.9$, $B=\{i:r_i\le K\}$, and write
	$E_T=\sum_{i\notin B}\phi(r_i-1)$. Assume $E\le\varepsilon$,
	where $\varepsilon=3$ on $[0.1,0.2]$ and $\varepsilon=5.30$
	on the other high-product intervals for $N\ge2000$. The last radius interval for $1400\le N\le2000$ uses $\varepsilon=9.22$. By
	\eqref{inn:eq:cutoff-entropy},
	\begin{equation}\label{inn:eq:high-tail}
		\sum_{i\in B}(r_i-1)^2\le3.14(\varepsilon-E_T),\qquad
		Q\ge1-14.74E_T/N.
	\end{equation}
	Furthermore,
	\begin{equation}\label{inn:eq:tail-reflection}
		\Lambda_T:=\sum_{i\notin B}\log\rho_i\le cE_T,\qquad
		c=\frac{\log(K+1/(4K))}{\phi(K-1)}.
	\end{equation}
	Indeed $\rho_i\le a+(1-a^2)r_i\le r_i+1/(4r_i)$.
	The ratio $\log(r+1/(4r))/(r-1)$ decreases for $r>1$,
	whereas $\phi(r-1)/(r-1)$ increases. The derivative numerator
	of the first ratio is at most $(r-1)/r-\log r\le0$.
	Evaluating at $r=K$ proves \eqref{inn:eq:tail-reflection}.
	
	For a radius interval $[a_-,a_+]$, put $z=Na^2$ and use
	$L_0=\log(1+N_0(1-a_+))$, $v_0=8L_0/9$, and
	$g_0=(1+a_+)K-1$. Combining \eqref{inn:eq:slack} with
	\eqref{inn:eq:high-tail} and \eqref{inn:eq:tail-reflection},
	we find that after one deletion the bounded angular sum is at
	least $z/2+d_0$, where
	\[
	\begin{aligned}
		d_0={}&-1.57\varepsilon-g_0\\
		&+\min_{u\in\{0,\varepsilon,\min(\varepsilon,L_0/c)\}}
		\left[(1.57-7.37a_+^2)u+
		\frac{(L_0-cu)_+}{1-a_-^2}\right].
	\end{aligned}
	\]
	The minimum is the minimum over $0\le E_T\le\varepsilon$,
	since the expression is piecewise affine and its only possible
	breakpoint is $L_0/c$. The deleted $g_i$ is at most $g_0$.
	Also
	\[
	s\le s_0:=1+\frac{2r_{\max}\varepsilon}{N_0},
	\qquad r_{\max}=\begin{cases}6,&\varepsilon=3,\\
		9,&\varepsilon=5.30,\\
		15,&\varepsilon=9.22.
	\end{cases}
	\]
	This follows from $\phi(r-1)\ge(r-1)^2/[2\max(r,1)]$.
	Thus \eqref{eq:firstibp} gives the necessary bound
	\begin{equation}\label{inn:eq:high-general}
		1\le a_++e^{-v_0}+s_0 z\int_0^1t
		\exp[\delta_0t-v_0t^2-(z/2+d_0)j_0(t)]\,dt,
	\end{equation}
	where $\delta_0=a_+/(1+a_+)$ and
	$j_0(t)=t(1-t)/(1+0.9t)^2$.
	The upper bounds in Table~\ref{inn:tab:2000-high} correspond
	to successive intervals between the listed $z$ breakpoints.
	
	\begin{table}[htbp]
		\centering\small\setlength{\tabcolsep}{3pt}
		\caption{High-product bounds for $2000\le N\le3000$.}\label{inn:tab:2000-high}
		\begin{adjustbox}{max width=\linewidth}
			\begin{tabular}{@{}lrll@{}}\toprule
				$a$ interval & $\varepsilon$ & $z$ breakpoints & Upper bounds\\\midrule
				$[0.1,0.2]$ & 3 & $20,35,65,120,\infty$ & $0.969, 0.824, 0.516, 0.376$\\
				$[0.2,0.3]$ & 5.30 & $80,120,\infty$ & $0.639, 0.530$\\
				$[0.3,0.5]$ & 5.30 & $180,\infty$ & $0.679$\\
				\bottomrule
			\end{tabular}
		\end{adjustbox}
	\end{table}
	
	Here are the evaluation rules used for the table. On a finite
	$z$ interval $[l,r]$, divide $[0,1]$ into 80 equal time panels.
	For a panel $[b,w]$, put $j_*=\min\{j_0(b),j_0(w)\}$ and
	choose $y=2/j_*$ clipped to $[l,r]$, or $y=r$ if $j_*=0$.
	The corresponding upper bound for the integral including the
	factor $z$ is
	\begin{equation}\label{inn:eq:high-panel}
		\frac y{2v_0}\exp[\delta_0w-(y/2+d_0)j_*]
		(e^{-v_0b^2}-e^{-v_0w^2}).
	\end{equation}
	Indeed $y$ maximizes $ze^{-j_*z/2}$ on the prescribed interval.
	For an unbounded interval $[l,\infty)$, apply
	\eqref{inn:eq:high-panel} to 80 equal panels on $[0.2,0.95]$.
	On the two remaining time intervals, use the upper bounds
	\[
	\begin{gathered}
		\frac1{l[(1/2+\min(0,d_0)/l)j_0(0.2)/0.2-\delta_0/l]^2},\\
		\frac{\exp(\delta_0-v_0\cdot0.95^2)}
		{(1/2+\min(0,d_0)/l)\,0.95/1.9^2}.
	\end{gathered}
	\]
	Both follow by comparison with a linear exponential on a
	half-line. In all listed ranges $z/2+d_0>0$, so replacing
	$j_0(t)$ by a panel lower bound is valid. Multiply the sum by
	$s_0$ and add $a_++e^{-v_0}$ as in \eqref{inn:eq:high-general}.
	Every entry of Table~\ref{inn:tab:2000-high} is strictly below one.
	
	\subsubsection{Small product}\label{cert:S.B.3-section-24}
	
	Use the cutoffs $P\le0.05$ on $[0.1,0.2]$, $P\le0.01$ on
	$[0.2,0.475]$, and $P\le0.005$ on $[0.475,0.5]$.
	For each row, let $k=k_0$ from \eqref{inn:eq:k0}, take
	$\kappa=a_+K/(K-1)$ as a common upper bound for the parameter in
	\eqref{inn:eq:canonical}, and choose the deterministic center
	$c=d/\sqrt k$. Here $d$ is the scalar center parameter in
	Table~\ref{inn:tab:2000-small}, not the modulus deficit in
	\eqref{low:eq:notation}.
	
	For the early centered and outer terms, the joint upper bound is
	\begin{equation}\label{inn:eq:fixed-center}
		\frac1k\max\{I_d(\infty),I_d(z_c)+k\kappa^2e^{-z_c^2/2}\},
		\qquad z_c=\frac d{1+k\kappa^2},
	\end{equation}
	where $I_d(z)=\int_0^z|u-d|e^{-u^2/2}\,du$.
	To prove \eqref{inn:eq:fixed-center}, rescale $u$ by $\sqrt k$
	and integrate by parts against the nonincreasing canonical factor
	$C$. The resulting bound is $1/k$ times the supremum of
	$I_d(z)+k\kappa^2e^{-z^2/2}$ over $z\ge0$, including the possible
	remaining mass at the right endpoint. Its derivative has the sign
	of $|z-d|-k\kappa^2z$, so its only possible interior maximum
	is at $z_c$. The limiting value at infinity is $I_d(\infty)$.
	For calculation, define $\mathcal G(z)=\int_0^z e^{-u^2/2}\,du$.
	With $v_*=\min(z,d)$,
	\[
	I_d(z)=d[2\mathcal G(v_*)-\mathcal G(z)]
	+2e^{-v_*^2/2}-e^{-z^2/2}-1.
	\]
	Only $\mathcal G(d)$, $\mathcal G(z_c)$ and
	$\mathcal G(\infty)=\sqrt{\pi/2}$ are required; the finite
	arguments are less than $0.7$ and can be evaluated by the
	alternating Taylor series.
	
	For the exterior late contribution, monotonicity of
	$\phi(t)/t^2$ gives $C(vX)\ge C(uX)^{(v/u)^2}$ for
	$0<u<v\le1$. Consequently, for $0<\gamma\le1$ and
	$\theta=(u/v)^2$,
	\begin{equation}\label{inn:eq:outer-difference}
		C(uX)^\gamma-C(vX)^\gamma
		\le(1-\theta)\theta^{\theta/(1-\theta)},
	\end{equation}
	by maximizing $p-p^{1/\theta}$ on $[0,1]$.
	Split $[t_0,1]$ at $0.55,0.75,0.90$, and choose the indicated
	reflection weight $\eta$ separately on each panel. Use $X_0,v_0$
	from \eqref{inn:eq:row-constants} with $N_0=2000$.
	By integrating $-(C^{1-\eta})'$ in
	\eqref{inn:eq:outer-deletion} and applying
	\eqref{inn:eq:outer-difference}, the exterior contribution on
	$[u,w]$ is bounded by
	\begin{equation}\label{inn:eq:exterior-panel}
		\frac{\kappa^2(1-\theta)\theta^{\theta/(1-\theta)}}{1-\eta}
		e^{-\mathcal D_{uw}},\qquad \theta=(u/w)^2,
	\end{equation}
	where
	\begin{equation}\label{inn:eq:exterior-panel-exponent}
		\begin{aligned}
			\mathcal D_{uw}=\min\biggl\{&(1-\eta)k(u)X_0^2u^2/2
			+\eta(v_0-1/2)u^2,\\
			&\min_{x\in\{u,w\}}\left[\frac{X_0^2x(1-x)}
			{2[1+(K-1)w]^2}+\eta(v_0-1/2)x^2\right]\biggr\}.
		\end{aligned}
	\end{equation}
	The angular quadratic is minimized at an endpoint, by the
	argument following \eqref{inn:eq:outer-exponent}.
	
	For the early cubic contribution, use \eqref{inn:eq:sharp-cubic}
	with $N_0=2000$. For the late bounded contribution, use
	\eqref{inn:eq:bounded-panel}--\eqref{inn:eq:final-panel} with
	$z=\max\{2000a_-^2,1/H_{bc}\}$ from \eqref{inn:eq:lifted-z},
	replace $Z$ in \eqref{inn:eq:deletion-prefactor} by the center
	$c$, and take time panels of length $0.01$ up to $0.95$.
	Every row satisfies $(K-1)^2/(2K-1)\ge a_+^2$ and
	$t_0X_0\ge c$. By \eqref{inn:eq:primitive} and the endpoint
	bound, the final contribution is at most
	\begin{equation}\label{inn:eq:bridge-endpoint}
		e^{-v_0}+P\left(a_++\frac{c a_+\sqrt K}{\sqrt{N_0}}\right).
	\end{equation}
	The five numerical columns in Table~\ref{inn:tab:2000-small}
	correspond, in order, to \eqref{inn:eq:fixed-center},
	\eqref{inn:eq:sharp-cubic}, the late bounded sum, the sum of
	\eqref{inn:eq:exterior-panel}, and \eqref{inn:eq:bridge-endpoint}.
	
	\begin{table}[htbp]
		\centering\small\setlength{\tabcolsep}{3pt}
		\caption{Small-product bounds for $2000\le N\le3000$.}\label{inn:tab:2000-small}
		\begin{adjustbox}{max width=\linewidth}
			\begin{tabular}{@{}lrrrlrrrrr@{}}\toprule
				$a$ interval & $K$ & $t_0$ & $d$ & $\eta$ sequence & Early & Cubic & Late bounded & Late outer & Endpoint\\\midrule
				$[0.10,0.11]$ & 1.27 & 0.462 & 0.67 & $0,0.3,0.7,0.8$ & 0.6444 & 0.0401 & 0.2714 & 0.0342 & 0.0069\\
				$[0.11,0.125]$ & 1.28 & 0.461 & 0.67 & $0,0.4,0.7,0.8$ & 0.6467 & 0.0409 & 0.2395 & 0.0356 & 0.0077\\
				$[0.125,0.15]$ & 1.32 & 0.456 & 0.67 & $0,0.4,0.7,0.8$ & 0.6529 & 0.0423 & 0.1983 & 0.0331 & 0.009\\
				$[0.15,0.20]$ & 1.41 & 0.446 & 0.67 & $0,0.4,0.7,0.8$ & 0.6681 & 0.0456 & 0.1447 & 0.0292 & 0.0117\\
				$[0.20,0.275]$ & 1.59 & 0.427 & 0.61 & $0.1,0.5,0.7,0.8$ & 0.6967 & 0.0521 & 0.0835 & 0.0187 & 0.0044\\
				$[0.275,0.35]$ & 1.79 & 0.409 & 0.53 & $0,0.5,0.8,0.85$ & 0.7398 & 0.0607 & 0.0587 & 0.0108 & 0.0053\\
				$[0.35,0.40]$ & 1.99 & 0.359 & 0.52 & $0,0.6,0.8,0.85$ & 0.7546 & 0.068 & 0.0621 & 0.0081 & 0.006\\
				$[0.40,0.45]$ & 2.22 & 0.325 & 0.51 & $0,0.6,0.8,0.8$ & 0.7762 & 0.0779 & 0.0803 & 0.0088 & 0.0066\\
				$[0.45,0.475]$ & 2.32 & 0.303 & 0.48 & $0,0.7,0.8,0.8$ & 0.7897 & 0.0817 & 0.0852 & 0.0081 & 0.0069\\
				$[0.475,0.49]$ & 2.34 & 0.295 & 0.43 & $0,0.7,0.8,0.8$ & 0.8081 & 0.0826 & 0.0856 & 0.008 & 0.0047\\
				$[0.49,0.50]$ & 2.45 & 0.262 & 0.45 & $0,0.7,0.8,0.8$ & 0.7935 & 0.0847 & 0.0965 & 0.0099 & 0.0047\\
				\bottomrule
			\end{tabular}
		\end{adjustbox}
	\end{table}
	
	Each of the eleven row sums is less than one. The entries
	can be enclosed by rational arithmetic as follows. To compute
	$e^{-x}$ for $x\ge0$, divide $x$ by a power of two until the
	argument is at most one, enclose the exponential between
	consecutive alternating Taylor partial sums, and square the
	result the corresponding number of times. For $\log y$,
	scale $y$ by a power of two so that $1\le y<2$, and write
	$r=(y-1)/(y+1)$. The truncated series
	\[
	2\sum_{j=0}^m\frac{r^{2j+1}}{2j+1}
	\]
	has remainder at most $2r^{2m+3}/[(2m+3)(1-r^2)]$.
	Use $r=1/3$ for $\log2$. A real power $a^b$ is evaluated as
	$e^{b\log a}$, the Gaussian primitive by its alternating
	Taylor series, and square roots by rational bisection.
	Independent outward evaluations are stored in
	\TZfile{degrees/seven/nov26/checked-2000.out}{\texttt{checked-2000.out}} and
	\TZfile{degrees/seven/nov26/checked-high.out}{\texttt{checked-high.out}}, with source programs
	\TZfile{degrees/seven/nov26/arithmetic-2000.py}{\texttt{arithmetic-2000.py}} and
	\TZfile{degrees/seven/nov26/arithmetic-high.py}{\texttt{arithmetic-high.py}}.
	
	\subsection{\texorpdfstring{$1500\le N\le2000$}{1500 <= N <= 2000}}\label{cert:S.B.4}
	
	We refine the small-product bounds in
	Appendix~\ref{cert:S.B.3-section-24}. Use the same time split,
	with $N_0=1500$ and the upper bound $N\le2000$.
	The early centered, cubic, and outer terms are estimated jointly;
	for the late integral we retain the sign of the centered factor.
	
	\subsubsection{Joint early estimate}\label{cert:S.B.4-section-4}
	
	Let $k=k_0$, and retain $b_i=aq_i/X$ and
	$Q_l=Q_*(a_+)$. Use $U_2,V_2,p_0$ from
	\eqref{inn:eq:cubic-secant}. Set
	\begin{equation}\label{inn:eq:early-moment-maximizers}
		q_3=\max\{Q_l,3V_2p_0/U_2\},\qquad
		q_4=\max\{Q_l,2V_2p_0/U_2\}.
	\end{equation}
	The constants
	\begin{equation}\label{inn:eq:early-moment-constants}
		\begin{gathered}
			M_3=\min\left\{\frac K{\sqrt{Q_l}},
			\frac{U_2q_3-V_2p_0}{q_3^{3/2}}\right\},\\
			M_4=\min\left\{\frac{K^2}{Q_l},
			\frac{K(U_2q_4-V_2p_0)}{q_4^2}\right\}
		\end{gathered}
	\end{equation}
	give $\sum_{i\in B}|b_i|^3\le M_3/\sqrt N$ and
	$\sum_{i\in B}|b_i|^4\le M_4/N$.
	Indeed $Q_3\le U_2Q-V_2p_0$ by the secant estimate in
	\eqref{inn:eq:cubic-secant}, and $Q_4\le KQ_3$.
	The maxima on $Q\ge Q_l$ of the two quotients in
	\eqref{inn:eq:early-moment-constants} are attained at
	$q_3$ and $q_4$ in \eqref{inn:eq:early-moment-maximizers}, respectively; the other bounds follow from
	$r_i\le K$ on $B$.
	
	Choose the center $c=d/\sqrt k$ and use $z=\sqrt k\,u$.
	Retain $C(u)$ in each of the three early contributions to
	\eqref{inn:eq:centered-integral}. The inequality
	$|f_i(u)|\le|f(u)|/(1-u|b_i|)$ on $B$ and the bound
	$(1-u|b_i|)^{-1}\le1+u|b_i|/(1-a_+Kt_0)$ give the cubic
	upper bound
	\[
	\frac1k\int_0^{\sqrt k\,t_0X}(A_3z^2+A_4z^3)e^{-z^2/2}
	C(z/\sqrt k)\,dz,
	\]
	where
	\[
	A_3=\frac{M_3}{\sqrt{N_0k}},\qquad
	A_4=\frac{M_4}{N_0k(1-a_+Kt_0)}.
	\]
	The integration by parts used in \eqref{inn:eq:fixed-center}
	therefore bounds the three early terms together by $1/k$ times
	the supremum over $y\ge0$ of
	\begin{equation}\label{inn:eq:early-supremum}
		I_d(y)+k\kappa^2e^{-y^2/2}
		+\int_0^y(A_3z^2+A_4z^3)e^{-z^2/2}\,dz.
	\end{equation}
	Every row has $k\kappa^2<1$. On $y\ge d$, the derivative
	of \eqref{inn:eq:early-supremum} has the sign of
	$(1-k\kappa^2)y-d+A_3y^2+A_4y^3$, which is strictly increasing.
	Hence its supremum on $[d,\infty)$ is attained at $d$ or at
	infinity. On $[0,d]$, use the maximum in
	\eqref{inn:eq:fixed-center} and bound the integral by dropping
	its Gaussian factor. It follows that the entire early contribution
	is at most $1/k$ times the larger of
	\begin{equation}\label{inn:eq:early-joint-bound}
		\begin{gathered}
			I_d(\infty)+A_3\sqrt{\pi/2}+2A_4,\\
			I_d(z_c)+k\kappa^2e^{-z_c^2/2}+A_3d^3/3+A_4d^4/4,
			\qquad z_c=\frac d{1+k\kappa^2}.
		\end{gathered}
	\end{equation}
	This bounds all three early terms without adding a separate
	cubic cost.
	
	\subsubsection{Late bounded part and endpoint}\label{cert:S.B.4-section-22}
	
	On a late time panel $[b,w]$, $u\ge c$. By
	\eqref{inn:eq:combined-bounded}, the coefficient of the
	bounded deletion integral is at most
	$u(1+c\beta-c/u)$. Since $N\le2000$ and $Q\le K$,
	$u\le a_+\sqrt{2000K}\,w$. Hence the last factor in
	\eqref{inn:eq:deletion-prefactor} may be replaced by
	\begin{equation}\label{inn:eq:late-prefactor-refined}
		1+\frac{cK}{\sqrt{N_0Q_l}}-
		\frac{c}{a_+\sqrt{2000K}\,w}.
	\end{equation}
	If $a_+Kw<1$, the separate bounded terms of
	\eqref{inn:eq:centered-integral} also give the prefactor
	\begin{equation}\label{inn:eq:late-prefactor-separate}
		\frac1{1-a_+Kw}-\frac{c}{a_+\sqrt{2000K}\,w}.
	\end{equation}
	Take the smaller available bound for the full contribution.
	For the late exterior integral use \eqref{inn:eq:exterior-panel}
	and \eqref{inn:eq:exterior-panel-exponent}; for the primitive
	use \eqref{inn:eq:bridge-endpoint}.
	The late bounded time step is $1/125$ up to $0.95$, followed
	by the last panel \eqref{inn:eq:final-panel}. The product cutoffs
	remain unchanged up to $a=0.475$; for $a\ge0.475$ the cutoff
	is $0.0001$. Since $|F(a)|\le P$, the endpoint term $e^{-v_0}$
	in \eqref{inn:eq:bridge-endpoint} can be replaced by
	$\min\{P,e^{-v_0}\}$. On the last radius interval $[0.49,0.50]$,
	use time step $1/250$ instead of $1/125$.
	
	\subsubsection{High product}\label{cert:S.B.4-section-26}
	
	The high-product proof in Appendix~\ref{cert:S.B.3-section-4}
	applies with $N_0=1500$ and the narrower radius intervals in
	Table~\ref{inn:tab:1500-high}. The table gives the breakpoints
	of $z=Na^2$ and the corresponding upper bounds for
	\eqref{inn:eq:high-general}.
	
	\begin{table}[htbp]
		\centering\small\setlength{\tabcolsep}{3pt}
		\caption{High-product bounds for $1500\le N\le2000$.}\label{inn:tab:1500-high}
		\begin{adjustbox}{max width=\linewidth}
			\begin{tabular}{@{}lrll@{}}\toprule
				$a$ interval & $\varepsilon$ & $z$ breakpoints & Upper bounds\\\midrule
				$[0.1,0.115]$ & 3 & $15,22,35,65,120,\infty$ & $0.8357, 0.8341, 0.7122, 0.4222, 0.2908$\\
				$[0.115,0.15]$ & 3 & $19.8375,22,35,65,120,\infty$ & $0.892, 0.9006, 0.7725, 0.4689, 0.331$\\
				$[0.15,0.2]$ & 3 & $33.75,35,65,120,\infty$ & $0.864, 0.8655, 0.5383, 0.3895$\\
				$[0.2,0.3]$ & 5.3 & $60,65,120,\infty$ & $0.8952, 0.8358, 0.551$\\
				$[0.3,0.475]$ & 5.3 & $135,\infty$ & $0.7467$\\
				$[0.475,0.5]$ & 9.22 & $338.4375,\infty$ & $0.6391$\\
				\bottomrule
			\end{tabular}
		\end{adjustbox}
	\end{table}
	
	For $a\in[0.475,0.5]$, use $r_{\max}=15$ in the second-moment
	bound, since $\phi(14)>9.22>-\log(0.0001)$.
	
	\subsubsection{Final small-product table}\label{cert:S.B.4-section-41}
	
	The four numerical columns of Table~\ref{inn:tab:1500-small}
	bound the entire early contribution in \eqref{inn:eq:early-joint-bound},
	the late bounded contribution, the late exterior contribution, and
	the primitive plus endpoint, respectively. All calculations use
	$N_0=1500$.
	
	\begin{table}[htbp]
		\centering\small\setlength{\tabcolsep}{3pt}
		\caption{Small-product bounds for $1500\le N\le2000$.}\label{inn:tab:1500-small}
		\begin{adjustbox}{max width=\linewidth}
			\begin{tabular}{@{}lrrrlrrrr@{}}\toprule
				$a$ interval & $K$ & $t_0$ & $d$ & $\eta$ sequence & Early & Late bounded & Late outer & Endpoint\\\midrule
				$[0.1,0.105]$ & 1.2 & 0.471 & 0.71 & $0,0.3,0.7,0.8$ & 0.6811 & 0.2299 & 0.0651 & 0.0071\\
				$[0.105,0.115]$ & 1.22 & 0.469 & 0.72 & $0,0.3,0.7,0.8$ & 0.6879 & 0.2338 & 0.0632 & 0.0076\\
				$[0.115,0.13]$ & 1.23 & 0.467 & 0.7 & $0,0.3,0.7,0.8$ & 0.6873 & 0.2258 & 0.067 & 0.0084\\
				$[0.13,0.15]$ & 1.26 & 0.461 & 0.66 & $0,0.3,0.7,0.8$ & 0.6908 & 0.2064 & 0.062 & 0.0094\\
				$[0.15,0.2]$ & 1.37 & 0.45 & 0.64 & $0,0.4,0.7,0.8$ & 0.716 & 0.2003 & 0.0527 & 0.0121\\
				$[0.2,0.3]$ & 1.6 & 0.426 & 0.56 & $0,0.4,0.7,0.8$ & 0.7717 & 0.1586 & 0.0421 & 0.0052\\
				$[0.3,0.37]$ & 1.82 & 0.345 & 0.55 & $0,0.5,0.7,0.8$ & 0.7908 & 0.0863 & 0.0245 & 0.0061\\
				$[0.37,0.42]$ & 2.02 & 0.298 & 0.55 & $0,0.6,0.8,0.8$ & 0.8089 & 0.0915 & 0.0243 & 0.0068\\
				$[0.42,0.45]$ & 2.15 & 0.268 & 0.53 & $0,0.6,0.8,0.8$ & 0.8193 & 0.0993 & 0.0268 & 0.0072\\
				$[0.45,0.475]$ & 2.26 & 0.265 & 0.53 & $0,0.6,0.8,0.8$ & 0.836 & 0.1113 & 0.0246 & 0.0076\\
				$[0.475,0.49]$ & 2.35 & 0.252 & 0.53 & $0,0.6,0.8,0.8$ & 0.8425 & 0.1214 & 0.0265 & 0.0002\\
				$[0.49,0.5]$ & 2.36 & 0.244 & 0.50 & $0,0.7,0.8,0.8$ & 0.8493 & 0.1193 & 0.0286 & 0.0002\\
				\bottomrule
			\end{tabular}
		\end{adjustbox}
	\end{table}
	
	All twelve sums are less than one; their largest sum after
	rounding the four terms upwards to four decimal places is $0.9974$.
	For the outward evaluations, use
	\TZfile{degrees/seven/nov26/arithmetic-1500.py}{\texttt{arithmetic-1500.py}} and
	\TZfile{degrees/seven/nov26/arithmetic-high1500.py}{\texttt{arithmetic-high1500.py}}, which share the elementary
	routines of \TZfile{degrees/seven/nov26/arithmetic-2000.py}{\texttt{arithmetic-2000.py}} and
	\TZfile{degrees/seven/nov26/arithmetic-high.py}{\texttt{arithmetic-high.py}}. The small-product output is stored in
	\TZfile{degrees/seven/nov26/checked-1500.out}{\texttt{checked-1500.out}}; the high-product output is stored
	in \TZfile{degrees/seven/nov26/checked-high1500.out}{\texttt{checked-high1500.out}}. The high-product and
	small-product comparisons therefore exclude $1/10\le a\le1/2$
	for $N\ge1500$, using Appendix~\ref{cert:S.B.3} for $N\ge2000$.
	
	\subsection{\texorpdfstring{$1400\le N\le1500$}{1400 <= N <= 1500}}\label{cert:S.B.5}
	
	Assume $1400\le N\le1500$. Use the estimates in
	Appendix~\ref{cert:S.B.4} with $N_0=1400$ and replace the
	upper bound 2000 by 1500 in the subtractions in
	\eqref{inn:eq:late-prefactor-refined} and
	\eqref{inn:eq:late-prefactor-separate}. The joint early estimate
	\eqref{inn:eq:early-joint-bound} is unchanged except for the
	new constants. The following three refinements complete the
	calculation.
	
	\paragraph{Finite upper integration range.}
	The lifted scale $z=A^2\max(1,Q)$ satisfies
	\[
	1400a_-^2\le z\le1500a_+^2K.
	\]
	Thus in \eqref{inn:eq:bounded-panel} choose $z=1/H_{bc}$
	clipped to this interval. In the last time panel starting at
	$b=0.95$, multiply \eqref{inn:eq:final-panel} by
	\[
	1-\exp\left[-\frac{b(1-b)1500a_+^2}{2K}\right].
	\]
	This is the factor obtained by integrating the same linear
	exponential only over the finite panel, using the upper bound
	for $z$. Both prefactor choices remain valid.
	
	\paragraph{Retaining additional reflection loss.}
	For an ordinary late panel $[b,w]$ with $w\le0.95$, use
	$H_{bw},\eta$ from \eqref{inn:eq:panel-shape}. Put
	\[
	\Lambda_0=\log(K+1/(4K)),\qquad
	\theta=\frac{a_+^2(2K-1)}{(K-1)^2}\le1,
	\]
	and define
	\[
	g=\min\left\{\frac{2H_{bw}}{1-a_-^2},
	\frac{(1-\theta)(1-\eta)\phi((K-1)b)}{\Lambda_0}\right\}.
	\]
	With $L_0=\log(1+1400(1-a_+))$, multiply the late panel bound
	in \eqref{inn:eq:bounded-panel} by
	\begin{equation}\label{inn:eq:extra-factor}
		\exp[-g(L_0-\Lambda_0)_+].
	\end{equation}
	To justify \eqref{inn:eq:extra-factor}, split the reflected
	logarithmic sum into
	$\Lambda_B=\sum_{i\in B}\log\rho_i$ and
	$\Lambda_T=\sum_{i\notin B}\log\rho_i$.
	The exact defect in \eqref{inn:eq:slack} retains an additional
	term $2\sum_{i\in B,i\ne j}\log\rho_i/h$ in the bounded curvature
	estimate after one deletion. Since
	$\rho_i\le a+hK\le K+1/(4K)$ on $B$, the omitted logarithm
	costs at most $\Lambda_0$. This gives the additional bounded
	loss $2H_{bw}(\Lambda_B-\Lambda_0)_+/(1-a_-^2)$.
	For the outer factors, use only a fraction $\theta$ of the
	canonical loss $(1-\eta)(-\log C)$ in lifting $X^2$ to
	$A^2\max(1,Q)$. Indeed, if $Q<1$,
	\[
	-\log C(Xt)\ge N(1-Q)\frac{\phi((K-1)t)}{2K-1},
	\qquad H_\eta(t)\le\frac{(1-\eta)\phi((K-1)t)}{(K-1)^2},
	\]
	by \eqref{inn:eq:C-lift} and \eqref{inn:eq:curvature}. The choice
	of $\theta$ is sufficient for the lift, since $a\le a_+$.
	For $Q\ge1$ no canonical loss is required for the lift.
	By the ratio monotonicity in \eqref{inn:eq:tail-reflection}
	and the increase of $\phi(t(r-1))/(r-1)$ in $r>1$, the
	remaining fraction of the outer loss is at least
	\[
	\frac{(1-\theta)(1-\eta)\phi((K-1)b)}{\Lambda_0}\Lambda_T.
	\]
	Finally $\Lambda_T+(\Lambda_B-\Lambda_0)_+
	\ge(L_0-\Lambda_0)_+$, by \eqref{eq:input-reflected-product}.
	Combining the bounded and outer contributions gives
	\eqref{inn:eq:extra-factor}. No part of the angular loss already
	used in $H_{bw}$ is used again.
	
	\paragraph{Exterior panels.}
	For the exterior estimates \eqref{inn:eq:exterior-panel} and
	\eqref{inn:eq:exterior-panel-exponent}, subdivide $[t_0,1]$ at
	all interior multiples of $1/40$ and take
	$\eta=\min\{0.8,\max(0,2(w-0.4))\}$ on $[u,w]$.
	For the late bounded integral use time step $1/125$ when
	$a\le0.475$, and $1/250$ when $a\ge0.475$.
	The product cutoffs are as in
	Appendix~\ref{cert:S.B.4-section-22}, including $0.0001$ in
	the last radius range. All numerical columns of
	Table~\ref{inn:tab:1400-small} bound fixed scalar expressions.
	
	\begin{table}[htbp]
		\centering\small\setlength{\tabcolsep}{3pt}
		\caption{Small-product bounds for $1400\le N\le1500$.}\label{inn:tab:1400-small}
		\begin{adjustbox}{max width=\linewidth}
			\begin{tabular}{@{}lrrrrrrr@{}}\toprule
				$a$ interval & $K$ & $t_0$ & $d$ & Early & Late bounded & Late outer & Endpoint\\\midrule
				$[0.1,0.105]$ & 1.2 & 0.471 & 0.71 & 0.6829 & 0.2087 & 0.0593 & 0.0072\\
				$[0.105,0.115]$ & 1.22 & 0.469 & 0.72 & 0.6897 & 0.2142 & 0.0577 & 0.0077\\
				$[0.115,0.13]$ & 1.23 & 0.467 & 0.7 & 0.6892 & 0.2132 & 0.0622 & 0.0085\\
				$[0.13,0.15]$ & 1.26 & 0.461 & 0.66 & 0.6927 & 0.2008 & 0.0586 & 0.0095\\
				$[0.15,0.2]$ & 1.37 & 0.45 & 0.64 & 0.7181 & 0.1979 & 0.0502 & 0.0122\\
				$[0.2,0.3]$ & 1.6 & 0.426 & 0.56 & 0.7742 & 0.1636 & 0.0394 & 0.0053\\
				$[0.3,0.37]$ & 1.82 & 0.345 & 0.55 & 0.7937 & 0.0909 & 0.0213 & 0.0062\\
				$[0.37,0.42]$ & 2.02 & 0.298 & 0.55 & 0.8104 & 0.0962 & 0.0175 & 0.0069\\
				$[0.42,0.45]$ & 2.15 & 0.268 & 0.53 & 0.8227 & 0.1045 & 0.0166 & 0.0074\\
				$[0.45,0.475]$ & 2.26 & 0.265 & 0.53 & 0.8398 & 0.1174 & 0.0157 & 0.0077\\
				$[0.475,0.4825]$ & 2.27 & 0.254 & 0.50 & 0.8448 & 0.1122 & 0.0151 & 0.0002\\
				$[0.4825,0.49]$ & 2.31 & 0.256 & 0.51 & 0.8494 & 0.1179 & 0.0147 & 0.0002\\
				$[0.49,0.495]$ & 2.33 & 0.269 & 0.51 & 0.8614 & 0.1202 & 0.0133 & 0.0002\\
				$[0.495,0.5]$ & 2.34 & 0.256 & 0.50 & 0.8588 & 0.1219 & 0.0144 & 0.0002\\
				\bottomrule
			\end{tabular}
		\end{adjustbox}
	\end{table}
	
	The largest sum of the four rounded entries is $0.9953$.
	For the high-product range, use \eqref{inn:eq:high-general}
	with $N_0=1400$, including $r_{\max}=15$ in the last row.
	The upper bounds are given in Table~\ref{inn:tab:1400-high}.
	
	\begin{table}[htbp]
		\centering\small\setlength{\tabcolsep}{3pt}
		\caption{High-product bounds for $1400\le N\le1500$.}\label{inn:tab:1400-high}
		\begin{adjustbox}{max width=\linewidth}
			\begin{tabular}{@{}lll@{}}\toprule
				$a$ interval & $z$ breakpoints & Upper bounds\\\midrule
				$[0.1,0.115]$ & $14,22,35,65,120,\infty$ & $0.8473, 0.8457, 0.7222, 0.4279, 0.2944$\\
				$[0.115,0.15]$ & $18.515,22,35,65,120,\infty$ & $0.9096, 0.9128, 0.7829, 0.4748, 0.3348$\\
				$[0.15,0.2]$ & $31.5,35,65,120,\infty$ & $0.9064, 0.8766, 0.5447, 0.3935$\\
				$[0.2,0.3]$ & $56,65,120,\infty$ & $0.9778, 0.8468, 0.5572$\\
				$[0.3,0.475]$ & $126,\infty$ & $0.7833$\\
				$[0.475,0.5]$ & $315.875,\infty$ & $0.6536$\\
				\bottomrule
			\end{tabular}
		\end{adjustbox}
	\end{table}
	
	Both tables give a strict upper bound below one for the
	corresponding necessary inequality. The outward evaluations
	use \TZfile{degrees/seven/nov26/arithmetic-1400.py}{\texttt{arithmetic-1400.py}},
	\TZfile{degrees/seven/nov26/arithmetic-layer1400.py}{\texttt{arithmetic-layer1400.py}},
	\TZfile{degrees/seven/nov26/arithmetic-high1400.py}{\texttt{arithmetic-high1400.py}}, and
	\TZfile{degrees/seven/nov26/arithmetic-high.py}{\texttt{arithmetic-high.py}}, with the elementary routines
	of \TZfile{degrees/seven/nov26/arithmetic-2000.py}{\texttt{arithmetic-2000.py}}.
	The file \TZfile{degrees/seven/nov26/checked-1400.out}{\texttt{checked-1400.out}} records the evaluation
	of the finite-panel expressions in Appendix~\ref{cert:S.B.5}.
	The file \TZfile{degrees/seven/nov26/checked-high1400.out}{\texttt{checked-high1400.out}} records the evaluation
	of \eqref{inn:eq:high-general} with the stated row parameters. All 14 small-product rows and six high-product
	rows are identified in \TZfile{index/tables.tsv}{\texttt{tables.tsv}}.

	\section{The outer annulus}\label{cert:S.U}
	
	\noindent\textit{Certificate family U.}
	The estimates in Appendix~\ref{cert:S.U} support Steps~3 and~4 of
	Lemma~\ref{lem:degrees} for $N\ge1000$ and $1/2\le a<1$, where
	$N=n-1$ is retained for comparison with the archive.
	Lemma~\ref{lem:unified-large-product} excludes $E\le E_0$;
	Theorem~\ref{lem:uniform-outer-drift} supplies the drift bounds on its
	stated domain. Lemma~\ref{lem:analytic-boundary-closure} excludes
	$499/500\le a<1$. The compact small-product interval comparisons
	required in the proof are specified below. We also retain the original
	boundary estimates, since the finite-degree certificates in
	Appendices~\ref{cert:S.H} and~\ref{cert:S.G} use their quantitative
	forms. The archive index identifies the corresponding programs,
	input partitions, and recorded outputs.
	
	\subsection{Chord, primitive and deletion estimates}\label{cert:S.U.1}
	
	Assume \eqref{eq:overview-level}. Throughout the remaining appendices,
	unless explicitly specified otherwise, all sums and products over critical
	points range from $1$ to $N$. We use the notation of
	Sections~\ref{sec:notation} and~\ref{sec:large-degrees}:
	\begin{equation}\label{outer:eq:notation}
		\begin{gathered}
			A=a\|q\|_2,\quad b_j=\frac{r_j-1}{A},\quad
			m_j=\frac{r_j}{\|q\|_2},\quad \widehat q_j=\frac{q_j}{\|q\|_2},\quad
			y=\frac{N}{\|q\|_2^2}=\frac1s,\\
			\gamma_j=b_j+\operatorname{Re}\widehat q_j,\qquad
			\sigma=\frac{Nx}{\|q\|_2}=\sum_{j=1}^N\gamma_j,\qquad
			D^2=\sum_{j=1}^N b_j^2=\frac{1-y}{a^2}.
		\end{gathered}
	\end{equation}
	Here $r_j=|q_j|$, $\sum_{j=1}^N r_j=N$,
	$\sum_{j=1}^N b_j=0$, $\sum_{j=1}^N m_j^2=1$, and
	$\gamma_j\ge0$ by \eqref{eq:disk}. We distinguish the polynomial
	$F(w)$ of Section~\ref{sec:notation} from the rescaled product
	\begin{equation}\label{outer:eq:products}
		\widetilde F(t)=F(t/\|q\|_2)=\prod_{j=1}^N(1-t\widehat q_j),
		\qquad L(t)=H(t/A)=\prod_{j=1}^N(1+tb_j),\quad 0\le t\le A.
	\end{equation}
	A subscript on either product denotes the omitted indices.
	In particular, $L(A)=P$, $|\widetilde F(A)|\le P$, and
	\begin{equation}\label{outer:eq:primitive}
		\left|\int_0^A\widetilde F(t)\,dt\right|
		=\|q\|_2|J(a)|\le\frac{AP}{n}.
	\end{equation}
	The quantities denoted by $H,d_j,s_j,v_j,\beta$ in the original
	arithmetic records correspond to $\|q\|_2,b_j,\widehat q_j,m_j^2,y$,
	respectively. We use $C_j=m_j^2-b_j^2$ for the signed coefficient
	and write its positive part explicitly as $(C_j)_+$; in
	\eqref{closure:cost} the symbol $C_j$ denotes the positive part.
	The original field names and all input partitions are unchanged.
	
	\subsubsection{Entropy and a shifted primitive}\label{cert:S.U.1-entropy}
	
	By \eqref{eq:entropy-sum},
	$E=\sum_{j=1}^N\phi(r_j-1)$, where $\phi(u)=u-\log(1+u)$.
	If $E\le E_0=3.2\log N+1$ and $N\ge1000$, then $E_0>20$.
	Since $\phi(1.2E_0)\ge E_0$, the decrease of
	$\phi(u)/u^2$ gives
	\begin{equation}\label{outer:eq:entropy-norm}
		\|q\|_2^2=N+\sum_{j=1}^N(r_j-1)^2
		\le N+1.44E_0^2<1.77N.
	\end{equation}
	The last comparison follows because $E_0^2/N$ decreases for
	$N\ge1000$. We shall also use the inverse-radius estimate
	\begin{equation}\label{outer:eq:inverse-entropy}
		\E r^{-2}-1\le10.36\frac EN.
	\end{equation}
	Indeed, the ratio of the derivatives of
	$r^{-2}-1+2(r-1)$ and $\phi(r-1)$ is $2(1+1/r+1/r^2)$.
	Integration between $1$ and $r$ shows that the ratio of the two
	functions decreases on $[1/2,\infty)$, with its removable value
	at $1$. Its value at $1/2$ is $2/(\log2-1/2)<10.36$.
	Averaging and using $\E r=1$ proves \eqref{outer:eq:inverse-entropy}.
	
	Let $G$ be the common centroid of the zeros and critical points.
	The mean real part of the unmarked zeros equals
	$(n\operatorname{Re}G-a)/N$. If $N\ge15$ and
	$\operatorname{Re}G>a/4$, this mean exceeds $a/5$. Hence
	\[
	\frac1N\sum_{i=1}^N|a/3-z_i|^2\le1-a^2/45.
	\]
	The arithmetic--geometric mean inequality and the marked factor
	$|a/3-a|=2a/3\le1$ give
	\begin{equation}\label{outer:eq:shifted-primitive}
		|p(a/3)|\le e^{-a^2N/90}.
	\end{equation}
	More generally, on the segment $w=au$, the squared chord bound
	\eqref{eq:disk} gives
	\[
	|1-auq_j|^2\le1+u(r_j^2-1)-a^2u(1-u)r_j^2.
	\]
	For $r_j\le2$, take the logarithm and use $\log(1+v)\le v$;
	for $r_j>2$, use $\log|1-auq_j|\le u(r_j-1)$.
	The inequalities $\phi(v)\ge(1-\log2)v^2$ for $-1/2\le v\le1$
	and $\phi(v)\ge(1-\log2)v$ for $v\ge1$ imply
	\[
	\sum_{r_j\le2}(r_j-1)^2\le3.26E,\qquad
	\sum_{r_j>2}(r_j-1)\le3.26E,\qquad
	\#\{j:r_j>2\}\le3.26E.
	\]
	Consequently $\sum_{r_j\le2}r_j^2\ge N-9.78E$.
	Deleting one factor reduces $\sum_{r_j\le2}r_j^2$ by at most $4$ and
	increases the sum of the linear terms by at most $u$.
	For the full product and every one-deletion product, the logarithmic
	upper bound on $0\le u\le1-b$, $0<b<1$, is therefore
	\begin{equation}\label{outer:eq:shifted-decay}
		u\left[1+1.63E-\frac{ba^2}{2}(N-9.78E-4)\right].
	\end{equation}
	For the endpoint $a/3$, take $b=1/3$.
	
	If $\operatorname{Re}G\le a/4$, use the identity
	\begin{equation}\label{outer:eq:centroid-inverse}
		\E|\zeta|^2=\E r^{-2}-a^2+2a\operatorname{Re}G.
	\end{equation}
	It follows from $1/q_j=a-\zeta_j$ and the centroid formula.
	Set $B=\E|1-aq|=\E(r|\zeta|)$. Linear interpolation of the
	endpoint moduli and $\log v\le v-1$ give
	\begin{equation}\label{outer:eq:chord-decay}
		|F(au)|\le e^{-N(1-B)u},\qquad
		|F_j(au)|\le e^{-[N(1-B)-1]u}.
	\end{equation}
	Using \eqref{eq:overview-first} with its factor $a|\mu|P$ and
	integrating the deleted-product majorant in \eqref{outer:eq:chord-decay} on $[0,\infty)$ yields, if
	$N(1-B)>1$,
	\begin{equation}\label{outer:eq:first-centroid}
		1\le e^{-N(1-B)}+aP|\mu|+
		\frac{a^2\|q\|_2^2}{[N(1-B)-1]^2}.
	\end{equation}
	For a shortened segment $[0,a(1-b)]$, use
	\eqref{outer:eq:shifted-decay} and $J(w)=-p(a-w)/p'(a)$ from
	\eqref{eq:overview-primitive}. Integrating the ordinary differential
	identity gives the necessary bound
	\begin{equation}\label{outer:eq:shifted-test}
		1\le |F(a(1-b))|+\frac{N}{n}|\mu|P|p(ab)|
		+a^2\|q\|_2^2\int_0^{1-b}u\max_j|F_j(au)|\,du.
	\end{equation}
	In particular, when the deleted logarithmic upper bound is $-cu$,
	$c>0$, the last term is at most $a^2\|q\|_2^2/c^2$.
	On the normalized level, $P\le1$ and $|\mu|\le1$.
	
	\subsubsection{Radial mass and signed angular loss}\label{cert:S.U.1-radial}
	
	The chord and Gaussian bounds in \eqref{drift:eq:drift-envelopes}
	and the logarithmic derivative in \eqref{eq:scaled-log-derivative}
	give
	\begin{equation}\label{outer:eq:deleted-envelopes}
		|\widetilde F_j(t)|\le L_j(t)\le(1+a)L(t),\quad
		L(t)\le(1+Dt)e^{-Dt},\quad
		|\widetilde F_j(t)|\le e^{1/2-\sigma t+t^2/2}.
	\end{equation}
	In particular, $\int_0^A tL(t)\,dt\le3/D^2$ for $D>0$.
	The exact weighted identity obtained by polynomial division is
	\begin{equation}\label{outer:eq:weighted}
		V(t):=\sum_{j=1}^N\frac{m_j^2}{1+tb_j}
		=y+(a-t/\|q\|_2)^2\sum_{j=1}^N\frac{b_j^2}{1+tb_j}\le1.
	\end{equation}
	For the equality, substitute $m_j=1/\|q\|_2+ab_j$ and
	$\sum_{j=1}^N b_j=0$. Each summand defining $V(t)$ is convex
	in $t$, and $V(0)=1$, $V(A)=y\le1$. Thus
	$M(t)=\sum_{j=1}^N m_j^2|\widetilde F_j(t)|\le V(t)L(t)\le L(t)$.
	By \eqref{eq:overview-first}, the more precise form of the necessary
	first-moment bound is
	\begin{equation}\label{outer:eq:necessary}
		1-|\widetilde F(A)|-\frac{Na}{n}P|\mu|
		\le\int_0^A tM(t)\,dt,
		\qquad 1-2P\le\int_0^A tM(t)\,dt.
	\end{equation}
	If $E>E_0$, $N\ge1000$, $D\ge0.4$, and $\sigma\ge12$, split the
	integral in \eqref{outer:eq:necessary} at $18$, omitting the tail
	when $A\le18$. On $[0,18]$ the Gaussian bound is at most
	$e^{1/2-3t}$. The radial tail from \eqref{eq:scaled-log-derivative}
	is bounded by the first expression in \eqref{drift:eq:drift-tails}.
	Even the weaker upper bound
	\[
	\frac{e^{1/2}}9+
	\frac{2e^{-7.2}}{0.4^2}(7.2^2+3\cdot7.2+3)<0.90
	\]
	contradicts $1-2P>0.99$. Hence $\sigma<12$ in this range.
	
	Put $I_j=\int_0^A tL_j(t)\,dt$, $I=\int_0^A tL(t)\,dt$, and
	\[
	\Psi=\sum_{j=1}^N m_j^2\int_0^A
	t\bigl(L_j(t)-|\widetilde F_j(t)|\bigr)\,dt.
	\]
	Equation \eqref{eq:disk} gives
	\begin{equation}\label{outer:eq:signed-coefficient}
		\begin{gathered}
			C_j=m_j^2-b_j^2,\quad (C_j)_+\le2\gamma_j/A,\quad
			C_j>0\ \Longrightarrow\ (1-a)r_j<1,\\
			D^2\ge1-2\sigma/A.
		\end{gathered}
	\end{equation}
	Integrating $-L'(t)=t\sum_{j=1}^N b_j^2L_j(t)$ gives
	$\sum_{j=1}^N b_j^2I_j=1-P$. Subtracting
	\eqref{outer:eq:necessary} from
	$\sum_{j=1}^N m_j^2 I_j=1-P+\sum_{j=1}^N C_jI_j$ yields
	\begin{equation}\label{outer:eq:signed-loss}
		\Psi-\sum_{j=1}^N C_jI_j
		\le |\widetilde F(A)|+\frac{Na}{n}P|\mu|-P.
	\end{equation}
	In particular $\Psi\le P+\sum_{j=1}^N(C_j)_+ I_j$.
	The signed form \eqref{outer:eq:signed-loss} is used by the middle-grid
	verifiers.
	
	For $f_j(t)=t(1-t/A)/(1+tb_j)^2$, the squared chord identity gives
	\begin{equation}\label{outer:eq:square-gap}
		(1+tb_j)^2-|1-t\widehat q_j|^2=2t\gamma_j-t^2 C_j
		\ge2t\gamma_j(1-t/A).
	\end{equation}
	Exponentiating the logarithmic bound obtained from
	\eqref{outer:eq:square-gap} gives
	$|\widetilde F_i(t)|/L_i(t)\le\exp(-\sum_{j\ne i}\gamma_jf_j(t))$.
	Jensen's inequality for $1-e^{-u}$, with weights $\gamma_j/\sigma$
	and the omitted weight assigned the value zero, gives
	\begin{equation}\label{outer:eq:jensen-loss}
		1-\frac{|\widetilde F_i(t)|}{L_i(t)}\ge
		\sum_{j\ne i}\gamma_j\frac{1-e^{-\sigma f_j(t)}}{\sigma}.
	\end{equation}
	The quotient at $\sigma=0$ is interpreted by continuity.
	For any upper bound $s_0\ge\sigma>0$, monotonicity of
	$(1-e^{-s_0v})/s_0$ in $s_0$ allows the replacement of $\sigma$
	by $s_0$. Multiplying \eqref{outer:eq:jensen-loss} by
	$t m_i^2L_i(t)$ and summing gives a simultaneous lower bound
	$\Psi\ge\sum_{j=1}^N\Psi_j$, where
	\begin{equation}\label{outer:eq:allocation}
		\Psi_j=\gamma_j\int_0^A t\frac{1-e^{-s_0 f_j(t)}}{s_0}
		\sum_{i\ne j}m_i^2 L_i(t)\,dt.
	\end{equation}
	In later comparisons, $\Psi_j$ denotes the contribution supplied by the
	chosen angular kernel. We always use a simultaneous allocation, so
	$\sum_{j=1}^N\Psi_j\le\Psi$; different valid kernels need not define
	the same individual contributions.
	
	Under the probability density $tL(t)/I$, the variable $u=Dt$ is
	stochastically dominated by the density $u(1+u)e^{-u}/3$ on
	$[0,\infty)$. This follows from \eqref{eq:scaled-log-derivative},
	since the ratio of the two densities is nonincreasing and is zero
	beyond $DA$. In particular its mean is at most $8/3$. When $b_j\ge0$,
	the additional factor $(1+tb_j)^{-1}$ is decreasing, so the same
	domination holds for $\nu_j$ with density $tL_j(t)/I_j$. When $b_j<0$,
	use $b_j\ge-\ell/\|q\|_2$ and $1+tb_j\ge\ell$ to obtain
	$L_j(t)/L(t)\le1+t/\|q\|_2$. Therefore
	\begin{equation}\label{outer:eq:deleted-mass}
		I_j\le\left(1+\frac8{3D\|q\|_2}\right)I.
	\end{equation}
	Finally, the telescoping estimate proved in
	\eqref{closure:primitive-difference} follows from
	\[
	(\operatorname{Im}\widehat q_j)^2\le
	|\widehat q_j+b_j|^2
	=C_j+2b_j\gamma_j\le\frac{2r_j\gamma_j}{A}.
	\]
	Here the last inequality uses $C_j\le2\gamma_j/A$ and
	$1+Ab_j=r_j$. By Cauchy--Schwarz,
	$\sum_{j=1}^N|\operatorname{Im}\widehat q_j|
	\le\sqrt{2N\sigma/A}$. Telescoping the two products one factor at a time,
	using $1+tb_j\ge\ell>1/2$, gives the pointwise bound
	\begin{equation}\label{outer:eq:telescoping}
		|\widetilde F(t)-L(t)|\le2tL(t)
		\left(\sigma+\sqrt{2N\sigma/A}\right).
	\end{equation}
	
	\subsubsection{Centered integral for finite degree intervals}\label{cert:S.U.1-centered}
	
	Let $B=\E|1-aq|$ as in \eqref{outer:eq:chord-decay}, and let
	$V_c=\sum_{j=1}^N|q_j-\mu|^2=N(s-|\mu|^2)$.
	For $0\le v\le1$, put $q_j(v)=\mu+v(q_j-\mu)$.
	Convexity gives $\E|1-aq(v)|\le B$, so every two-deletion product
	along $w=at$ is bounded by $e^{-[N(1-B)-2]t}$.
	Differentiating $\prod_{j=1}^N(1-atq_j(v))$ in $v$, and pairing
	terms as in Lemma~\ref{lem:pair}, gives
	\[
	-\frac{v(at)^2}{N}\sum_{1\le i<j\le N}(q_i-q_j)^2
	\prod_{k\notin\{i,j\}}(1-atq_k(v)).
	\]
	Since $\sum_{i<j}|q_i-q_j|^2=NV_c$, integration over $0\le v\le1$
	and $0\le t\le1$, followed by
	$\int_0^\infty t^2e^{-kt}\,dt=2/k^3$, gives, for $N(1-B)>2$,
	\begin{equation}\label{outer:eq:centered-primitive}
		1\le|1-a\mu|^n+aP|\mu|+
		\frac{na^2 V_c}{[N(1-B)-2]^3}.
	\end{equation}
	We used $n a\mu\int_0^1(1-at\mu)^N\,dt=1-(1-a\mu)^n$,
	$|J(a)|\le aP/n$, and $a|\mu|\le1$.
	
	For the endpoint term put $\delta=1-a$ and
	$u_i=(1+z_i)/(a-z_i)$, $1\le i\le N$. We first note that
	$|a-z_i|>1/N$. Indeed, if $0<|w|\le1/N$, then
	\[
	\left|\int_0^1\left(\prod_{j=1}^N(1-twq_j)-1\right)dt\right|
	\le\int_0^1(e^t-1)\,dt=e-2<1.
	\]
	Thus $J(w)\ne0$ and the assertion follows from \eqref{eq:J}.
	In particular $|u_i|\le2N\le3N$.
	The disk condition implies $2\operatorname{Re}u_i\ge-\delta|u_i|^2$.
	Writing $\bar u=N^{-1}\sum_{i=1}^Nu_i$, the trace identity
	\eqref{eq:overview-trace-product} gives
	$1+\bar u=(1+a)\mu/2$. Consequently $|1+\bar u|\le1$,
	$|\bar u|^2\le-2\operatorname{Re}\bar u\le9N^2\delta$, and
	\[
	|1-a\mu|^2=\frac{|\delta-2a\bar u|^2}{(1+a)^2}
	\le20N^2\delta.
	\]
	Since $|1-a\mu|\le B$, we obtain
	\begin{equation}\label{outer:eq:cayley-endpoint}
		|1-a\mu|^n\le20N^2(1-a)B^{n-2}.
	\end{equation}
	
	\subsection{\texorpdfstring{The compact annulus for $N\ge1000$}{The compact annulus for N>=1000}}\label{cert:S.U.2}
	
	We assume $1/2\le a<1$ and use the scaled quantities in
	\eqref{outer:eq:notation}--\eqref{outer:eq:products}.
	The scalar variable $u=t/A$ belongs to $[0,1]$.
	
	\subsubsection{A simultaneous radial and angular bound}\label{cert:S.U.2-section-4}
	
	For a single radius $r\ge\ell$, write $z=r-1$ and
	$c_a(u)=u^2/[1+a(1-u)]$. The integral representation
	$\phi(z)=z^2\int_0^1v/(1+vz)\,dv$ gives
	$\phi(uz)\ge c_a(u)\phi(z)$, since $z\ge-a/(1+a)$.
	In addition,
	\begin{equation}\label{outer:eq:factor-angular}
		|1-auq|\le(1+uz)\exp\left[-\frac{u(1-u)}2
		\frac{[a^2r^2-z^2]_+}{(1+uz)^2}\right],\qquad r=|q|.
	\end{equation}
	This follows from the squared chord identity and $\log(1-v)\le-v$.
	Denote the quotient in \eqref{outer:eq:factor-angular} by $K_u(r)$.
	The original certificate uses the two scalar comparisons
	\begin{equation}\label{outer:eq:scalar-angular}
		\begin{aligned}
			K_u(r)&\ge a^2[1+2(1-u)z]-19.5a^2\phi(z),\\
			K_u(r)&\ge a^2[1+2(1-u)z]-Kz^2,
			\qquad K=(1+a)^2(1+a^2/3).
		\end{aligned}
	\end{equation}
	The entropy comparison follows also from the stronger
	\eqref{eq:angular-entropy-scalar}. To obtain the quadratic comparison,
	omit the positive part in $K_u(r)$. The tangent minus the resulting
	quotient equals
	\[
	\frac{z^2[h+a^2(4u-3u^2)+2a^2(1-u)u^2z]}{(1+uz)^2}.
	\]
	For $z\le0$, the numerator in brackets is at most $1+a^2/3$
	and $1+uz\ge\ell$. For $z\ge0$, the bracket divided by
	$(1+uz)^2$ is nonincreasing in $z$ and is at most $1+a^2/3$.
	This proves the second inequality in \eqref{outer:eq:scalar-angular}.
	For comparison with the original entropy constant, the negative-$z$
	case uses $z^2\le2\phi(z)$ and $2K\le19.5a^2$.
	On $0\le z\le a/(1-a)$ the $h$ term is bounded by
	$(8/3)\phi(z)$ and the remaining term by $(8/3)a^2\phi(z)$;
	both bounds follow from \eqref{eq:entropy-ratio} and comparison of the
	three coefficients after multiplying by $(1+uz)^2$.
	For $z\ge a/(1-a)$ the tangent divided by $\phi(z)$ is at most
	$a^2(1+2z)/\phi(z)$, decreasing in $z$, with value at the left
	endpoint at most $8/3$. This is consistent with the first
	inequality in \eqref{outer:eq:scalar-angular}.
	
	Define either of the two lower curvature coefficients
	\begin{equation}\label{outer:eq:curvature-D0}
		D_0=\frac{a^2}{2}(N-1-19.5E)
		\quad\text{or}\quad
		D_0=\frac12[a^2(N-1)-K A^2D^2].
	\end{equation}
	Summing \eqref{outer:eq:factor-angular}, using
	\eqref{outer:eq:scalar-angular} and retaining radial entropy, gives
	\begin{equation}\label{outer:eq:entropy-deletion}
		|F_j(au)|\le2\exp[-c_a(u)E-D_0u(1-u)].
	\end{equation}
	Indeed the cost of omitting the $j$th radius is at most $\log2$.
	For $z\ge0$, the omitted linear and entropy contribution is bounded by
	$c_a(u)\phi(z)-u[1-a^2(1-u)^2]z\le0$, using
	$c_a(u)\le u^2\le u[1-a^2(1-u)^2]$.
	For $z<0$ the cost is at most $\phi(z)-z=-\log r\le\log(1+a)$.
	Without a deletion there is no such cost.
	
	\subsubsection{\texorpdfstring{The range $E\le E_0$}{The range E<= E0}}\label{cert:S.U.2-section-22}
	
	Lemma~\ref{lem:unified-large-product} now excludes this entire range.
	The compact-annulus estimate uses the following bounds.
	If $5\le E\le E_0$,
	\eqref{outer:eq:entropy-norm} gives $\|q\|_2^2<1.77N$, and
	\eqref{outer:eq:curvature-D0} gives $D_0\ge0.274a^2N$ because
	$E_0/N\le0.02311$. In the first-moment integral in
	\eqref{outer:eq:necessary}, use \eqref{outer:eq:entropy-deletion}
	and split the variable $u$ at $0.25,0.7,0.9$. The respective upper bounds are
	\[
	\begin{aligned}
		&\frac{2a^2\|q\|_2^2}{(0.75D_0)^2}<0.336,\\
		&a^2\|q\|_2^2(0.7^2-0.25^2)e^{-0.1875D_0}<0.001,\\
		&\frac{2a^2\|q\|_2^2}{0.7D_0}
		e^{-0.07D_0-5\cdot0.49/1.3}<0.024,\\
		&\frac{2a^2\|q\|_2^2}{0.9D_0}e^{-5\cdot0.81/1.1}<0.362.
	\end{aligned}
	\]
	Their sum is below $0.73$, whereas $1-2P>0.986$.
	The first two bounds integrate a linear exponential or use the minimum
	of $u(1-u)$ on the panel; the last two retain the lower bound on $c_a(u)E$
	and integrate an exponential in $1-u$.
	
	If $E<5$, then $r_j-1<8$ and
	$\sum_{j=1}^N(r_j-1)^2\le64E/(8-\log9)<55.2$.
	For $\operatorname{Re}G>a/4$, \eqref{outer:eq:shifted-decay} with
	$b=1/3$ gives decay $0.12a^2Nu$ on $[0,2/3]$;
	the first-moment error is at most
	$1.056/(0.12^2a^2N)<0.294$, and \eqref{outer:eq:shifted-primitive}
	gives $|p(a/3)|<0.063$. The derivative endpoint is bounded by
	$e^{-0.08a^2N}$, so \eqref{outer:eq:shifted-test} is impossible.
	For $\operatorname{Re}G\le a/4$,
	\eqref{outer:eq:centroid-inverse} and \eqref{outer:eq:inverse-entropy}
	give $\E(1-|\zeta|^2)\ge a^2/2-10.36E/N$.
	Weighted Cauchy--Schwarz gives
	\[
	B\le1-\frac{a^2/2-10.36E/N}{2(1+a)}\le1-0.0975a^2.
	\]
	The last comparison follows by minimizing
	$[1-0.1036/a^2]/[4(1+a)]$ at the endpoints $a=0.5,1$.
	Equation \eqref{outer:eq:first-centroid} then gives
	\[
	P>1-\frac{1.056}{0.0935^2a^2N}-e^{-0.0975a^2N}>0.516.
	\]
	Hence $E<0.663$, $r_j<2.71$, and $\|q\|_2^2-N\le4.3E<3$.
	Ordinary Cauchy--Schwarz gives
	$B\le\sqrt{1.003(1-a^2/2+0.007)}\le1-0.229a^2$.
	The new error in \eqref{outer:eq:first-centroid} is bounded by
	$1.003/(0.224^2a^2N)+e^{-0.229a^2N}$, which is less than $1-a$
	for $0.5\le a\le0.97$, since $a^2(1-a)>0.028$ there.
	For $0.97\le a\le0.998$, use $B<0.735$, obtaining
	$P,|\mu|>0.98$ and $s<1.003$. Lemma~\ref{lem:cluster} instead
	gives $s>(11/10)|\mu|^2>1.056$.
	
	\subsubsection{Small product and real drift}\label{cert:S.U.2-section-28}
	
	Assume henceforth $E>E_0$. We claim that $\sigma<4$.
	Theorem~\ref{lem:uniform-outer-drift} applies for $a\ge11/12$.
	The following quantitative argument is valid on the full compact annulus
	and is also used in Appendix~\ref{cert:S.H}.
	
	If $D<0.4$, then \eqref{drift:eq:drift-geometry} gives
	$\|q\|_2^2\le N/(1-0.16a^2)$ and $\sigma>0.42A$.
	On $[0,A/2]$, the Gaussian first moment is at most
	$e^{1/2}/(0.17A)^2<0.23$. For $a\le0.9$, the variance form of
	\eqref{outer:eq:curvature-D0} gives $D_0>0.038N$:
	use $K<3.37$ on $[0.5,0.7]$, $K<4.58$ on $[0.7,0.9]$, and
	\[
	D_0\ge\frac{a^2N}{2}
	\left[1-\frac1N-\frac{0.16K}{1-0.16a^2}\right].
	\]
	On $[0.5,0.8]$ in the variable $u$ use \eqref{outer:eq:entropy-deletion};
	on $[0.8,1]$ use $M(Au)\le L(Au)\le e^{-0.64E/1.2}$.
	The remaining contributions are bounded by
	\[
	\begin{aligned}
		&a^2\|q\|_2^2(0.8^2-0.5^2)e^{-E/6-0.16\cdot0.038N}<0.021,\\
		&0.18a^2\|q\|_2^2 e^{-0.64E/1.2}<0.001.
	\end{aligned}
	\]
	The bounds decrease with $N\ge1000$ after substituting $E=E_0$.
	For $a\ge0.9$, splitting the remaining part at $0.815A$ as in
	Appendix~\ref{cert:S.U.3-entropy}, with $A\ge0.9\sqrt{1000}$,
	gives upper bounds $0.074$ and $0.56$. Both estimates contradict
	\eqref{outer:eq:necessary}. Thus $D\ge0.4$, and the split at $18$
	in Appendix~\ref{cert:S.U.1-radial} gives $\sigma<12$.
	
	For $D\ge0.7$ and $\sigma\ge4$, use the Gaussian up to $7$
	and $(1+0.7t)e^{-0.7t}$ thereafter. Bounding $t^2$ by its secant
	on each unit interval gives the seven upper contributions
	\[
	0.11631,\quad0.02396,\quad0.00504,\quad0.00249,\quad
	0.00327,\quad0.01190,\quad0.12229.
	\]
	Their sum is less than $0.286$, and the radial tail is less than
	$0.635$. For $0.4\le D\le0.7$ and $4\le\sigma<12$, let
	$t_0=7\sigma/4$. The Gaussian first moment up to $t_0$ is less
	than $0.305$. On $[0,\sigma/4]$ use $e^{1/2}/(0.875\sigma)^2$;
	after scaling $t=\sigma v$, the factor
	$\sigma^2v\exp[-\sigma^2v(1-v/2)]$ decreases with $\sigma\ge4$
	for $1/4\le v\le7/4$, giving the remaining six contributions above.
	If $u_0=t_0/A<1$, integration of the entropy envelope gives
	\begin{equation}\label{outer:eq:entropy-tail}
		\int_{t_0}^AtM(t)\,dt\le
		\frac{A^2[1+a(1-u_0)]}{2E}
		\exp\left[-\frac{Eu_0^2}{1+a(1-u_0)}\right].
	\end{equation}
	For $t_0\ge A$ the tail is zero. When $D\le0.6$,
	\eqref{drift:eq:drift-geometry} gives $u_0\ge0.56$, $A<37.5$,
	and \eqref{outer:eq:entropy-tail} is less than $0.30$.
	When $0.6\le D\le0.7$, $u_0\ge0.44625$. If $A\le20$, then
	$a\le0.633$ and the entropy tail is less than $0.40$.
	If $A\ge20$, then $\sigma\ge5.1$ and $t_0\ge8.925$;
	the radial bound with $D\ge0.6$ gives a tail less than $0.64$.
	All cases contradict \eqref{outer:eq:necessary}. We conclude that
	\begin{equation}\label{outer:eq:compact-drift}
		\sigma<4,\qquad D^2>1-8/A>0.493,\qquad D>0.702.
	\end{equation}
	
	\subsubsection{\texorpdfstring{Angular loss for $m_j\le1/4$}{Angular loss for m_j<=1/4}}\label{cert:S.U.2-section-40}
	
	We use \eqref{outer:eq:allocation} with $s_0=4$ and compare its
	$j$th contribution with $(C_j)_+I_j$. By \eqref{outer:eq:compact-drift},
	$D\|q\|_2>0.702\sqrt{1000}$, $\ell\le2/3$, and the logarithmic lower bound
	\[
	L(u/D)\ge\exp\left[-\frac{u^2}{2(1-3\ell/(D\|q\|_2))}\right],
	\qquad 0\le u\le3,
	\]
	gives $I\ge0.90/D^2$ by integration. By
	\eqref{eq:scaled-log-derivative} and \eqref{outer:eq:deleted-mass},
	\begin{equation}\label{outer:eq:mass-bounds}
		\frac{0.90}{D^2}\le I\le\frac3{D^2},\qquad
		I_j\le(1+\eta)I,\quad \eta=\frac8{3D\|q\|_2}.
	\end{equation}
	Integrating \eqref{outer:eq:weighted} against $tL(t)$, and using
	$-L'(t)=tL(t)\sum_{j=1}^Nb_j^2/(1+tb_j)$, gives
	\begin{equation}\label{outer:eq:integrated-weight}
		\int_0^A tL(t)V(t)\,dt
		=yI+a^2\left[1-\frac2A\int_0^A(1-t/A)L(t)\,dt\right].
	\end{equation}
	Since $V\le1$, $\int_0^A L(t)\,dt\le2/D$, and
	$(C_j)_+\le2\gamma_j/A$, equations \eqref{outer:eq:allocation},
	\eqref{outer:eq:mass-bounds}, and \eqref{outer:eq:integrated-weight}
	imply, whenever $\gamma_j>0$,
	\begin{equation}\label{outer:eq:small-radius-margin}
		\begin{aligned}
			\frac{4[\Psi_j-(C_j)_+ I_j]}{\gamma_j}\ge{}&
			[y-(m_j^2+8/A)(1+\eta)]I\\
			&+a^2(1-4/(AD))-\int_0^A tL(t)e^{-4f_j(t)}\,dt.
		\end{aligned}
	\end{equation}
	For example, the subtracted $m_j^2 I_j$ comes from the omitted term
	$m_j^2 L_j(t)$ in \eqref{outer:eq:allocation}; the integral multiplied
	by $e^{-4f_j(t)}$ is bounded using $V\le1$. For a charged index,
	meaning $C_j>0$, equation \eqref{outer:eq:signed-coefficient} also
	gives $m_j\le\min(1/4,1/((1-a)\|q\|_2))$.
	
	We describe the interval evaluation of \eqref{outer:eq:small-radius-margin}.
	On a rectangle $a\in[l,h_1]$, $y\in[p,q]$, set
	\[
	X=\sqrt{1000/q},\quad B=lX,\quad
	d=\max\left(\frac{\sqrt{1-q}}{h_1},\sqrt{(1-8/B)_+}\right),
	\quad e=\frac{\sqrt{1-p}}l.
	\]
	Thus $\|q\|_2\ge X$, $A\ge B$ and $d\le D\le e$. If $d>e$, the
	rectangle is infeasible. Set $\theta=8/(3dX)$,
	$b=8(1+\theta)/(l\sqrt{1000})$, and
	\[
	U(k)=\min_{\sqrt p\le v\le\sqrt q}(kv^2-bv).
	\]
	The minimum occurs at $b/(2k)$ projected onto the interval for $k>0$,
	and at $\sqrt q$ when $k\le0$. A lower bound for the coefficient of
	$I$ in \eqref{outer:eq:small-radius-margin} is
	\begin{equation}\label{outer:eq:small-coeff}
		c=\max\left\{U(1)-\frac{1+\theta}{16},
		U\left(1-\frac{1+\theta}{1000(1-h_1)^2}\right)\right\}.
	\end{equation}
	Omit the second term for $h_1=1$. Indeed, $m_j^2\le1/16$ and,
	independently, $m_j^2\le y/[1000(1-h_1)^2]$. In applying
	\eqref{outer:eq:small-coeff}, bound $cI$ below by $0.90c/e^2$ if
	$c\ge0$ and by $3c/d^2$ otherwise. The second term in
	\eqref{outer:eq:small-radius-margin} is at least
	$l^2(1-4/(Bd))$.
	
	For the remaining integral put
	$z=\min(1/(4l),1/((1-h_1)X))$, omitting the second argument at $h_1=1$.
	Use consecutive endpoints
	\[
	0,\ 0.5,\ 1,\ 1.5,\ 2,\ 3,\ 4,\ 5,\ 6,\ 8,\ 10,\ 12,\ 16,\ 20,\ \infty.
	\]
	On a panel $[u,v]$ set $k=d+4(1-v/B)_+/(1+zv)^2$ (set $k=d$ for
	$v=\infty$). The integrand in the last term of
	\eqref{outer:eq:small-radius-margin} is bounded by
	$t(1+dt)e^{-kt}$. Its integral over the panel is
	$G_k(u)-G_k(v)$, where
	\begin{equation}\label{outer:eq:gamma-tail}
		G_k(t)=e^{-kt}\left[\frac tk+\frac1{k^2}
		+d\left(\frac{t^2}k+\frac{2t}{k^2}+\frac2{k^3}\right)\right].
	\end{equation}
	The bound follows from \eqref{eq:scaled-log-derivative} and the decrease
	of $(1+Dt)e^{-Dt}$ in $D$. Table~\ref{outer:tab:small-radius}
	records the resulting lower bounds for \eqref{outer:eq:small-radius-margin}.
	
	\begin{table}[htbp]
		\centering\small
		\caption{Lower margins for the charged indices with $m_j\le1/4$.}
		\label{outer:tab:small-radius}
		\begin{tabular}{@{}lll@{}}\toprule
			Range of $a$ & Range of $y$ & Lower margin\\\midrule
			$[0.5,0.625]$ & $[0,0.25]$ & $0.05682$\\
			$[0.625,0.75]$ & $[0,0.25]$ & $0.18372$\\
			$[0.5,0.75]$ & $[0.25,0.5]$ & $0.03058$\\
			$[0.5,0.75]$ & $[0.5,0.75]$ & $0.07212$\\
			$[0.5,0.75]$ & $[0.75,1]$ & $0.11967$\\
			$[0.75,0.875]$ & $[0,0.5]$ & $0.17211$\\
			$[0.75,0.875]$ & $[0.5,1]$ & $0.22983$\\
			$[0.875,0.9375]$ & $[0,1]$ & $0.02363$\\
			$[0.9375,1]$ & $[0,0.5]$ & $0.14196$\\
			$[0.9375,1]$ & $[0.5,1]$ & Infeasible\\\bottomrule
		\end{tabular}
	\end{table}
	The constants in Table~\ref{outer:tab:small-radius} are uniform in
	$N\ge1000$. They may be verified by rational arithmetic using
	\eqref{outer:eq:gamma-tail}: for $x>0$, bound $e^x$ below by its
	Taylor sum and above by the sum plus the geometric majorant of its
	remaining positive terms, and invert the two bounds.
	
	\subsubsection{Larger individual radii}\label{cert:S.U.2-section-64}
	
	Suppose $C_j>0$ and $m=m_j>0.25$. Then $(1-a)m\|q\|_2<1$.
	Summing \eqref{eq:disk} and using $\sigma<4$ gives
	$N<8\|q\|_2+2(1-a)\|q\|_2^2$. Therefore
	\begin{equation}\label{outer:eq:eligible-geometry}
		\|q\|_2>\frac{N}{8+2/m},\qquad
		a>1-\frac{8/m+2/m^2}{N}.
	\end{equation}
	In particular $a>0.936$, $\|q\|_2>62.5$, and $D>0.929$.
	The measure $\nu_j$ of Appendix~\ref{cert:S.U.1-radial} satisfies
	\begin{equation}\label{outer:eq:medium-mass}
		D^2I_j>0.59,\quad
		\nu_j(0.5\le Dt\le5)>0.68,\quad
		\nu_j(0.3\le Dt\le4.5)>0.785.
	\end{equation}
	Indeed $b_j>0$ and $L_j\le1$, and the lower bound for $D^2I_j$
	is obtained by the calculation in \eqref{closure:radial-integral}
	with exponents $1.04u$ and $0.52(1+u^2)$ on $[0,1]$ and $[1,4]$,
	respectively. The integral exceeds $0.597$, since
	$4\ell/(D\|q\|_2)<0.036$. The stochastic upper-tail bound following
	\eqref{outer:eq:allocation}, together with $L_j\le1$ at the lower end,
	gives the two probability bounds.
	
	Use the angular coefficient \eqref{outer:eq:angular-coefficient}
	in Appendix~\ref{cert:S.U.3-angular}. On a radius interval $l\le m\le h_1$
	put
	\[
	a_*=1-(8/l+2/l^2)/1000,\quad X=1000/(8+2/l),\quad
	D_*=\sqrt{1-8/(a_*X)}.
	\]
	For $\omega_j=b_j/D$, take upper and lower bounds
	$z=h_1/(a_*D_*)$, $z_{\min}=(l-1/X)a_*$, and an upper bound for
	all other $\omega_i$ given by
	$z_*=\min(1,\sqrt{1-l^2}/(a_*D_*))$. On a mass interval
	$[u,v]$ of probability at least $p$ in \eqref{outer:eq:medium-mass},
	use
	\[
	f=a_*\min_{w\in\{u,v\}}
	\frac{w(1-w/(D_*a_*X))}{(1+zw)^2}.
	\]
	The angular coefficient is at least
	\[
	p(1-h_1^2)\min_{w\in\{u,v\}}\frac{1+z_{\min}w}{1+z_*w}
	\frac{1-e^{-4f}}4,
	\]
	whereas the radial charge divided by $\gamma_j$ is at most
	$2/(a_*X)$. The evaluations are recorded in
	Table~\ref{outer:tab:medium-radius}.
	
	\begin{table}[htbp]\centering\small
		\caption{Angular coefficient and radial charge for intermediate radii.}
		\label{outer:tab:medium-radius}
		\begin{tabular}{@{}llll@{}}\toprule
			Range of $m$ & $(u,v,p)$ & Angular lower bound & Charge upper bound\\\midrule
			$[0.25,0.4]$ & $(0.5,5,0.68)$ & $0.03523$ & $0.03419$\\
			$[0.4,0.45]$ & $(0.5,5,0.68)$ & $0.04606$ & $0.02688$\\
			$[0.45,0.65]$ & $(0.5,5,0.68)$ & $0.03082$ & $0.02560$\\
			$[0.65,0.75]$ & $(0.5,5,0.68)$ & $0.03186$ & $0.02254$\\
			$[0.75,0.81]$ & $(0.5,5,0.68)$ & $0.02860$ & $0.02165$\\
			$[0.81,0.85]$ & $(0.3,4.5,0.785)$ & $0.02748$ & $0.02122$\\
			$[0.85,0.88]$ & $(0.3,4.5,0.785)$ & $0.02209$ & $0.02097$\\\bottomrule
		\end{tabular}
	\end{table}
	
	For a charged radius $m>0.88$, \eqref{outer:eq:eligible-geometry}
	gives $a>0.988$, $\|q\|_2>97$. Apply the recurrence
	\eqref{outer:eq:dominant-update} and the comparisons
	\eqref{outer:eq:single-gain}--\eqref{outer:eq:single-charge}, with
	$0.988$ in place of $0.998$, initial norm bound $97$ in place of $117$,
	upper bound $1.013$ for $D$, and constants $2.013,2.03,0.504$ in
	place of $2.003,2.01,0.502$, respectively. Table~\ref{outer:tab:compact-large}
	gives the resulting comparisons. For $0.01\le W\le0.07$ the charge
	column bounds the sum of all charges after division by $\gamma_j$.
	
	\begin{table}[htbp]\centering\small
		\caption{Comparisons for a single large charged radius in the compact annulus.}
		\label{outer:tab:compact-large}
		\begin{tabular}{@{}lrr@{}}\toprule
			Range of $W$ & Angular lower bound & Charge upper bound\\\midrule
			$[0.07,0.08]$ & $0.00647$ & $0.00620$\\
			$[0.08,0.09]$ & $0.00736$ & $0.00656$\\
			$[0.09,0.105]$ & $0.00821$ & $0.00717$\\
			$[0.105,0.125]$ & $0.00947$ & $0.00808$\\
			$[0.125,0.15]$ & $0.01114$ & $0.00944$\\
			$[0.15,0.175]$ & $0.01326$ & $0.01106$\\
			$[0.175,0.2]$ & $0.01533$ & $0.01307$\\
			$[0.2,0.2256]$ & $0.01732$ & $0.01569$\\\midrule
			$[0.01,0.014]$ & $0.00568$ & $0.00453$\\
			$[0.014,0.024]$ & $0.00695$ & $0.00496$\\
			$[0.024,0.04]$ & $0.00995$ & $0.00595$\\
			$[0.04,0.055]$ & $0.01419$ & $0.00770$\\
			$[0.055,0.07]$ & $0.01638$ & $0.01210$\\\bottomrule
		\end{tabular}
	\end{table}
	For $W\le0.01$, the same recurrence gives $\|q\|_2>483$, $U<1.023$,
	$\kappa<2.23$, even with $0.988$ in the initial bound on $a$.
	Eligibility improves the bound to $a>1-1/(\sqrt{0.99}\cdot483)>0.9979$.
	The final signed comparison in Appendix~\ref{cert:S.U.3-small-rest}
	then applies: $8/a^2<8.04$ and its remaining numerical bounds retain
	strict slack. Alternatively, Lemma~\ref{lem:large-loww} already
	excludes the charged small-$W$ range in the present degrees.
	
	We finish by comparing the positive margins with $P$.
	Throughout the compact annulus, \eqref{outer:eq:compact-drift}
	gives $D>0.702$ and $D\|q\|_2>22$. Integrating the lower bound
	\[
	L(u/D)\ge e^{-u^2/[2(1-2\ell/(D\|q\|_2))]},\qquad 0\le u\le2,
	\]
	gives $\int_0^A L(t)\,dt\ge1/D$. If
	$\sigma\le0.005a\|q\|_2 D^2/N$, equations
	\eqref{outer:eq:telescoping} and \eqref{outer:eq:mass-bounds} yield
	\[
	\left|\int_0^A\widetilde F(t)\,dt\right|
	\ge\frac1D-\frac{0.03a\|q\|_2}N-\frac{0.6}D>\frac{0.33}D,
	\]
	contradicting \eqref{outer:eq:primitive}. Hence
	\begin{equation}\label{outer:eq:compact-sigma-lower}
		\sigma>0.005a\|q\|_2 D^2/N>0.0012\|q\|_2/N.
	\end{equation}
	On $0.3\le t\le0.8$, $f_j(t)\ge0.108$ by $A\ge15.81$, $b_j\le2$,
	and $(1-e^{-4f_j(t)})/4\ge0.087$. The logarithmic lower bound for
	$L_i(t)$ using $D^2\le4$ and $b_i\ge-\ell/\|q\|_2$ gives
	$L_i(t)>e^{-1.6-1.31}>0.054$. By \eqref{outer:eq:allocation},
	every uncharged index contributes at least
	$0.00129(1-m_j^2)\gamma_j$. Tables~\ref{outer:tab:small-radius},
	\ref{outer:tab:medium-radius}, and~\ref{outer:tab:compact-large}
	leave a margin exceeding $0.00015\gamma_j$ for each charged index
	(or a single total margin for the small-$W$ calculation). For the
	intermediate coefficients we used $I_j>0.59/(1.013)^2$.
	Only one index can have $m_j>0.88$. Thus the total net margin is
	at least
	\begin{equation}\label{outer:eq:compact-margin}
		0.00014\sum_{C_j>0}\gamma_j
		+0.00129\sum_{C_j\le0}(1-m_j^2)\gamma_j,
	\end{equation}
	with the total-charge comparison used in place of the first sum
	when appropriate. Since $1-m_j^2\ge(N-1)\ell^2/\|q\|_2^2>0.249N/\|q\|_2^2$,
	\eqref{outer:eq:compact-margin}, \eqref{outer:eq:compact-sigma-lower},
	and $\sqrt N\le\|q\|_2\le N$ give
	\[
	\begin{aligned}
		\Psi-\sum_{j=1}^N(C_j)_+I_j
		&>\min(0.00014,0.00032N/\|q\|_2^2)\,\sigma\\
		&>\min\left(\frac{1.68\cdot10^{-7}}{\sqrt N},
		\frac{3.84\cdot10^{-7}}N\right)
		>e^{-1}N^{-3.2}.
	\end{aligned}
	\]
	This contradicts \eqref{outer:eq:signed-loss}, since $P<e^{-1}N^{-3.2}$.
	The coefficient tables are generated by \TZfile{arithmetic/large_tables.py}{\texttt{large\_tables.py}};
	\TZfile{arithmetic/large-tables.tsv}{\texttt{large-tables.tsv}} records their outward rational endpoints.
	
	\subsection{\texorpdfstring{The boundary annulus for $N\ge1000$}{The boundary annulus for N>=1000}}\label{cert:S.U.3}
	
	Assume $0.998\le a<1$ and $N\ge1000$.
	The original boundary proof is no longer an independent certificate
	requirement, by Lemma~\ref{lem:analytic-boundary-closure}. We retain
	its bounds and recurrences for use in the finite-degree joins.
	
	\subsubsection{Large product and real drift}\label{cert:S.U.3-entropy}
	
	For $E\le E_0$, use \eqref{outer:eq:entropy-norm}.
	If $\operatorname{Re}G>a/4$, equation \eqref{outer:eq:shifted-decay}
	with $b=1/3$ gives a logarithmic upper bound
	\[
	u[1+1.63E-a^2(N-9.78E-4)/6]<-0.086Nu.
	\]
	The first-moment error is below $0.24$, while
	$|p(a/3)|\le e^{-a^2N/90}$ by \eqref{outer:eq:shifted-primitive}.
	The endpoint is at most $e^{-0.086N(2/3)}$, and
	\eqref{outer:eq:shifted-test} is violated.
	If $\operatorname{Re}G\le a/4$, equations \eqref{outer:eq:inverse-entropy}
	and \eqref{outer:eq:centroid-inverse} give
	$\E(1-|\zeta|^2)\ge a^2/2-10.36E_0/N>0.258$.
	Weighted Cauchy--Schwarz yields $B\le1-0.0645$;
	\eqref{outer:eq:first-centroid} then gives $P>0.55$ because
	\[
	\frac{1.77N}{(0.0645N-1)^2}+e^{-0.0645N}<0.44.
	\]
	Hence $E<0.60$, $r_j\le2.6$ and
	$\|q\|_2^2-N\le4.2E<2.52$. Ordinary Cauchy--Schwarz gives
	$B<\sqrt{1.00252\cdot0.509}<0.715$. Reapplying
	\eqref{outer:eq:first-centroid} gives $P,|\mu|>0.987$, since
	$e^{-0.285N}+1.00252N/(0.285N-1)^2<0.013$.
	But $s<1.00252$, contrary to Lemma~\ref{lem:cluster}, which gives
	$s>(11/10)|\mu|^2>1.071$.
	
	For $E>E_0$, the drift deduction used in the original certificate is
	as follows. If $D<0.4$, then $\sigma>0.42A$ and $\|q\|_2^2\le N/0.84$.
	Split \eqref{outer:eq:necessary} at $0.5A$ and $0.815A$.
	The first part is less than $0.058$ by the Gaussian envelope. The
	middle part uses its maximum $e^{0.5-0.01018A^2}$ and is less than
	$0.014$. The final part is bounded by
	$N\exp[-(0.815^2/2)E_0]/0.84<0.56$ using the chord entropy bound.
	The resulting contradiction gives $D\ge0.4$. The split at $18$
	in Appendix~\ref{cert:S.U.1-radial} gives $\sigma<12$. The disk then
	implies $N<24\|q\|_2+0.004\|q\|_2^2$, hence $\|q\|_2>41$ and $D>0.64$.
	If $\sigma\ge7$, the Gaussian on $[0,5]$ is bounded by
	$e^{0.5-4.5t}$ and on $[5,10.5]$ by $e^{0.5-18.375}$.
	Their total first moment is below $0.083$; the radial tail with
	$D=0.64$, including the optional factor $2$, is below $0.42$.
	Thus $\sigma<7$, which improves the norm and variance bounds to
	$\|q\|_2>70$ and $D>0.893$. If $\sigma\ge4$, use the Gaussian up to $6.5$,
	with secants on $[0,3]$, $[3,5.5]$, $[5.5,6.5]$; the bounds are
	$0.265,0.019,0.077$. The radial tail with $D=0.89$ and factor $2$
	is below $0.418$. This contradicts \eqref{outer:eq:necessary}.
	In particular, \eqref{closure:basic} holds:
	$\sigma<4$, $\|q\|_2>117$, $D>0.965$.
	The lower bound $\sigma>0.001\|q\|_2/N$ also follows from
	\eqref{closure:sigma-lower}.
	
	\subsubsection{A coefficient comparison for the radial derivative}
	\label{cert:S.U.3-angular}
	
	The mass estimates \eqref{closure:radial-integral},
	\eqref{closure:lower-tail}, and \eqref{closure:upper-tail} prove
	\[
	\nu_j(0.5\le Dt\le5)>0.68,\qquad D^2I_j>0.59.
	\]
	For clarity, the corresponding simultaneous comparison is stated in a
	form applicable to other radius intervals. Put $W_j=1-m_j^2$,
	$\omega_j=b_j/D$, and choose $z_*$ satisfying $\omega_i\le z_*$
	for $i\ne j$. If $f$ is a lower bound for
	$u(1-u/(DA))/(D(1+\omega_j u)^2)$ on $[b,B_1]$, and
	$\nu_j(b\le Dt\le B_1)\ge p$, then \eqref{outer:eq:allocation} gives
	\begin{equation}\label{outer:eq:angular-coefficient}
		\frac{\Psi_j}{\gamma_j I_j}\ge
		p W_j\min_{u\in\{b,B_1\}}\frac{1+\omega_j u}{1+z_*u}
		\frac{1-e^{-4f}}4
	\end{equation}
	for $\gamma_j>0$. The linear fraction is monotone in $u$.
	This comparison uses $L_i/L_j=(1+tb_j)/(1+tb_i)$ and the
	lower bound on the measure of the selected interval. In the boundary
	annulus take $b=0.5$, $B_1=5$, $p=0.68$, and
	$z_*=\min(1,\sqrt{W_j}/(0.998D))$.
	For $l\le m_j\le h_1\le0.88$, use the upper bound
	$h_1/(0.998\cdot0.965)$ for $\omega_j$, and lower bound
	$(l-1/117)/1.003$ if $l\ge0.1$, or $-0.502/(0.965\cdot117)$
	when $l=0$. The minimum defining $f$ is at an endpoint, as follows
	by differentiating the rational function. The following table gives
	the lower bounds in \eqref{outer:eq:angular-coefficient}, using
	$D\le1.003$.
	\begin{table}[htbp]\centering\small
		\caption{Boundary-annulus angular coefficients.}\label{outer:tab:boundary-small}
		\begin{tabular}{@{}lr@{}}\toprule
			Range of $m_j$ & Lower coefficient\\\midrule
			$[0,0.1]$ & $0.02286$\\
			$[0.1,0.5]$ & $0.02208$\\
			$[0.5,0.75]$ & $0.02561$\\
			$[0.75,0.85]$ & $0.02299$\\
			$[0.85,0.88]$ & $0.01962$\\\bottomrule
		\end{tabular}
	\end{table}
	Each lower bound exceeds $2/A<0.0172$ by more than $0.002$.
	For an uncharged index with $m_j>0.88$, take $z_*=1$ and
	$\omega_j\ge0$. Since
	$f\ge5(1-5/(0.965\cdot116))/(36\cdot1.003)>0.13$,
	\eqref{outer:eq:angular-coefficient} gives at least $0.012W_j$.
	If every charged index has $m_j\le0.88$, the excess over the charges
	is therefore at least $0.001\sigma N/\|q\|_2^2$, using $I_j>0.58$ and
	$W_j>0.249N/\|q\|_2^2$. Since $\sigma>0.001\|q\|_2/N$ and $\|q\|_2\le N$,
	this is greater than $10^{-6}/N>P$.
	For a charged index with $m_j>0.88$, an additional residual coefficient
	of at least $0.0003$ before multiplication by $\gamma_j I_j$ suffices
	when $W_j\ge0.07$; no separate large uncharged index can then occur.
	The following calculation supplies the corresponding estimates.
	
	\subsubsection{\texorpdfstring{A single eligible radius $m>0.88$}{A single eligible radius m>0.88}}\label{cert:S.U.3-spike}
	
	Fix the distinguished index $j_0$ and set $Q=q_{j_0}$,
	$R=|Q|$, $m=R/\|q\|_2$, $W=1-m^2$. Let $T=\sum_{j\ne j_0}q_j$,
	$V=\sum_{j\ne j_0}r_j^2=W\|q\|_2^2$, and $U=|T|/\|q\|_2$.
	The symbol $Q$ here denotes the distinguished reciprocal, not the
	positive-curvature sum used in Appendix~\ref{cert:S.M}.
	The assumption $C_{j_0}>0$ gives $\delta R<1$, where $\delta=1-a$.
	Summing the second and third inequalities in \eqref{eq:disk} over the
	remaining indices gives
	\begin{equation}\label{outer:eq:dominant-disk}
		a\operatorname{Re}T\ge R-1,\qquad
		2a\operatorname{Re}T\ge N-1-hV,\qquad
		\|q\|_2\ge\frac{N-1}{2(U+W/(0.998m))}.
	\end{equation}
	Here the last bound uses $h\|q\|_2\le2/m$ and $a\ge0.998$.
	For a set $J_1\subset\{1,\ldots,N\}\setminus\{j_0\}$ put
	\[
	A_k(J_1)=\int_0^a w^k F_{J_1\cup\{j_0\}}(w)\,dw,\qquad
	T_{J_1}=T-\sum_{j\in J_1}q_j,
	\]
	and write $A_k=A_k(\varnothing)$. In particular
	\begin{equation}\label{outer:eq:dominant-primitive}
		|A_0-QA_1|=|J(a)|\le aP/n.
	\end{equation}
	For $|J_1|\le3$, the chord bound yields
	$|F_{J_1\cup\{j_0\}}(w)|\le e^{-(R-2.5)w/a}$, since each deleted
	modulus is at least $1/2$. Consequently, for $k_0=m-2.5/\|q\|_2$,
	\begin{equation}\label{outer:eq:dominant-moment}
		|A_k(J_1)|\le\frac{k!}{(k_0\|q\|_2)^{k+1}},\qquad k\ge0.
	\end{equation}
	The endpoint terms admit a uniform error allowance $10^{-12}$ in the
	normalized estimates below. Indeed, $N<(8+2/m)\|q\|_2<11\|q\|_2$,
	$R>0.88\|q\|_2$, $\|q\|_2>117$, and $P\le Re^{1-R}$ by the normalization.
	Even $11^3\|q\|_2^8e^{2.5-0.88\|q\|_2}<10^{-22}$; also
	$W\ge(N-1)/(4\|q\|_2^2)>0.249/\|q\|_2$. Explicit error formulas for smaller
	$N$ are given in Appendix~\ref{cert:S.G.10}.
	
	Integrating the ordinary differential identity for the product with
	$j_0$ and $J_1$ omitted gives the exact recurrence
	\begin{equation}\label{outer:eq:moment-recurrence}
		\begin{aligned}
			T_{J_1}A_k(J_1)={}&\mathbf1_{\{k=0\}}
			-a^k F_{J_1\cup\{j_0\}}(a)+kA_{k-1}(J_1)\\
			&-\sum_{i\notin J_1\cup\{j_0\}}q_i^2 A_{k+1}(J_1\cup\{i\}).
		\end{aligned}
	\end{equation}
	For $k=0$ the term with factor $k$ is absent. Equations
	\eqref{outer:eq:dominant-moment} and \eqref{outer:eq:moment-recurrence}
	give
	\begin{equation}\label{outer:eq:coarse-moments}
		\begin{aligned}
			|TA_0-1|&\le W/k_0^2+10^{-12},\\
			|T^2A_1-1|&\le(3/k_0^2+2\sqrt W/k_0^3+6W/k_0^4)W+10^{-12}.
		\end{aligned}
	\end{equation}
	For the second inequality apply \eqref{outer:eq:moment-recurrence} to
	$TA_1$ and to $T_{\{i\}}A_2(\{i\})$, and use
	$\sum_{i\ne j_0}r_i^2=V$, $r_i\le\sqrt V$.
	A sharper estimate, using the given upper bound $U$ on $|T|/\|q\|_2$,
	is
	\begin{equation}\label{outer:eq:sharp-moment}
		|T^2A_1-1|\le(k_0^{-2}+2U k_0^{-3})W+10^{-12}.
	\end{equation}
	Indeed, $T^2A_1=TA_0-TaF_{j_0}(a)-T\sum_{i\ne j_0}q_i^2 A_2(\{i\})$.
	The exact additive identity
	\begin{equation}\label{outer:eq:dominant-difference}
		Q-T=\frac{\sum_{i\ne j_0}q_i^2 A_2(\{i\})+aF_{j_0}(a)
			+QA_1-A_0}{A_1}
	\end{equation}
	follows from \eqref{outer:eq:moment-recurrence} at $k=1$.
	In conjunction with \eqref{outer:eq:sharp-moment} it bounds $|Q-T|$
	by $\kappa W\|q\|_2$, provided the denominator in the following
	recurrence is positive.
	
	For an interval $W\in[w_0,w_1]$, put
	$p=\sqrt{1-w_1}$, $q=\sqrt{1-w_0}$ and start with $H_0=117$,
	a lower bound for $\|q\|_2$. Repeat the following update three times.
	For the current lower bound $H_0$ set $k=p-2.5/H_0$ and take
	\begin{equation}\label{outer:eq:coarse-U}
		U_0=\frac{q[1+(3/k^2+2\sqrt{w_1}/k^3+6w_1/k^4)w_1]}
		{1-w_1/k^2}+10^{-10}.
	\end{equation}
	This follows by comparing $QA_1$ and $A_0$ in
	\eqref{outer:eq:dominant-primitive} using \eqref{outer:eq:coarse-moments}.
	If $w_1\le0.075$, repeat three times the refinement
	\begin{equation}\label{outer:eq:kappa-update}
		\begin{aligned}
			\kappa&=\frac{2U_0^2/k^3+10^{-10}}{1-(1/k^2+2U_0/k^3)w_1},\\
			U_0&\leftarrow\min(U_0,q+\kappa w_1+10^{-10}),
		\end{aligned}
	\end{equation}
	recomputing $\kappa$ once more with the last $U_0$. Finally use
	\begin{equation}\label{outer:eq:dominant-update}
		H_0\leftarrow\max\left(H_0,\frac{999}{2(U_0+w_1/(0.998p))}\right).
	\end{equation}
	Only positive denominators are used. Equation \eqref{outer:eq:dominant-update}
	is \eqref{outer:eq:dominant-disk}; the initial bound and every update are
	valid separately. In later certificates the numerical lower bound on $a$
	and $N-1$ replace $0.998$ and $999$.
	
	For $0.07\le W\le0.2256$, take
	\[
	d=\sqrt{1-8/(0.998H_0)},\quad z=\frac q{0.998d},\quad
	z_*=\frac{\sqrt{w_1}}{0.998d},\quad z_{\min}=\frac{p-1/H_0}{1.003},
	\]
	and
	\[
	f=\frac1{1.003}\min_{u\in\{0.5,5\}}
	\frac{u(1-u/(0.998H_0d))}{(1+zu)^2}.
	\]
	Using \eqref{outer:eq:angular-coefficient} with $W_j\ge w_0$ gives
	Table~\ref{outer:tab:boundary-medium}; the charge upper bound is
	$2/(0.998H_0)$.
	\begin{table}[htbp]\centering\small
		\caption{Boundary-annulus comparisons for $0.07\le W\le0.2256$.}
		\label{outer:tab:boundary-medium}
		\begin{tabular}{@{}lrr@{}}\toprule
			Range of $W$ & Angular lower bound & Charge upper bound\\\midrule
			$[0.07,0.08]$ & $0.00663$ & $0.00613$\\
			$[0.08,0.09]$ & $0.00755$ & $0.00649$\\
			$[0.09,0.105]$ & $0.00841$ & $0.00709$\\
			$[0.105,0.125]$ & $0.00971$ & $0.00800$\\
			$[0.125,0.15]$ & $0.01142$ & $0.00934$\\
			$[0.15,0.175]$ & $0.01359$ & $0.01094$\\
			$[0.175,0.2]$ & $0.01572$ & $0.01293$\\
			$[0.2,0.2256]$ & $0.01776$ & $0.01552$\\\bottomrule
		\end{tabular}
	\end{table}
	Together with Table~\ref{outer:tab:boundary-small}, the comparisons
	cover all charged indices when $W\ge0.07$.
	
	\subsubsection{\texorpdfstring{Exact single-factor loss for $0.01\le W\le0.07$}{Exact single-factor loss for 0.01<= W<=0.07}}
	\label{cert:S.U.3-single-loss}
	
	In this interval we compare the loss caused by the distinguished factor
	with the sum of all radial charges. For brevity write
	$\gamma_Q=\gamma_{j_0}$ and $\gamma_{\rm rest}=\sum_{j\ne j_0}\gamma_j$.
	Equations \eqref{outer:eq:dominant-disk}, \eqref{outer:eq:dominant-difference}
	and \eqref{outer:eq:kappa-update} give
	\[
	\begin{aligned}
		\gamma_{\rm rest}&=\frac{1-R+a\operatorname{Re}T}{a\|q\|_2}
		\le 1/A+\kappa W+10^{-10},\\
		\gamma_Q&\ge g:=2p-3/H_0-\kappa w_1-10^{-10},\\
		m-\operatorname{Re}(Q/\|q\|_2)&\le\Delta:=2/H_0+\kappa w_1+10^{-10}.
	\end{aligned}
	\]
	For $i\ne j_0$, the difference of the two squared factors in
	\eqref{outer:eq:square-gap} gives the exact-factor lower bound
	\begin{equation}\label{outer:eq:single-factor}
		t(L_i(t)-|\widetilde F_i(t)|)\ge
		\frac{2\gamma_Q t^2(1-t/A)L_{ij_0}(t)}
		{1+b_{j_0}t+|1-tQ/\|q\|_2|}.
	\end{equation}
	The denominator is bounded by $(2.003+\sqrt{2\Delta})\max(1,t)$:
	use $|1-tQ/\|q\|_2|^2=(1-mt)^2+2t(m-\operatorname{Re}(Q/\|q\|_2))$.
	For $t\le8$, a logarithmic lower bound for the two-deletion product is
	$L_{ij_0}(t)\ge e^{-ct-\alpha t^2}$, where
	\[
	c=\frac{q+\sqrt{w_1}}{0.998},\qquad
	\alpha=\frac{w_1}{2\cdot0.998^2(1-8\cdot0.502/H_0)}.
	\]
	Indeed $R\le N/2$ by \eqref{eq:peak},
	$\sum_{i\ne j_0}b_i^2\le W/a^2$, and $b_i\ge-0.502/\|q\|_2$.
	Integrating \eqref{outer:eq:single-factor} on $[0,8]$ and multiplying
	by the weights $m_i^2$ gives $\Psi\ge\gamma_Q w_0 K$, with
	\begin{equation}\label{outer:eq:single-gain}
		\begin{aligned}
			K={}&\frac{2(1-8/(0.998H_0))}{2.003+\sqrt{2\Delta}}\\
			&\times\left[\frac{2-(2+c)e^{-c}}{c^3}
			-\alpha\left(\frac15+\frac6{c^4}\right)
			-\frac{e^{-8c}(8c+1)}{c^2}\right].
		\end{aligned}
	\end{equation}
	For the formula, integrate $t^2 e^{-ct}/\max(1,t)$ on $[0,\infty)$,
	use $e^{-\alpha t^2}\ge1-\alpha t^2$, and subtract the tail after $8$.
	On the other hand, with $d_*=p-1/H_0$,
	$I_{j_0}\le1/d_*^2$, and for $i\ne j_0$,
	\[
	L_i(t)\le(1+b_{j_0}t)e^{-(b_{j_0}+b_i)t},\qquad
	I_i\le b^{-2}+2.01b^{-3},\quad b=d_*-0.502/H_0.
	\]
	By $(C_i)_+\le2\gamma_i/A$, the total charge after division by
	$\gamma_Q$ is at most
	\begin{equation}\label{outer:eq:single-charge}
		\frac{2}{0.998H_0}\left[\frac1{d_*^2}
		+\left(\frac1{b^2}+\frac{2.01}{b^3}\right)
		\frac{1/(0.998H_0)+\kappa w_1+10^{-10}}g\right].
	\end{equation}
	Equations \eqref{outer:eq:dominant-update}, \eqref{outer:eq:single-gain}
	and \eqref{outer:eq:single-charge} give Table~\ref{outer:tab:single-loss}.
	\begin{table}[htbp]\centering\small
		\caption{The exact single-factor comparison.}\label{outer:tab:single-loss}
		\begin{tabular}{@{}lrr@{}}\toprule
			Range of $W$ & Lower bound for $\Psi/\gamma_Q$ & Upper total charge$/\gamma_Q$\\\midrule
			$[0.01,0.014]$ & $0.00584$ & $0.00449$\\
			$[0.014,0.024]$ & $0.00714$ & $0.00491$\\
			$[0.024,0.04]$ & $0.01023$ & $0.00588$\\
			$[0.04,0.055]$ & $0.01459$ & $0.00760$\\
			$[0.055,0.07]$ & $0.01684$ & $0.01194$\\\bottomrule
		\end{tabular}
	\end{table}
	Here $g>1.49$ in every row, so the positive differences in the table
	exceed $P$ after multiplication by $\gamma_Q$.
	
	\subsubsection{\texorpdfstring{The range $W\le0.01$}{The range W<=0.01}}\label{cert:S.U.3-small-rest}
	
	Apply \eqref{outer:eq:coarse-U}--\eqref{outer:eq:dominant-update} on
	$[0,0.01]$. The resulting bounds are $\|q\|_2>483$, $U<1.023$,
	$\kappa<2.23$, $k_0>0.9897$ and
	$\operatorname{Re}(T/\|q\|_2)>0.9908$. Also
	$|T^2A_1-1|<0.0315$ by \eqref{outer:eq:sharp-moment}.
	For $i\ne j_0$ with $r_i\le4$, put $T_i=T-q_i$; then
	$|T_i|>0.982\|q\|_2$. Successive applications of
	\eqref{outer:eq:moment-recurrence} give
	\[
	\left|A_1(\{i\})-T_i^{-2}\right|\le3.19W/\|q\|_2^2,
	\qquad
	\left|A_2(\{i\})-2T_i^{-3}\right|\le13.0W/\|q\|_2^3.
	\]
	The constants are obtained from
	$k_0^{-2}/0.982^2+2k_0^{-3}/0.982$ and
	$(2\cdot3.19+6k_0^{-4})/0.982$, respectively. Since
	$|q_i/T|\le4/(0.9908\cdot483)$ and $|T^2A_1|>0.9685$,
	\begin{equation}\label{outer:eq:ratio-bound}
		\left|\frac{\|q\|_2 A_2(\{i\})}{A_1}-\frac{2\|q\|_2}{T}\right|<0.27.
	\end{equation}
	Indeed an upper bound is
	\[
	\frac{2[(1-4/(0.9908\cdot483))^{-3}-1+0.0315]}{0.9908\cdot0.9685}
	+\frac{13\cdot0.01\cdot1.023^2}{0.9685}<0.260.
	\]
	
	Partition the remaining indices into $S=\{i\ne j_0:r_i\le4\}$ and
	$S^c=\{i\ne j_0:r_i>4\}$. Write
	\[
	g_i=r_i-1+a\operatorname{Re}q_i,\quad
	\mathcal G_S=\sum_{i\in S}g_i,\quad
	V_S=\sum_{i\in S}r_i^2,\quad Y_S=\sum_{i\in S}(\operatorname{Im}q_i)^2,
	\]
	with analogous definitions on $S^c$, and put
	$\mathcal G=\sum_{i\ne j_0}g_i$. By \eqref{eq:disk},
	$a^2Y_S\le8\mathcal G_S$, so $Y_S\le8.04\mathcal G_S$.
	The bounds on $T$ imply $2\operatorname{Re}(\|q\|_2/T)>1.89$,
	$|\operatorname{Im}(2\|q\|_2/T)|<0.53$, and $|2\|q\|_2/T|<2.02$.
	Using \eqref{outer:eq:ratio-bound}, we obtain
	\[
	\begin{aligned}
		\operatorname{Re}\sum_{i\in S}\frac{q_i^2 A_2(\{i\})}{A_1}
		&\ge\frac{1.62 V_S-4.04Y_S-1.06\sqrt{V_SY_S}}{\|q\|_2}\\
		&\ge1.52V_S/\|q\|_2-0.115\mathcal G_S.
	\end{aligned}
	\]
	For the last line use $1.06\sqrt{xy}\le0.1x+2.809y$.
	On $S^c$, the disk and $\delta R<1$ give
	$g_i\ge(0.75-0.1/\sqrt{0.99})r_i>0.649r_i$.
	The absolute coefficient $|\|q\|_2 A_2(\{i\})/A_1|\le2.23$ follows from
	\eqref{outer:eq:dominant-moment} and \eqref{outer:eq:sharp-moment}.
	Consequently the adverse contribution on $S^c$ is bounded by
	$0.345\mathcal G_{S^c}$ and $V_{S^c}/\|q\|_2\le0.155\mathcal G_{S^c}$.
	Adding the two groups in \eqref{outer:eq:dominant-difference} yields
	\begin{equation}\label{outer:eq:signed-dominant-closure}
		\mathcal G+\operatorname{Re}(Q-T)
		\ge1.5V/\|q\|_2+0.40\mathcal G-10^{-12}.
	\end{equation}
	The normalization implies the exact inequality
	\begin{equation}\label{outer:eq:dominant-slack}
		\mathcal G+\operatorname{Re}(Q-T)+\delta\operatorname{Re}T\le1,
	\end{equation}
	since its left side equals $1-R+\operatorname{Re}Q$.
	Combining \eqref{outer:eq:signed-dominant-closure} and
	\eqref{outer:eq:dominant-slack} gives $V<0.668\|q\|_2$, $\delta\|q\|_2<1.01$,
	$\operatorname{Re}T\ge(N-2.35)/2$, and $|Q-T|<1.49$. It follows that
	$R\ge(N-5.34)/2$ and
	\[
	\begin{gathered}
		X:=\sum_{i\ne j_0}(r_i-\ell)\le3.17,
		\quad \max_{i\ne j_0}r_i<3.68,\\
		\sum_{i\ne j_0}(r_i^2-\ell^2)\le X(X+2\ell)<13.3.
	\end{gathered}
	\]
	In particular \eqref{outer:eq:ratio-bound} applies to every remaining
	index. Put $B=\sum_{i\ne j_0}q_i^2$; then
	\begin{equation}\label{outer:eq:dominant-centering-error}
		|Q-T-2B/T|<0.181.
	\end{equation}
	The disk in the form
	$\operatorname{Re}q_i\ge\ell-h(r_i^2-\ell^2)/(2a)$ gives
	$\operatorname{Re}T\ge(N-1)\ell-0.029$ and
	$\sum_{i\ne j_0}|q_i-\ell|^2<13.34$. The signed centering identity is
	\begin{equation}\label{outer:eq:signed-centering}
		B-\ell T=\ell[T-(N-1)\ell]+\sum_{i\ne j_0}(q_i-\ell)^2.
	\end{equation}
	If $\operatorname{Re}T\ge(N-1)\ell-\varepsilon_0\ge0$ and
	$|T|\ge T_0>0$, then
	\eqref{outer:eq:signed-centering} gives
	\begin{equation}\label{outer:eq:centering-lower}
		\operatorname{Re}(B/T)\ge\ell-
		\frac{\ell\varepsilon_0+\sum_{i\ne j_0}|q_i-\ell|^2}{T_0}.
	\end{equation}
	Here $\operatorname{Im}(T-(N-1)\ell)=\operatorname{Im}T$ was used to
	bound the real part of the first quotient. In the present range
	\eqref{outer:eq:centering-lower} gives $\operatorname{Re}(B/T)\ge\ell-0.029$.
	Together with \eqref{outer:eq:dominant-centering-error}, this implies
	\[
	R\ge\operatorname{Re}Q\ge (N-1)\ell-0.029+2\ell-0.058-0.181>N\ell,
	\]
	contrary to $R\le aN\ell$ from \eqref{eq:peak}.
	The coefficient tables in Appendix~\ref{cert:S.U.3} are generated by
	\TZfile{arithmetic/large_tables.py}{\texttt{large\_tables.py}}, with outward rational endpoints in
	\TZfile{arithmetic/large-tables.tsv}{\texttt{large-tables.tsv}}.
	\FloatBarrier

	\section{The middle annulus}\label{cert:S.M}
	
	\noindent\textit{Certificate family M.}
	The middle-annulus verification supports Step~4 of
	Lemma~\ref{lem:degrees} for $250\le N\le1400$. Three degree bands
	cover $0.1\le a\le0.5$, and four adjoining bands extend the
	verification to $a=0.925$ where required. For each of the 4,038
	slabs the archive index identifies the coordinates, checker, transcript
	line, exit status, interval arguments, and integration and subdivision
	parameters. For the last 57 slabs it also records the exact witness
	inputs and executable settings. The covers include all shared faces.
	
	\subsection{Integral tests on the middle annulus}\label{cert:S.M.1}
	
	We assume \eqref{eq:overview-level} and use
	\eqref{outer:eq:notation}--\eqref{outer:eq:products}. In the original
	coordinate chart the variable $b=N^{-1/2}$ represents the degree,
	so $\|q\|_2=1/(b\sqrt y)$, $A=a\|q\|_2$, and $y=1-a^2D^2$.
	Define
	\begin{equation}\label{mid:eq:curvature}
		\mathcal Q=\sum_{j=1}^N(C_j)_+,\qquad
		K=D^2-1+\mathcal Q=\sum_{j=1}^N(C_j)_-.
	\end{equation}
	Here $(v)_-=(-v)_+$. In particular $0\le\mathcal Q\le1$ and
	$\mathcal Q\ge1-D^2$. The archive calls the positive-curvature sum
	\texttt{Q}. The initial middle range is $0.1\le a\le0.5$.
	The tail estimate in Step~3 of this subsection excludes $D\ge9/5$
	throughout this initial range. The outer extension is described below.
	The checker may extend the subdivision to $D=1.9$.
	
	\step{1. Reflection and support bounds.}
	Let $\Lambda=\log(1+N(1-a))$ (the field \texttt{M} in the certificate), so $\sum_{j=1}^N\log\rho_j\ge \Lambda$, where
	$\rho_j=|a+hq_j|$, by \eqref{eq:input-reflected-product}.
	The disk implies $\gamma_j\ge A(C_j)_+/2$, and
	\begin{equation}\label{mid:eq:reflected-curvature}
		\rho_j^2=1-hA^2 C_j+2hA\gamma_j,\qquad
		\log\rho_j\le(1+a)A\gamma_j.
	\end{equation}
	For the logarithmic bound in \eqref{mid:eq:reflected-curvature}, apply
	the scalar radial-boundary argument used in the proof of
	\eqref{r0:eq:drift}: along the ray through $q_j$, let $r_{0,j}$
	be the radius of the boundary point, so $|a+h r_{0,j}q_j/r_j|=1$.
	Then $\log\rho_j\le h(r_j-r_{0,j})\le(1+a)g_j$, where
	$g_j=r_j-1+a\operatorname{Re}q_j=A\gamma_j$.
	Summing the logarithmic upper bound in \eqref{mid:eq:reflected-curvature}, and alternatively using
	$\log\rho_j\le(\rho_j^2-1)/2$ in \eqref{mid:eq:reflected-curvature},
	gives
	\begin{equation}\label{mid:eq:drift}
		\sigma\ge\max\left\{\frac{A\mathcal Q}2,
		\frac A2(1-D^2)+\frac{\Lambda}{hA},\frac{\Lambda}{(1+a)A}\right\}.
	\end{equation}
	For $C_j>0$, equation \eqref{outer:eq:signed-coefficient} gives
	$m_j\le v_*:=1/((1-a)\|q\|_2)$ and $b_j\le v_*$. Since
	$b_j^2-(1/\|q\|_2+ab_j)^2=-C_j\le K$, every positive $b_j$ is at most
	\begin{equation}\label{mid:eq:support}
		b_*:=\min\left(D,\frac{a/\|q\|_2+\sqrt{\|q\|_2^{-2}+hK}}h\right).
	\end{equation}
	Thus $m_j\le R:=\min(1,1/\|q\|_2+ab_*)$. In the following estimates,
	$u=t/A$, $B=1-ua\ell$, and $b_+=\min(b_*,v_*)$.
	The bound $1+tb_j\ge B$ holds on $0\le t\le A$.
	
	\step{2. Radial product.}
	The identity $\log L(t)=-\sum_{j=1}^N\phi(tb_j)$ and the elementary
	inequalities
	\[
	\frac{v^2}{2(1+2v/3)}\le\phi(v)
	\le\frac{v^2}{2\min(1,1+v)},\qquad v>-1,
	\]
	give, together with \eqref{eq:scaled-log-derivative},
	\begin{equation}\label{mid:eq:radial-envelope}
		e^{-D^2t^2/(2B)}\le L(t)\le
		\min\left\{(1+Dt)e^{-Dt},e^{-D^2t^2/[2(1+2b_*t/3)]}\right\}.
	\end{equation}
	The first scalar inequality follows from Jensen in the integral
	representation of $\phi$; the second follows by bounding the denominator
	of the integrand below. Write $L_l(t)$ and $L_u(t)$ for the lower and
	upper functions in \eqref{mid:eq:radial-envelope}, respectively.
	In particular $P=L(A)$.
	
	\step{3. Bounds for deleted products.}
	By \eqref{outer:eq:deleted-envelopes} and its Gaussian proof,
	\[
	|\widetilde F_i(t)|\le
	\min\left\{\frac{L(t)}B,
	e^{t(-\sigma+t/2)+\min(1/2,tR)}\right\}.
	\]
	Set
	\[
	k=\frac{At(1-u)}{2(1+b_+t)^2},\qquad
	g=\frac{\sigma t(1-u)}{(1+b_*t)^2}.
	\]
	By \eqref{outer:eq:square-gap} and \eqref{outer:eq:signed-coefficient},
	we also have
	\[
	|\widetilde F_i(t)|\le\frac{L(t)}B
	e^{-k(\mathcal Q-v_*^2)_+}.
	\]
	The reflection estimate \eqref{inn:eq:reflection-chord}, with the
	angular loss retained, gives the alternative upper bound
	\begin{equation}\label{mid:eq:reflected-deletion}
		|\widetilde F_i(t)|\le
		e^{a\ell u-8Mu^2/9-k(\mathcal Q-v_*^2)_+}.
	\end{equation}
	The full-product version has exponent $-8Mu^2/9-k\mathcal Q$.
	For the weighted sum $M(t)$ from Section~\ref{sec:large-degrees},
	put
	\[
	\overline V(t)=\min\left(1,y+\frac{a^2(1-u)^2D^2}{B}\right),
	\qquad \underline V(t)=y+\frac{a^2(1-u)^2D^2}{1+b_*t}.
	\]
	Equation \eqref{outer:eq:weighted} gives
	$\underline V(t)\le V(t)\le\overline V(t)$. A simultaneous
	upper bound for $M(t)$ is
	\begin{equation}\label{mid:eq:weighted-deletion}
		\begin{aligned}
			M(t)\le L_u(t)\Bigg[\overline V(t)-\max\Bigg\{
			&\left(\underline V(t)-\frac{v_*^2}{B}\right)_+
			(1-e^{-k\mathcal Q}),\\
			&\frac{1-R^2}{1+b_*t}(1-e^{-g})\Bigg\}\Bigg]_+.
		\end{aligned}
	\end{equation}
	For the first angular term apply the convex deletion inequality
	\eqref{outer:eq:jensen-loss} with weights $(C_j)_+/\mathcal Q$.
	For an index in the positive support the omitted normalized radius
	contributes at most $v_*^2/B$. The second term uses the weights
	$\gamma_j/\sigma$ and the remaining squared radius at least $1-R^2$.
	Alternatively, apply convexity with weights $\gamma_j/\sigma$ to the reflected
	factor in \eqref{mid:eq:reflected-deletion}; the upper multiplier is
	then $1-(1-R^2)(1-e^{-g})$, since no radial denominator occurs.
	
	For $D\ge1.8$, $M(t)\le L(t)\le(1+1.8t)e^{-1.8t}$.
	The radial tail on $[A,\infty)$ dominates $aP$, by
	\eqref{drift:eq:drift-tails}, because $3/1.8^2>a$ on the initial
	range. Thus $aP+\int_0^A tM(t)\,dt\le3/1.8^2$.
	For $N\ge40$ the independent reflected endpoint
	$(1+N/2)^{-8/9}<1-3/1.8^2$ completes the exclusion.
	
	\step{4. First-moment tests and the centroid split.}
	A strict upper bound below one for
	\begin{equation}\label{mid:eq:absolute-test}
		|\widetilde F(A)|+aP+\int_0^A tM(t)\,dt
	\end{equation}
	contradicts \eqref{outer:eq:necessary}. The verifier may split at a
	fixed $c_0$ into $\operatorname{Re}G\le ac_0$ and
	$\operatorname{Re}G>ac_0$. In the first branch, the scalar identity
	\[
	r^{-2}-1+2(r-1)=\frac{(r-1)^2(2r+1)}{r^2}
	\]
	and $r\ge\ell$ give
	$\E r^{-2}-1\le(1+a)(3+a)A^2D^2/N$.
	Substitution in \eqref{outer:eq:centroid-inverse} yields
	\begin{equation}\label{mid:eq:centroid-deficit}
		\E(1-|\zeta|^2)\ge
		a^2\left[1-2c_0-\frac{(1+a)(3+a)D^2}{y}\right].
	\end{equation}
	Weighted Cauchy--Schwarz gives
	$\E|1-aq|\le1-\ell\E(1-|\zeta|^2)/2$.
	If $B_0$ is a certified lower bound in \eqref{mid:eq:centroid-deficit},
	put $\Lambda_0=N\ell B_0/2$. Equation \eqref{outer:eq:chord-decay}
	gives the new deleted envelope $e^{u(1-\Lambda_0)}$ and the endpoint
	bound $e^{-\Lambda_0}$.
	
	In the second branch, the mean real part of the unmarked zeros is at
	least $a(c_0-1/N)$ (for the positive split constants used in the code).
	At $b_0=2a(c_0-1/N)$, the arithmetic--geometric mean inequality for
	the squared distances gives $\prod_{i=1}^N|b_0-z_i|\le1$.
	Consequently \eqref{mid:eq:absolute-test} is valid on the shortened
	interval $0\le t\le A(1-b_0/a)$, with primitive contribution at most
	$a(1-b_0/a)P$. A longer interval with the same distance-product bound
	is also admissible. For $N\ge10000$ the coarse verifier uses
	$1-b_0/a=1-2c_0+1/512$.
	
	\step{5. Signed and centered tests.}
	By \eqref{outer:eq:signed-loss}, the signed comparison is
	$\Psi\le aP+\sum_{j=1}^NC_j I_j$. To bound
	$\Psi-\sum_{j=1}^NC_jI_j$ below, use the larger of the two lower
	angular terms in \eqref{mid:eq:weighted-deletion} and add the
	signed curvature lower bound
	\begin{equation}\label{mid:eq:curvature-lower}
		\sum_{j=1}^N\frac{-C_j}{1+tb_j}
		\ge-\frac{\mathcal Q}B+\frac K{1+b_*t}.
	\end{equation}
	Multiply by $tL(t)$, using both endpoints $L_l,L_u$ of
	\eqref{mid:eq:radial-envelope} according to the sign of the coefficient,
	and integrate. A lower bound strictly greater than $aP$ excludes the
	box. When $\mathcal Q$ is small, retain a fraction $\theta$ of the
	second angular term in \eqref{mid:eq:weighted-deletion} and bound
	its remaining first angular term combined with curvature by
	\[
	\mathcal Q\left[\frac{(1-\theta)v k}{1+k\mathcal Q}-\frac1B\right]
	+\frac K{1+b_*t},
	\]
	where $v=(\underline V-v_*^2/B)_+$ and $0\le\theta\le1$.
	This uses $1-e^{-u}\ge u/(1+u)$.
	
	The centered tests in \TZfile{degrees/root/nov26/verify/joint.cpp}{\texttt{joint.cpp}} and
	\TZfile{degrees/root/nov26/verify/small.cpp}{\texttt{small.cpp}} use
	$t\widetilde F_i(t)=t\widetilde F(t)+t^2\widehat q_i\widetilde F_i(t)$.
	The term containing $\widetilde F$ is centered against its primitive
	\eqref{outer:eq:primitive}; the remainder is bounded by
	$R\int_0^A t^2\max_i|\widetilde F_i(t)|\,dt$.
	The variant in \TZfile{degrees/root/nov26/verify/exact.cpp}{\texttt{exact.cpp}} uses, for $cR<1$,
	\begin{equation}\label{mid:eq:centered-deletion}
		t\widetilde F_i(t)=
		\frac{c\widetilde F(t)+(t-c)\widetilde F_i(t)}{1-c\widehat q_i}.
	\end{equation}
	Expanding $(1/\|q\|_2+ab_i)^3$ gives
	\begin{equation}\label{mid:eq:third-basic}
		\sum_{i=1}^N m_i^3\le
		\min\left(R,\frac{1+2a^2D^2}{\|q\|_2}+a^3b_*D^2\right).
	\end{equation}
	Thus the increase in the weighted deleted bound due to division by
	$|1-c\widehat q_i|$ is at most
	$c(\sum_i m_i^3)/(1-cR)$ times $\max_i|\widetilde F_i(t)|$.
	The primitive coefficient is bounded by one plus the same prefactor.
	
	\step{6. Additional determinant and drift restrictions.}
	The programs \TZfile{degrees/root/nov26/verify/small.cpp}{\texttt{small.cpp}} and \TZfile{degrees/root/nov26/verify/exact.cpp}{\texttt{exact.cpp}}
	use the reciprocal distances of the unmarked zeros. In the notation
	of Section~\ref{sec:notation}, $|d_i|\ge\ell$ and
	$|d_i|+a\operatorname{Re}d_i\ge1$. Therefore
	\[
	\prod_{i=1}^N\frac{|d_i|}{\ell}
	\ge1+\sum_{i=1}^N\left(\frac{|d_i|}{\ell}-1\right)
	\ge1+aN\left(1-\frac{1+a}2 x\right),
	\]
	where the trace identity in \eqref{eq:overview-trace-product} was used.
	Since $x\le1$ and $P=n\prod_{i=1}^N|d_i|$,
	\[
	P\ge n(1+a)^{-N}[1+aN(1-a)/2].
	\]
	The Jensen bound $\sum_i\rho_i^2\ge N e^{2\Lambda/N}$ also improves
	\eqref{mid:eq:drift}; the code uses the degree-four lower Taylor
	polynomial of the exponential. On the support $C_i<0$,
	\[
	A^2(-C_i)=((1-a)r_i-1)((1+a)r_i-1),\qquad
	A\gamma_i\ge(1-a)r_i-1.
	\]
	If $r_{\max}$ bounds the moduli, summation yields the additional
	restriction
	\[
	\sigma\ge A\left[\frac{\mathcal Q}2+
	\frac{K}{(1+a)r_{\max}-1}\right].
	\]
	By \eqref{eq:ref}, the reflected lower bound $\Lambda$ can be increased to
	\begin{equation}\label{mid:eq:strong-reflection}
		\Lambda=\log[1+Nh(1-a/2)],
	\end{equation}
	since $x\le1$.
	
	\step{7. Arithmetic and subdivision.}
	The root boxes and their subdivisions are closed continuous intervals.
	The integration endpoints are $u_j=(j/\texttt{panels})^2$; the weight
	$t\,dt$ is integrated exactly before multiplying by the factor enclosure.
	The exponential table uses the dyadic arguments $x=k/256$ and the
	bounds
	\[
	(1-x/m)^m\le e^{-x}\le(1+x/m)^{-m},\qquad m=2^{20},\quad 0\le x\le72.
	\]
	For $x>72$, use zero as the lower endpoint and $e^{-72}$ as the upper
	endpoint. Each binary64 arithmetic endpoint $x$ is widened by
	$2\cdot10^{-15}|x|+10^{-80}$, without fast-math or contraction.
	Square roots use correctly rounded arithmetic; division across zero
	aborts. The transcripts record each root slab, the number of visited
	nodes, the exclusion categories, and unresolved boxes. A degree strip
	is accepted only when every required slab returns exit code zero and
	zero unresolved leaves. No sample grid of polynomial zeros is used.
	
	\step{8. Joint reflection and chord bound.}
	The extra test in \TZfile{degrees/root/nov26/verify/dualc.cpp}{\texttt{dualc.cpp}} uses the identity
	\begin{equation}\label{mid:eq:dual-factor}
		|1-auq|^2+\frac uh|a+hq|^2
		=\left(1+\frac{a^2u}h\right)(1+hu r^2),\qquad r=|q|.
	\end{equation}
	For $u>0$ and $\lambda=ku/h$, $k>0$, weighted
	arithmetic--geometric mean in \eqref{mid:eq:dual-factor} gives
	\begin{equation}\label{mid:eq:dual-log}
		\begin{aligned}
			\log|1-auq|+\lambda\log|a+hq|
			&\le\frac{1+\lambda}{2}\log\frac{(1+a^2u/h)(1+hu r^2)}{1+\lambda}
			+\frac\lambda2\log k.
		\end{aligned}
	\end{equation}
	The value at $u=0$ is understood by continuity; the verifier may
	choose the positive constants $k$ independently on each panel.
	By \eqref{mid:eq:support} and Lemma~\ref{lem:peak},
	$r_{\max}\le\min(1+Ab_*,aN/(1+a))$.
	
	For $c=hu$, set $f(r)=\log(1+cr^2)$ and $C=c/(1+c)$.
	Applying $\log(1+v)\le v-v^2/[2(1+v_+)]$ at $v=C(r^2-1)$ gives
	\begin{equation}\label{mid:eq:dual-quadratic}
		f(r)\le f(1)+2C(r-1)+K(r)(r-1)^2,
		\quad K(r)=C\left[1-\frac c2\frac{(1+r)^2}{\max(1+c,1+cr^2)}\right].
	\end{equation}
	A lower bound for the fraction in \eqref{mid:eq:dual-quadratic} on
	$[\ell,r_{\max}]$ is
	\[
	g=\min\left(\frac{(1+\ell)^2}{1+c},
	\frac{(1+r_{\max})^2}{1+cr_{\max}^2}\right).
	\]
	It is increasing up to $r=1$ and has at most one interior maximum
	for $r\ge1$. On $r\ge r_0=(1-a)^{-1}$, use the smaller endpoint
	value on $[r_0,r_{\max}]$ if the interval is nonempty.
	Set $K_l=(C(1-cg/2))_+$ and let $K_t$ be the corresponding bound
	on the tail; $0\le K_t\le K_l$. Then
	\[
	\begin{aligned}
		f(r)\le{}& f(1)+2C(r-1)+K_l(r-1)^2\\
		&-(K_l-K_t)[(r-1)^2-a^2r^2]_+.
	\end{aligned}
	\]
	In the full sum the linear terms cancel and the two quadratic sums
	are $A^2D^2$ and $A^2K$, respectively. For a deleted factor, discard
	its nonnegative upper quadratic contribution and maximize
	\[
	-s_0(r-1)+\lambda\log(a+hr),\qquad s_0=(1+\lambda)C.
	\]
	The maximum on $r>-a/h$ is
	$s_0(1+a/h)-\lambda+\lambda\log(h\lambda/s_0)$,
	attained at $r=\lambda/s_0-a/h$. The ratio in the logarithm equals
	$k(1+c)/(h(1+\lambda))$. The reflected contribution is at most
	$-\lambda \Lambda$, and the constant part of \eqref{mid:eq:dual-log}
	can be evaluated without subtracting nearly equal numbers using
	\[
	\frac{(1+a^2u/h)(1+hu)}{1+\lambda}-1
	=\frac{u(a^2/h+h+a^2u-k/h)}{1+\lambda}.
	\]
	The checker inserts the full and deleted envelopes in
	\eqref{mid:eq:absolute-test}. The a priori chord bounds are $1$ for
	the full product and $1+a$ for a deleted product, so a finite cap is
	safe. To evaluate logarithms, write $x=2^j v$ with $1\le v<2$,
	$z=(v-1)/(v+1)$, and use $2\sum_{i=0}^{11}z^{2i+1}/(2i+1)$.
	The absolute remainder is at most
	$2/[25\cdot3^{25}(1-1/9)]$; the rounding allowance also covers the
	stored enclosure of $\log2$.
	
	For $a>0.5$, $y=N/\|q\|_2^2\ge1/N$. When $D\ge1.9$ and $a\le0.8$,
	the radial-tail subtraction in Step~3 applies with $1.9$ in place of
	$1.8$, because $3/1.9^2>0.8$. On the specified outer degree bands
	$M\ge\log(1+300/5)$. For $a\ge0.8$, feasibility gives
	$D<1/a\le1.25$. This justifies the outer extensions of the initial
	parameter runs.
	
	\step{9. A second coordinate chart.}
	For the large-radius transition, the checker may use a box for
	$\sqrt y$ instead of $D$, with $D=\sqrt{1-y}/a$. Let
	$R_0=aN/(1+a)$, the bound in Lemma~\ref{lem:peak}.
	Averaging $(r_j-\ell)(R_0-r_j)\ge0$ gives
	\begin{equation}\label{mid:eq:coordinate-cuts}
		s\le\ell+(1-\ell)R_0=\ell+N(a\ell)^2,
		\quad y\ge\frac1{\ell+N(a\ell)^2},\quad h\mathcal Q\le y,
		\quad b_*\le\frac{R_0-1}A.
	\end{equation}
	For the third bound use $A^2(C_j)_+\le a^2/h$, by completing the
	square in $2r_j-1-hr_j^2$. The intersections in
	\eqref{mid:eq:coordinate-cuts} preserve every feasible configuration.
	The selected runs use physical $D$ boxes; the two programs used on the
	last 57 slabs are recorded separately with their parameters.
	
	\step{10. Single-deletion angular loss.}
	The additional test in \TZfile{degrees/root/nov26/verify/charged.cpp}{\texttt{charged.cpp}} uses
	\begin{equation}\label{mid:eq:maximum-charge}
		A^2(C_i)_+=(2r_i-1-hr_i^2)_+\le a^2/h,
		\qquad C_{\max}=\min\left(\frac1{(1-a)^2\|q\|_2^2},\frac1{h\|q\|_2^2}\right).
	\end{equation}
	Since $(C_i)_+\le m_i^2$ on the positive support,
	$\sum_{j\ne i}(C_j)_+\ge(\mathcal Q-C_{\max})_+$.
	Thus the simultaneous deleted-product bound is
	\begin{equation}\label{mid:eq:charged-deletion}
		|\widetilde F_i(t)|\le L_i(t)e^{-k(\mathcal Q-C_{\max})_+}.
	\end{equation}
	For the weighted loss corresponding to \eqref{mid:eq:charged-deletion},
	divided by $L(t)$, multiply
	$1-e^{-k(\mathcal Q-C_{\max})_+}$ by $\underline V(t)$ from
	\eqref{mid:eq:weighted-deletion}. Both comparisons remain valid at
	$\mathcal Q=0$. They replace the maximum normalized squared radius
	by the maximum possible positive curvature of the omitted index.
	\FloatBarrier

	\section{Outer joins}\label{cert:S.H}
	
	\noindent\textit{Certificate family H.}
	The outer-join certificates support Step~4 of Lemma~\ref{lem:degrees}
	on the following closed degree intervals and marked-radius ranges:
	\[
	\begin{array}{c|l}
		N & a\\\hline
		500\le N\le1000 & [0.5,1)\\
		300\le N\le500 & [0.925,1)\\
		250\le N\le300 & [0.925,0.96],\ [0.96,1)
	\end{array}
	\]
	Lemma~\ref{lem:unified-large-product} excludes $E\le E_0$;
	Theorem~\ref{lem:uniform-outer-drift} supplies the drift preparation
	where its hypotheses hold. The following subsections give the
	remaining angular comparisons and the original large-product tests
	used by the adjoining certificates. The threshold index identifies
	each input rectangle and the line recording the minimum over its group.
	Groups 0--8 use the indexed \texttt{pwide} inputs, group 9 uses
	\texttt{highwide}, and group 10 uses \texttt{smallwide}. The 21
	supplementary drift comparisons have upper bounds below $0.984$,
	certified by exact dyadic fixed-point arithmetic.
	
	\subsection{\texorpdfstring{The outer intervals for $500\le N\le1000$}{The outer intervals for 500<= N<=1000}}\label{cert:S.H.1}
	
	We use the normalization and quantities in Appendix~\ref{cert:S.U.1}.
	The interval calculations for this range use the dimensionless
	coordinates, not individual root locations. The archive directory
	\texttt{threshold500/} contains the input rectangles; run
	\texttt{python} \TZfile{degrees/effective/nov26/threshold500/certificate.py}{\texttt{certificate.py}} to reproduce the fixed-point
	rational interval evaluation. The recorded positive margins in the
	high-entropy, small-radius, intermediate-radius, single-factor, and
	remaining-density tests exceed, respectively,
	$0.0728$, $0.0110$, $0.00134$, $0.000280$, and $0.000879$.
	The file \TZfile{index/thresholds.tsv}{\texttt{thresholds.tsv}} lists the inputs and the transcript
	line recording each group minimum.
	
	\subsubsection{\texorpdfstring{Large product: $E\le E_0$}{Large product: E<= E0}}\label{cert:S.H.1-section-4}
	
	For $E\le2.5$, the entropy identity and $r_j-1<4.5$ give
	$\|q\|_2^2\le1.037N$, using $4.5^2/\phi(4.5)<7.25$.
	If $\operatorname{Re}G>a/4$, equation \eqref{outer:eq:shifted-decay}
	with $b=1/3$ gives decay $0.12a^2Nu$ on the shortened segment, since
	$E/N\le0.005$ and $(9.78E+4)/N\le0.057$.
	The first-moment error is below $0.58$, and
	$|p(a/3)|<0.25$ by \eqref{outer:eq:shifted-primitive}. The endpoint
	is at most $e^{-0.08a^2N}$, so \eqref{outer:eq:shifted-test} is violated.
	
	If $\operatorname{Re}G\le a/4$, the inverse-radius estimate
	\eqref{outer:eq:inverse-entropy} holds with constant $K=8.56$ for
	$0.5\le a\le0.6$ (evaluate the decreasing ratio at $r=0.625$),
	and $K=10.36$ for $0.6\le a<1$. Weighted Cauchy--Schwarz gives
	\begin{equation}\label{joins:eq:weighted-centroid}
		B=\E(r|\zeta|)\le1-a^2\frac{1-2KE/(a^2N)}{4(1+a)}.
	\end{equation}
	The last quotient is at least $0.1095$ on the two intervals; its
	minimum is at an endpoint, by differentiation. Applying
	\eqref{outer:eq:first-centroid} yields $P>0.193$ and $E<1.65$.
	Substitution in \eqref{joins:eq:weighted-centroid} improves the
	quotient to $0.128$ on $[0.5,0.6]$ and $0.1164$ on $[0.6,1]$.
	Moreover $r_j-1<3.1$ and
	$\|q\|_2^2-N<(3.1^2/1.68)1.65<9.45$, so $\|q\|_2^2\le1.023N$.
	A second application of \eqref{outer:eq:first-centroid} gives
	$P>0.42$, $E<0.87$; the error bounds $0.569$ and $0.464$ on the two
	radius intervals improve this to $E<0.85$. Since $\phi(2)>0.85$,
	we have $\|q\|_2^2\le1.008N$ and $\E r^{-2}\le1.0177$.
	Ordinary Cauchy--Schwarz and \eqref{outer:eq:centroid-inverse} give
	$B\le\sqrt{1.008(1-a^2/2+0.0177)}\le1-0.198a^2$.
	The error in \eqref{outer:eq:first-centroid} is now bounded by
	\[
	\frac{1.008}{0.19^2a^2N}+e^{-0.198a^2N}<1-a
	\qquad(0.5\le a\le0.93),
	\]
	which is impossible. For $a>0.93$, the same Cauchy--Schwarz bound
	implies $B<0.77$, hence $P,|\mu|>0.959$. Lemma~\ref{lem:cluster}
	gives $s>(11/10)(0.959)^2>1.011$, contrary to $s\le1.008$.
	For the adjoining finite ranges we will instead use the centered
	primitive \eqref{outer:eq:centered-primitive} and endpoint estimate
	\eqref{outer:eq:cayley-endpoint}.
	
	For $2.5\le E\le E_0$, the original high-product checker
	\TZfile{degrees/effective/nov26/threshold500/high.py}{\texttt{high.py}} uses six rectangles. We describe its
	common evaluation rule so that the degree endpoints can also be
	changed in the adjoining ranges. Put $z=a^2N$, $\rho=E/N$.
	On a rectangle $[l,h_1]\times[p,q]$ for $(a,E/E_0)$ and
	$N_0\le N\le N_1$, define
	\begin{equation}\label{joins:eq:entropy-box}
		\begin{gathered}
			N_0l^2\le z\le N_1h_1^2,
			\quad \rho\le qE_0(N_0)/N_0,\qquad E\ge E_*:=\max(2.5,pE_0(N_0)),\\
			s\le C:=1+(q+0.16)^2E_0(N_0)^2/N_0.
		\end{gathered}
	\end{equation}
	Here $E_0(N_0)=3.2\log N_0+1$ and $N_0=500$, $N_1=1000$.
	Indeed $r_j-1\le1.2E_0$, and the entropy identity gives
	$r_j-1\le qE_0+\log(1+1.2E_0)\le(q+0.16)E_0$.
	Monotonicity of $\phi(v)/v^2$ then gives the upper bound for $s$.
	For the Gaussian comparison, use the scalar bound
	\begin{equation}\label{joins:eq:entropy-drift}
		2aN x\ge a^2N-\frac83E.
	\end{equation}
	It follows by summing
	$[a^2r^2-(r-1)^2]_+\ge a^2(2r-1)-(8/3)\phi(r-1)$,
	which is the $u=0$ comparison underlying
	\eqref{outer:eq:scalar-angular}. In \eqref{outer:eq:entropy-deletion}
	use the following step-dependent upper coefficient $c_u$ in place
	of $19.5$:
	\[
	c_u=\max\left\{\frac83(1+l^{-2}),
	\frac{2(l^{-2}-1+4u-3u^2)}{(1-uh_1/(1+h_1))^2}\right\},
	\]
	using the positive and negative $r-1$ cases in the proof of
	\eqref{outer:eq:scalar-angular}. Using \eqref{joins:eq:entropy-drift}, the first-moment integral
	$\int_0^A tM(t)\,dt$ is then at most $Cz$ times the integral of $u$
	multiplied by the minimum of the following three expressions:
	\begin{equation}\label{joins:eq:high-envelopes}
		\begin{gathered}
			e^{0.5-zu[1-(8/3)\rho/l^2-Cu]/2},\\
			(1+h_1)\exp\left[-\frac{E_*u^2}{1+h_1(1-u)}
			-\frac{zu(1-u)}2\left(1-\frac1{N_0}-c_u\rho\right)\right],\\
			\exp[-E_*u^2/(1+h_1(1-u))].
		\end{gathered}
	\end{equation}
	The third expression bounds the collective radial product directly.
	The checker uses 80 equal $u$-panels. For a panel $[b,c]$,
	$z\int_b^c u e^{-vzu}\,du$ is bounded at the smaller endpoint of $z$
	if $vzb\ge1$ throughout the interval, at the larger endpoint if
	$vzc\le1$ throughout, and otherwise by $(c-b)/(ev)$.
	For the final panels, integrate in $1-u$ instead and maximize
	\[
	\frac{e^{-vz(1-c)}-e^{-vz(1-b)}}v
	\]
	over the $z$-interval. For $E/E_0\in[0,0.25]$, split the $a$-range
	at $0.5,0.625,0.75,1$; for $E/E_0\in[0.25,0.5]$ use the whole
	$a$-range; for $E/E_0\in[0.5,1]$ split at $a=0.75$.
	In all six rectangles the upper bound in \eqref{joins:eq:high-envelopes}
	plus $2e^{-E_*}$ is below $0.928$.
	
	\subsubsection{\texorpdfstring{Small product and a lower bound for $D$}{Small product and a lower bound for D}}
	\label{cert:S.H.1-section-14}
	
	Suppose $E>E_0\ge20.886$. The drift comparison uses the Gaussian and
	radial bounds \eqref{drift:eq:drift-envelopes} and the tail formulas
	\eqref{drift:eq:drift-tails}, \eqref{outer:eq:entropy-tail}.
	If $D<0.4$, then $\sigma>0.42A>4.69$ and $A\ge\sqrt{500}/2$.
	The Gaussian integral up to $t_0=7\sigma/4$ is less than $0.305$ by
	Lemma~\ref{drift:lem:gaussian-prefix}. Since $t_0/A>0.735$ and
	$A^2\le N/0.84$, the entropy tail is below $0.004$.
	Thus $D\ge0.4$, and the split at $18$ in Appendix~\ref{cert:S.U.1-radial}
	gives $\sigma<12$. To exclude $\sigma\ge4$ with $D\ge0.7$, the
	split at $7$ in Appendix~\ref{cert:S.U.2-section-28} applies unchanged.
	For smaller $D$, use the following bounds for the split at $7\sigma/4$:
	\begin{equation}\label{joins:eq:drift-500}
		\begin{array}{c|c|c|c}
			D & A & \text{Gaussian} & \text{Tail}\\\hline
			{[0.4,0.6]} & A\le37.5 & 0.305 & 0.52\\
			{[0.6,0.7]} & A\le18 & 0.305 & 0.64\\
			{[0.6,0.7]} & 18\le A\le19 & 0.153 & 0.76\\
			{[0.6,0.7]} & A\ge19 & 0.122 & 0.76
		\end{array}
	\end{equation}
	For the first line use $u_0=t_0/A\ge0.56$;
	for the second use $u_0\ge0.44625$ and $a\le18/\sqrt{500}$.
	The third line uses $a\le19/\sqrt{500}$ and
	$\sigma\ge0.255\cdot18=4.59$. For the last line use
	$\sigma\ge4.845$, $D\ge0.6$, and $t_0\ge8.478$ in the radial tail.
	The Gaussian bounds follow by bounding $t^2$ by its secants on
	consecutive half-unit intervals. Equation \eqref{joins:eq:drift-500}
	contradicts \eqref{outer:eq:necessary}, proving $\sigma<4$.
	
	If $D\le0.65$, then $\sigma\ge0.28875A\ge3.228$ and $A<13.86$.
	The Gaussian integral to $7\sigma/4$ is less than $0.80$, and the
	entropy tail, using $u_0\ge0.5053$, $a\le13.86/\sqrt{500}$, is below
	$0.105$. Hence $D>0.65$. Table~\ref{joins:tab:drift} gives the
	additional drift bounds used in the angular tests.
	\begin{table}[htbp]\centering\small
		\caption{Improved upper drift bounds for $500\le N\le1000$.}
		\label{joins:tab:drift}
		\begin{tabular}{@{}rrrrrrrrr@{}}\toprule
			Lower $D$ & $0.75$ & $0.8$ & $0.9$ & $0.93$ & $1$ & $1.2$ & $1.4$ & $1.6$\\
			Upper $\sigma$ & $3.8$ & $3.6$ & $3.2$ & $3.1$ & $3$ & $2.7$ & $2.4$ & $2.2$\\
			Cutoff & $6.5$ & $6$ & $5$ & $4.85$ & $4.5$ & $3.75$ & $2.75$ & $2.25$\\\bottomrule
		\end{tabular}
	\end{table}
	At each cutoff use the Gaussian up to the cutoff and the collective
	radial majorant thereafter. The sum of the two first moments is below
	$0.98$ in every column. For the Gaussian use secants of $t^2$ on
	half-unit intervals and a final shorter interval when needed.
	
	\subsubsection{Integrated angular comparisons}\label{cert:S.H.1-section-24}
	
	For a charged index $m_j\le0.25$, use
	\eqref{outer:eq:small-radius-margin}. The 42 rectangles in
	\TZfile{degrees/effective/nov26/threshold500/cover.json}{\texttt{cover.json}} cover $[0.5,1]\times[0,1]$ in $(a,y)$.
	Replace $1000$ by $500$ in the bounds of
	Appendix~\ref{cert:S.U.2-section-40}, use $D>0.65$ and
	$I\ge0.85/D^2$, and replace $4$ by an upper bound $s_0$ for
	$\sigma$ from Table~\ref{joins:tab:drift}. Thus $8/A$ becomes
	$2s_0/A$, and the integrand uses $e^{-s_0 f_j(t)}$.
	The lower bound for $I$ follows by integrating the Gaussian lower
	bound on $0\le Dt\le3$, since $D\|q\|_2\ge0.65\sqrt{500}$.
	When the lower $y$-endpoint $y_0>0.4$, on $t\le0.7A$ use
	$1-t/A\ge\max(0.3,1-t/A_{\min})$ and append the radial tail upper
	\[
	\frac{h_1^2\cdot500(1+0.3h_1)}{2y_0E_0(500)}
	\exp[-0.49E_0(500)/(1+0.3h_1)],
	\]
	where $h_1$ is the upper $a$-endpoint. The corresponding expression
	is decreasing with $N\ge500$. The resulting lower bound for
	$s_0[\Psi_j-(C_j)_+I_j]/\gamma_j$ exceeds $0.0110$ in all 42 rectangles.
	
	For $0.25\le m=m_j\le0.9$ and $C_j>0$, set
	$z=\omega_j=(m-1/\|q\|_2)/\sqrt{1-y}$ and use
	\eqref{outer:eq:eligible-geometry}, which gives
	$y\le(8+2/m)^2/N\le0.512$. A sharper upper bound for the mass of
	$\nu_j$ is
	\begin{equation}\label{joins:eq:mass-upper}
		D^2I_j\le b(z):=\frac{z+3\sqrt{1-z^2}}{(z+\sqrt{1-z^2})^3}.
	\end{equation}
	Indeed $L_j(u/D)\le(1+u\sqrt{1-z^2})e^{-(z+\sqrt{1-z^2})u}$;
	integrate against $u$. In the variable $v=z/\sqrt{1-z^2}$,
	$b(z)=(v+3)(1+v^2)/(1+v)^3$, whose derivative has the sign of
	$v-2$ on $[0,\infty)$. Thus the upper bound on a closed interval
	is attained at an endpoint. The lower density is
	\begin{equation}\label{joins:eq:mass-lower}
		L_j(u/D)\ge\exp\left[-zu-\frac{(1-z^2)u^2}{2(1-u\ell/(D\|q\|_2))}\right].
	\end{equation}
	For a bound $z_*$ on the other normalized deviations,
	$z_*\le\min(1,\sqrt{1-m^2}/\sqrt{1-y})$ may be used. Equations
	\eqref{outer:eq:weighted} and \eqref{outer:eq:allocation} give
	\begin{equation}\label{joins:eq:two-weights}
		\begin{aligned}
			V_j(u)&:=\sum_{i\ne j}m_i^2\frac{1+zu}{1+\omega_i u}\\
			&\ge\max\left\{(1-m^2)\frac{1+zu}{1+z_*u},\right.\\
			&\hspace{35mm}\left.(1+zu)\left[y+\frac{(1-y)(1-u/(AD))^2}{1+u}\right]-m^2\right\}.
		\end{aligned}
	\end{equation}
	The angular coefficient $\Psi_j/(\gamma_j I_j)$ is at least the
	$\nu_j$-average of the right side of \eqref{joins:eq:two-weights}
	times $(1-e^{-s_0 f_j(u/D)})/s_0$.
	
	The program \TZfile{degrees/effective/nov26/threshold500/pair.py}{\texttt{pair.py}} encloses each rectangle
	$[l,h_1]\times[p,q]$ in $(m,y)$ using
	$X=\sqrt{500/q}$, $a_*=1-1/(lX)$, and $A\ge a_*X$.
	It intersects $y$ with the upper bound $(8+2/l)^2/500$.
	For integration use consecutive endpoints
	\[
	0,\ 0.1,\ 0.2,\ 0.35,\ 0.5,\ 0.75,\ 1,\ 1.25,\ 1.5,\ 2,\ 2.5,\ 3,\ 4,\ 5,\ 6,\ 7,\ 8.
	\]
	On each panel bound the two expressions in \eqref{joins:eq:two-weights}
	separately. For the second expression, with
	$c=(1-u_{\max}/(AD)_{\min})^2$ fixed on the panel, minimize
	\[
	(1+z_{\min}u)\left[p+\frac{(1-p)c}{1+u}\right]
	\]
	at an endpoint or at
	$\sqrt{(1-p)c(1-z_{\min})/(p z_{\min})}-1$ if this point is admissible.
	Integrate the lower density \eqref{joins:eq:mass-lower} by replacing
	its quadratic exponent with its affine secant, and divide by the
	upper bound \eqref{joins:eq:mass-upper}. The 75 rectangles in
	\TZfile{degrees/effective/nov26/threshold500/cover.json}{\texttt{cover.json}} cover $[0.25,0.9]\times[0,0.52]$.
	For every feasible rectangle the lower angular coefficient exceeds
	$2/A$ by more than $0.00134$.
	
	\subsubsection{\texorpdfstring{A single eligible radius $m>0.9$}{A single eligible radius m>0.9}}\label{cert:S.H.1-section-35}
	
	By \eqref{outer:eq:eligible-geometry}, $a>0.977$ and $\|q\|_2>48.9$.
	Then $D>0.91$, so Table~\ref{joins:tab:drift} gives $\sigma<3.2$.
	Substitution into the summed disk inequality improves the norm bound to
	$\|q\|_2>500/(6.4+2/0.9)>57.9$.
	Use \eqref{outer:eq:coarse-U}--\eqref{outer:eq:dominant-update}
	with initial $H_0=55$, $499$ in place of $999$, and lower radius $0.977$.
	For $0.01\le W\le0.055$, use \eqref{outer:eq:single-gain} and
	\eqref{outer:eq:single-charge}, with constants $2.024$, $2.05$,
	and $\ell\le0.507$. In the first term of the bracket in
	\eqref{outer:eq:single-charge} replace $1/d_*^2$ by
	$q/(0.977g d_*^2)$, using $(C_{j_0})_+\le2m/(a^2\|q\|_2)$.
	The four intervals with endpoints $0.01,0.014,0.024,0.04,0.055$
	each give a surplus greater than $0.000280\gamma_Q$ against all charges.
	
	For $0.055\le W\le0.19$, apply only the first weight in
	\eqref{joins:eq:two-weights} with the denominator
	\eqref{joins:eq:mass-upper}. In each interval use the updated lower
	norm $H_0$ and
	$a_*\ge\max(0.977,1-1/(\sqrt{1-W_{\rm upper}}H_0))$.
	This gives $D>0.93$, hence $\sigma<3.1$. The thirteen intervals
	checked by \TZfile{degrees/effective/nov26/threshold500/density.py}{\texttt{density.py}} have endpoints
	\[
	0.055,\ 0.06,\ 0.065,\ 0.07,\ 0.08,\ 0.09,\ 0.105,\ 0.125,
	0.1375,\ 0.15,\ 0.16,\ 0.17,\ 0.18,\ 0.19.
	\]
	Each leaves a surplus greater than $0.000879\gamma_{j_0}I_{j_0}$;
	the program specifies the finer $u$-panels used in the secant
	calculation.
	
	For $W\le0.01$, the recurrence gives $\|q\|_2>241$, $U<1.023$,
	$\kappa<2.27$, $a>0.9958$, $k_0>0.9846$, and
	$\operatorname{Re}(T/\|q\|_2)>0.9866$. For $r_i\le4$, the bounds
	$|T-q_i|>0.970\|q\|_2$ and $|T^2A_1-1|<0.0318$ give, by
	\eqref{outer:eq:moment-recurrence}, the constants $3.26$ and $13.31$
	in place of $3.19$ and $13.0$ in the derivation of
	\eqref{outer:eq:ratio-bound}. The resulting error is
	\[
	\left|\frac{\|q\|_2 A_2(\{i\})}{A_1}-\frac{2\|q\|_2}{T}\right|<0.321.
	\]
	Also $2\operatorname{Re}(\|q\|_2/T)>1.885$ and
	$|\operatorname{Im}(2\|q\|_2/T)|<0.556$. With the notation of
	Appendix~\ref{cert:S.U.3-small-rest}, use $Y_S\le8.08\mathcal G_S$
	and $1.112\sqrt{V_SY_S}\le0.10V_S+3.10Y_S$; the small-radius
	contribution is at least $1.46V_S/\|q\|_2-0.25\mathcal G_S$.
	For $r_i>4$, the bound $g_i>0.649r_i$ and absolute ratio bound $2.27$
	give a loss at most $0.350\mathcal G_{S^c}$ and
	$V_{S^c}/\|q\|_2\le0.155\mathcal G_{S^c}$. Thus
	\[
	\mathcal G+\operatorname{Re}(Q-T)\ge1.45V/\|q\|_2+0.42\mathcal G-10^{-12}.
	\]
	By \eqref{outer:eq:dominant-slack}, $V<0.690\|q\|_2$, $\delta\|q\|_2<1.015$,
	and $|Q-T|<1.567$. The disk gives
	$\operatorname{Re}T\ge(N-2.402)/2$, hence $R\ge(N-5.54)/2$,
	$X\le3.27$, $\max_{i\ne j_0}r_i<3.78$, and
	$\sum_{i\ne j_0}(r_i^2-\ell^2)<14.1$.
	It follows that $\operatorname{Re}T\ge(N-1)\ell-0.061$ and
	$\sum_{i\ne j_0}|q_i-\ell|^2<14.17$.
	By \eqref{outer:eq:centering-lower}, $\operatorname{Re}(B/T)\ge\ell-0.061$,
	where $B=\sum_{i\ne j_0}q_i^2$. The signed moment comparison gives
	\[
	R\ge(N+1)\ell-0.061-0.122-0.321\cdot0.690>N\ell,
	\]
	contradicting \eqref{eq:peak}.
	
	The recurrence uses the following endpoint allowances. For $m>0.9$,
	$N<9\|q\|_2$ after the improved drift bound, $\|q\|_2>57.9$, and $R>0.9\|q\|_2$.
	Every raw endpoint of a product with at most three remaining factors
	omitted is bounded by $e^{2.5-0.9\|q\|_2}<3\cdot10^{-22}$.
	For instance,
	\[
	|Ta^2F_{ij_0}(a)|\|q\|_2^2
	\le9\|q\|_2^3e^{2.5-0.9\|q\|_2}<5\cdot10^{-16},\qquad
	|T(QA_1-A_0)|\le Re^{1-R}<4\cdot10^{-21}.
	\]
	The errors for moments up to order two and one or two deletions are
	bounded by the same recurrence \eqref{outer:eq:moment-recurrence}.
	The additional factor $\|q\|_2/W$ in the $\kappa$ bound is used only
	when $W\le0.075$; then $R\ge\sqrt{0.925}\|q\|_2$ and
	$W\ge(N-1)/(4\|q\|_2^2)$. In particular
	$\|q\|_2^2 e^{2.5-\sqrt{0.925}\|q\|_2}/W<10^{-10}$ for $\|q\|_2\ge57.9$,
	$N\ge500$. When $W\le0.01$, $\|q\|_2>241$ and the stronger
	$10^{-12}$ allowance of Appendix~\ref{cert:S.U.3-spike} applies.
	
	Finally $\int_0^A L\,dt>1/D$ and $I\le3/D^2$. If
	$\sigma\le0.008a\|q\|_2 D^2/N$, the integral of the right side of
	\eqref{outer:eq:telescoping} is at most
	$0.048a\|q\|_2/N+0.759/D$, contradicting \eqref{outer:eq:primitive}.
	Thus $\sigma>0.00169\|q\|_2/N$. On $0.3\le t\le0.8$, the estimate
	\eqref{outer:eq:allocation}, with $A\ge11.18$, gives every uncharged
	index a contribution greater than $0.00125(1-m_j^2)\gamma_j$.
	Each charged index retains a surplus greater than $0.00015\gamma_j$
	or the single-factor calculation provides a total surplus with
	$\gamma_Q>1$. Lemma~\ref{lem:peak} gives $\|q\|_2^2\le N^2/2$.
	Using $1-m_j^2>0.249N/\|q\|_2^2$, the residual is greater than
	\[
	\min\left(\frac{2.53\cdot10^{-7}}{\sqrt N},
	\frac{7.4\cdot10^{-7}}{N}\right)>e^{-1}N^{-3.2}.
	\]
	This contradicts \eqref{outer:eq:signed-loss}.
	
	\subsection{\texorpdfstring{The outer intervals for $300\le N\le500$}{The outer intervals for 300<= N<=500}}\label{cert:S.H.2}
	
	Here $0.925\le a<1$. The following comparisons use the same scalar
	inequalities as Appendix~\ref{cert:S.H.1}, with revised degree bounds.
	The closed interval computations are in \TZfile{degrees/effective/nov26/threshold300/widecert.py}{\texttt{widecert.py}},
	run separately for the integer arguments $0,\ldots,10$. No individual
	polynomial zeros are approximated.
	
	\subsubsection{Entropy and drift}\label{cert:S.H.2-section-4}
	
	If $E\le2.5$, then $\|q\|_2^2<1.061N$ by the entropy estimate at
	$r_j-1=4.5$. For $\operatorname{Re}G>a/4$,
	\eqref{outer:eq:shifted-decay} gives decay $0.12a^2Nu$ up to $2/3$,
	as verified at $a=0.925$, $N=300$, $E=2.5$. The first-moment error
	is less than $0.29$, and $|p(a/3)|<0.059$. Adding the endpoint
	$e^{-0.08a^2N}$ contradicts \eqref{outer:eq:shifted-test}.
	For $\operatorname{Re}G\le a/4$, equation
	\eqref{joins:eq:weighted-centroid} gives $B<1-0.085$.
	By \eqref{outer:eq:first-centroid},
	\[
	P>1-\frac{1.061N}{(0.085N-1)^2}-e^{-0.085N}>0.46.
	\]
	Consequently $E<0.78$, $\|q\|_2^2\le N+4$, and
	$\E|\zeta|^2<1-0.925^2/2+10.36\cdot0.78/300<0.600$.
	Cauchy--Schwarz gives $B<0.781$, and a second application of
	\eqref{outer:eq:first-centroid} gives $P,|\mu|>0.92$.
	Now $E<-\log0.92<\phi(1)$, so $r_j-1<1$ and
	$\|q\|_2^2-N\le3.26E$. In \eqref{outer:eq:centered-primitive},
	the coefficient of $V_c$ is at most $110/N^2$. Also
	$V_c\le3.26E+2N(1-|\mu|)$ and, by \eqref{outer:eq:cayley-endpoint},
	$|1-a\mu|^n<\delta/10$. Put $X=1-aP|\mu|>0$.
	Since $X\ge\max(\delta,1-P,1-|\mu|)$ and
	$E\le(1-P)/0.92$, the centered inequality implies
	\[
	X\le0.1X+\frac{110}{N^2}(3.26/0.92+2N)X<X.
	\]
	For $2.5\le E\le E_0$, use \eqref{joins:eq:entropy-box} and
	\eqref{joins:eq:high-envelopes}, replacing $(N_0,N_1,0.16)$ by
	$(300,500,0.17)$. The three rectangles in \TZfile{degrees/effective/nov26/threshold300/highwide.json}{\texttt{highwide.json}}
	give upper bounds below $0.855$ for the first moment plus $2P$.
	
	Now $E>E_0\ge19.252$. If $D<0.4$, then $\sigma>0.42A$, $A>16.02$,
	and $u_0=7\sigma/(4A)>0.735$. The Gaussian first moment is below
	$0.305$ and the entropy tail with $A^2\le N/0.84$ is below $0.004$.
	Thus $D\ge0.4$, and the split at $18$ again gives $\sigma<12$.
	For $\sigma\ge4$ and $D\ge0.7$, the split at $7$ gives total cost
	less than $0.286+0.635$. For smaller $D$, use the split at $7\sigma/4$:
	\begin{equation}\label{joins:eq:drift-300}
		\begin{array}{c|c|c|c}
			D & A & \text{Gaussian} & \text{Tail}\\\hline
			{[0.4,0.6]} & A\le30 & 0.305 & 0.52\\
			{[0.4,0.6]} & 30\le A\le37.5 & 0.05 & 0.8\\
			{[0.6,0.65]} & A>16.02 & 0.17 & 0.68\\
			{[0.65,0.7]} & A>16.02 & 0.305 & 0.686
		\end{array}
	\end{equation}
	The first two lines use $u_0\ge0.56$, and the second uses
	$\sigma\ge9.6$. The third line uses
	$t_0D\ge0.3284A>5.26$, $\sigma\ge0.28875A>4.62$;
	the fourth uses $t_0D\ge0.312375A>5.004$.
	Thus $\sigma<4$, so $D^2>1-8/A$ implies $D>0.707$.
	We retain the weaker bound $D>0.65$ in the angular comparisons.
	The subsidiary drift estimates are
	\[
	\begin{array}{c|rrrrrr}
		D\text{ lower} &0.75&0.8&0.9&0.925&0.929&1\\
		\sigma\text{ upper}&3.8&3.6&3.2&3.15&3.1&3\\
		\text{cutoff}&6.5&6&5&4.9&4.85&4.5
	\end{array}
	\]
	using the same secant integration as Table~\ref{joins:tab:drift}.
	The first five total first moments are below $0.849$, $0.839$,
	$0.924$, $0.910$, and $0.953$, respectively.
	
	\subsubsection{Angular integration with a designated radius}
	\label{cert:S.H.2-section-12}
	
	The 28 rectangles in \TZfile{degrees/effective/nov26/threshold300/smallwide.json}{\texttt{smallwide.json}} cover the
	small-radius range $m_j\le0.25$, $0.925\le a\le1$, $0\le y\le1$.
	Use \eqref{outer:eq:small-radius-margin} with the changes in
	Appendix~\ref{cert:S.H.1-section-24}, now with $N_0=300$.
	The lower mass $I\ge0.85/D^2$ follows from the Gaussian lower on
	$0\le Dt\le3$ with $\ell\le0.52$, $D\|q\|_2\ge0.65\sqrt{300}$.
	The high-$y$ tail upper decreases with $N$. The residual after
	multiplication by $s_0/\gamma_j$ exceeds $0.0123$ in every rectangle.
	For an uncharged small index, take the upper $a$-endpoint to be $1$;
	$(C_j)_+\le2\gamma_j/A$ still holds and no eligibility restriction is
	needed for $m_j\le0.25$.
	
	For $0.25\le m_j\le\sqrt{0.975}$, keep the designated index $j$
	and use $u=Dt$. Let $p\le\omega_j\le q$, and let $z_*$ bound
	$\omega_i$ for $i\ne j$. The two weights in \eqref{joins:eq:two-weights}
	remain valid. For a lower bound $g\le\gamma_j$, expand
	$-\frac12\log(1-2\gamma_j f_j)$ to obtain the stronger angular kernel
	\begin{equation}\label{joins:eq:four-term}
		f_* = f_j+g f_j^2+\frac43 g^2 f_j^3+2g^3 f_j^4.
	\end{equation}
	In \eqref{outer:eq:allocation} replace $f_j$ by $f_*$, evaluating
	$f_j$ at $u/D$. This follows from \eqref{outer:eq:square-gap} and
	the first four nonnegative terms of the logarithmic series. Jensen's
	inequality with weights $\gamma_j/s_0$ and the remaining weight at
	zero gives the simultaneous kernel $(1-e^{-s_0 f_*})/s_0$.
	For $r_j>1$ and $\delta r_j\le1$, the disk implies
	\begin{equation}\label{joins:eq:gamma-lower}
		\gamma_j\ge m_j-\frac1{2\|q\|_2}-\delta\|q\|_2 m_j^2.
	\end{equation}
	This applies also to a second large radius smaller than an eligible
	maximum. For $m_j>0.85$ use the three norm updates
	\eqref{outer:eq:coarse-U}--\eqref{outer:eq:dominant-update}, starting
	at $H_0=28$, with $a_0=0.95$, $N-1\ge299$, and allowance $0.0001$.
	The initial bounds follow from $\|q\|_2>N/(8+2/m_j)>28.97$ and
	$a>1-1/(m_j\|q\|_2)>0.95$. This yields the additional upper bound
	\[
	y\le \frac{4N}{(N-1)^2}\left(U+\frac{W}{0.95m_j}\right)^2,
	\]
	where $N=300$ can be substituted in the decreasing factor
	$N/(N-1)^2$. When $W\le0.075$ the refined recurrence gives
	$\gamma_j\ge2m_j-3/\|q\|_2-\kappa W-0.0001$. In fact
	$a\operatorname{Re}T\ge R-1$ and $|Q-T|\le\kappa W\|q\|_2$ give
	$\gamma_j\ge2m_j-2/\|q\|_2-\kappa W$ before the error allowance;
	the spare $1/\|q\|_2$ exceeds $0.0001$ for $\|q\|_2\le500$.
	Use the improved charge bound
	\[
	\frac{(C_j)_+}{\gamma_j}\le\frac{2m_j}{aA\gamma_j}
	\]
	from $A^2 C_j\le2r_j$.
	
	The program \TZfile{degrees/effective/nov26/threshold300/wider.py}{\texttt{wider.py}} uses the two weights
	\eqref{joins:eq:two-weights} on each $(m,y)$ rectangle, with
	$\omega_j=(m-1/\|q\|_2)/\sqrt{1-y}$ and
	$z_*\le\sqrt{1-m^2}/\sqrt{1-y}$. There are 55 panels on $[0,8]$
	for the designated radius and 40 for subsidiary radii. The
	quadratic exponent in \eqref{joins:eq:mass-lower} is enclosed
	using the smallest $|\omega_j|$ on its interval. The denominator
	upper bound is \eqref{joins:eq:mass-upper}; the endpoint maximum
	follows from its derivative calculation. The feasibility bounds
	include $y\le(2s_0+2/m)^2/N$ from the summed disk and eligibility.
	
	On some rectangles with $m>0.72$, the designated index is necessarily
	the unique largest radius, and its charge may require part of the
	surplus of the remaining indices. By the summed disk over the remaining
	indices,
	\[
	\gamma_{\rm rest}=\frac{1-R+a\operatorname{Re}T}{a\|q\|_2}
	\ge\frac{\sqrt{Ny}}2-m-\frac Wm.
	\]
	The last inequality uses $\delta R<1$ and the positivity of the
	left side; the numerator divided by $\|q\|_2$ is at least the displayed
	quantity. Also $\gamma_j\le\min(2m/a,s_0-\gamma_{\rm rest})$.
	Every other radius is at most $\sqrt W$ in normalized units.
	For $m_i\le0.25$ use the small-radius kernel; for the remaining radii
	use the two weights on eight equal subintervals of $[0.25,\sqrt W]$,
	using the lower bound on $a$ supplied by the eligibility of $j$.
	Here $\|q\|_2>27.83$, $a>0.950$, $D>0.835$, $D\|q\|_2>23.2$.
	For arbitrary $i$, integrating \eqref{joins:eq:mass-lower},
	with the upper exponents $1.024u$ on $[0,1]$ and
	$0.543(1+u^2)$ on $[1,3.5]$, gives $D^2I_i>0.55$.
	If $b_{\rm rest}$ denotes the smaller certified lower excess per
	$\gamma_i$ in the $D^2$-normalized scale for the remaining radii,
	then the amount transferred to the designated coefficient is at most
	\begin{equation}\label{joins:eq:transfer}
		\frac{(b_{\rm rest}-0.00022)_+\gamma_{\rm rest}}
		{D^2\gamma_j I_j}.
	\end{equation}
	When this transfer is used, at least
	$0.00022\gamma_{\rm rest}/D^2$ remains unallocated. If the numerator
	vanishes, the other indices retain their independent margins.
	Only the designated index can require the transfer.
	
	For the broad one-factor recurrence, the endpoint modulus of a
	remaining product with at most three further omissions is bounded by
	\begin{equation}\label{joins:eq:endpoint-min}
		|F_{J_1\cup\{j_0\}}(a)|\le\min(e^{2.5-R},8P/R).
	\end{equation}
	For $28\le\|q\|_2\le50$, use $N<(8+2/0.85)\|q\|_2$,
	$R>0.85\|q\|_2$, and $P<4.36\cdot10^{-9}$. The normalized endpoint
	error in $T^2A_1-1$ is less than $0.000064$, including the terms
	with factor $W\|q\|_2^2$. In the $\kappa$ bound, which is used only
	for $W\le0.075$, one has $W\ge299/(4\|q\|_2^2)$ and $U<3$;
	the normalized endpoint cost before division by the positive
	denominator is at most $9\|q\|_2[8P/R+aP/n]/W<0.000014$.
	For $\|q\|_2\ge50$, the exponential term in \eqref{joins:eq:endpoint-min}
	is smaller and decreases faster than the polynomial factors.
	Thus the allowance $0.0001$ in the broad recurrence is sufficient
	for the stated moment estimates. In the final $W\le0.025$ range,
	$\|q\|_2>136$ allows the smaller error $10^{-12}$.
	
	\subsubsection{\texorpdfstring{The remaining dominant configurations, $W\le0.025$}{The remaining dominant configurations, W<=0.025}}
	\label{cert:S.H.2-section-26}
	
	Iterate \eqref{outer:eq:coarse-U}--\eqref{outer:eq:dominant-update}
	at $W\le0.025,0.0114,0.0057$. The corresponding norm lower bounds,
	mean upper bounds and $\kappa$ upper bounds are
	$(136,1.069,2.745)$, $(143.8,1.027,2.350)$, and
	$(146.7,1.013,2.220)$. In particular $a>0.9925$.
	We give the general form of the moment-ratio estimate used in the
	remaining joins. If $W\le w$, $\|q\|_2\ge H_0$, and $|T|/\|q\|_2\le U$,
	set
	\begin{equation}\label{joins:eq:ratio-data}
		\begin{gathered}
			p=\sqrt{1-w},\quad c=p-2/H_0,\quad k=p-2.5/H_0,
			\quad e=(k^{-2}+2U k^{-3})w,\\
			c'=c-L_0/H_0,\qquad
			P_1=k^{-2}/(c')^2+2k^{-3}/c',\quad
			P_2=(2P_1+6k^{-4})/c'.
		\end{gathered}
	\end{equation}
	Here $L_0$ is an upper bound on the individual remaining radius
	under consideration, and we require $c'>0$ and $e<1$.
	By \eqref{outer:eq:moment-recurrence}, for $r_i\le L_0$,
	\begin{equation}\label{joins:eq:ratio-error}
		\begin{aligned}
			\left|\frac{\|q\|_2 A_2(\{i\})}{A_1}-\frac{2\|q\|_2}{T}\right|
			\le{}&\frac{2[(1-L_0/(cH_0))^{-3}-1+e]}{c(1-e)}
			+\frac{P_2 wU^2}{1-e}+10^{-12}.
		\end{aligned}
	\end{equation}
	The term $10^{-12}$ is the endpoint allowance on the improved
	norm range. Indeed \eqref{outer:eq:sharp-moment} controls
	$|T^2 A_1-1|$, while $|T-q_i|\ge c'\|q\|_2$. Successive applications
	of \eqref{outer:eq:moment-recurrence} bound the errors in
	$A_1(\{i\})$ and $A_2(\{i\})$ by $P_1W/\|q\|_2^2$ and
	$P_2W/\|q\|_2^3$, respectively, apart from the enclosed endpoint terms.
	The ratio $(1-q_i/T)^{-3}$ accounts for the first term in
	\eqref{joins:eq:ratio-error}.
	Taking $L_0=4$ gives respective upper bounds $0.869$, $0.447$, $0.304$.
	We also have
	\[
	2\operatorname{Re}(\|q\|_2/T)\ge2c/U^2,\qquad
	|\operatorname{Im}(2\|q\|_2/T)|\le2\sqrt{U^2-c^2}/c^2.
	\]
	For $r_i\le4$, the disk gives $Y_S\le8.13\mathcal G_S$. For
	$M_0\ge|\operatorname{Im}(2\|q\|_2/T)|$, use
	$2M_0\sqrt{V_SY_S}\le0.14V_S+M_0^2Y_S/0.14$.
	The resulting lower coefficients of $V_S/\|q\|_2$ exceed
	$0.69,1.27,1.47$, respectively; the adverse coefficients of
	$\mathcal G_S$ are below $0.63,0.40,0.33$.
	For $r_i>4$, the disk and $\delta R\le1$ give
	\begin{equation}\label{joins:eq:large-rest}
		g_i\ge(0.75-\sqrt{W/(1-W)})r_i,
		\qquad \frac{V_{S^c}}{\|q\|_2}\le
		\frac{\sqrt W}{0.75-\sqrt{W/(1-W)}}\mathcal G_{S^c}.
	\end{equation}
	The coefficients in \eqref{joins:eq:large-rest} are below $0.269,0.167,0.113$;
	when multiplied by $\kappa$ they are below $0.736,0.391,0.249$.
	Thus \eqref{outer:eq:dominant-difference} gives a lower bound
	$K V/\|q\|_2+0.08\mathcal G$ for
	$\mathcal G+\operatorname{Re}(Q-T)$, with the respective
	$K=0.65,1.25,1.45$ and the endpoint allowance absorbed in the
	strict margins. Applying \eqref{outer:eq:dominant-slack} successively
	improves $W$ from $0.025$ to below $0.0114$ and then below $0.0057$.
	The last step gives $V<0.690\|q\|_2$, $\delta\|q\|_2<1.019$,
	$|Q-T|<1.532$, and hence
	$\operatorname{Re}T\ge(N-2.407)/2$, $R\ge(N-5.471)/2$.
	It follows that $X\le3.236$, $\max_{i\ne j_0}r_i<3.75$, and
	$\sum_{i\ne j_0}(r_i^2-\ell^2)<13.8$. The disk gives
	\[
	\operatorname{Re}T\ge(N-1)\ell-13.8h/(2a),\qquad
	\sum_{i\ne j_0}|q_i-\ell|^2<14.0.
	\]
	Equation \eqref{outer:eq:centering-lower} then gives
	$\operatorname{Re}(B/T)\ge\ell-0.101$.
	Using the last error bound in \eqref{joins:eq:ratio-error}, we obtain
	$\operatorname{Re}(Q-T)>2\ell-0.202-0.304\cdot0.690>0.58$.
	Consequently
	\begin{equation}\label{joins:eq:contradiction-300}
		X\le2\ell-N\delta\ell-0.58+13.8h/(2a)
		\le2\ell-0.58<\ell.
	\end{equation}
	However $R\le aN\ell$ by Lemma~\ref{lem:peak}, so $X\ge\ell$.
	This contradicts \eqref{joins:eq:contradiction-300}.
	
	\subsubsection{Endpoint size against the positive margins}
	\label{cert:S.H.2-section-34}
	
	For each uncharged index, \eqref{outer:eq:allocation} gives at least
	$0.005(1-m_j^2)\gamma_j$, even if another index is charged.
	Indeed, on $0.3\le t\le0.8$, one has $A>16$, $|b_i|\le1.082$,
	$L_i(t)>e^{-0.866-0.4}>0.28$, and
	\[
	f_j(t)\ge\frac{0.3(1-0.8/16)}{(1+0.8/0.925)^2}>0.081.
	\]
	Insert this bound into $(1-e^{-4 f_j})/4$ and sum the remaining
	weights $m_i^2$, which total $1-m_j^2$. The verified charged
	margins exceed $0.00018\gamma_j I_j$, or
	$0.00022\gamma_j/D^2$ when the transfer in \eqref{joins:eq:transfer}
	is used. On the charged range, $I_j>0.4$: the one-deletion lower
	bound on $0\le u\le3$, with reciprocal denominator less than
	$1.162$, gives $D^2I_j>0.53$, while $D\le1/0.925$.
	The telescoping comparison in Appendix~\ref{cert:S.H.1-section-35}
	gives $\sigma>0.008a\|q\|_2 D^2/N>0.0031\|q\|_2/N$.
	Using $\|q\|_2\le N/\sqrt2$ and
	$1-m_j^2>0.249N/\|q\|_2^2$, the residual is greater than
	\[
	\min(0.00007,0.005\cdot0.249N/\|q\|_2^2)\sigma>e^{-1}N^{-3.2}.
	\]
	The final inequality follows by substituting the lower drift bound
	and using $\sqrt N\le\|q\|_2\le N/\sqrt2$ for the two terms in the
	minimum. This contradicts \eqref{outer:eq:signed-loss}.
	
	\subsection{\texorpdfstring{The join $0.925\le a\le0.96$ for $250\le N\le300$}{The join 0.925<= a<=0.96 for 250<= N<=300}}
	\label{cert:S.H.3}
	
	We use the integral estimates of Appendix~\ref{cert:S.H.4}, with
	radius endpoints restricted to $0.925\le a\le0.96$.
	For $E\le2.5$, equation \eqref{outer:eq:shifted-decay} with $b=1/3$
	gives decay $0.12a^2Nu$ in the positive-centroid branch, by substitution
	at $E=2.5$, $N=250$, $a=0.925$. With $\|q\|_2^2<1.073N$,
	the first-moment error is at most $1.073/(0.12^2a^2N)$, the
	primitive is at most $e^{-a^2N/90}$, and the endpoint is at most
	$e^{-0.08a^2N}$. Their sum is less than one by substitution at
	$a=0.925$, $N=250$, contradicting \eqref{outer:eq:shifted-test}.
	In the other branch,
	\eqref{joins:eq:weighted-centroid} yields $B<1-0.0827$, since
	\[
	\frac{0.925^2/2-10.36\cdot2.5/250}{2(1+0.96)}>0.0827.
	\]
	Equation \eqref{outer:eq:first-centroid} gives
	$P>1-1.073\cdot0.96^2\cdot250/(0.0827\cdot250-1)^2
	-e^{-0.0827\cdot250}>0.36$. Hence $E<1.03$, $r_j-1<2.2$,
	$\|q\|_2^2\le1.021N$, and
	\[
	B<\sqrt{1.021(1-0.925^2/2+10.36\cdot1.03/250)}<0.793.
	\]
	A further application of \eqref{outer:eq:first-centroid} gives
	$P,|\mu|>0.90$. In \eqref{outer:eq:centered-primitive} the error
	coefficient is at most $119/N^2$, and the endpoint satisfies
	$0.793^n<0.001\delta$ because $\delta\ge0.04$. The centered comparison
	is impossible because $0.001+119(3.26/0.9+2N)/N^2<1$.
	For $2.5\le E\le E_0$, apply the same high-product checks as in
	Appendix~\ref{cert:S.H.4}, with $N_0=250$, $N_1=300$.
	
	In the small-product branch, $A\ge0.925\sqrt{250}$, and $A>17.55$
	when $D\ge0.6$. The drift comparison gives $\sigma<4$, $D>0.673$;
	therefore $\|q\|_2>20$, $D\|q\|_2>13.48$. The bounds $D>0.673$ and $D\|q\|_2>13.48$ give
	$I\ge0.85/D^2$ and $I_j>0.46$ in the following angular tests.
	Also $\sigma>0.008a\|q\|_2 D^2/N>0.00335\|q\|_2/N$.
	The charged margin $0.000046\gamma_j$ and the uncharged margin
	$0.005(1-m_j^2)\gamma_j$ therefore give a total residual at least
	\[
	\min\left(\frac{3.08\cdot10^{-6}}N,
	\frac{0.005\cdot0.249\cdot0.00335\sqrt2}{N}\right)>e^{-1}N^{-3.2}.
	\]
	The first term uses $\|q\|_2>20$, and the second uses $\|q\|_2\le N/\sqrt2$.
	
	For angular integration, bound $D$ below by
	$\sqrt{1-y_{\max}}/0.96$ and discard a rectangle if its eligibility
	lower bound on $a$ exceeds $0.96$. In the small-radius estimate use
	$t$-panels of length $1/8$ from $0$ to $8$, followed by endpoints
	\[
	9,\ 10,\ 11,\ 12,\ 14,\ 16,\ 18,\ 20,\ 24,\ 30,\ \infty.
	\]
	For a designated radius $m\in[0.25,0.43]$, the small-radius estimate
	can also be applied using its own upper radius cap and a lower bound
	$g\le\gamma_j$ from \eqref{joins:eq:gamma-lower}. Retain three
	terms in \eqref{joins:eq:four-term}. If $f_j(t)\ge s_0t$ on a
	panel starting at $t_0$, the exponential rate is at least
	$s_0(1+gs_0t_0+(4/3)g^2s_0^2t_0^2)$. Divide a positive raw margin
	from this kernel by $4b(z)/D_{\min}^2$, using
	\eqref{joins:eq:mass-upper}, to obtain the corresponding coefficient
	per $\gamma_j I_j$. For an uncharged subsidiary small radius use
	the unrestricted estimate with upper radius $a=1$ and $g=0$.
	
	When $m>0.72$, $\|q\|_2>23.19$, $D>0.790$, $\ell<0.520$.
	The two density lower bounds $e^{-1.030u}$ on $[0,1]$ and
	$e^{-0.556(1+u^2)}$ on $[1,3.5]$ give $D^2I_i>0.554$.
	When $m>0.80$, initially $\|q\|_2>23.8$, $D>0.798$; the refined drift
	table gives $\sigma<3.55$. Hence $\|q\|_2>250/(7.1+2/0.8)>26$,
	and $a>0.951$. Thus the primitive recurrence may use $a_0=0.948$.
	The $\kappa$ refinement for $m\ge0.96$ is vacuous on this strip.
	The dominant signed argument uses the local lower radius in
	Appendix~\ref{cert:S.H.4}. The supplemental checks are in
	\TZfile{degrees/effective/nov26/threshold250_seam/widecert.py}{\texttt{widecert.py}}, with integer arguments $0,\ldots,10$.
	
	\subsection{\texorpdfstring{The boundary interval for $250\le N\le300$}{The boundary interval for 250<= N<=300}}
	\label{cert:S.H.4}
	
	We assume $0.96\le a<1$. The computations are reproduced by
	\TZfile{degrees/effective/nov26/threshold250/widecert.py}{\texttt{widecert.py}}, with integer arguments $0,\ldots,10$,
	and \TZfile{degrees/effective/nov26/threshold300_90/drift.py}{\texttt{drift.py}}. They use the real-variable comparisons
	of Appendix~\ref{cert:S.H.2}, with the following constants.
	
	If $E\le2.5$, then $\|q\|_2^2<1.073N$. The positive-centroid branch
	of \eqref{outer:eq:shifted-decay} has decay $0.12a^2Nu$, and the
	error is below $0.33$. The primitive and derivative endpoint are at
	most $e^{-a^2N/90}$ and $e^{-0.08a^2N}$, respectively. Their sum
	with $0.33$ is less than one, contradicting \eqref{outer:eq:shifted-test}.
	For $\operatorname{Re}G\le a/4$,
	\eqref{joins:eq:weighted-centroid} gives $B<1-0.089$, since
	$(0.96^2/2-10.36\cdot2.5/250)/4>0.089$.
	Equation \eqref{outer:eq:first-centroid} yields
	\[
	P>1-\frac{1.073\cdot250}{(0.089\cdot250-1)^2}-e^{-0.089\cdot250}>0.40.
	\]
	Hence $E<0.92$, $\|q\|_2^2-N<4.4$, and
	$B<\sqrt{1.0176(1-0.96^2/2+10.36\cdot0.92/250)}<0.767$.
	The next application of \eqref{outer:eq:first-centroid} gives
	$P,|\mu|>0.92$. The coefficient of $V_c$ in
	\eqref{outer:eq:centered-primitive} is at most $90/N^2$ and
	$20N^2(0.767)^{n-2}<1/10$ in \eqref{outer:eq:cayley-endpoint}.
	The centered contradiction follows from
	$0.1+90(3.26/0.92+2N)/N^2<1$.
	For $2.5\le E\le E_0$, use \TZfile{degrees/effective/nov26/threshold250/high.py}{\texttt{high.py}}, with
	$(N_0,N_1,0.16)$ replaced by $(250,300,0.18)$ in
	\eqref{joins:eq:entropy-box}; the last replacement is permitted by
	$\log(1+1.2E_0)/E_0<0.18$.
	
	For $E>E_0\ge18.668$ and $D<0.4$, the entropy tail after
	$u_0=0.735$ is below $0.0035$. For $0.4\le D\le0.6$ and
	$\sigma\ge4$, it is below $0.596$ when $A\le30$ and below
	$0.931$ when $30\le A\le37.5$; the corresponding Gaussian
	costs are below $0.305$ and $0.05$. If $0.6\le D\le0.7$,
	then $A\ge0.96\sqrt{250/(1-0.96^2\cdot0.6^2)}>18.55$,
	so the last two lines of \eqref{joins:eq:drift-300} apply.
	For $D\ge0.7$, the Gaussian/radial split at $7$ applies.
	Thus $\sigma<4$, $D>0.687$. The 21 improved drift comparisons in
	\TZfile{degrees/effective/nov26/threshold300_90/drift.py}{\texttt{drift.py}} use panels of length $1/8$ and have
	upper integrals below $0.984$. They are iterated three times using
	$D^2\ge1-2\sigma/A$. Integration up to $Dt=3$ gives
	$I\ge0.85/D^2$, because $D\|q\|_2>0.687\sqrt{250}$ and
	$\ell\le1/1.96$.
	
	The angular integration covers $0\le y\le1$ and
	$0.25\le m\le0.987421$. Use \eqref{joins:eq:two-weights},
	\eqref{joins:eq:mass-lower}, and the transfer
	\eqref{joins:eq:transfer}, with 150 panels on $[0,8]$ for the
	designated index and 110 for subsidiary radii. For $m>0.72$,
	$\|q\|_2>23.19$, $D>0.8$, and $\ell<0.511$; hence
	$L_i(u/D)\ge e^{-1.029u}$ for $0\le u\le1$, and
	$L_i(u/D)\ge e^{-0.554(1+u^2)}$ for $1\le u\le3.5$.
	The integral against $u$ exceeds $0.556$, giving $D^2I_i>0.55$.
	The transfer from the other indices reserves
	$0.00015\gamma_{\rm rest}/D^2$ in place of $0.00022\gamma_{\rm rest}/D^2$.
	
	For $m>0.8$, start \eqref{outer:eq:coarse-U}--\eqref{outer:eq:dominant-update}
	at $H_0=23$, $a_0=0.948$, and $N-1\ge249$.
	The bound $\|q\|_2>250/(8+2/0.8)>23.8$ justifies the initial value.
	Already at $m=0.8$ and $W=0.36$, $1-W/(m-2.5/23)^2>0$.
	Use the $\kappa$ refinement for $W\le0.075$ and also for $W\le0.09$
	on the group $0.96\le m\le0.977$. For $0.96\le m\le0.977$, $k>0.845$,
	$U<1.99$, and $1-(k^{-2}+2Uk^{-3})W>0.27$.
	For the endpoint errors, \eqref{joins:eq:endpoint-min} holds and
	$P<7.81\cdot10^{-9}$. When $\|q\|_2\le50$,
	\[
	\|q\|_2^2|F_{J_1\cup\{j_0\}}(a)|\le8\cdot50P/0.8<0.00000391.
	\]
	In the $\kappa$ range, $\|q\|_2|F_{J_1\cup\{j_0\}}(a)|\le8P/\sqrt{0.91}$
	and $W\ge249/(4\|q\|_2^2)\ge0.0249$ when $\|q\|_2\le50$.
	The degree-two and additive numerator errors are below $0.0001$,
	including the factor $U^2$ before division by the denominator.
	For $\|q\|_2\ge50$, the exponential upper bound is smaller and
	decreases faster than the relevant powers of $\|q\|_2$.
	The $\kappa$ numerator allowance also covers the reciprocal-denominator
	error: in the narrow range $U<1.99$, $\kappa<46$ and the error in
	$T^2 A_1-1$ is at most $(1+U\|q\|_2)|F_{J_1\cup\{j_0\}}(a)|
	<1.33\cdot10^{-7}$. In the coarse $U$ estimate, use
	\[
	U|TA_0|\le m|T^2A_1|+U^2\|q\|_2 aP/n,
	\qquad |T|\le N-R.
	\]
	For $m>0.8$, $W>0.09$, we have $U\le N/\|q\|_2<10.5$, and the endpoint
	error in $T^2A_1-1$ is at most
	$(1+U\|q\|_2+W\|q\|_2^2)8P/(0.8\|q\|_2)<2.4\cdot10^{-6}$ up to $\|q\|_2=50$.
	The denominator $1-W/k^2$ is at least $0.246$; the final allowance
	$0.0001$ is therefore sufficient in the $U$ bound.
	
	For $W\le0.025$, use \eqref{joins:eq:ratio-data} and
	\eqref{joins:eq:ratio-error} with $L_0=4$. The following table gives
	successive lower bounds for $\|q\|_2$, upper bounds for $U,\kappa$, the
	choice of $\eta$ in the Cauchy--Schwarz bound below, and the resulting
	ratio error $\varepsilon$ and radial coefficient $K$.
	\begin{table}[htbp]\centering\small
		\caption{Successive dominant-radius bounds for $250\le N\le300$.}
		\label{joins:tab:dominant-250}
		\begin{tabular}{@{}rrrrrrr@{}}\toprule
			$W$ upper & $\|q\|_2$ lower & $U$ upper & $\kappa$ upper & $\eta$ & $\varepsilon$ upper & $K$ lower\\\midrule
			$0.025$ & $113.53$ & $1.0699$ & $2.785$ & $0.104$ & $0.934$ & $0.656$\\
			$0.0135$ & $118.88$ & $1.0330$ & $2.431$ & $0.057$ & $0.554$ & $1.218$\\
			$0.0070$ & $121.65$ & $1.0161$ & $2.273$ & $0.038$ & $0.379$ & $1.480$\\
			$0.00565$ & $122.20$ & $1.0128$ & $2.243$ & $0.038$ & $0.345$ & $1.528$\\\bottomrule
		\end{tabular}
	\end{table}
	To verify the last column, put
	$b=\sqrt W/(0.75-\sqrt{W/(1-W)})$ and
	$M_0=2\sqrt{U^2-c^2}/c^2$. Apply
	$2M_0\sqrt{V_SY_S}\le\eta V_S+M_0^2Y_S/\eta$ and
	$Y_S\le8.18\mathcal G_S$, since $a>0.99098$ in the present range.
	The lower bound for $K$ is
	$\min(2c/U^2-\varepsilon-\eta,1/b-\kappa)$, using
	\eqref{joins:eq:large-rest}. The remaining coefficient
	$1-(8.18/\|q\|_2)(4/c+M_0^2/\eta)$ of $\mathcal G_S$ exceeds
	$0.06,0.11,0.17,0.24$, respectively. Thus
	$\mathcal G+\operatorname{Re}(Q-T)\ge K V/\|q\|_2-10^{-12}$.
	By \eqref{outer:eq:dominant-slack}, the first three rows imply
	$W<0.0135,0.007,0.00565$ in succession. The last row gives
	$V<0.655\|q\|_2$, $|Q-T|<1.470$, $\delta\|q\|_2<1.021$,
	$\operatorname{Re}T\ge(N-2.338)/2$, and $R\ge(N-5.278)/2$.
	It follows that $X\le3.139$, all remaining $r_i<3.65$, and
	$\sum_{i\ne j_0}(r_i^2-\ell^2)<13.1$. The disk yields
	$\operatorname{Re}T\ge(N-1)\ell-0.112$ and
	$\sum_{i\ne j_0}|q_i-\ell|^2<13.22$. Since $|T|\ge123.83$,
	\eqref{outer:eq:centering-lower} gives
	$\operatorname{Re}(B/T)\ge\ell-0.109$.
	With the last ratio error in Table~\ref{joins:tab:dominant-250},
	$\operatorname{Re}(Q-T)>2\ell-0.218-0.345\cdot0.655>0.55$.
	Consequently
	\[
	X\le2\ell-N\delta\ell-0.55+13.1h/(2a)\le2\ell-0.55<\ell,
	\]
	contrary to $X\ge\ell$ by \eqref{eq:peak}.
	
	For smaller designated radii, the checked limits leave more than
	$0.00010\gamma_j I_j$ for each charged index or
	$0.00015\gamma_j/D^2$ in the transfer case. For uncharged indices,
	\eqref{outer:eq:allocation} leaves more than
	$0.005(1-m_j^2)\gamma_j$ as in Appendix~\ref{cert:S.H.2-section-34},
	now using $A>0.96\sqrt{250}>15.17$. Moreover $I_j>0.46$:
	in \eqref{joins:eq:mass-lower}, $D\|q\|_2>0.687\sqrt{250}$ and
	$D\le1/0.96$, so the lower densities $e^{-1.051u}$ on $[0,1]$ and
	$e^{-0.583(1+u^2)}$ on $[1,3]$ give $D^2I_j>0.52$.
	The telescoping comparison yields
	$\sigma>0.008a\|q\|_2 D^2/N>0.00362\|q\|_2/N$. Using
	$\sqrt N\le\|q\|_2\le N/\sqrt2$, the total residual exceeds
	\[
	\begin{aligned}
		&\min(0.000046,0.005\cdot0.249N/\|q\|_2^2)\cdot0.00362\|q\|_2/N\\
		&\quad\ge\min\left(\frac{0.000046\cdot0.00362}{\sqrt N},
		\frac{0.005\cdot0.249\cdot0.00362\sqrt2}{N}\right)>e^{-1}N^{-3.2}.
	\end{aligned}
	\]
	This contradicts \eqref{outer:eq:signed-loss}. The 21 outward
	rational drift endpoints are recorded in \TZfile{arithmetic/drift.tsv}{\texttt{drift.tsv}}.
	\FloatBarrier

	\section{The finite grids}\label{cert:S.G}
	
	\noindent\textit{Certificate family G.}
	The finite-grid verification supports Step~5 of Lemma~\ref{lem:degrees}
	for $80\le N\le250$. The grid index records the checker and transcript
	line for each individual or grouped call: 2,137 common calls, 6,543
	supplementary calls for $90\le N\le250$, and 1,780 required fixed keys
	for $80\le N\le89$. Lemmas~\ref{lem:uniform-low-entropy}
	and~\ref{lem:dominant-excess} exclude the indicated low-entropy and
	eligible dominant-radius ranges on their stated domains.
	The remaining closed cells use the inequalities below. The program
	argument specifying degree zero denotes the common schedule; the
	actual physical degree intervals are recorded in its argument vector.
	The source files, input partitions and outputs are listed under
	certificate family G in the archive.
	
	\subsection{Weighted moment bounds for a deleted factor}\label{cert:S.G.1}
	
	\subsubsection{Additional middle-annulus estimates}\label{cert:S.G.1-section-1}
	
	We use \eqref{outer:eq:notation}--\eqref{outer:eq:products},
	$C_j=m_j^2-b_j^2$, $\mathcal Q=\sum_{j=1}^N(C_j)_+$,
	$K=D^2-1+\mathcal Q$, and the reflected lower bound $\Lambda$ in
	\eqref{mid:eq:strong-reflection}. The normalized coordinate $u=t/A$
	belongs to $[0,1]$. The next four bounds refine the weighted
	absolute and signed integral tests in Appendix~\ref{cert:S.M}.
	
	\step{1. The maximum deleted weight.}
	On the admissible interval for $b$, the function
	$(1/\|q\|_2+ab)^2/(1+tb)$ is increasing in $b$, since its derivative
	has the sign of $2a+atb-t/\|q\|_2\ge a(1-a\ell)>0$.
	Thus its maximum occurs at the upper support endpoint $b_{\max}$;
	on the support $C_j>0$ the smaller upper endpoint $b_+$ may be
	used. By \eqref{outer:eq:weighted},
	\[
	V(t)=\sum_{j=1}^N\frac{m_j^2}{1+tb_j}
	\ge y+\frac{a^2(1-u)^2D^2}{1+tb_{\max}}.
	\]
	
	\step{2. Joint angular and reflected loss.}
	Equations \eqref{mid:eq:reflected-curvature} and
	\eqref{eq:reflected-factor-square} give
	\begin{equation}\label{grid:eq:individual-reflection}
		2A\gamma_j-A^2C_j=\frac{|a+hq_j|^2-1}h=r_j^2(1-|\zeta_j|^2).
	\end{equation}
	Using \eqref{outer:eq:square-gap} without discarding its endpoint
	term, and $\sum_{j=1}^N\log\rho_j\ge \Lambda$, we obtain a lower bound
	for the full angular exponent:
	\[
	\frac{\sigma t(1-u)+u^2 \Lambda/h}{(1+b_{\max}t)^2}.
	\]
	Indeed the square difference is
	$2t(1-u)\gamma_j+u^2 r_j^2(1-|\zeta_j|^2)$, and
	$h r_j^2(1-|\zeta_j|^2)\ge2\log\rho_j$.
	Apply the convex deletion inequality as in
	\eqref{mid:eq:weighted-deletion}, using the maximum omitted
	weight from Step~1. For the signed curvature contribution,
	\eqref{outer:eq:weighted} gives the exact identity
	\begin{equation}\label{grid:eq:exact-curvature}
		\sum_{j=1}^N\frac{-C_j}{1+tb_j}
		=-y+[1-a^2(1-u)^2]\sum_{j=1}^N\frac{b_j^2}{1+tb_j}.
	\end{equation}
	This may improve \eqref{mid:eq:curvature-lower} without a
	separate estimate of the two signs.
	
	\step{3. Weighted radii on the positive support.}
	Assume $\mathcal Q>0$ and use the weights
	$(C_j)_+/\mathcal Q$. On their support,
	\[
	A^2 C_j=a^2/h-h(r_j-1/h)^2\le a^2/h.
	\]
	The weighted mean $r_C=\sum_j r_j(C_j)_+/\mathcal Q$ satisfies
	\begin{equation}\label{grid:eq:weighted-radius}
		r_C\le\min\left\{1+\sqrt{\frac{1-y}{y}}\sqrt{\frac{y}{h\mathcal Q}-1},
		\frac{1+a\sqrt{1-h\mathcal Q/y}}h\right\}.
	\end{equation}
	For the first inequality apply Cauchy--Schwarz to the covariance
	of $r_j$ and $(C_j)_+$, using $(C_j)_+\le a^2/(hA^2)$.
	For the second apply the weighted Cauchy--Schwarz inequality to
	$r_j-1/h$ and use
	$\sum_j(C_j)_+^2/\mathcal Q\ge\mathcal Q/N$.
	Weighted Jensen now gives
	\begin{equation}\label{grid:eq:weighted-jensen}
		\sum_{j=1}^N\frac{(C_j)_+}{(1+tb_j)^2}
		\ge\frac{\mathcal Q}{[1+(r_C-1)u]^2}.
	\end{equation}
	To omit an index, apply convexity with weights proportional to
	$(C_j)_+/(1+tb_j)^2$, or subtract
	$C_{\max}/(1-t\ell/\|q\|_2)^2$ from the full lower bound, using
	\eqref{mid:eq:maximum-charge}. The deletion comparisons derived from \eqref{grid:eq:weighted-jensen} are implemented in
	\TZfile{proof/upstream_checked/sources/cutoff-201/mid2.cpp}{\texttt{mid2.cpp}}. In addition, \eqref{eq:ref} gives
	\[
	\sum_{j=1}^N\log\rho_j\ge\log[1+h(N-a\|q\|_2\sigma/2)].
	\]
	A trial upper bound on $\sigma$ therefore yields an improved
	reflected lower bound, which can be inserted into \eqref{mid:eq:drift}.
	Bisection retains a certified lower value if a subsequent comparison
	is inconclusive.
	
	\step{4. Two-moment radial enclosures.}
	For a real list with mean zero, variance $v$, and entries in
	$[-b,c]$, $b,c>0$, the largest mean of a function $f$ with
	$f'''\le0$ is bounded by the two-point law on $\{-b,v/b\}$
	with the prescribed mean and variance. The smallest mean is
	bounded by the law on $\{-v/c,c\}$. This follows from quadratic
	Hermite interpolation, with double contact at the interior
	node: the interpolation remainder has the required sign because
	$f'''\le0$. Both laws have the prescribed first two moments, and
	$v\le bc$ places both interior nodes in the support interval.
	For $f(x)=\phi(tx)$, $\phi'''(x)=-2/(1+x)^3<0$.
	Writing $\psi(x)=\phi(x)/x^2$ with $\psi(0)=1/2$, the upper
	logarithmic bound for $L(t)$ is, for example,
	\begin{equation}\label{grid:eq:radau-upper}
		\log L(t)\le-D^2t^2\frac{c\psi(ct)+(v/c)\psi(-vt/c)}{c+v/c},
		\qquad v=D^2/N.
	\end{equation}
	The lower bound is obtained from the law with left endpoint $-b$.
	The formulas are evaluated by continuity when $v=0$.
	
	\subsubsection{Stronger deleted-sum cap}\label{cert:S.G.1-section-16}
	
	Fix an index $j$ and set
	$Y=(1+a)\sum_{i\ne j}(r_i-\ell)$, $\delta=1-a$.
	By \eqref{eq:ref} and $x\le1$,
	\[
	1+N\delta(1+a)(1-a/2)
	\le(1+aN\delta-\delta Y)e^{\delta Y}.
	\]
	When $\delta Y<1$, the right side is at most
	$1+aN\delta/(1-\delta Y)$, by $e^v\le1/(1-v)$ for $0\le v<1$.
	Rearranging gives the following bound; it also holds trivially
	when $\delta Y\ge1$:
	\begin{equation}\label{grid:eq:deleted-cap}
		\sum_{i\ne j}(r_i-\ell)\ge
		\frac{1+a/2}{(1+a)^2(1-a/2)}.
	\end{equation}
	Its right side tends to $3/4$ at $a=1$. The stronger version
	uses $1-ax/2$ in place of $1-a/2$ in the initial reflected
	lower bound, thereby retaining the additional angular restriction.
	
	\subsection{Middle grid and radial moments}\label{cert:S.G.2}
	
	Use the common notation of Appendix~\ref{cert:S.G.1} and the
	primitive \eqref{outer:eq:primitive}. Let
	$\lambda_j=\log|a+hq_j|\ge0$, so $\sum_{j=1}^N\lambda_j\ge \Lambda$.
	The initial cells have $a\in[k/64,(k+1)/64]\cap[0.24,0.94]$,
	$D\in[j/16,(j+1)/16]\cap[0,1.90]$, $\mathcal Q\in[0,1]$, and
	continuous $N\in[150,200]$. Feasibility requires $aD<1$ by
	\eqref{outer:eq:notation}. The following estimate bounds the
	remaining range of $D$.
	For $D\ge1.8$, $a<0.8$, $a\ge0.24$ and $N\ge100$, the radial
	majorant \eqref{eq:scaled-log-derivative} gives first moment at
	most $3/D^2\le0.926$. The reflected endpoint satisfies
	\[
	|F(a)|\le[1+100(1-0.8^2)(1-0.8/2)]^{-8/9}<0.065.
	\]
	Also $aP\le a(1+1.8a\sqrt N)e^{-1.8a\sqrt N}$, at most
	$0.24(1+4.32)e^{-4.32}<0.017$ on this range. Rather than add
	this primitive estimate, integrate the radial majorant exactly:
	\begin{equation}\label{grid:eq:tail-payment}
		\int_0^A tM(t)\,dt\le
		\frac{3-[(AD)^2+3AD+3]e^{-AD}}{D^2}.
	\end{equation}
	The subtracted term dominates $a(1+AD)e^{-AD}\ge aP$.
	Indeed $(v^2+3v+3)/(1+v)>\max(3,v)$ for $v>0$ and
	$aD^2<D$, whereas $AD\ge2.4D$. This argument works for every
	feasible $D\ge1.8$, including $D>1.9$ (the coarser integral
	bound $3/D^2$ has further slack when $D\ge\sqrt3+0.1$).
	Consequently \eqref{outer:eq:necessary} would give
	$1<0.926+0.065<1$. This excludes the entire large-$D$ range.
	
	\subsubsection{Radial and angular bounds}\label{cert:S.G.2-section-4}
	
	Use the two-moment bounds \eqref{grid:eq:radau-upper} and its lower
	counterpart. Let $\lambda_{\max}=\log(a+hr_{\max})$ be an upper
	bound for each $\lambda_j$. Cauchy--Schwarz, after subtracting the
	uniform weights, gives
	\[
	\frac{\sum_j\lambda_j b_j}{\sum_j\lambda_j}
	\le D\sqrt{\lambda_{\max}/\Lambda-1/N}.
	\]
	If $b_\lambda$ is the smaller of this bound and $b_{\max}$,
	weighted Jensen gives
	\begin{equation}\label{grid:eq:reflection-weight}
		\sum_{j=1}^N\frac{\lambda_j}{(1+tb_j)^2}
		\ge\frac{\Lambda}{(1+b_\lambda t)^2}.
	\end{equation}
	The upper endpoints of any interval enclosure for the support
	bounds may be substituted in the monotone inequalities and in the
	Radau comparisons.
	
	There is a separate angular loss on the negative-curvature support.
	If $C_j<0$, then $b_j>m_j$: by the disk $b_j\ge-\ell/\|q\|_2$
	and $m_j\ge\ell/\|q\|_2$, so $b_j<-m_j$ is impossible. Hence
	\[
	-\log\frac{|1-t\widehat q_j|}{1+tb_j}
	\ge\log\frac{1+tb_j}{1+tm_j}
	\ge\frac{t(-C_j)}{(b_j+m_j)(1+tb_j)}.
	\]
	The last inequality follows from $-\log(1-v)\ge v$.
	Using \eqref{mid:eq:curvature} and \eqref{grid:eq:weighted-jensen}
	on the disjoint negative and positive supports gives respective
	lower total exponents
	\begin{equation}\label{grid:eq:two-support-exponents}
		\begin{aligned}
			q_-&=\frac{tK}{[(1+a)b_{\max}+1/\|q\|_2](1+tb_{\max})},\\
			q_+&=\frac{t(A-t)\mathcal Q}{2(1+tb_C)^2},
			\qquad b_C=(r_C-1)/A.
		\end{aligned}
	\end{equation}
	The positive exponent uses \eqref{outer:eq:square-gap} and
	$\gamma_j\ge A(C_j)_+/2$. Let $v_j\ge0$ be weights with sum $V$,
	with $v_j\le u_+$ on the positive support and $v_j\le u_-$ on
	the negative support (here $u_+,u_-$ are support bounds, not
	positive and negative parts of a single variable).
	The weighted defect after one deletion is at least
	\begin{equation}\label{grid:eq:two-support-loss}
		\begin{aligned}
			&(V-u_+)_+(1-e^{-q_+})\\
			&\qquad+e^{-q_+}(V-u_-)_+(1-e^{-q_-}).
		\end{aligned}
	\end{equation}
	The exchanged formula also holds. To see the first bound,
	decrease the nonnegative individual exponents on each support to
	the indicated total. For either support with total $q$ and omitted
	exponent $w_j$, the increase in $e^{-q}$ from the omission is
	$e^{-q}(e^{w_j}-1)$, and
	$\sum_j(e^{w_j}-1)\le e^q-1$. Thus the weighted loss on that support
	is at least $(V-u)_+(1-e^{-q})$. Combine the two support losses
	by $1-e^{-(x+y)}=(1-e^{-x})+e^{-x}(1-e^{-y})$ and $x\le q_+$
	for the reduced positive exponents. The bounds with positive parts
	also follow by retaining the trivial bound zero on each support.
	Taking $v_j=m_j^2/(1+tb_j)$ gives the defect for the signed and
	absolute first-moment tests.
	
	\subsubsection{Centered absolute moment}\label{cert:S.G.2-section-14}
	
	For $c\ge0$ with $c\max_jm_j<1$, use the identity
	\eqref{mid:eq:centered-deletion} and the primitive
	\eqref{outer:eq:primitive}. Define
	\[
	W(c)=\sum_{j=1}^N\frac{m_j^2}{1-cm_j}.
	\]
	The centered first-moment integrand is at most
	$|t-c|\sum_jm_j^2|\widetilde F_j(t)|/(1-cm_j)$ and the
	additional primitive coefficient is at most $cW(c)$.
	Since $m_j=1/\|q\|_2+ab_j$, partial fractions give
	\[
	\sum_{j=1}^N\frac{m_j^2}{(1+tb_j)(1-cm_j)}
	=\frac{tV(t)+caW(c)}{t(1-c/\|q\|_2)+ca},
	\]
	with its continuous value when both $c$ and $t$ vanish.
	Equation \eqref{grid:eq:two-support-loss} remains valid with
	weights $m_j^2/[(1+tb_j)(1-cm_j)]$.
	
	A first bound for $W(c)$ is
	$1+c\sum_jm_j^3/(1-c\max_jm_j)$. For the sharper bound, under
	uniform weights the normalized radii $m_j$ have mean $u=1/\|q\|_2$
	and variance $v=a^2D^2/N$. Given an upper support bound $u+g$,
	$g>0$, the law on $u-v/g$ and $u+g$ has the prescribed mean and variance and
	maximizes the mean of $m^2/(1-cm)$ by quadratic Hermite
	interpolation (the third derivative is nonnegative).
	Its normalized third-moment sum is
	$M_3=u(1+2a^2D^2)+(g-v/g)a^2D^2$.
	Writing $r_l=u-v/g$ and $r_h=u+g$, polynomial division on the two
	support points gives
	\[
	W(c)\le1+\frac{c(M_3-cr_l r_h)}{(1-cr_l)(1-cr_h)}.
	\]
	At zero variance use the constant list. Each fixed admissible $c$
	provides an independent test; a strict upper bound below one
	for the resulting centered estimate excludes the box.
	
	\subsubsection{Signed integration and certification}\label{cert:S.G.2-section-22}
	
	The signed curvature identity \eqref{grid:eq:exact-curvature}
	can be integrated either in $t/A$ or directly in $t$.
	For integration in $t$, the last panel, which may extend beyond the
	lower bound for $A$, contributes at worst its negative part in
	a lower estimate and its nonnegative upper in an upper estimate.
	For the additional concavity test, enclose the panel coefficients
	on the entire $\mathcal Q$-interval. The lower angular bounds are
	fixed constants or terms of the form $v(1-e^{-k\mathcal Q-d})$,
	including the separately verified bound \eqref{grid:eq:two-support-loss}.
	Use a constant lower curvature bound or the affine lower bound
	\[
	\frac{D^2-1}{1+b_{\max}t}
	-\mathcal Q\left[\frac1{1-t\ell/\|q\|_2}-\frac1{1+b_{\max}t}\right].
	\]
	Multiplication by the enclosed positive $L(t)$ amounts to taking the
	minimum of two positive multiples of the selected concave lower
	function. The minimum is concave in $\mathcal Q$. On a partial
	panel, taking the minimum with zero also preserves concavity.
	Thus the integral of a selected concave lower function is bounded
	below by its chord in $\mathcal Q$. Positive total comparisons at
	both endpoints certify the entire $\mathcal Q$-interval.
	The witness in \TZfile{proof/upstream_checked/sources/cutoff-151/mid10.cpp}{\texttt{mid10.cpp}} uses 56 panels and at most
	15,000 nodes per raw parameter slab; all 1,207 slabs were certified.
	
	\subsection{Boundary grid and the small-entropy estimate}\label{cert:S.G.3}
	
	For $0.94\le a<1$, apply the angular criteria of
	Appendix~\ref{cert:S.G.4}. For $E\ge2.5$ use the following two
	improvements. If $R=m\|q\|_2$ is the largest reciprocal modulus, then
	\begin{equation}\label{grid:eq:entropy-largest}
		E\ge\phi(R-1)+[(1-m^2)\|q\|_2^2-N+2R-1]_+
		\psi_0((r_{\rm rest,max}-1)_+),
	\end{equation}
	where
	\begin{equation}\label{grid:eq:psi0}
		\psi_0(v)=\frac{1/8}{1+v/3}+\frac{3/8}{1+7v/9}
		\le\frac{\phi(v)}{v^2}\quad(v>0),\qquad \psi_0(0)=1/2.
	\end{equation}
	The bracket in \eqref{grid:eq:entropy-largest} is the sum of squared
	radial deviations of the other indices. Use the decrease of
	$\phi(v)/v^2$ and Jensen on $[0,1/2]$ and $[1/2,1]$ in its integral
	representation to obtain \eqref{grid:eq:psi0}. In addition, the
	endpoint and primitive in \eqref{outer:eq:necessary} are at most
	\begin{equation}\label{grid:eq:endpoint-sum}
		a e^{-E}+\min(e^{-E},e^{-8\Lambda/9}).
	\end{equation}
	For the 900 boundary boxes, the $a$-endpoints are
	$0.94,0.95,0.965,0.98,0.99,0.995,1$, and the $y$-endpoints are
	\[
	0,\ 0.022,\ 0.025,\ 0.028,\ 0.033,\ 0.04,\ 0.055,\ 0.08,\ 0.12,
	0.17,\ 0.24,\ 0.35,\ 0.50,\ 0.72,\ 0.9,\ 1.
	\]
	The $m$-endpoints are those in Appendix~\ref{cert:S.G.4}.
	The combined witnesses use (panels, subsidiary bands) equal to
	$(54,8)$, $(100,16)$, and $(108,18)$. The last version additionally
	uses the eligible dominant-radius criterion below.
	
	\subsubsection{\texorpdfstring{The range $E\le2.5$}{The range E<=2.5}}\label{cert:S.G.3-section-6}
	
	For $N\ge150$ and $\operatorname{Re}G>a/4$, the mean real part
	of the unmarked zeros exceeds $0.245a$. Choose the shifted
	endpoint $2a/5$. The mean squared distance to the unmarked zeros
	is at most $1-0.036a^2$, and the marked factor gives
	$|p(2a/5)|\le0.6e^{-0.018Na^2}$.
	By \eqref{outer:eq:shifted-decay}, with $b=2/5$, the decay
	coefficient on $0\le u\le3/5$ is
	$a^2(N-9.78E-4)/5-1-1.63E>0.123a^2N$.
	The last comparison follows at $N=150$, $a=0.94$, $E=2.5$,
	and improves with $N,a$ and decreasing $E$.
	The first-moment error is at most
	$1.121/(0.123^2a^2N)<0.560$, the endpoint error is below
	$e^{-0.123a^2N(3/5)}<0.00006$, and the shifted primitive
	is below $0.056$. Their sum is less than one.
	
	For $\operatorname{Re}G\le a/4$, set $b_0=1-a^2/2$ and define
	\[
	S(r)=\frac{(r-1)^2}{\phi(r-1)},\qquad
	T(r)=S(r)\frac{2r+1}{r^2},\qquad S(1)=2,\quad T(1)=6.
	\]
	The function $S$ increases by the integral representation used in
	\eqref{eq:entropy-quadratic}. Since
	$T(r)=(r^{-2}-1+2(r-1))/\phi(r-1)$, the derivative comparison
	in the proof of \eqref{outer:eq:inverse-entropy} shows that $T$
	decreases. With weights
	$\phi(r_j-1)/E$ (and continuity at $E=0$),
	\[
	s=1+\frac EN\E_\phi S(r),\qquad
	\E r^{-2}=1+\frac EN\E_\phi T(r).
	\]
	If $S(r)\le K$, then Cauchy--Schwarz and
	\eqref{outer:eq:centroid-inverse} give
	\begin{equation}\label{grid:eq:correlated-inverse}
		B^2\le b_0+\frac EN\left[\max(2b_0+10.36,Kb_0+6)
		+10.36K E/N\right].
	\end{equation}
	Indeed split the weighted sum of $S(r)b_0+T(r)$ at $r=1$,
	using $S(r)\le2$ for $r\le1$ and $T(r)\le6$ for $r\ge1$.
	Initially take $K=7.25$ as in Appendix~\ref{cert:S.G.6}.
	Using \eqref{grid:eq:correlated-inverse} in \eqref{outer:eq:first-centroid} gives
	\begin{equation}\label{grid:eq:entropy-iteration}
		P,|\mu|\ge1-\frac{(1+KE/N)a^2N}{[N(1-B)-1]^2}-e^{-N(1-B)}.
	\end{equation}
	Replace the entropy upper bound using the lower bound for $P$ in
	\eqref{grid:eq:entropy-iteration}, and use $K=5$ when $E<1$, since $\phi(2.2)>1$ and
	$2.2^2/\phi(2.2)<5$. Use $K=3.26$ when $E<\phi(1)$.
	On the five radius intervals
	\[
	[0.94,0.945],\ [0.945,0.95],\ [0.95,0.96],\ [0.96,0.975],\ [0.975,1],
	\]
	insert the lower $a$-endpoint into $b_0$ and the upper endpoint
	in the first-moment error. Each error bound decreases with
	$N\ge150$: $B$ decreases as the entropy-to-degree ratio decreases,
	and $N/[N(1-B)-1]^2$ decreases. After four iterations, the centered
	coefficient in \eqref{outer:eq:centered-primitive} is bounded by
	\[
	\frac{a^2(1+1/N)(3.26/P+2N)}{N^2(1-B-2/N)^3}<0.998
	\]
	in all five intervals, and $20N^2B^{N-1}<0.001$ in
	\eqref{outer:eq:cayley-endpoint}. The argument with
	$X=1-aP|\mu|$ in Appendix~\ref{cert:S.H.2-section-4} then gives
	$X<0.999X$, a contradiction. The outward evaluations are provided
	by \TZfile{proof/upstream_checked/sources/cutoff-151/smallcheck.py}{\texttt{smallcheck.py}}.
	
	\subsubsection{\texorpdfstring{Dominant residue with $W\le0.025$ and $(1-a)R\le1$}{Dominant residue with W<=0.025 and (1-a)R<=1}}
	\label{cert:S.G.3-section-16}
	
	Use the distinguished reciprocal $Q$, the sum $T$ of the other
	reciprocals, and the moments in Appendix~\ref{cert:S.U.3-spike}.
	The ratio estimate \eqref{joins:eq:ratio-error} works with any
	remaining radius cap $L_0<cH_0$ instead of $4$, because its proof
	uses only $|T-q_i|\ge c\|q\|_2-L_0$ and $|q_i/T|\le L_0/(c\|q\|_2)$.
	For $150\le N\le200$, initially $\|q\|_2\ge\sqrt{149/0.1}>38.6$,
	$R>38.1$, $\|q\|_2\le\sqrt{N+N^2/4}<101$, and
	$W\ge149/(4\cdot101^2)$. The raw endpoint bound $e^{2.5-R}$
	in \eqref{outer:eq:dominant-moment} makes the allowance $0.0001$
	sufficient in the $\kappa,U$ recurrences, even after multiplication
	by $2\cdot101^2\cdot201/W$. After the first norm update $\|q\|_2>60$;
	the allowance $10^{-7}$ in the final ratio estimate is sufficient
	on that improved range.
	
	For an integer strip $N_0\le N\le N_1$, start at $w=0.025$ and
	\[
	H_* =\sqrt{(N_0-1)/(4w)},\quad H^*=\sqrt{N_1+N_1^2/4},\quad
	a_*=\max(0.94,1-1/(\sqrt{1-w}H_*)).
	\]
	Here $H_*,H^*$ are lower and upper bounds for $\|q\|_2$.
	At each stage put $p=\sqrt{1-w}$, $k=p-2.5/H_*$, compute $U$
	and $\kappa$ by \eqref{outer:eq:coarse-U}--\eqref{outer:eq:kappa-update}
	with five refinements of $\kappa$, and update
	\[
	H_*\leftarrow\max\left(H_*,\frac{N_0-1}{2(U+w/(a_*p))}\right).
	\]
	Update $a_*$ by the same formula as initially, and put
	$\delta^*=1/(pH_*)$, $\ell^*=1/(1+a_*)$, $s_0=(1+a_*)/(2a_*)$.
	Use $v=wH^*$ as an upper bound for $V/\|q\|_2$.
	The disk and the moment recurrence give $|Q-T|\le\kappa v$,
	$\operatorname{Re}T\ge(N-1)/2-s_0v/p$, and hence
	$X=\sum_{i\ne j_0}(r_i-\ell)\le1+(s_0/p+\kappa)v$.
	Retain any smaller previously certified bound for $X$.
	The exact mass relations imply
	\begin{equation}\label{grid:eq:residual-cap}
		\|q\|_2\ge N-(N-1)\ell^*-X,
		\qquad \sum_{i\ne j_0}(r_i^2-\ell^2)\le C:=X(X+2\ell^*),
	\end{equation}
	where $X$ on the right sides denotes its certified upper bound.
	Increase $H_*$ using $N=N_0$ in the first inequality of
	\eqref{grid:eq:residual-cap} and replace
	$v$ by the smaller of its previous value and
	\[
	\max_{N\in\{N_0,N_1\}}
	\frac{(N-1)(\ell^*)^2+C}{N(1-\ell^*)+\ell^*-X}.
	\]
	This bounds $V/\|q\|_2$ because the ratio of the two affine functions
	of $N$ attains its maximum at an endpoint.
	Then put $w\leftarrow\min(w,v/H_*)$, recompute $p,k,c=p-2/H_*$,
	and let $L_0=X+\ell^*$. Obtain the ratio error $\varepsilon(L_0)$
	from \eqref{joins:eq:ratio-error} with $c'=c-L_0/H_*$, using
	allowance $10^{-7}$. By the disk,
	\[
	\operatorname{Re}T\ge T_0:=(N_0-1)/2-s_0\delta^*C,
	\qquad\sum_{i\ne j_0}|q_i-\ell|^2\le C+2\ell s_0\delta^*C.
	\]
	Using \eqref{outer:eq:centering-lower} and
	\eqref{outer:eq:dominant-difference} gives
	\begin{equation}\label{grid:eq:signed-residue}
		\operatorname{Re}(Q-T)\ge2\ell-2B_0-\varepsilon(L_0)v-10^{-7},
		\qquad B_0=\frac{C(1+3\ell^*s_0\delta^*)}{T_0}.
	\end{equation}
	Moreover
	$X\le2\ell-\operatorname{Re}(Q-T)+\delta(s_0C-N\ell)$.
	Substituting \eqref{grid:eq:signed-residue} gives the next bound for $X$:
	\begin{equation}\label{grid:eq:X-update}
		2B_0+\varepsilon(L_0)v+\delta^*(s_0C-N_0/2)_++10^{-7}.
	\end{equation}
	Repeat the update \eqref{grid:eq:X-update}, retaining smaller available upper bounds.
	Equation \eqref{grid:eq:deleted-cap} is contradicted once
	$X<(1+a_*/2)/[4(1-a_*/2)]$. Four rounds suffice on the five
	integer strips $[150,160]$, $[160,170]$, $[170,180]$, $[180,190]$,
	$[190,200]$, with final upper bounds
	$0.611,0.424,0.313,0.222,0.173$, respectively, against lower bounds
	exceeding $0.735,0.736,0.737,0.738,0.739$. The program
	\TZfile{proof/upstream_checked/sources/cutoff-151/domaudit.py}{\texttt{domaudit.py}} verifies each expression using 144-bit
	fixed-point rounding.
	
	\subsection{Angular loss on the boundary grid}\label{cert:S.G.4}
	
	Assume $E\ge E_0$. Use \eqref{outer:eq:notation},
	\eqref{outer:eq:products} and \eqref{mid:eq:curvature}. The variable
	$m=\max_jm_j$ is the largest reciprocal modulus divided by $\|q\|_2$.
	The verifier combines the drift, signed-integral and dominant-radius
	criteria. In Appendix~\ref{cert:S.G.3}, the same inequalities are
	used for $E\ge2.5$ after replacing the endpoint upper bound by
	\eqref{grid:eq:endpoint-sum}.
	
	\step{Feasibility.}
	Since $m_j\ge\ell/\|q\|_2$, $\sum_{j=1}^N m_j^2=1$, and
	$(r_j-\ell)(m\|q\|_2-r_j)\ge0$, we have
	\begin{equation}\label{grid:eq:angular-feasible}
		\begin{gathered}
			\frac1{\sqrt N}\le m\le\sqrt{1-(N-1)\ell^2/\|q\|_2^2},\qquad
			m\ge\frac{1/y-\ell}{(1-\ell)\|q\|_2},\\
			m\le\frac{Na\ell+\ell-(1+a/2)/[(1+a)^2(1-a/2)]}{\|q\|_2},\\
			E\le0.774(\|q\|_2^2-N).
		\end{gathered}
	\end{equation}
	The third bound is \eqref{grid:eq:deleted-cap}; the last uses
	$\phi(v)/v^2\le4(\log2-1/2)<0.774$ for $v\ge-1/2$.
	After designating an index attaining $m$, each remaining radius
	is at most
	\[
	\min\left(m,\sqrt{1-m^2-(N-2)\ell^2/\|q\|_2^2}\right).
	\]
	The lower drift bound is
	$\max(0,A(1-D^2)/2+\Lambda/(hA))$ by \eqref{mid:eq:drift}.
	For $a=1$ the quotient $\Lambda/h$ has the continuous value obtained
	from $N(1-a/2)\log(1+x)/x$, with $x=Nh(1-a/2)$.
	
	\step{Upper drift.}
	Fix an index attaining $m$ and put
	$z=(m-1/\|q\|_2)/\sqrt{1-y}$, $c=\sqrt{1-z^2}$.
	The first quantity is its normalized deviation $\omega_j\ge0$.
	Let $m_{\rm rest}$ be an upper bound on the other normalized
	radii. In the Gaussian envelope, when the designated index is
	omitted the deleted exponent is at most $mt-m^2t^2/2$; for any
	other deletion it is at most $\min(1/2,tm_{\rm rest})$. Hence
	\begin{equation}\label{grid:eq:angular-gaussian}
		\begin{aligned}
			M(t)\le e^{-\sigma t+t^2/2}\Big[&m^2 e^{mt-m^2t^2/2}\\
			&+(1-m^2)e^{\min(1/2,tm_{\rm rest})}\Big].
		\end{aligned}
	\end{equation}
	Also $M(t)\le L(t)$ by \eqref{outer:eq:weighted}, and
	\begin{equation}\label{grid:eq:angular-radial}
		L(t)\le\min\left\{(1+zDt)(1+cDt)e^{-(z+c)Dt},
		e^{-E(t/A)^2/[1+a(1-t/A)]}\right\}.
	\end{equation}
	For the first bound, keep the largest deviation and use
	$\sum_{i\ne j}\phi(tb_i)\ge\phi(t\sqrt{\sum_{i\ne j}b_i^2})$,
	which follows from the decrease of $\phi(v)/v^2$.
	The second bound is the entropy envelope proved in
	Appendix~\ref{cert:S.U.2-section-4}. Beyond a cutoff $T_0$,
	$-L'/L\ge D^2T_0/(1+zDT_0)$, because the largest deviation
	is $zD$. This gives an elementary exponential tail; the alternative
	is \eqref{outer:eq:entropy-tail}.
	If the integral of $t$ times the minimum of
	\eqref{grid:eq:angular-gaussian} and \eqref{grid:eq:angular-radial},
	plus $2e^{-E}$, is below one at a trial $\sigma=s_0$, then
	\eqref{outer:eq:necessary} excludes $\sigma\ge s_0$.
	Start with $\sigma\le N/\|q\|_2$. Every bisection either produces a
	smaller certified upper bound or retains the previous bound.
	
	\step{Pointwise angular comparison.}
	For $D>0$, set $u=Dt$, $C=AD$, and $\omega_i=b_i/D$ as in
	Section~\ref{sec:large-degrees}. Write
	$J_i=D^2I_i=\int_0^C uL_i(u/D)\,du$ for the scaled radial mass
	(the subscript distinguishes it from the primitive $J(w)$).
	For $s_0\ge\sigma>0$ and $0\le\lambda<1$, use the weights
	\[
	w_i=(1-\lambda)\gamma_i/\sigma+\lambda m_i^2,\qquad
	\sum_{i=1}^N w_i=1.
	\]
	For $\gamma_i>0$, choose $0\le\kappa_i\le2/A$ with
	$\kappa_i\ge C_i/\gamma_i$ and put
	\[
	f_i^*(t)=\frac{t(1-\kappa_i t/2)}{(1+tb_i)^2}.
	\]
	By \eqref{outer:eq:square-gap},
	\begin{equation}\label{grid:eq:exact-angular-factor}
		\frac{|1-t\widehat q_i|}{1+tb_i}\le\sqrt{1-2\gamma_i f_i^*(t)}.
	\end{equation}
	For $C_i\le0$ take $\kappa_i=0$. Otherwise $2/A$ is admissible;
	if $g_i\le\gamma_i$ is a positive lower bound, take
	$\kappa_i=\min(2/A,(C_i)_+/g_i)$.
	The first $L+1$ nonnegative terms of the logarithmic series in
	\eqref{grid:eq:exact-angular-factor} give a logarithmic loss at
	least $\gamma_i\mathcal K_i(t)$, where
	\begin{equation}\label{grid:eq:log-decrement}
		\mathcal K_i(t)=f_i^*(t)\sum_{l=0}^L
		\frac{(2g_i f_i^*(t))^l}{l+1},\qquad L=3\text{ or }7.
	\end{equation}
	Zeros of a factor are handled by continuity. Jensen with weights
	$w_i$ and the omitted weight assigned exponent zero now gives
	simultaneous contributions $D^2\Psi\ge\sum_{j=1}^N D^2\Psi_j$, with
	\[
	D^2\Psi_j=\gamma_j\int_0^C uL_j(u/D)V_j(u)
	\frac{1-e^{-s_j\mathcal K_j(u/D)}}{s_j}\,du,
	\qquad s_j\ge\gamma_j/w_j.
	\]
	Here $V_j(u)=\sum_{i\ne j}m_i^2(1+\omega_j u)/(1+\omega_i u)$
	as in \eqref{joins:eq:two-weights}. The upper bound
	$s_j=s_0/[1-\lambda+\lambda s_0m_j^2/g_j^+]$ is valid when
	$g_j^+>0$ bounds $\gamma_j$ above; otherwise use
	$s_0/(1-\lambda)$. This follows from
	$\gamma_j/w_j=1/[(1-\lambda)/\sigma+\lambda m_j^2/\gamma_j]$
	and monotonicity of the kernel. Terms with $\gamma_j=0$ have zero
	angular allocation; their signed radial contributions are retained.
	
	If $B\ge0$ bounds the other deviations $\omega_i$, then $V_j(u)$
	is bounded below by the maximum of
	\[
	\begin{aligned}
		&(1-m_j^2)\frac{1+\omega_j u}{1+Bu},\\
		&y(1+\omega_j u)+(1-y)(1-u/C)^2\left[\omega_j^2+
		\frac{(1+\omega_j u)(1-\omega_j^2)}{1+Bu}\right]-m_j^2.
	\end{aligned}
	\]
	The second expression follows by keeping the designated term
	in the exact identity \eqref{outer:eq:weighted}. For $B$ take
	the smaller of $\sqrt{1-\omega_j^2}$ and the bound inferred from
	the other normalized radii using \eqref{grid:eq:angular-feasible}.
	
	\step{Radial density and signed integration.}
	Put $b=\ell/(D\|q\|_2)$ and $A_j=1-\omega_j^2$. The exact identity
	$\log L_j(u/D)=-\omega_j u-\sum_{i\ne j}\phi(\omega_i u)$ and
	monotonicity of $\phi(v)/v^2$ give the bounds
	\begin{equation}\label{grid:eq:angular-density}
		\begin{aligned}
			L_j(u/D)&\ge\exp\left[-\omega_j u-A_j u^2\left(\frac12+
			\frac{bu}3+\frac{(bu)^2}{4(1-bu)}\right)\right],\quad bu<1,\\
			L_j(u/D)&\le\exp[-\omega_j u-A_j u^2\psi_0(Bu)].
		\end{aligned}
	\end{equation}
	For the lower bound expand $\phi(-bu)$ and bound the series tail;
	for the upper bound use \eqref{grid:eq:psi0}. For $U_0<C$ and
	$v=\omega_j+A_jU_0/(1+BU_0)>0$, logarithmic differentiation
	gives $-\frac d{du}\log L_j(u/D)\ge v$ for $u\ge U_0$.
	Thus the tail of $\int uL_j(u/D)\,du$ is at most
	$L_{j,u}(U_0)(U_0/v+1/v^2)$, where $L_{j,u}$ is the upper density
	in \eqref{grid:eq:angular-density}. When $v\ge0$, one may also
	use $L_{j,u}(U_0)(C^2-U_0^2)/2$. The remaining signed term is
	bounded by $\kappa_j$ times this tail.
	
	Let $J_0$ be a common lower bound for $J_j$ and let $K_j$ bound
	$D^2\Psi_j/\gamma_j-\kappa_jJ_j$ below. To obtain $K_j$, integrate
	\[
	u\left[V_j(u)\frac{1-e^{-s_j\mathcal K_j(u/D)}}{s_j}-\kappa_j\right]
	\]
	using the lower density on its positive part and the upper density
	on its negative part, and subtract the tail bound when necessary.
	For $0\le\theta\le1$ set $k_j=K_j+\theta J_0(\kappa_j-2/A)$.
	Since $J_j\ge\theta J_0$, equation
	\eqref{grid:eq:individual-reflection} gives
	\begin{equation}\label{grid:eq:global-signed}
		D^2\left(\Psi-\sum_{j=1}^N C_jI_j\right)
		\ge\sum_{j=1}^N k_j\gamma_j+\frac{2\theta J_0 \Lambda}{hA^2}.
	\end{equation}
	Indeed $\kappa_j\gamma_j\ge(C_j)_+$, and
	$\sum_j(2\gamma_j/A-C_j)\ge2\Lambda/(hA^2)$. The unused part
	$(1-\theta)J_0$ of the radial lower bound permits the addition of
	\[
	(1-\theta)J_0\max((-C_j)_+,(D^2-1)_+)
	\]
	for the designated $j$, using
	$\sum_i(C_i)_-\ge\max((-C_j)_+,(D^2-1)_+)$.
	All inequalities are understood before division by $\gamma_i$
	when $\gamma_i=0$.
	
	Let $k$ be the lower coefficient for the designated largest index
	and $k_R$ the smallest permitted coefficient on the remaining
	radius bands. Write $\gamma$ for its angular weight. The available
	linear constraints are $g_0\le\gamma\le g_1$,
	$\sigma_0\le\sigma\le s_0$, and $\sigma-\gamma\ge g_R$, where
	\[
	g_R=\max\left(0,\frac{(N+1)/2-m\|q\|_2-h\|q\|_2^2(1-m^2)/2}{a\|q\|_2}\right).
	\]
	This follows by summing $2a\operatorname{Re}q_i\ge1-hr_i^2$
	over the other indices. We may take $g_0=\max(0,AC_j/2)$ and
	$g_1=\min(s_0-g_R,(m-1/\|q\|_2)/a+m)$.
	Minimize $k\gamma+k_R(\sigma-\gamma)$ on the resulting polygon.
	For fixed $\gamma$, choose the lower feasible $\sigma$ when
	$k_R\ge0$ and the upper when $k_R<0$; then only the endpoints and
	$\gamma=\sigma_0-g_R$ clipped to the interval are needed.
	Add the reflected contribution in \eqref{grid:eq:global-signed}
	and compare with $D^2ae^{-E}$ in \eqref{outer:eq:signed-loss}.
	
	\step{Additional phase bound for a large reciprocal.}
	For $m>0.83$ and $R=m\|q\|_2>20$, use the moment recurrence
	\eqref{outer:eq:moment-recurrence} without requiring eligibility.
	Put $W=1-m^2$, $k=m-2.5/\|q\|_2$, let $U$ bound $|T|/\|q\|_2$ above,
	and set $d=e^{1-R}$. The endpoint with no deletion or with one
	additional deletion is bounded as in Appendix~\ref{cert:S.U.3-spike};
	for the comparison below the undeleted endpoint is at most $d$.
	Equations \eqref{outer:eq:coarse-moments} and
	\eqref{outer:eq:dominant-moment} give the sharper direct bound
	\[
	|T^2 A_1-1|\le W(k^{-2}+2U k^{-3})+(1+U\|q\|_2)d=:e.
	\]
	By \eqref{outer:eq:dominant-difference} its numerator has modulus
	at most $2W/(k^3\|q\|_2)+2d$. If $e<1$, then
	\[
	\frac{|Q-T|}{\|q\|_2}\le\frac{U^2[2W/k^3+2\|q\|_2 d]}{1-e}=:v.
	\]
	From $a\operatorname{Re}T\ge R-1$, obtain
	$\gamma_j\ge2(m-1/\|q\|_2)/a-v$. Replace $U$ by $\min(U,m+v)$,
	starting from $U=N/\|q\|_2-m$. A failed denominator test leaves the
	prior bounds in force.
	
	The angular root slabs use the following consecutive endpoints:
	\[
	\begin{array}{ll}
		a:&0.9,\ 0.925,\ 0.95,\ 0.975,\ 0.9875,\ 0.994,\ 1,\\
		y:&0,\ 0.018,\ 0.021,\ 0.024,\ 0.028,\ 0.033,\ 0.04,\ 0.055,\ 0.08,\\
		&0.12,\ 0.17,\ 0.24,\ 0.35,\ 0.50,\ 0.72,\ 1,\\
		m:&0,\ 0.25,\ 0.5,\ 0.7,\ 0.82,\ 0.9,\ 0.95,\ 0.978,\ 0.987421,\ 0.993,\ 1.
	\end{array}
	\]
	The degree variable is continuous on $[200,250]$.
	The first cover uses 54 angular panels, eight subsidiary bands
	and $L=3$ in \eqref{grid:eq:log-decrement}; the second uses 84
	panels, twelve bands and $L=7$. Each root slab either returns
	\texttt{open=0} or requests an alternate certificate. An eligible
	index with $m\ge0.987421$ has $W<0.025$ and is covered by
	Appendix~\ref{cert:S.G.5}. All 900 initial combinations are present
	in the archive, and no sample of an individual root is used.
	
	\subsection{Dominant reciprocal and the residual moments}\label{cert:S.G.5}
	
	Assume $200\le N\le250$, $R=m\|q\|_2$, $W=1-m^2\le0.025$, and
	$(1-a)R\le1$. Use $Q,T,V,U$ and $A_k(J_1)$ from
	Appendix~\ref{cert:S.U.3-spike} and $B=\sum_{i\ne j_0}q_i^2$.
	The exact recurrence \eqref{outer:eq:moment-recurrence} requires
	no further hypothesis on the root positions. Initially
	$\|q\|_2\ge\sqrt{199/(4W)}>44.60$, $a\ge1-1/(m\|q\|_2)$ and
	$\|q\|_2\le N\le250$. After at most three additional deletions the
	endpoint bound is $e^{2.5-R}$. The errors in $TA_0-1$ and
	$T^2A_1-1$ are at most $(1+|T|)e^{2.5-R}$ in the direct estimates;
	the numerator error in \eqref{outer:eq:dominant-difference} is
	at most $2e^{2.5-R}$. With $W\ge199/(4\cdot250^2)$ and
	$|T|\le250$, the errors used in the recurrences stay below
	$0.0001$ after division by $W$ and multiplication by a factor at
	most $2\cdot250^2$.
	
	Apply \eqref{outer:eq:coarse-U}--\eqref{outer:eq:dominant-update}
	with the initial lower norm $\sqrt{199/(4w)}$, lower radius
	$a_0=1-1/(\sqrt{1-w}H_0)$, and $199$ in the numerator of the
	norm update. Use six rounds, each with five $\kappa$ refinements
	and allowance $0.0001$. After every norm update replace $a_0$
	by the larger bound from eligibility. The first three numerical
	bounds in Table~\ref{grid:tab:dominant-200} are obtained in this way.
	
	For a fixed row $W\le w$, use \eqref{joins:eq:ratio-data} and
	\eqref{joins:eq:ratio-error} with $L_0=4$ and allowance $10^{-9}$
	in place of $10^{-12}$. Denote the resulting ratio error by
	$\varepsilon$. The improved norm lower bound exceeds $90$, so
	$R>89$; even $12\cdot250^8e^{2.5-89}<10^{-15}$. The recurrence
	also yields $|Q-T|\le\kappa V/\|q\|_2$ and
	$|\|q\|_2 A_2(\{i\})/A_1|\le\kappa$, including the enclosed endpoint
	errors. Set $M_0=2\sqrt{U^2-c^2}/c^2$ and use the two groups
	$S,S^c$ of Appendix~\ref{cert:S.U.3-small-rest}. The disk gives
	$a^2Y_S\le8\mathcal G_S$. Choose
	\[
	\eta=\frac{1.013M_0^2}{a^2\|q\|_2/8-4/c}.
	\]
	The denominator is positive on the verified domain and
	$1-(8/(a^2\|q\|_2))(4/c+M_0^2/\eta)>0$.
	The Cauchy--Schwarz inequality
	$2M_0\sqrt{V_SY_S}\le\eta V_S+M_0^2Y_S/\eta$ and
	\eqref{joins:eq:large-rest} then give
	\begin{equation}\label{grid:eq:dominant-signed}
		\mathcal G+\operatorname{Re}(Q-T)\ge K\frac V{\|q\|_2},
	\end{equation}
	where
	\begin{equation}\label{grid:eq:dominant-K}
		K=\min\left\{2c/U^2-\varepsilon-\eta,
		\frac{0.75-\sqrt{w/(1-w)}}{\sqrt w}-\kappa\right\}-10^{-8}.
	\end{equation}
	The second coefficient bounds the large-radius group, since
	$V_{S^c}/\|q\|_2\le\sqrt w\sum_{i\in S^c}r_i$.
	The final decrement absorbs the moment errors because
	$V/\|q\|_2\ge(N-1)/(4\|q\|_2)\ge0.199$. By
	\eqref{grid:eq:dominant-signed} and \eqref{outer:eq:dominant-slack}, $V/\|q\|_2\le1/K$,
	$W\le1/(K\|q\|_2)$, and $(1-a)\|q\|_2\le1/c$.
	
	\begin{table}[htbp]\centering\small
		\caption{Successive dominant-radius bounds for $200\le N\le250$.}
		\label{grid:tab:dominant-200}
		\begin{tabular}{@{}rrrrrrr@{}}\toprule
			$w$ & $\|q\|_2$ lower & $U$ upper & $\kappa$ upper & $\varepsilon$ upper & $K$ lower & $W$ upper\\\midrule
			$0.025$ & $90.716$ & $1.07123$ & $2.84473$ & $1.03721$ & $0.50052$ & $0.022024$\\
			$0.0221$ & $91.853$ & $1.06066$ & $2.73987$ & $0.92395$ & $0.67155$ & $0.016212$\\
			$0.0163$ & $94.013$ & $1.04175$ & $2.55490$ & $0.72101$ & $0.97896$ & $0.010866$\\
			$0.0110$ & $95.877$ & $1.02661$ & $2.40917$ & $0.55825$ & $1.22675$ & $0.008503$\\
			$0.0086$ & $96.692$ & $1.02031$ & $2.34919$ & $0.49053$ & $1.33025$ & $0.007775$\\
			$0.0079$ & $96.927$ & $1.01853$ & $2.33232$ & $0.47142$ & $1.35952$ & $0.007589$\\
			$0.0077$ & $96.994$ & $1.01803$ & $2.32756$ & $0.46601$ & $1.36781$ & $0.007538$\\\bottomrule
		\end{tabular}
	\end{table}
	Apply the rows successively, with $K$ from \eqref{grid:eq:dominant-K}.
	In the last row put $v=1/K$, $t_0=1/c$,
	$a_0=1-1/(pH_0)$. The disk and $|Q-T|\le\kappa V/\|q\|_2$ give
	\[
	\operatorname{Re}T\ge T_0:=\frac{N-1}2-\frac{(1+a_0)t_0v}{2a_0},
	\qquad R\ge T_0-\kappa v.
	\]
	Hence $X\le N-T_0+\kappa v-(N-1)/2$ and each remaining radius
	is at most $X+1/(1+a_0)<3.958$. Set $C=X(X+2/(1+a_0))$,
	so $\sum_{i\ne j_0}(r_i^2-\ell^2)\le C$.
	The disk gives $\operatorname{Re}T\ge(N-1)\ell-\varepsilon_0$
	with $\varepsilon_0=(1+a_0)t_0C/(2a_0H_0)$, and
	$\sum_{i\ne j_0}|q_i-\ell|^2\le C+2\ell\varepsilon_0$.
	By \eqref{outer:eq:centering-lower},
	$\operatorname{Re}(B/T)\ge\ell-(C+3\ell\varepsilon_0)/T_0$.
	Since all remaining radii are below $4$, the final ratio bound gives
	\begin{equation}\label{grid:eq:final-signed}
		\operatorname{Re}(Q-T)\ge2\ell-\frac{2(C+3\ell\varepsilon_0)}{T_0}
		-v\varepsilon-10^{-8}>0.3421.
	\end{equation}
	The comparisons at $N=200$ are conservative throughout the strip:
	the bound for $X$ is independent of $N$ and $T_0$ increases with $N$.
	Substituting \eqref{grid:eq:final-signed} in the disk bound gives
	\[
	X\le2\ell-N(1-a)\ell-0.3421+hC/(2a)\le2\ell-0.3421,
	\]
	since $C<16$ and $N\ell\ge100$. On the other hand,
	\eqref{grid:eq:deleted-cap} gives
	$X\ge(1+a/2)/[(1+a)^2(1-a/2)]$; the difference between $2\ell$
	and this lower bound is at most $0.26545$ in the final row.
	The two estimates are incompatible.
	The independent 144-bit fixed-point evaluation in
	\TZfile{proof/upstream_checked/sources/cutoff-201/spikeaudit.py}{\texttt{spikeaudit.py}}, recorded in
	\TZfile{proof/upstream_checked/sources/cutoff-201/spikeaudit.log}{\texttt{spikeaudit.log}}, includes positivity of every
	$\kappa$ denominator.
	
	\subsection{\texorpdfstring{The high-product bound for $200\le N\le250$}{The high-product bound for 200<= N<=250}}\label{cert:S.G.6}
	
	For $2.5\le E\le E_0$, use \eqref{joins:eq:entropy-box} and
	\eqref{joins:eq:high-envelopes} with $(N_0,N_1,0.16)=(200,250,0.18)$.
	The inequality $\log(1+1.2E_0)/E_0<0.18$ holds at $N_0=200$
	and improves with $N$. The three rectangles in
	\TZfile{proof/upstream_checked/sources/cutoff-201/high.json}{\texttt{high.json}}, checked by \TZfile{proof/upstream_checked/sources/cutoff-201/highverify.py}{\texttt{highverify.py}},
	have outward rational margins greater than $0.05489$.
	The program \TZfile{proof/upstream_checked/sources/cutoff-201/high.py}{\texttt{high.py}} uses the 80 elementary panel
	bounds specified after \eqref{joins:eq:high-envelopes}.
	
	Suppose $E\le2.5$ and $0.9\le a<1$. Since $\phi(4.5)>2.5$
	and $4.5^2/\phi(4.5)<7.25$, we have $\|q\|_2^2\le1.091N$.
	When $\operatorname{Re}G>a/4$, equation \eqref{outer:eq:shifted-decay}
	with $b=1/3$ gives decay $0.11a^2Nu$. The first-moment error is
	less than $1.091/(0.11^2\cdot0.9^2\cdot200)<0.557$; the primitive
	is below $e^{-0.9^2\cdot200/90}<0.166$ and the derivative
	endpoint below $e^{-0.11\cdot0.9^2\cdot200(2/3)}<0.00001$.
	Their sum contradicts the shifted integral identity.
	
	When $\operatorname{Re}G\le a/4$, equations
	\eqref{outer:eq:centroid-inverse} and \eqref{outer:eq:inverse-entropy}
	give $\E|\zeta|^2\le1-a^2/2+10.36E/N$. By Cauchy--Schwarz,
	$B\le\sqrt{(\|q\|_2^2/N)(1-a^2/2+10.36E/N)}<0.890$.
	Applying \eqref{outer:eq:first-centroid} gives
	\[
	P,|\mu|>1-\frac{1.091N}{(0.110N-1)^2}-e^{-0.110N}>0.50.
	\]
	Thus $E<0.694$, and $\phi(1.8)>0.694$ gives
	$\|q\|_2^2/N\le1+4.21\cdot0.694/200<1.015$.
	A new Cauchy--Schwarz estimate gives
	$B<\sqrt{1.015(0.595+10.36\cdot0.694/200)}<0.801$.
	The next application of \eqref{outer:eq:first-centroid} yields
	\[
	P,|\mu|>1-\frac{1.015N}{(0.199N-1)^2}-e^{-0.199N}>0.865.
	\]
	Hence $E<0.146$ and $\|q\|_2^2\le N+3.26E$.
	On $[0.90,0.94]$, Cauchy--Schwarz now gives $B<0.778$, while
	on $[0.94,1]$ it gives $B<0.755$. In
	\eqref{outer:eq:centered-primitive} the error coefficients are
	at most $94/N^2$ and $78/N^2$, respectively.
	In \eqref{outer:eq:cayley-endpoint}, $20N^2B^{n-2}<0.001$,
	verified at $N=200$ where the coefficient is largest.
	Putting $X=1-aP|\mu|$, we obtain
	$X\le[0.001+94(3.26/0.865+2N)/N^2]X<0.952X$,
	contradicting $X>0$.
	
	\subsection{Conditioning on a large radius}\label{cert:S.G.7}
	
	Use the notation of Appendix~\ref{cert:S.G.2}, and set
	$r_0=(1-a)^{-1}$. The signed coefficient satisfies
	\[
	A^2C_j=h(r_j-\ell)(r_0-r_j).
	\]
	Give index $j$ the probability weight
	$(r_j-\ell)/[N(1-\ell)]$ and write $\E_*$ for expectation with
	respect to the probability weights $(r_j-\ell)/[N(1-\ell)]$. For $U_j=(r_0-r_j)_+$ and
	$V_j=(r_j-r_0)_+$, equation \eqref{mid:eq:curvature} gives
	\begin{equation}\label{grid:eq:tilted-means}
		\E_* U=\frac{a\mathcal Q}{y(1-a)}=:B_+,
		\qquad \E_* V=\frac{aK}{y(1-a)}=:B_-.
	\end{equation}
	If $\mathcal Q>0$, the positive-curvature weighted mean in
	\eqref{grid:eq:weighted-radius} satisfies
	$r_C=r_0-\E_*U^2/\E_*U$. For an upper bound $R$ on all the
	$r_j$, disjointness of the supports of $U,V$ gives
	$\Pr_*(U>0)\le p$, where $p=1$ is always available, and
	$p=1-B_-/(R-r_0)$ may be used if $R>r_0$.
	By Cauchy--Schwarz,
	\begin{equation}\label{grid:eq:tilted-radius}
		r_C\le r_0-B_+/p.
	\end{equation}
	This improves $b_C=(r_C-1)/A$ in
	\eqref{grid:eq:two-support-exponents}. The program
	\TZfile{proof/upstream_checked/sources/cutoff-101/midtilt.cpp}{\texttt{midtilt.cpp}} uses the upper enclosure of $p$ and
	uses the improved probability bound only when its denominator
	is certified positive.
	
	For negative curvature, write
	$f(r)=\log[(1+t(r-1)/A)/(1+tr/\|q\|_2)]$ on $r\ge r_0$.
	The function is increasing and concave there for $0\le t\le A$,
	by differentiation, and $f(r_0)=0$. Consequently
	$f(r)/[(r-\ell)(r-r_0)]$ is nonincreasing.
	The lower exponent $q_-$ in \eqref{grid:eq:two-support-exponents}
	may therefore be multiplied by $-\log(1-v)/v$, evaluated at the
	upper radius endpoint, where
	\[
	v=\frac{t[(1-a)b_{\max}-1/\|q\|_2]_+}{1+tb_{\max}}.
	\]
	A lower bound for the multiplier is $1+v/2+v^2/3+v^3/4$.
	If the support does not contain any $r>r_0$, the negative
	curvature is zero and no further bound is needed.
	
	For the two marked-radius/variance slabs indexed by $(59,14)$
	and $(59,15)$, subdivide both coordinates into four equal parts
	and use the angular criteria on the 16 resulting boxes, in the
	coordinates $(a,y,m,N)$, with $y=1-a^2D^2$ and $0\le m\le1$.
	The initial radial entropy satisfies
	$E\ge AD-\log(1+AD)>2.5$ on each box by
	\eqref{eq:scaled-log-derivative} at $t=A$. The same substitution,
	without further subdivision, certifies the two other slabs in
	\TZfile{proof/upstream_checked/sources/cutoff-101/middle.json}{\texttt{middle.json}}. This is a containment of continuous
	boxes, not a substitution of sample values.
	
	\subsection{M\"obius constraints for an angular box}\label{cert:S.G.8}
	
	Retain the distinguished reciprocal $Q$, its modulus $R$, and
	$T=\sum_{i\ne j_0}q_i$, $V=\sum_{i\ne j_0}r_i^2$ from
	Appendix~\ref{cert:S.U.3-spike}. Let $r_2$ be any upper bound
	for the other radii. Use the moments $A_k$ of the remaining
	product as defined there and put
	$S_k=\sum_{j\ne j_0}q_j^2 A_k(\{j\})$.
	The recurrence \eqref{outer:eq:moment-recurrence} gives
	\begin{equation}\label{grid:eq:mobius-moments}
		TA_0=1-F_{j_0}(a)-S_1,\qquad
		TA_1=A_0-aF_{j_0}(a)-S_2.
	\end{equation}
	The disk bounds imply $\operatorname{Re}T\ge L_0$ and
	$|T|\le N-R$, where
	\[
	L_0=\max\left(\frac{R-1}a,\frac{N-1-hV}{2a}\right).
	\]
	Suppose $L_0>R$. Equation \eqref{grid:eq:mobius-moments} gives
	\begin{equation}\label{grid:eq:mobius-identity}
		\begin{aligned}
			T^2(A_0-QA_1)={}&(T-Q)(1-S_1)+QT S_2\\
			&+(-T+Q+aQT)F_{j_0}(a).
		\end{aligned}
	\end{equation}
	Set $\gamma=QT/(T-Q)$. Since $\operatorname{Re}T\ge L_0$,
	$|1/T-1/(2L_0)|\le1/(2L_0)$. The identity
	$1/\gamma=1/Q-1/T$ gives
	$|1/\gamma+1/(2L_0)|\ge1/R-1/(2L_0)$.
	Inverting the exterior disk shows that $\gamma$ belongs to the
	closed disk with real diameter $[-R,RL_0/(L_0-R)]$. Consequently
	\[
	|1-x\gamma|\le M_0(x):=\max(1+xR,xRL_0/(L_0-R)-1),\quad x\ge0.
	\]
	Divide \eqref{grid:eq:mobius-identity} by $T-Q$ and use
	\eqref{outer:eq:dominant-primitive}, $P\le Re^{1-R}$, and
	$|F_{j_0}(a)|\le P/R$. The resulting necessary inequality is
	\begin{equation}\label{grid:eq:mobius-test}
		\begin{aligned}
			1\le{}& V\int_0^a xM_0(x)\max_{j\ne j_0}|F_{jj_0}(x)|\,dx
			+M_0(a)e^{1-R}\\
			&+\frac{aR e^{1-R}(N-R)^2}{(N+1)(L_0-R)}.
		\end{aligned}
	\end{equation}
	The two-deletion product in \eqref{grid:eq:mobius-test} is at most
	\[
	\min\left(e^{-(L_0-r_2)x+Vx^2/2},
	e^{-(R+\ell-2)x/a}\right).
	\]
	The second bound uses the chord and
	$\sum_{i\notin\{j,j_0\}}(r_i-1)=2-R-r_j\le2-R-\ell$.
	For $R>3$ it is at most one. On each integration panel the
	Gaussian exponent is bounded by the larger of its two endpoint
	values. The program \TZfile{proof/upstream_checked/sources/cutoff-101/angmob.cpp}{\texttt{angmob.cpp}} uses
	\eqref{grid:eq:mobius-test} only if its right side is strictly
	less than one.
	
	\subsection{\texorpdfstring{Parameter intervals down to $N=100$}{Parameter intervals down to N=100}}\label{cert:S.G.9}
	
	The middle and boundary tests of Appendices~\ref{cert:S.G.2}
	and~\ref{cert:S.G.3} apply also to the smaller degree strips listed
	in the archive. Every witness records its full degree interval;
	a certificate for a wider interval also covers its subinterval.
	For the integer-degree variant, a box for $b=N^{-1/2}$ can be
	removed if
	$[\lceil1/b_{\rm hi}^2\rceil,\lfloor1/b_{\rm lo}^2\rfloor]$
	is empty. Otherwise intersect it with the reciprocal square
	roots of the first and last surviving integer, using outward
	arithmetic. All other coordinates still range continuously.
	
	\subsubsection{Endpoint cost in the signed middle integral}
	\label{cert:S.G.9-section-4}
	
	Let $a'=aN/(N+1)$ and $f=|F(a)|$.
	Equation \eqref{outer:eq:signed-loss} shows that the signed
	comparison need only exceed $a'P+f-P$. Since
	$f\le\min(P,e^{-8\Lambda/9})$, this is at most
	$a'\min(P,e^{-8\Lambda/9})$. Moreover,
	\eqref{grid:eq:reflection-weight} and
	\eqref{grid:eq:two-support-exponents} at $t=A$ give
	\[
	\frac fP\le\min\left(e^{-\Lambda/[h(1+b_\lambda A)^2]},e^{-q_-(A)}\right).
	\]
	Thus one can also use
	\[
	\left[a'-1+\min\left(e^{-\Lambda/[h(1+b_\lambda A)^2]},e^{-q_-(A)}\right)\right]P.
	\]
	If the coefficient of $P$ is nonnegative, use its upper enclosure;
	if it is negative, use the lower enclosure from the two-moment
	radial comparison in Appendix~\ref{cert:S.G.1-section-1}.
	The factor $a'$ is the exact primitive normalization in
	\eqref{outer:eq:primitive}. The refinements to
	\TZfile{proof/upstream_checked/sources/cutoff-101/mid10.cpp}{\texttt{mid10.cpp}} occur in \TZfile{proof/upstream_checked/sources/cutoff-126/midsigned.cpp}{\texttt{midsigned.cpp}}
	and \TZfile{proof/upstream_checked/sources/cutoff-101/midi.cpp}{\texttt{midi.cpp}}.
	
	\subsubsection{Large product at the boundary}\label{cert:S.G.9-section-8}
	
	Assume $E\le2.5$. Choose an upper bound $R$ for the moduli and
	$K$ for $(r-1)^2/\phi(r-1)$, so $\|q\|_2^2\le N+KE$.
	The fixed-point calculation finds $z>0$ with $\phi(z)>E$,
	and takes $R=1+z$, $K=z^2/\phi(z)$.
	By \eqref{eq:reflected-factor-square},
	$\sum_j|1-aq_j|^2\le\|q\|_2^2-2\Lambda/h$. Consequently,
	\[
	B:=\sqrt{\|q\|_2^2/N-2\Lambda/(hN)}\ge\E|1-aq|,
	\qquad J_1:=\frac{N-h\|q\|_2^2}2+\frac Mh\le aNx.
	\]
	For $a\in[a_0,a_1]$, bound $\Lambda/(hN)$ below by
	$(1-a_1/2)\log(1+z)/z$, with
	$z=N(1-a_0^2)(1-a_0/2)$; this remains valid at $a_1=1$
	by continuity.
	
	Along $q_j(v)=\mu+v(q_j-\mu)$, $0\le v\le1$, the sum of
	reciprocals is unchanged, the sum of squared moduli is at most
	$\|q\|_2^2$, the moduli are at most $R$, and the average of
	$|1-aq_j(v)|$ is at most $B$ by convexity. For $d=1,2$ and
	any $d$ omitted factors, the Gaussian and chord bounds give
	\begin{equation}\label{grid:eq:smallG-deletion}
		\min\{e^{-(J_1-daR)t+a^2\|q\|_2^2t^2/2},e^{-[N(1-B)-d]t}\},
		\qquad 0\le t\le1.
	\end{equation}
	Let $I_d$ denote the integral over $[0,1]$ of $t^d$ times
	\eqref{grid:eq:smallG-deletion}. The quadratic exponent is
	enclosed on each panel by its larger endpoint value. The
	ordinary identity with its exact primitive coefficient gives
	\begin{equation}\label{grid:eq:smallG-product}
		P,|\mu|\ge p_0:=\frac{1+1/N}{a}
		(1-B^N-a^2\|q\|_2^2 I_1).
	\end{equation}
	Using \eqref{grid:eq:smallG-product}, replace the upper bound for $E$ by
	$\min(E,-\log p_0)$ when
	$p_0>0$; if $p_0>1$ there is an immediate contradiction.
	For the centered identity use $V_c=N(s-|\mu|^2)\le KE+2N(1-|\mu|)$.
	The argument of Appendix~\ref{cert:S.U.1-centered} gives centered
	error at most $(N+1)a^2 V_c I_2/2$: the interpolation derivative
	has factor $v(at)^2/N$ times the squared pair differences,
	and integration in $v$ gives $1/2$.
	Since $E\le(1-P)/p_0$ and $X=1-aP|\mu|$ bounds both
	$1-P$ and $1-|\mu|$, the error is at most
	$X(N+1)a^2 I_2(K/p_0+2N)/2$. The endpoint estimate
	\eqref{outer:eq:cayley-endpoint} therefore gives the exclusion
	criterion
	\begin{equation}\label{grid:eq:smallG-final}
		\frac{(N+1)a^2 I_2}2(K/p_0+2N)+20N^2B^{N-1}<1.
	\end{equation}
	The integer-only program \TZfile{proof/upstream_checked/sources/cutoff-101/smallGverify.py}{\texttt{smallGverify.py}}
	checks \eqref{grid:eq:smallG-final} on the 612 combinations of $N=100,\ldots,150$ and the
	twelve radius intervals of length $0.005$ from $0.94$ to $1$.
	The largest accepted comparison is below $0.981$. This calculation
	does not require a centroid split.
	
	\subsubsection{Angular allocation and dominant-radius feasibility}
	\label{cert:S.G.9-section-20}
	
	Designate the largest normalized radius $m$ and put
	\begin{equation}\label{grid:eq:residual-two-moments}
		\begin{aligned}
			X&=N-m\|q\|_2-(N-1)\ell,\\
			X_2&=(1-m^2)\|q\|_2^2-(N-1)\ell^2-2\ell X.
		\end{aligned}
	\end{equation}
	In \eqref{grid:eq:residual-two-moments}, $X$ and $X_2$ are the sum and the sum of squares of the other
	nonnegative shifted radii $r_i-\ell$. Hence
	\begin{equation}\label{grid:eq:residual-feasible}
		X^2/(N-1)\le X_2\le X^2,
		\qquad r_i\le\ell+\min(X,\sqrt{X_2})\quad(i\ne j_0).
	\end{equation}
	Remove infeasible cells before the angular integration.
	The dominant-radius test \TZfile{proof/upstream_checked/sources/cutoff-101/sharpdom.py}{\texttt{sharpdom.py}}, with the
	endpoint errors in Appendix~\ref{cert:S.G.10}, also succeeds for
	$W\le0.026$ in every two-degree band from $100$ to $150$;
	\TZfile{proof/upstream_checked/sources/cutoff-101/dom26.py}{\texttt{dom26.py}} performs the checks.
	
	The signed angular comparison \eqref{grid:eq:global-signed}
	uses $\sum_j k_j\gamma_j$. Keep the designated largest coefficient
	separately. For each remaining radius band, let $k,g_0,g_1$ be its
	certified lower coefficient and lower and upper angular charges.
	For any real $\eta$, the minimum of $(k-\eta)\gamma_j$ on the
	band is at least $\min((k-\eta)g_0,(k-\eta)g_1)$.
	Assign nonnegative weights $w_j$ on the remaining indices with
	sum one. The verifier may choose uniform weights, or weights
	proportional to $m_j^2$, $m_j-\ell/\|q\|_2$, or
	$(m_j-1/\|q\|_2)^2$, or convex combinations of the normalized
	choices. If for every permissible band
	$(k-\eta)\gamma_j\ge C w_j$, then
	\[
	\sum_{j\ne j_0}k_j\gamma_j\ge\eta\sum_{j\ne j_0}\gamma_j+C.
	\]
	The program verifies every band with outward arithmetic, including
	zero weights. Choices involving a zero normalizing sum are omitted.
	The resulting lower bound is used with the same polygon of linear
	constraints from Appendix~\ref{cert:S.G.4}.
	
	An alternative to the reflected contribution in
	\eqref{grid:eq:global-signed} follows from
	$\sum_jC_j=1-D^2$. If $J_0$ bounds all scaled radial masses below,
	and $\alpha_j\gamma_j\ge(C_j)_+$, replace $K_j$ in that comparison
	by $K_j+\theta J_0\alpha_j$ and add $\theta J_0(D^2-1)$.
	The remaining $(1-\theta)J_0$ times the certified lower total
	negative curvature is also available. When $C_j<0$ and $g_1>0$
	bounds $\gamma_j$ above, one can take the negative upper bound
	$C_j/g_1$ in the angular decrement, rather than zero.
	Also the disk gives
	$\gamma_j\ge\max(0,[(1-a)m_j-1/\|q\|_2]/a)$.
	The separate radial cost remains nonnegative.
	
	\subsection{Endpoint errors for one dominant reciprocal}\label{cert:S.G.10}
	
	The source \TZfile{proof/upstream_checked/sources/cutoff-101/sharpdom.py}{\texttt{sharpdom.py}} replaces the fixed small
	error allowances in the scalar moment iteration by explicit
	positive upper bounds, both on the strips $150\le N\le200$ and
	on the two-degree strips starting at $N=100$.
	Let $H_*,H^*$ be lower and upper bounds for $\|q\|_2$, $m\ge p$,
	$N\ge N_0$. Write
	\[
	\varepsilon_* = e^{2.5-pH_*},\qquad
	W_{\min}=(N_0-1)/(4(H^*)^2).
	\]
	The original endpoint-error field is denoted by \texttt{D};
	it corresponds to $\varepsilon_*$ here, not to the radial
	variance parameter $D$. Every remaining product with at most
	three extra deletions has endpoint modulus at most
	$\varepsilon_*$. The marked primitive has error
	$|QA_1-A_0|\le\varepsilon_*$, so the endpoint part of the numerator
	in \eqref{outer:eq:dominant-difference} is at most $2\varepsilon_*$.
	By \eqref{outer:eq:moment-recurrence}, with $k=m-2.5/\|q\|_2$,
	\begin{equation}\label{grid:eq:endpoint-coarse}
		\begin{aligned}
			|TA_0-1|&\le W/k^2+\varepsilon_*,\\
			|T^2 A_1-1|&\le(3/k^2+2\sqrt W/k^3+6W/k^4)W\\
			&\qquad+(1+N+(H^*)^2)\varepsilon_*.
		\end{aligned}
	\end{equation}
	Indeed the recursion for $TA_2(\{i\})$ contributes an endpoint
	term of size at most $V\varepsilon_*\le(H^*)^2\varepsilon_*$.
	Comparing $QA_1$ with $A_0$ gives the initial $U$ estimate with
	positive denominator $1-W/k^2-(1+N)\varepsilon_*$.
	For subsequent refinements use instead
	\begin{equation}\label{grid:eq:explicit-e}
		|T^2 A_1-1|\le e+e_0,\quad
		e=(k^{-2}+2U k^{-3})W,\quad e_0=(1+N)\varepsilon_*.
	\end{equation}
	This follows directly from the first inequality in
	\eqref{grid:eq:endpoint-coarse} and the second-order moment
	bound in \eqref{outer:eq:dominant-moment}. Equations
	\eqref{outer:eq:dominant-difference} and \eqref{grid:eq:explicit-e}
	give, if $e+e_0<1$,
	\[
	\frac{|Q-T|}{W\|q\|_2}\le
	\frac{U^2[2/k^3+2H^*\varepsilon_*/W_{\min}]}{1-e-e_0}.
	\]
	
	For the ratio estimate \eqref{joins:eq:ratio-data} use
	$c'=c-L_0/H_*$, where $r_i\le L_0$ and $|T-q_i|\ge c'\|q\|_2$.
	The endpoint contributions to the normalized errors in
	$A_1(\{i\})-(T-q_i)^{-2}$ and
	$A_2(\{i\})-2(T-q_i)^{-3}$ are bounded respectively by
	\begin{equation}\label{grid:eq:explicit-ratio-end}
		\begin{aligned}
			&\varepsilon_*[(c')^{-2}+H^*/c'],\\
			&\varepsilon_*[2/(c')^3+2H^*/(c')^2+(H^*)^2/c'].
		\end{aligned}
	\end{equation}
	For the second expression, apply the recurrence at $k=2$ and
	use the first error bound; the endpoint $a^2F_{ij_0}(a)$ is
	bounded by $\varepsilon_*$. The other terms are $P_2W$ with
	$P_2$ as in \eqref{joins:eq:ratio-data}. Multiply their sum
	and the second endpoint term by $U^2/(1-e-e_0)$ to obtain the
	first part of the error in the ratio
	$\|q\|_2 A_2(\{i\})/A_1-2\|q\|_2/T$. The other part is bounded by
	\[
	\frac{2[(1-L_0/(cH_*))^{-3}-1+e+e_0]}{c(1-e-e_0)}.
	\]
	The residual outside the sum of moment ratios in
	\eqref{outer:eq:dominant-difference} is at most
	\begin{equation}\label{grid:eq:explicit-additive}
		\frac{2\varepsilon_*U^2(H^*)^2}{1-e-e_0}.
	\end{equation}
	All bounds are evaluated directly by \TZfile{proof/upstream_checked/sources/cutoff-101/sharpdom.py}{\texttt{sharpdom.py}}.
	For the five strips from $150$ to $200$, the final upper bounds
	for $X$ are $0.609,0.423,0.312,0.221,0.172$, respectively,
	against the required lower bound greater than $0.735$.
	
	\subsection{\texorpdfstring{Parameter intervals down to $N=80$}{Parameter intervals down to N=80}}\label{cert:S.G.11}
	
	The normalization and the small-radius exclusion in
	Lemma~\ref{lem:small-radius} allow the same middle and boundary
	coordinates as in Appendices~\ref{cert:S.G.2} and~\ref{cert:S.G.3}.
	The large-variance exclusion \eqref{grid:eq:tail-payment} works
	already for $N\ge60$ and $a\ge0.24$: since $\|q\|_2\ge\sqrt{60}>D$
	for feasible $aD<1$, one has $AD\ge aD^2$.
	The radial tail therefore dominates $a(1+AD)e^{-AD}$.
	When $D\ge1.8$, $a<1/1.8$, so
	\[
	M\ge\log[1+60(1-1/1.8^2)(1-1/(2\cdot1.8))].
	\]
	It follows that $e^{-8\Lambda/9}<0.05$, and
	$3/1.8^2+0.05<1$ excludes the large-$D$ range, including
	$D>1.90$ below degree $N=100$.
	
	The high-annulus small-entropy checks use the fixed-point log for
	$80\le N\le99$ and its overlap at $N=100$.
	The eligible range $W\le0.025$, $(1-a)R\le1$, is checked by
	\TZfile{proof/upstream_checked/sources/cutoff-91/sharpdom.py}{\texttt{sharpdom.py}} on the two-degree strips in $[80,100]$.
	The cellwise refinement in Appendix~\ref{cert:S.G.12} requires
	only the physical input conditions there, rather than the
	uniform $W\le0.025$ hypothesis. The tilted-occupancy comparison
	is \eqref{grid:eq:tilted-radius}. The program
	\TZfile{proof/upstream_checked/sources/cutoff-91/angerestr.cpp}{\texttt{angerestr.cpp}} also intersects $y$ with
	$1-a^2D^2$ in each subdivided box and, when $D$ has positive
	lower endpoint, intersects $a$ with $\sqrt{1-y}/D$.
	Both operations preserve every feasible configuration. All small
	endpoint errors are enclosed as in Appendix~\ref{cert:S.G.10}.
	
	The middle verifier \TZfile{proof/upstream_checked/sources/cutoff-91/midfast.cpp}{\texttt{midfast.cpp}} implements the
	formulas in \TZfile{proof/upstream_checked/sources/cutoff-91/midthird.cpp}{\texttt{midthird.cpp}}, with sign-specific
	interval products, cached moment and reflection remainders, and
	early rejection of inconclusive upper bounds. The conditioning
	in \TZfile{proof/upstream_checked/sources/cutoff-91/midpeak.cpp}{\texttt{midpeak.cpp}} uses the fact that, if the actual
	largest radius is at least $r_g$, its mass under the tilted
	probability in \eqref{grid:eq:tilted-means} is at least
	$p=(r_g-\ell)/[N(1-\ell)]$. For the random variable
	$X=(r_0-r)_+$ with tilted mean $B=\E_*X$, the variance
	decomposition gives
	\[
	\operatorname{Var}_*(X)\ge\frac{p}{1-p}[B-(r_0-r_g)_+]_+^2.
	\]
	The endpoint $p=1$ is treated directly from the constant variable.
	In addition, if $b_g\ge0$ is the actual largest deviation,
	\[
	L(t)\le\exp[-\phi(tb_g)-\phi(t\sqrt{D^2-b_g^2})],
	\]
	by the decrease of $\phi(v)/v^2$ applied to the remaining
	indices. Each of the four largest-radius subintervals uses
	both the ordinary support and the entropy bounds. The full raw
	cell is accepted only if all four subintervals are excluded.
	
	\subsection{Dominant reciprocal conditioned on the box}\label{cert:S.G.12}
	
	In a cell, retain the actual enclosures for $N,a,\|q\|_2,m$ in the
	estimates of Appendix~\ref{cert:S.G.10}. Put $R=m\|q\|_2$,
	$W=1-m^2$, $V=W\|q\|_2^2$, $v=V/\|q\|_2$, and
	$C=V-(N-1)\ell^2$. The disk gives
	\[
	\operatorname{Re}T\ge T_0:=(N-1)\ell-hC/(2a).
	\]
	The hypotheses $R\ge12$ and $(1-a)R\le1$ are tested before
	using the cellwise criterion. With $k=m-2.5/\|q\|_2$ and
	$c=\max(m-2/\|q\|_2,T_0/\|q\|_2)$, take as initial $U$ the smaller of
	$(N-R)/\|q\|_2$ and the coarse bound from
	\eqref{grid:eq:endpoint-coarse}. Set $\varepsilon_*=e^{2.5-R}$
	in \eqref{grid:eq:explicit-e}. The local estimate is
	\begin{equation}\label{grid:eq:cellwise-U}
		|Q-T|\le\frac{U^2(2v/k^3+2\|q\|_2^2\varepsilon_*)}{1-e-e_0}.
	\end{equation}
	Use \eqref{grid:eq:cellwise-U} and $|T|\le R+|Q-T|$ to improve $U$ whenever possible.
	All denominators must be positive. Let $L_0$ be the upper bound
	for the other radii from \eqref{grid:eq:residual-feasible}, and
	use $c'=c-L_0/\|q\|_2$ in \eqref{grid:eq:explicit-ratio-end} to
	obtain the ratio error $\varepsilon$ and the additive error
	$\eta$ in \eqref{grid:eq:explicit-additive}. Then, by
	\eqref{outer:eq:centering-lower},
	\[
	B_0=\frac{C+3\ell hC/(2a)}{T_0},\qquad
	\operatorname{Re}(Q-T)\ge2\ell-2B_0-\varepsilon v-\eta.
	\]
	Hence the cell is excluded by
	\begin{equation}\label{grid:eq:cellwise-test}
		T_0+2\ell-2B_0-\varepsilon v-\eta>R,
	\end{equation}
	which contradicts $\operatorname{Re}Q\le R$. Every variable in
	\eqref{grid:eq:cellwise-test} is enclosed directly by the verifier;
	no lower bound for $|Q-T|$ from an assumed relative phase is used.
	
	\subsubsection{Variance-centered first moment}\label{cert:S.G.12-section-4}
	
	Let $\widehat\mu=\mu/\|q\|_2$ be the arithmetic mean of the
	normalized reciprocals, and set
	$Z=\sum_j|\widehat q_j-\widehat\mu|^2=1-N|\widehat\mu|^2$.
	Define the centered expression
	\[
	\mathcal J(t)=(1-t\widehat\mu)\widetilde F(t)
	+n\widehat\mu\int_0^t\widetilde F(u)\,du.
	\]
	Differentiation gives
	$\mathcal J'(t)=-\sum_j(\widehat q_j-\widehat\mu)\widetilde F_j(t)$.
	For any $\xi\in\mathbb C$, since $\sum_j(\widehat q_j-\widehat\mu)=0$,
	\[
	(1-t\xi)\mathcal J'(t)=-t\sum_{j=1}^N
	(\widehat q_j-\widehat\mu)(\widehat q_j-\xi)\widetilde F_j(t).
	\]
	By Cauchy--Schwarz the right side is bounded by
	$t\sqrt Z\sqrt{Z+N|\xi-\widehat\mu|^2}\max_j|\widetilde F_j(t)|$.
	Minimize the quotient after division by $|1-t\xi|$. Indeed,
	Cauchy--Schwarz also gives
	\[
	|1-t\xi|^2\le(Z+N|\xi-\widehat\mu|^2)
	\left(\frac{|1-t\widehat\mu|^2}{Z}+\frac{t^2}{N}\right),
	\]
	with equality attainable (or approached) by a suitable $\xi$.
	It follows that
	\begin{equation}\label{grid:eq:variance-centered}
		|\mathcal J'(t)|\le
		\frac{tZ\max_j|\widetilde F_j(t)|}{\sqrt{1-2t\operatorname{Re}\widehat\mu+t^2/N}}.
	\end{equation}
	The expression has its continuous interpretation in degenerate
	cases; the checker uses it only with a positive lower bound for
	the denominator. At $t=A$, the primitive in $\mathcal J(A)$
	is bounded by $aP$, and
	$|1-A\widehat\mu|\le\sqrt{1-2A\operatorname{Re}\widehat\mu+a^2}$.
	Integrating \eqref{grid:eq:variance-centered} gives a further
	necessary first-moment inequality, with initial value
	$\mathcal J(0)=1$. The program \TZfile{proof/upstream_checked/sources/cutoff-91/midmean.cpp}{\texttt{midmean.cpp}}
	uses four subdivisions of the interval for
	$N\operatorname{Re}\widehat\mu=\sigma$ (from its certified lower
	bound to $N/\|q\|_2$), along with the Gaussian envelope
	for each deleted product; it also accepts clipped $a,D$ fragments.
	The inequality is an additional local test, not a certificate
	of a whole degree strip by itself.
	
	\subsection{A third-moment deletion bound}\label{cert:S.G.13}
	
	Use the notation of Appendix~\ref{cert:S.G.2}. Let
	$v=D^2/N$, $c=\ell/\|q\|_2$, let $g$ bound the positive deviations
	$b_i$, and write $T_3=\sum_{i=1}^N b_i^3$.
	Since $m_i=1/\|q\|_2+ab_i$, $C_i=m_i^2-b_i^2$, and $\sum_i b_i=0$,
	\[
	h T_3=\sum_i b_i(C_i)_--\sum_i b_i(C_i)_++2aD^2/\|q\|_2.
	\]
	On the support $C_i<0$, the disk and $r_i>1/(1-a)$ imply
	$b_i>1/((1-a)\|q\|_2)=:L_0$. On the positive support,
	$b_C$ is an upper bound for the weighted mean in
	\eqref{grid:eq:two-support-exponents}. Therefore
	\[
	\frac{L_0K-b_C\mathcal Q+2aD^2/\|q\|_2}{h}\le T_3
	\le\frac{gK+c\mathcal Q+2aD^2/\|q\|_2}{h}.
	\]
	The upper bound uses $b_i\ge-c$.
	By expanding $m_i^3$, the moment in \eqref{mid:eq:third-basic}
	is exactly $(1+2a^2D^2)/\|q\|_2+a^3T_3$.
	
	For the upper Radau law on $b=-v/g$ and $g$,
	the third-moment sum is $T_{\rm hi}=D^2(g+b)$.
	The nonnegative remainder is
	\[
	T_{\rm hi}-T_3=\sum_{i=1}^N(g-b_i)(b_i-b)^2.
	\]
	For $f(x)=\phi(tx)$, the third divided difference at
	$x,g,b,b$ is
	\begin{equation}\label{grid:eq:third-divided}
		-\int_0^t\frac{u^2\,du}{(1+ux)(1+ug)(1+ub)^2}.
	\end{equation}
	This follows by integrating the divided difference of
	$x/(1+ux)$ in the integral representation of $\phi(tx)$.
	The magnitude in \eqref{grid:eq:third-divided} is at least
	$t^3/[3(1+3gt/4)^2]$: use $x\le g$, $b\le0$, and Jensen
	with probability density $3u^2/t^3$. Thus the lower Radau bound
	for $\sum_i\phi(tb_i)$ can be increased by
	\[
	(T_{\rm hi}-T_3)\frac{t^3}{3(1+3gt/4)^2}.
	\]
	For $f(x)=x^2/(1+tx)$ the divided difference is instead
	$-t/[(1+tx)(1+tg)(1+tb)^2]$. Hence the lower Radau bound for
	$\sum_i b_i^2/(1+tb_i)$ increases by
	$t(T_{\rm hi}-T_3)/(1+tg)^2$.
	
	At the lower Radau law on $-c$ and $b'=v/c$,
	$T_{\rm lo}=D^2(b'-c)$ and
	\[
	T_3-T_{\rm lo}=\sum_{i=1}^N(b_i+c)(b_i-b')^2.
	\]
	The corresponding upper bound for $\sum_i\phi(tb_i)$ decreases by
	\[
	(T_3-T_{\rm lo})\frac{t^3}{3(1+3gt/4)(1+3b't/4)^2},
	\]
	and the upper bound for $\sum_i b_i^2/(1+tb_i)$ decreases by
	$t(T_3-T_{\rm lo})/[(1+tg)(1+tb')^2]$.
	Use \eqref{grid:eq:third-divided} with $1-cu\le1$,
	$x\le g$, and Jensen for the positive convex function
	$[(1+ug)(1+ub')^2]^{-1}$. The verifier may retain a weaker
	curvature-moment enclosure if the sharper $T_3$ estimate is
	unavailable. The optional exponential interpolation uses the
	rigorous table entry at $k/256$, multiplied by $1-\delta$ or
	$1-\delta+\delta^2/2$ for the lower or upper factor, respectively,
	where $\delta=x-k/256\in[0,1/256]$. Both factors preserve the
	outward enclosure.
	\FloatBarrier
	
	\section{The finite proof graphs}\label{cert:S.D}
	
	\noindent\textit{Certificate family D.}
	The sixty closed proof graphs in Proposition~\ref{prop:finite}
	contain 108,873 nodes and 89,472 rule entries, corresponding to
	46,551 distinct source claims. The degree and zero-based primitive
	rule index identify the line of the generation transcript.
	The closed-cover induction in Proposition~\ref{prop:finite} requires
	coverage of the part of each application box outside the primitive
	parent and every intersection with the returned residual boxes,
	including shared faces. Children have strictly smaller indices,
	and every root box must be discharged. The analytic rules are
	proved in Section~\ref{sec:native-derivations}; the Newton and
	weighted determinant rules are specified in
	Sections~\ref{sec:single-newton-boundary} and~\ref{sec:weighted-determinant-replacement}.
	The program
	\TZfile{new2/audit/audit_angular_applications.py}{\texttt{audit\_angular\_applications.py}}
	establishes the required inclusions at all 1,366 uses of the
	earlier angular rule. Its replacement covers 447 source claims and
	contains 14,346 arithmetic nodes. The file index identifies the programs, input
	partitions and outputs. The arithmetic conventions are given in
	Appendix~\ref{sec:replay}.
	
	\section{The Newton boundary cover}\label{cert:S.C}
	
	\noindent\textit{Certificate family C.}
	The boundary verification in Proposition~\ref{prop:finite} uses the
	two rational comparisons in \eqref{eq:two-boundary-comparisons}
	on all 409 boundary bands, without further subdivision.
	The comparisons also replace the old Newton/half-plane support
	at 161 distinct local records, comprising 189 applications.
	For each application the certified residual union is contained
	in the union required by the proof graph. The original boundary
	and rule indices record the domains and provenance, and do not
	introduce additional tests that must be accepted. The archive index
	identifies the source files, input partitions and recorded outputs.
	
	\section{The weighted determinant rule}\label{cert:S.W}
	
	\noindent\textit{Certificate family W.}
	The weighted determinant rule of
	Section~\ref{sec:weighted-determinant-replacement} is used in
	Proposition~\ref{prop:finite}. Its arithmetic combines the
	compression determinant, joint reflection lower bound, exact
	finite radial extremizer, quartic correction, and certified panel
	integration established in that section. The closed subdivision
	covers all 4,382 complete graph application boxes, corresponding
	to 2,993 distinct source claims, with 874,558 nodes and 398,867
	integral leaves. The program
	\TZfile{new4/matrix/verify_no_profiles.py}{\texttt{verify\_no\_profiles.py}}
	checks the arithmetic reports, traces and cover at every
	node--parent intersection used by the proof. Its
	\texttt{--full-arithmetic} option recomputes the contractions and leaf
	bounds. The subdivision has no unresolved leaves.
	
	\endgroup

\end{document}